\documentclass[11pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,longtable,microtype}
\usepackage[hmargin=28mm,top=29mm,bottom=29mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{153D54}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{branch}{HTML}{11665F}
\definecolor{ochre}{HTML}{87450F}
\usepackage[hidelinks,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={Finite solvable descent on curves and the section conjecture over number fields},
 pdfauthor={Sihan Chen},pdfsubject={Arithmetic geometry and the fundamental group of curves}}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\et}{\mathrm{\acute{e}t}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\G}{\mathbb{G}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cS}{\mathcal{S}}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\aug}{aug}
\DeclareMathOperator{\codim}{codim}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\qb}{\overline{\Q}}
\newcommand{\kb}{\overline K}
\newcommand{\trd}{\operatorname{trdeg}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\cW}{\mathcal W}
\newcommand{\cX}{\mathcal X}
\newcommand{\cR}{\mathcal R}
\newcommand{\Ql}{\Q_\ell}
\newcommand{\Zl}{\Z_\ell}
\newcommand{\Gm}{\G_{\mathrm m}}
\newcommand{\wh}{\widehat}
\newcommand{\sym}{\mathrm{sym}}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\cokerop}{\operatorname{coker}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\df}{\mathrm d}
\newcommand{\shag}{\mathrm{Sha}}
\DeclareMathOperator{\Ann}{Ann}
\title{Finite solvable descent on curves and the section conjecture over number fields}
\author{Sihan Chen}
\date{29 December 2026}
\newcommand{\contactaddress}{\href{mailto:3565586261@qq.com}{\nolinkurl{3565586261@qq.com}}}

\begin{document}
\thispagestyle{plain}
\begin{center}
  \vspace*{7mm}
  {\LARGE\bfseries Finite solvable descent on curves and the\\[4pt]
  section conjecture over number fields\par}
  \vspace{6mm}
  {\large\scshape Sihan Chen\par}
  \vspace{2mm}
  {\small 29 December 2026\par}
\end{center}
\medskip
\begin{abstract}
For a smooth proper geometrically connected curve of genus at least two over
a number field, the main theorem identifies the rational points with the
adelic families that survive finite solvable descent of derived length at
most three, with connected components at the real places. It suffices to
use geometrically supersolvable groups whose orders involve a fixed prime
\(\ell\) and one varying prime. With all abelian tests retained, a single
additional torsor for each term of a suitable sequence of primes suffices.
The sequence has density zero and is independent of the field, curve
and \(\ell\). Survival at infinitely many of its terms is enough.

The proof bounds the kernel of simultaneous localization along the
homology tower. On a finite list of covers, symmetric deck correspondences
and a comparison of ordinary paths give one finite set supporting
the local points as the prime and the lifts vary. The argument uses
OpenAI's arithmetic comparison results and finiteness theorem for
Tate--Shafarevich groups. Combining finite descent with the local section
theorems gives Grothendieck's section conjecture over number fields.
Every continuous section, up to geometric conjugacy, comes from a
unique rational point.
\end{abstract}

\medskip
\begin{quotation}\small
\noindent\emph{Scope of the literature review.}
The search for overlap with prior publications and publicly
available preprints was not exhaustive. Correspondence concerning
substantial overlap may be addressed to \contactaddress\ and
should include full bibliographic details and references to the
relevant passages in both works.
\end{quotation}


\bigskip
\noindent\textbf{Guide to the proof.}
Section~\ref{sec:finish} combines the localization bound
(Theorem~\ref{th:loc}) and the two finite-support arguments
(Propositions~\ref{pr:alg} and~\ref{pr:trans}).
Section~\ref{sec:outside} gives an alternative deduction of
Corollary~\ref{th:sc} with finitely many local conditions omitted.

Lemma~\ref{le:transfer} compares several paths at once.
Proposition~\ref{pr:constant} applies it to fixed arguments.
For moving arguments, Proposition~\ref{th:joint} and
Lemma~\ref{le:specid} use the same subgroup on each approximation.
Section~\ref{sec:exclude} compares the resulting dimension bounds.

\clearpage
\pdfbookmark[1]{Structure of the proof}{guide.map}
\begingroup
\setlength{\parindent}{0pt}
{\sffamily\bfseries\Large\color{ink} Structure of the proof\par}
\smallskip
{\small Fix \(\ell\) and choose a finite list of covers. As the second prime \(p\) varies, the cover
and lift may change within this list. The support on the original curve is fixed.\par}
\medskip
\newcommand{\mapkey}[3]{\hyperref[#1]{\textcolor{#2}{\textbf{#3}}}}
\newcommand{\mapnum}[1]{\ref*{#1}}
\begin{tikzpicture}[x=1mm,y=-1mm,
  every node/.style={font=\small\sffamily,text=ink,inner sep=0pt,outer sep=0pt},
  band/.style={font=\sffamily\footnotesize\bfseries,anchor=west},
  arm/.style={align=center,rounded corners=1.4mm,text width=73mm,minimum height=19mm},
  leftarm/.style={arm,fill=ink!6},
  rightarm/.style={arm,fill=branch!7},
  whole/.style={arm,text width=153mm,fill=ink!6},
  edge/.style={line width=.55pt,ink!70,-{Stealth[length=1.7mm,width=1.45mm]}},
  side/.style={line width=.55pt,branch,-{Stealth[length=1.7mm,width=1.45mm]}}]
\node[band] at (0,2) {A\quad Fix the covers};
\node[band,text=branch] at (80,2) {B\quad Compare several paths at once};
\node[leftarm] (rankmap) at (36.5,16) {
  \mapkey{th:loc}{ink}{Localization on the tower \enspace\S\S\mapnum{sec:rank}--\mapnum{sec:coh}}\\[1pt]
  Bound the loss of rank by \(o(N_n)\)\\
  along every infinite branch.};
\node[rightarm] (compmap) at (116.5,16) {
  \mapkey{le:transfer}{branch}{Joint comparison \enspace Lemma \mapnum{le:transfer}}\\[1pt]
  Use one candidate and compatible\\
  markings for the whole list.};
\node[leftarm] (fixmap) at (36.5,41) {
  \mapkey{pr:unit}{ink}{Units and the choice of level \enspace\S\mapnum{sec:deck}, \S\mapnum{sec:level}}\\[1pt]
  \((m-B_n)/2\ge m/5>\delta_n+d+d b_n\)\\
  Select the levels before varying \(p\).};
\node[rightarm] (graphmap) at (116.5,41) {
  \mapkey{pr:translations}{branch}{Graph torsors \enspace\S\S\mapnum{sec:mixed}--\mapnum{sec:kummer}}\\[1pt]
  Produce orbit minors by arithmetic\\
  translations on a two-step group.};
\node[leftarm] (htmap) at (36.5,66) {
  \mapkey{pr:height}{ink}{Height equations \enspace Prop.\ \mapnum{pr:height}}\\[1pt]
  A matched lift at a split prime solves\\
  equations with the same \(c_p\).};
\node[rightarm] (orbitmap) at (116.5,66) {
  \mapkey{sec:analytic}{branch}{Coordinates and charts \enspace\S\S\mapnum{sec:analytic}--\mapnum{sec:charts}}\\[1pt]
  Treat constants by \mapkey{pr:constant}{branch}{\mapnum{pr:constant}}. For moving paths\\
  use the same subgroup in \mapkey{th:joint}{branch}{\mapnum{th:joint}} and \mapkey{le:specid}{branch}{\mapnum{le:specid}}.};
\draw[edge] (rankmap) -- (fixmap);
\draw[edge] (fixmap) -- (htmap);
\draw[side,rounded corners=1mm] (compmap.west) -- (76.5,16) |- (orbitmap.west);
\draw[side] (graphmap) -- (orbitmap);
\node[whole,fill=ochre!7,minimum height=17mm] (movemap) at (76.5,91.5) {
  \mapkey{pr:trans}{ochre}{Exclude transcendental coordinates \enspace Proposition \mapnum{pr:trans}}\\[1pt]
  One such coordinate would make the two dimension bounds incompatible.};
\draw[edge] (htmap) -- (36.5,83);
\draw[side] (orbitmap) -- (116.5,83);
\node[whole,minimum height=17mm] (algmap) at (76.5,114) {
  \mapkey{pr:alg}{ink}{Confine the algebraic coordinates \enspace Proposition \mapnum{pr:alg}}\\[1pt]
  Codimension at least two gives finiteness by Habegger--Pila on each cover.};
\draw[edge] (movemap) -- (algmap);
\node[whole,fill=ink,text=white,minimum height=17mm] (suppmap) at (76.5,136.5) {
  \mapkey{sec:finish}{white}{One finite support on \(X\) \enspace\S\mapnum{sec:finish}}\\[1pt]
  Project all the finite sets to \(X\) and take their reduced union \(Z_X\).};
\draw[edge] (algmap) -- (suppmap);
\node[leftarm,minimum height=25mm] (stollmap) at (36.5,164) {
  \mapkey{th:descent}{ink}{Finite descent \enspace Theorem \mapnum{th:descent}}\\[1pt]
  Apply Stoll's criterion on a density-one\\
  set of places of a splitting field.\\
  Descend the resulting point to \(K\).};
\node[rightarm,minimum height=25mm] (sparsemap) at (116.5,164) {
  \mapkey{cor:sparse}{branch}{Sparse tests \enspace Corollary \mapnum{cor:sparse}}\\[1pt]
  Keep the abelian tests. Compactness\\
  gives support after reduction. Apply\\
  \mapkey{pr:detect}{branch}{Proposition \mapnum{pr:detect}} on a single sequence.};
\draw[edge] (36.5,145) -- (stollmap);
\draw[side] (116.5,145) -- (sparsemap);
\node[leftarm,minimum height=17mm] (secmap) at (36.5,191) {
  \mapkey{th:sc}{ink}{Sections \enspace Corollary \mapnum{th:sc}}\\[1pt]
  Apply the local section theorem\\
  and the finite-support criterion.};
\node[rightarm,fill=ink!3,minimum height=17mm] (fgmap) at (116.5,191) {
  \mapkey{sec:fg}{ink}{Other forms \enspace\S\mapnum{sec:fg}}\\[1pt]
  Treat open curves, the birational case\\
  and finitely generated fields.};
\draw[edge] (stollmap) -- (secmap);
\draw[edge] (secmap) -- (fgmap);
\end{tikzpicture}\par
\smallskip
{\footnotesize The upper branches supply the two estimates used in
Section~\ref{sec:exclude}. The lower branches give separate deductions
from the same finite set \(Z_X\).\par}
\endgroup
\clearpage
\begingroup
\linespread{0.935}\small
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup
\clearpage

\section{Introduction and main results}\label{sec:main}

Grothendieck's section conjecture asks whether a splitting of the arithmetic fundamental exact
sequence of a proper hyperbolic curve comes from a rational point \cite[(7) and the subsequent
correction]{Gr}. Over a number field, OpenAI's local section theorem \cite[Theorem~1.1]{Local},
together with the real section theorem, supplies a family of local points for each splitting.
The remaining question is how to force all these points to come from a single rational point.
We prove a finite descent assertion that applies to local families even when no splitting has
been given.

A difficulty in using one prime at a time is that the covering curve, the lift to it and the
finite set of candidate points could all depend on that prime. We fix a finite list of covers
first. On each relevant cover we exclude transcendental coordinates and then bound all possible
algebraic coordinates by a single finite set. This order of the quantifiers permits the sparse
version of the descent theorem below.

Let \(K\) be a number field and \(X/K\) a smooth proper geometrically connected curve of genus
\(g\ge2\). Following \cite[\S1]{Err}, put
\[
 X(\A_K)_\bullet=
   \prod_{v\nmid\infty} X(K_v)\times
   \prod_{v\,\text{real}}\pi_0(X(K_v)).
\]
Complex factors are omitted. A family survives a torsor \(Z\to X\) under a finite \'etale \(K\)-group scheme \(G\)
if its classes in \(H^1(K_v,G)\) are localizations of one class in \(H^1(K,G)\).
At a real place evaluation is constant on connected components, since a
finite \'etale torsor is locally constant in the analytic topology. We allow
arbitrary Galois actions. Write \(X(\A_K)_\bullet^{\cF}\) for survival of all such torsors
whose geometric groups belong to a specified class \(\cF\). Fix an arbitrary prime \(\ell\).
For each prime \(q\ne\ell\), let \(\cF_{\ell,q}\) consist of finite groups \(H\) admitting a
normal \(q\)-subgroup \(B\) such that
\begin{equation}\label{eq:family}
       [B,B]\subset Z(H),\qquad
       H/B\text{ is an abelian }\ell\text{-group},\qquad
       \exp(H/B)\mid q-1 .
\end{equation}
Each \(\cF_{\ell,q}\) is closed under taking subgroups, quotients and finite products. Put
\(\cF_\ell=\bigcup_{q\ne\ell}\cF_{\ell,q}\). The union need not be closed under arbitrary
products. The restriction on primes concerns the order of the geometric group and places no
condition on a splitting field of the group scheme.

Every \(H\) in this class is supersolvable and has derived length at most three. Indeed
\(H'\subset B\) and \(H''\subset [B,B]\subset Z(H)\). The central group \([B,B]\) has a refinement by normal subgroups with
cyclic factors of prime order. On the successive elementary abelian layers from the \(q\)-power
filtration of \(B/[B,B]\), conjugation factors through \(H/B\). Its representations over
\(\F_q\) split as sums of characters by the exponent condition and coprimality. Thus this
filtration can also be refined with all factors of prime order. Finish with the abelian
quotient. We always mean \emph{geometric} supersolvability. The refinement need not be stable
under the arithmetic Galois action. Remark~\ref{rem:outer} explains why this distinction
affects the truth of the descent statement.

\begin{theorem}[Finite descent with two primes]\label{th:descent}
For every such \(K,X\) and every fixed prime \(\ell\),
\[
 X(K)=X(\A_K)_\bullet^{\cF_\ell}
      =X(\A_K)_\bullet^{\mathrm{ssol}}
      =X(\A_K)_\bullet^{\mathrm{sol},\,\le3}
      =X(\A_K)_\bullet^{\mathrm{sol}}
      =X(\A_K)_\bullet^{\mathrm{f\text{-}cov}} .
\]
Here \(\mathrm{ssol}\) denotes geometric supersolvability and \(\le3\)
bounds the derived length. The last two loci test all finite solvable
groups and all finite groups, respectively.
\end{theorem}

\begin{corollary}[The proper section conjecture over number fields]\label{th:sc}
\postdisplaypenalty=10000
The map
\[
 X(K)\longrightarrow
 \left\{\text{continuous sections of }\pi_1(X)\to G_K\right\}
                    /\pi_1(X_{\kb})\text{-conjugacy}
\]
is bijective.
\end{corollary}

The two restricted classes between \(\cF_\ell\) and all solvable
groups need not be compared with one another. Each contains
\(\cF_\ell\), so the two equalities follow separately from the
first equality and survival of diagonal points. The next result
restricts the nonabelian tests further.

\begin{corollary}[Sparse nonabelian tests]\label{cor:sparse}
Take a set \(\mathcal Q\) of rational primes meeting every Frobenius conjugacy class of every
finite Galois extension of \(\Q\) infinitely often at unramified primes. In
Theorem~\ref{th:descent} it suffices to test all finite abelian groups together with just the
\(\cF_{\ell,q}\) for \(q\in\mathcal Q\setminus\{\ell\}\). The set \(\mathcal Q\) may have
density zero among the primes.

There are integers \(M,b\ge1\) depending only on \(X/K,\ell\) such that we need only
\emph{one torsor} for each \(q\in\mathcal Q\) with \(\ell^M\mid q-1\), and we can ignore
finitely many failures. For a suitable integer \(a=a(q)\ge1\) its geometric group is
\begin{equation}\label{eq:single}
       \left(\Delta\,\big/\,\big(\Delta_M^{q^a}
                         [\Delta,[\Delta_M,\Delta_M]]\big)\right)^b ,
\end{equation}
where \(\Delta=\pi_1(X_{\kb})\), \(\Delta_M\) is the kernel of the maximal abelian quotient of
exponent dividing \(\ell^M\), the inner power denotes the closed subgroup generated by powers
and the outer power is a direct product. In particular the number of generators of the groups
used for the additional tests is at most \(2gb\). The choices are independent of the family
being tested.

Moreover, \(\mathcal Q\) contains a sequence \(q_1<q_2<\cdots\)
with \(q_j>2^j\) independent of \(X/K\) and \(\ell\).
For each fixed \(X/K,\ell\), the congruence \(\ell^M\mid q_j-1\)
holds eventually. Every nondiagonal family surviving finite
abelian descent survives the indicated single torsor at only
finitely many indices. Equivalently, survival at infinitely many
indices suffices together with finite abelian descent. The
torsors may depend on \(X/K,\ell\).
\end{corollary}

The results allow arbitrary Mordell--Weil rank, endomorphism
field and multiplicities of the factors of the Jacobian.
The height equations on the intermediate covers use central
extensions. The question of finite abelian descent alone
remains separate. Section~\ref{sec:fg} treats finitely generated
fields and the open and birational versions.

\subsection{Results used in the proof}\label{sec:inputs}
The argument uses the following results of OpenAI.
\begin{enumerate}[leftmargin=*,itemsep=3pt]
\item \emph{Comparison of paths.} In Section~\ref{sec:transfer} we use the approximation and
comparison constructions in \cite{PS,AC,MP,OZ} to treat
several paths on the same approximation. The estimates
concern the two endpoint actions, the restrictions on their
common path variables and the simultaneous readings of the
resulting columns. Section~\ref{sec:kummer} computes an arithmetic orbit at a
generic point. Section~\ref{sec:special} obtains identities on the same approximation using a
distinguished analytic sheet.
\item \emph{Rational classes.} We use \cite[Theorem~1.1]{Sha} for Jacobians \(A/F\) over number
fields. It suffices that \(T_p\shag(A/F)=0\) outside a finite set of primes \(p\) depending on
\(A/F\). For Theorem~\ref{th:descent} one can even allow a density-zero set of exceptions, as
explained in Remark~\ref{rem:weaksha}.
The 19 December edition is used with the correction of
25 December to the generator count on p.~479 in
\cite[proof of Proposition~18.3]{Sha}.
For independent checks of the Lean export of the finiteness
theorem see Sutherland \cite[entry for \texttt{ShaAV}]{Suth}.
\item \emph{Sections.} The local section theorem \cite[Theorem~1.1]{Local} is used in passing
from Theorem~\ref{th:descent} to Corollary~\ref{th:sc}. One route to
the extension to finitely generated fields of positive transcendence
degree in Section~\ref{sec:fg} uses the strong Bombieri--Lang theorem
of \cite{Voj}. We give the references for an alternative there.
\end{enumerate}
The affine rank theorem (Theorem~\ref{th:aff}) and the localization bound at the tower prime
(Theorem~\ref{th:loc}) are independent of these results. In particular we use neither an
analytic rank bound nor a vanishing conjecture for Iwasawa \(\mu\)-invariants.

For algebraic arguments we apply Lemma~\ref{le:transfer} to auxiliary curves
alone in Proposition~\ref{pr:constant}. The cases of pure abelian logarithms,
including algebraic lifts to the universal vector extension, are already
the assertions of He and Jian \cite[Theorems~1.2 and~1.3]{HJ}. For scalar
logarithms of algebraic numbers see \cite[Theorem~1.1]{LGK}, used also in
\cite{PS}. We use the abelian curve theorem of Habegger and Pila
\cite[Theorem~1.1]{HP} for the finite set in Section~\ref{sec:alg}.
For the diagonal criterion see Stoll \cite[Proposition~3.6 and Theorems~3.11, 8.2]{Stoll}
with \cite{Err}, and its extension by Betts, Kumpitsch and L\"udtke
\cite[Theorem~2.9]{BKL}. We recall the differences in quantifiers before
Proposition~\ref{pr:detect}.

\subsection{Relation to previous results}
\paragraph{Uniform support and coverings.}
Stoll proposed finding one finite subscheme for many places and
applying this on covering curves to prove solvable descent
\cite[\S4]{StOW}. In version~8 of his article
\cite[Conjectures~9.5 and~9.7, Theorems~9.6 and~9.8]{St8},
the deduction uses a strong Chabauty assertion for an abelian
factor at a density-one set of places, a small-rank condition
on twists of a multiplication cover and a Tate--Shafarevich
hypothesis. For the finite-support criteria we use the
published article with its corrections \cite{Stoll,Err}.

For the nonabelian Chabauty setting of Kim
\cite{KimS,KimA}, Betts \cite[Conjecture~1.2]{BetSt}
formulates a uniform finite-subscheme conjecture and proves
cases over \(\Q\). In \cite[Theorem~A\({}'\)]{BetSt} the map
to a split torus torsor induces a surjection on pro-unipotent
fundamental groups, the torsor has dimension at least two and
the base abelian variety has rank zero. See also his Theorems~B and~B\({}'\)
on quadratic Albanese varieties and Remark~1.6 on the section
application. Here the locus is defined by simultaneous logarithm and
height equations on covers at split primes. Bounding the
kernel of localization along the tower lets us treat this
locus without a rank hypothesis on an abelian factor.

\paragraph{Descent and sections.}
Harari and Stix \cite[Theorem~2.1 and the first remark following its proof]{HS}
relate finite descent to the existence of a global section matching given local sections.
OpenAI \cite[Proposition~8.1 and Theorem~8.2]{Local} identifies the full
localization image and proves that the finite-cover equality implies the proper
section conjecture. This uses the local section theorems and, for the latter implication,
Stix's finite-support criterion \cite[Corollary~5]{Stix}.
Theorem~\ref{th:descent} supplies the descent equality in that
implication by testing the smaller family \(\cF_\ell\). For the sparse
variant, compactness at a single prime gives agreement only after
reduction. Proposition~\ref{pr:detect} treats this weaker form of
agreement.

\paragraph{Local finiteness and uniform support.}
Betts and Stix \cite[Theorem~A]{BS} obtain a finite image of Selmer sections
at each finite place if the number field has no CM subfield. For a curve with a rational base point and a fixed odd
prime of good reduction, Goel \cite[Theorem~B]{GoelKim} obtains a
finite projection of the simultaneous Chabauty--Kim locus at all
sufficiently large depths. The places are those above a fixed set
of places of the field of moduli, and account for at least half
of the total local degree. Here the same finite set of algebraic
points must work as the prime varies. For a diagonal argument
using information at many primes, see
\cite[Theorems~2.9 and~2.21]{BKL}.

For related assertions in specific cases see Zhou for projective Fermat
curves of degree at least four over \(\Q\) \cite[Theorem~1.1]{Zhou}.
For Selmer sections of the corresponding open Fermat curves of
degree at least three, see \cite[Theorem~A]{Ald}.
Goel treats non-isotrivial curves \cite[Theorem~A]{Goel}.
Luo and Watanabe treat a constant curve over the function field of its power, with an empty
real locus at a chosen embedding and either even genus or simple Jacobian
over the ground field \cite[Theorem~1.1]{LW}. All curves over number fields
are isotrivial in the sense of \cite{Goel}. Sections~\ref{sec:outside}
and~\ref{sec:fg} discuss the results at odd local primes and
the birational form of the conjecture.

\paragraph{Localization and heights.}

Ellenberg \cite[Theorem~3.1]{Ell} gives a linear upper bound
on Mordell--Weil ranks in a pro-\(\ell\) tower, with good
reduction away from a finite set and trivial Galois action on
the mod-\(\ell\) homology of the initial curve. Here we bound the kernel of localization.
We combine the Iwasawa cohomology arguments of
\cite{Lim,Zeh} with a rank calculation for the actual
point-stabilizer permutation modules, proved in Section~\ref{sec:rank}. The height equations on
the resulting covers use correspondences defined over a splitting field. Individual
correspondences need not descend to \(K\). Keeping all their conjugates, and retaining the
local heights before taking any global sum, are essential to the estimates below.

Quadratic Chabauty already uses height functions
\cite{BD}. The construction of a torus torsor over the Jacobian by
pulling back Poincar\'e biextensions and lifting the Abel--Jacobi map
is central to geometric quadratic Chabauty over \(\Q\) and over number
fields \cite[\S2]{ELid}, \cite[\S3]{CLXY}. Here the required inference is
from a matching section of a specified quotient on a cover, without a global
point on that cover. Individual split-place equations are kept modulo
a single simultaneous unit image. Sections~\ref{sec:deck} and
\ref{sec:height} give the additional rank and descent arguments.

\subsection{The two estimates}
The prime \(\ell\) of the covering tower, the varying odd rational prime \(p\) of the
logarithms and the prime \(2\) of the arithmetic path comparison have different roles. We may
take \(p\ne\ell\), and \(\ell=2\) is allowed. On the \(n\)-th cover \(Y_n\), with Jacobian
\(A_n\), put
\[
 r_n=\rk A_n(K),\qquad
 w_{n,p}=\rk_{\Q_p}\left(A_n(K)\otimes\Q_p
           \xrightarrow{\,(\log_v)_{v\mid p}\,}
                    \bigoplus_{v\mid p}(\Lie A_n)(K_v)\right).
\]
In this formula \((\Lie A_n)(K_v)\) denotes the \(K_v\)-points of the Lie algebra. We show
\(r_n-w_{n,\ell}=o(\dim A_n)\), and transfer this upper bound to odd \(p\) splitting completely
in the normal closure of \(K\). The estimate is on the freedom \emph{after} fixing the
logarithms. A bound on \(r_n\) by \([K:\Q]\dim A_n+o(\dim A_n)\) alone would not suffice.

The geometric deck transformations give a space of \(m_n\) symmetric homomorphisms, with
\(m_n\) growing linearly in \(\dim A_n\). On each of the split local factors there are \(m_n\)
height coordinates. After allowing the unknown global units, the image of any algebraically
defined space of variations projecting onto even one of these factors still has dimension at
least \(m_n/5\), for large \(n\). The approximations introduce at most \([K:\Q]\) endpoint
parameters. Their unit logarithms may specialize. We bound the rank lost per missing
independent unit coordinate by the largest multiplicity in a permutation representation, which
is sublinear in the genus. If more than \([K:\Q]\) unit coordinates are lost, the resulting
dimension decrease alone suffices. On a given tower we can therefore fix a level before varying
\(p\). A compactness argument bounds the required levels simultaneously for all possible towers
on the given curve. This order of the choices will be important in the final application of
finite support.

\section{Ranks on finite affine lattices}\label{sec:rank}

Let \(T\) be a free \(\Zl\)-module of finite positive rank \(b\). Put \(l_0=\ell\) for odd
\(\ell\) and \(l_0=4\) for \(\ell=2\). Let \(\Sigma\) be a closed uniform pro-\(\ell\) subgroup
of \(1+l_0\End(T)\). We allow the trivial group. Put
\[
  G=T\rtimes\Sigma,\qquad T_n=T/\ell^n T,\qquad N_n=|T_n|,
  \qquad k_0=\F_\ell .
\]
The element \((a,h)\) acts by \(x\mapsto a+hx\). Write \(V_n=k_0[T_n]\) for this permutation
representation. The stabilizer of \(0\in T_n\) is \(U_n=\ell^n T\rtimes\Sigma\).

\begin{theorem}\label{th:aff}
For every \(0\ne f\in k_0[[G]]\),
\[
                      \lim_{n\to\infty}
             \frac{\rk_{k_0}(f\mid V_n)}{N_n}=1 .
\]
Consequently, if \(M\) is a finitely generated torsion right module over \(R=\Zl[[G]]\), then
\begin{equation}\label{eq:aff}
       \rk_{\Zl}\big(M\otimes_R\Zl[T_n]\big)=o(N_n).
\end{equation}
\end{theorem}

For comparison, Ellenberg and Logan \cite[Definition~1 and Theorem~5]{ELo}
treat coinvariants by non-normal subgroups under an eccentricity condition.
In the affine matrix embedding their denominator is
\(\ell^{nb+n}/|\Sigma\bmod\ell^n|\). This is
\(\ell^{n(b+1-\dim\Sigma)+O(1)}\), hence bounded if \(\dim\Sigma\ge b+1\),
whereas the number of double cosets is at least one.
Indeed a nonidentity \(h\in\Sigma\) is an \(\ell^t\)-th power of an
\(h_0\in\Sigma\setminus\Sigma^\ell\) by uniformity. With valuation the
minimum over entries, the congruence assumption gives
\(v_\ell(h-1)=t+v_\ell(h_0-1)\) by the binomial formula. The second
valuation is bounded by compactness, proving the estimate by the indices
of power subgroups. The estimate is immediate for trivial \(\Sigma\).
For the power filtration the denominator is exactly
\(\ell^{n(b+1-\dim\Sigma)}\), since
\(G^{\ell^n}=\ell^n T\rtimes\Sigma^{\ell^n}\). Indeed
\((1+h+\cdots+h^{\ell-1})T\subset\ell T\), so iteration gives one
inclusion and taking powers separately gives the other.

For the characteristic-\(\ell\) variant and faithfulness with large
stabilizers see \cite[Example~2 and Remarks~7, 9]{ELo}. If \(b=1\)
and \(\Sigma\simeq\Zl\) acts nontrivially, the inverse limit of the
permutation modules is free of rank one over the completed translation
algebra. Venjakob \cite[Example~2.2 and Proposition~4.2(i)--(ii)]{VWeier}
thus gives faithfulness over both \(\F_\ell\) and \(\Zl\) in that case.
The following lemma also gives faithfulness over \(\Zl\) in all
dimensions, by dividing a nonzero annihilator by its \(\ell\)-content
on the torsion-free lattices and then reducing modulo \(\ell\).

\begin{lemma}\label{le:faith}
The action of \(k_0[[G]]\) on the family \((V_n)_{n\ge0}\) is faithful.
\end{lemma}
\begin{proof}
Use the description of the completed group algebra as measures with values in \(k_0\) on the
underlying profinite space, dual to locally constant functions. Choose a basis of \(T\). The
map of spaces
\[
   (a,h)\longmapsto (a,h e_1,\ldots,h e_b)\in T^{1+b}
\]
is a closed embedding. Pushforward of measures is injective, since each locally constant
function on a closed subspace extends to the ambient profinite space. We use the additive group
of the ambient lattice to identify its measure space with
\[
                k_0[[X,Y_1,\ldots,Y_b]],
\]
where each variable displayed is a block of \(b\) variables. A basis vector of the lattice maps
to \(1+X_j\) or \(1+Y_{ij}\). The embedding of measures need not respect convolution.

Write \(P\) for the image of \(f\). If \(f\) kills every \(V_n\), for every \(x=(x_i)\in T\)
the pushforward of \(f\) by \((a,h)\mapsto a+hx\) vanishes. Its reductions are the results of
applying \(f\) to the individual point masses at \(x\bmod\ell^n\). Thus
\[
             P(X,[x_1]X,\ldots,[x_b]X)=0
                         \quad(x_i\in\Zl),
       \qquad [c]X_j=(1+X_j)^c-1 .
\]
These substitutions detect every series. To prove this for one block let \(P(X,Y)\ne0\),
allowing further formal parameters in the coefficient ring. Among its monomials take those of
least total \(Y\)-degree \(u\), and among these the least total \(X\)-degree \(v\). Substitute
\(Y_j=X_j^q\) for \(q=\ell^a>v\), as given by \(c=\ell^a\) in characteristic \(\ell\). The
terms of degree \(qu+v\) survive. Indeed their exponents \(q\alpha+\beta\) uniquely determine
\(\beta\) by reduction modulo \(q\), and then \(\alpha\). No larger \(Y\)-degree contributes.
Fix \(x_2,\ldots,x_b\) and apply this argument to infer that
\(P(X,Y_1,[x_2]X,\ldots,[x_b]X)=0\) as a formal series.
Next leave \(Y_1\) in the coefficient ring and release \(Y_2\).
Repeating gives \(P=0\), hence \(f=0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:aff}]
For a finite dimensional continuous \(k_0\)-representation \(W\) of \(G\) write
\(d_f(W)=\rk(f\mid W)\). For a filtration by subrepresentations this rank is at least the sum
of the ranks on the subquotients, by the block triangular matrix. Every simple constituent is
trivial since \(G\) is pro-\(\ell\).

Use the isomorphism
\[
           \iota_n:G\longrightarrow U_n,\qquad
                  (a,h)\longmapsto(\ell^n a,h)
\]
to transport a \(G\)-module to \(U_n\), denoting the transported module by a superscript
\((n)\). Induction is exact and
\[
     \operatorname{Ind}_{U_n}^G V_j^{(n)}=V_{n+j}.
\]
This follows from the stabilizers \(\iota_n(U_j)=U_{n+j}\). Inducing a composition series of
\(V_j\) shows that \(a_n=d_f(V_n)/N_n\) is nondecreasing. Let \(a\) be its limit.

Fix any nonzero finite dimensional continuous \(W\) and write \(W_0\) for the same vector space
with the given \(\Sigma\)-action and trivial \(T\)-action. There is a \(j\) such that
\[
        \ker(k_0[[G]]\to\End V_j)
            \ \subset\ \ker(k_0[[G]]\to\End W_0).
\]
The kernels on the left decrease since the reduction maps of the permutation sets induce
surjections of the linearizations. Their intersection is zero by Lemma~\ref{le:faith}, and the
assertion follows by compactness as the right hand kernel is open. The image algebra on \(V_j\)
is, as a left module, a submodule of \(\End V_j\) with action on the outputs. This last module
is a sum of copies of \(V_j\). Since \(W_0\) is a quotient of a finite sum of the regular
modules of the image algebra, it occurs as a subquotient of \(V_j^{\oplus m}\) for some \(m\).
Choose a filtration with that subquotient and refine the other pieces to trivial factors.

For \(n\) large, \(W_0^{(n)}=W|_{U_n}\), since \(\ell^nT\) acts trivially on \(W\). Its
induction is \(V_n\otimes_{k_0}W\) with diagonal action, by the tensor identity. A composition
series of \(V_n\) shows
\[
             d_f(V_n\otimes W)\ \ge\ N_n d_f(W).
\]
Transporting and inducing the preceding filtration now gives
\[
              mN_j a_{n+j}
                   \ \ge\ d_f(W)+(mN_j-\dim W)a_n .
\]
Here \(j,m,W\) are fixed while \(n\) tends to infinity. Consequently \(a\ge d_f(W)/\dim W\) for
every such \(W\).

For regular representations of the power quotients the rank
estimate goes back to Harris \cite[corrected Theorem~1.10]{Har}
over \(\Zl\). See \cite[Theorem~2.1 and its proof]{BLLS} for both
coefficient rings. Take \(W=k_0[G/G^{\ell^s}]\). The congruence
condition makes \(G\) powerful, including the fourth-power condition
at two. It is finitely generated and torsion-free, hence uniform
\cite[Theorem~4.5]{DDMS}. For \(e=\dim G\), the associated
graded ring of \(k_0[[G]]\) for the
augmentation filtration is the polynomial ring in \(e\) variables, using an ordered uniform
basis \cite[Theorem~7.24]{DDMS}, \cite[\S3.4]{AB}.
For the underlying filtered group algebra theorem with the
filtration from a \(p\)-valuation, see Lazard
\cite[III, Th\'eor\`eme~2.3.3]{Laz}. At level \(s\) the graded quotient is the truncation by the
\(\ell^s\)-th powers of the variables. These powers vanish there, and the dimensions agree. If
the initial form of \(f\) has degree \(c\), the ordered monomials with each exponent strictly
below \(\ell^s-c\) give independent images under \(f\). On each initial degree no truncation is
encountered and multiplication by the initial form is injective. Thus \(a\ge(1-c/\ell^s)^e\)
for \(\ell^s>c\), proving \(a=1\).

The ring \(R\) is a noetherian domain with a skew field of fractions, by the uniform group
algebra theorem \cite[\S\S4.1, 4.3]{AB} and the Ore condition for noetherian domains. For a fixed finite generating set of \(M\), choose a
nonzero right annihilator of each generator separately. The resulting cyclic presentations give
a surjection from a finite sum of modules \(R/f_iR\) onto \(M\). Over \(\Ql\) the rank of
\(f_i\) on the permutation lattice is unchanged by removing its content, and is then at least
the rank modulo \(\ell\) of the primitive element. Tensor the presentation with the permutation
module and apply the first assertion.
\end{proof}

\begin{remark}[A quantitative rank bound]\label{rem:finite-aff}
The compactness step admits a quantitative substitute. Set
\(A(d)=d\ell^{\lfloor \ell d/(\ell-1)\rfloor}\) for \(d\ge0\).
If a nonzero series in \(X,Y,Z\), with \(Z\) denoting all
remaining blocks, has order at most \(d\), one substitution
\(Y_i=X_i^q\) simultaneously in the coordinates of this block
gives a series of order at most \(A(d)\), for some
\(q=\ell^h\), \(0\le h\le\lfloor \ell d/(\ell-1)\rfloor\).
Indeed, for \(q_h=\ell^h\) minimize \(v+q_h u\) over nonzero
monomials, with \(u\) the \(Y\)-degree and \(v\) the degree
in all other variables. Break ties by least \(u\), and denote
the pair by \((u_h,v_h)\). Then \(u_h\) is nonincreasing and
\[
 v_h-v_{h-1}\le q_h(u_{h-1}-u_h),\qquad
 \sum_{h=0}^{H}v_h/q_h
 \le \frac{\ell}{\ell-1}(v_0+u_0-u_H)
 \le\frac{\ell d}{\ell-1}.
\]
For the middle inequality sum the recurrence after division by
\(q_h\), using \(q_{h-1}/q_h=1/\ell\). Thus some \(h\) in the
stated range has \(v_h<q_h\). All minimizing monomials then
have the same pair of degrees. Their \(X\)-exponents can be
recovered by reduction modulo \(q_h\), so the leading part
survives. Its degree is at most \(q_hd\).

Choose \(t\) so that \(W_0\) factors through the reduction of
\(\Sigma\) modulo \(\ell^t\). If an element acts nontrivially
on \(W_0\), the pushforward of its measure to the matrices
modulo \(\ell^t\) is nonzero. In the notation of
Lemma~\ref{le:faith}, set \(X=0\) and reduce each matrix
variable modulo its \(\ell^t\)-th power. The resulting series
is this pushforward in additive coordinates, so \(P\) has
order at most \(d=b^2(\ell^t-1)\). Applying the block argument
\(b\) times shows that any \(j\ge1\) with
\(\ell^j>A^{\circ b}(d)\) suffices for the kernel inclusion.
Indeed the surviving term of total degree below \(\ell^j\)
survives on \(T_j\).

Take \(W=k_0[G/G^{\ell^s}]\), \(\ell^s>c\).
We can use \(m=N_j\dim W\) in the subquotient construction,
since \(\End V_j\) uses \(N_j\) copies and \(\dim W\)
generators suffice for \(W_0\). For \(n\ge s\) the filtration
inequality gives
\[
 1-a_n\le 1-(1-c/\ell^s)^e+
          (1-N_j^{-2})^{\lfloor(n-s)/j\rfloor}.
\]
Indeed iterate with step \(j\) and use monotonicity for the
remaining levels.
\end{remark}

\section{Localization on the homology tower}\label{sec:coh}

Let \(\Delta=\pi_1(X_{\kb})\), \(P=\Delta^{(\ell)}\) its maximal pro-\(\ell\) quotient and
\(T=P^{\ab}=T_\ell\Jac X\). Suppose we have a section of
\[
 1\longrightarrow T\longrightarrow
         \pi_1(X)/\ker(\Delta\to T)\longrightarrow G_K\longrightarrow1
\]
which is locally induced by points at finite places. Use this section as origin. Pull back
\(\ell^nT\rtimes G_K\) to define the finite \'etale cover \(Y_n\to X\). These covers are
geometrically connected, with geometric deck group \(T_n\). Write
\[
         h_n=g(Y_n)=1+(g-1)N_n,\qquad A_n=\Jac Y_n .
\]
Let \(S\) be a finite set containing the archimedean places, the places over \(\ell\) and the
places of bad reduction of \(X\).

\begin{theorem}[Localization along the homology tower]\label{th:loc}
For this tower, at every prime \(\ell\),
\[
 \dim_{\Ql} H^2(G_{K,S},V_\ell A_n)=o(N_n),
 \qquad
 r_n-w_{n,\ell}=o(N_n).
\]
In particular the estimate before change of logarithm prime is independent of the period conjectures.
\end{theorem}

\subsection{A single module for the tower}
Pass to a fixed finite extension \(F/K\) in the torsion tower for which
the image \(\Sigma\) on \(T\) is uniform and contained in
\(1+l_0\End(T)\). Indeed the image in this congruence subgroup
is compact \(\ell\)-adic analytic, so it has a uniform open subgroup
\cite[Theorem~8.32]{DDMS}. The Weil pairing gives \(\mu_{l_0}\subset F\),
so \(F\) has no real places even at two. The extension is unramified
outside \(S\) by good reduction. Write \(S\) also for the places
above it. Restriction is injective on rational \(H^2\) by
corestriction. Put
\[
 \cG=G_{F,S},\qquad R=\Zl[[T\rtimes\Sigma]],\quad
 R_0=\Zl[[\Sigma]],\qquad I=\ker(R\to R_0).
\]
We use the right action of the group algebra on coefficient modules, and the commuting left
actions for cohomology. Let \(P\) act on \(R\) by left multiplication through \(T\). Define
\[
                U=H^1(P,R)(1),\qquad M=H^2(\cG,U).
\]

For \(\sigma\in G_F\), lift the value at \(\sigma\) of the
specified section to the arithmetic group with geometric kernel \(P\). Use conjugation on \(P\)
and left multiplication by the image of \(\sigma\) in \(\Sigma\) on coefficients, with the indicated
twist. Two lifts differ by an element of \(\ker(P\to T)\), whose inner action with the
coefficient action is trivial on cohomology. This gives a genuine action without lifting the
section to a section with kernel \(P\). Continuity follows by descending the continuous action
of the inverse image of the section, or by taking finite coefficient systems. At a good place
of residue characteristic different from \(\ell\),
choose a local point section and conjugate it by one geometric element
so that its projection with kernel \(T\) agrees with the specified
section. This gives admissible lifts in the group with kernel \(P\).
Before conjugation, inertia acts trivially on \(P\) by smooth proper
specialization with the extending point as base point
\cite[Exp.~X, Corollaire~3.9]{SGA1}, \cite[Tag~0C0R]{StacksF}. After conjugation its action on
\(P\) is still trivial, being conjugate as an automorphism to the identity.
The linear image and cyclotomic character are also trivial on inertia.
This proves unramifiedness for the action on cohomology with \(R\) and
with each coefficient module used below, for one fixed \(S\) in the
whole tower.

For the Demushkin group background see \cite{Lab,NSW}. We use
a finite free resolution of length two for the trivial compact module
and the equivariant orientation isomorphism
\[
                H^2(P,B)(1)\simeq B_P .
\]
For finite \(P\)-modules \(B\)
killed by \(\ell^a\), group cohomology agrees with geometric curve
cohomology with the associated locally constant coefficients. Indeed in
the tower of geometric Galois covers of \(\ell\)-power degree one first
trivializes the coefficients. Degree-one classes then die on further
covers by their torsor description, and degree-two classes die on covers
of degree divisible by \(\ell^a\), by the trace formula for pullback.
Such covers exist since all the curves have positive genus, and taking
the core in the original group still gives an \(\ell\)-group quotient.
Higher cohomology vanishes. The covering spectral sequence gives the
comparison. By \'etale duality \cite[Theorem~24.1]{MilEt} the
map \(B\to B_P\) induces an isomorphism in degree two, since
\(\Hom(B_P,\Z/\ell^a)=\Hom(B,\Z/\ell^a)^P\). The trace on the
curve identifies \(H^2(P,B_P)(1)\) with \(B_P\). Arithmetic
equivariance follows from the naturality of cup product and the
trace normalized by the class of a geometric point.

For \(B=\F_\ell\) the dimensions are \(1,2g,1,0,\ldots\).
These give the free ranks in a minimal compact resolution of
\(\Zl\) over \(\Lambda=\Zl[[P]]\). Write \(\mathfrak m\) for
the maximal ideal. It is generated on the right by \(\ell\)
and the differences \(g_i-1\) for a finite set of topological generators of
\(P\), since the right ideal they generate is compact and dense
in \(\mathfrak m\). Thus \(\mathfrak m L\) is closed for every
compact left module \(L\). Starting with augmentation, take
a minimal free cover at each step. Its kernel \(L\) is contained
in \(\mathfrak m\) times the covering module, so dimension
shifting identifies the continuous \(\F_\ell\)-dual of
\(L/\mathfrak m L\) with the next cohomology group. Lifting a
basis gives the next cover by compact Nakayama, and the
vanishing in degree three terminates the resolution.

Pass to inverse limits for compact coefficients. The finite free resolution
computes these limits since the finite coefficient complexes have finite
cohomology and surjective transition maps on cochains. The relations
defining coinvariants form a closed submodule, being the sum of the
images of finitely many generator differences. Thus
\(H^2(P,R)(1)=R_0\), with left Galois action through the left regular
action of \(\Sigma\). The cochain modules are finite free over \(R\)
on the right, so noetherianity gives finite generation of \(U\).

For finite \(\ell\)-primary coefficients the orders are
invertible in the \(S\)-integers and there are no real
places. Thus \(\operatorname{cd}_\ell\cG\le2\) by
\cite[I, Theorem~4.10(c)]{ADT}, also \cite[(8.3.18)]{NSW}.
In degrees one and two the localization kernels and the local
groups at the finitely many places of \(S\) are finite by
\cite[I, Theorems~4.10(a) and~2.1]{ADT}. Hence the global
cohomology groups are finite as well. We use
continuous cohomology on compact metrizable \(\Zl\)-modules. Taking finite quotients by a
decreasing cofinal system of stable open submodules computes it by inverse limits. The cochains
at these stages have surjective transition maps and the cohomology groups are finite, so there
is no derived-limit term. For a short exact sequence use the induced submodules and quotients
from the middle system. In particular \(H^2\) is right exact. If \(D\) is a finitely generated
compact right \(R\)-module with commuting Galois action, and \(B\) is finitely presented on the
left, this gives
\begin{equation}\label{eq:base}
 H^2(\cG,D)\otimes_R B
                 \simeq H^2(\cG,D\otimes_R B).
\end{equation}
Indeed give \(B\) a left presentation in row notation
\((x_i)\mapsto(\sum_i x_i r_{ij})_j\).
After tensoring by \(D\) the map
\((d_i)\mapsto(\sum_i d_i r_{ij})_j\) is continuous and
Galois-equivariant. Only \(\Zl\)-linearity is needed here.
The same matrix presents both sides by right exactness. This
is natural in \(B\), also for commuting right actions on \(B\).
The images are compact. For \(B\) the residue field this gives finiteness of
\(H^2(\cG,D)\) modulo the maximal ideal. The product with this ideal is closed by finite
generation of the ideal on the left. Compact Nakayama implies that \(H^2(\cG,D)\) is finitely
generated, in particular for \(D=U\). One may prove this version by reducing modulo every
finite continuous quotient and using ordinary Nakayama, followed by compactness. Tensor
products here and below agree with the completed ones on the finite presentations.

\begin{lemma}\label{le:change}
For \(B=R_0\) and \(B=E_n=\Zl[T_n]\), with their indicated left actions, there is a
Galois-equivariant exact sequence
\[
   H_2(T,B)\longrightarrow U\otimes_R B
      \longrightarrow H^1(P,B)(1)
      \longrightarrow H_1(T,B)\longrightarrow0.
\]
For \(B=R_0\) the surjection \(H^1(P,R_0)(1)\to H_1(T,R_0)\) is an
isomorphism, and the first term is \(\bigwedge^2 T\otimes_{\Zl} R_0\)
with diagonal action.
\end{lemma}
\begin{proof}
Let \(C^\bullet\) be the length-two finite free right complex computing \(H^*(P,R)(1)\). Put
\(D=\cokerop d^0\), \(D'=\im d^1\). Tensor the sequences
\[
 0\to U\to D\to D'\to0,\qquad
 0\to D'\to C^2\to R_0\to0.
\]
The kernel of \(D\otimes_R B\to C^2\otimes_R B\) is \(H^1(P,B)(1)\), by freeness of the
original resolution and right exactness of cokernels. The two tensor sequences give the
asserted sequence with outside terms \(\Tor^R_i(R_0,B)\). To identify
these with \(H_i(T,B)\), induce the Koszul resolution of the trivial
right \(\Zl[[T]]\)-module to \(R\). In the coordinates \(T\times\Sigma\),
expansion in ordered monomials on \(\Sigma\) gives a product of copies
of \(\Zl[[T]]\) as a left module. The finite free Koszul complex
therefore becomes a product of exact augmented complexes, with
augmentation target \(R_0\). Tensoring it over \(R\) with \(B\)
recovers the Koszul complex for \(T\) on \(B\).

The constructions are natural for the compatible changes of \(P\) and the coefficients. More
explicitly, lift each automorphism of \(P\) to a semilinear comparison of the resolution, and
on cochains precompose with the lift of the inverse and apply the coefficient map. Comparison
maps are unique up to homotopy. In particular, the cochain maps on the complex for \(R\) are
right \(R\)-linear since the
coefficient map is left multiplication, with the scalar twist.
Although the intermediate modules \(D,D'\) were defined using a
resolution, every chain comparison gives a diagram of the two tensor
sequences. On the displayed four terms the vertical maps depend only
on the maps on \(H^1(P,R)(1)\), \(H^1(P,B)(1)\) and \(H^2(P,R)(1)\),
by functoriality of \(\Tor\). Thus the resulting sequence is equivariant
without a choice of compatible chain lifts for all Galois elements. On the resolution induced
from \(T\), the lift of left multiplication by \(\sigma\in\Sigma\) on \(R_0\) acts by the
comparison for \(t\mapsto\sigma t\) on the first factor and by \(\sigma r\) on the ring factor.
This gives precisely the diagonal action on homology. Inner discrepancies as above act
trivially on the resulting cohomology and on these outside terms.

For \(B=R_0\) the two terms of the last surjection are free right \(R_0\)-modules of the same
rank \(\rk_{\Zl}T\). A surjection between them is an isomorphism, for example by reduction over
the local ring. The first term follows from the homology of the free abelian pro-\(\ell\)
group.
\end{proof}

\subsection{Weak Leopoldt and lifting relations}
\begin{lemma}\label{le:tors}
The module \(M\) is torsion over \(R\).
\end{lemma}
\begin{proof}
By Lemma~\ref{le:change} and \eqref{eq:base}, \(M/MI\) is a quotient of
\[
         H^2\big(\cG,(\textstyle\bigwedge^2 T)\otimes_{\Zl}R_0\big).
\]
This is the Shapiro model for Iwasawa cohomology over \(F_\infty=F(T)\), the field of all
\(\ell\)-power division points of the original Jacobian. Here \(F(T)\) denotes the field cut
out by the action on the Tate module. The left Galois action on the second factor is left
multiplication, and the commuting module structure is by right multiplication. In the
left-module convention invert that right action. The equivalence of (a) and (c) of
\cite[Lemma~7.1]{Lim}, also \cite[Remark~2.15 and Theorem~2.17]{Zeh}, gives torsion over
\(R_0\) if
\[
 H^2\big(G_{F_\infty,S},
                (\textstyle\bigwedge^2T)\otimes\Ql/\Zl\big)=0.
\]
Indeed the Galois group of \(F_\infty/F\) is the uniform group
\(\Sigma\), the extension is unramified outside \(S\), and the Weil
pairing places all \(\ell\)-power roots of unity in \(F_\infty\).
This gives \(S\)-admissibility. Both \(T\) and \(\mu_{\ell^\infty}\)
are trivial on \(G_{F_\infty,S}\), so the torsion coefficient is a
finite sum of copies of \(\mu_{\ell^\infty}\).

Compute cohomology by the direct limit over finite subextensions
\(E/F\) of \(F_\infty/F\) and over \(\mu_{\ell^j}\).
For \(U_E=\Spec\cO_{E,S_E}\), we have
\cite[II, Proposition~2.9]{ADT}
\[
H^2(G_{E,S_E},\mu_{\ell^j})\simeq
 H^2_{\et}(U_E,\mu_{\ell^j}),
\]
since \(\ell\) is invertible on \(U_E\). The Kummer sequence
on the right has kernel \(\Pic(U_E)/\ell^j\) and quotient
\(\operatorname{Br}(U_E)[\ell^j]\). The kernel dies in the limit over
\(j\), since the maps multiply by \(\ell\) and the class group is finite.
Brauer classes have invariants supported on \(S_E\). At a finite place
above \(\ell\) the cyclotomic character has open image, and at any other
finite place the residue cardinality has infinite order in
\(\Zl^\times\). Hence a single sufficiently high finite cyclotomic
extension inside \(F_\infty\) makes all the local degrees at the finite
places of \(S_E\) divisible by \(\ell^j\). Restriction multiplies each
invariant by its local degree, so the class dies by the local-global
theorem for the Brauer group. There are no real places. This proves the
vanishing, as in \cite[Proposition~2.18]{Zeh}.
For a proof using positive-dimensional local decomposition
groups see Venjakob \cite[proof of Corollary~4.8(i)]{Ven}.

For the torsion implication in right-module notation put
\(D=\bigwedge^2 T\), \(M_0=H^2(\cG,D\otimes_{\Zl}R_0)\), and for \(U\) open normal in
\(\Sigma\) write \(C_{j,U}=(\Zl/\ell^j)[\Sigma/U]\). By \eqref{eq:base} over \(R_0\), there are
natural identifications
\[
     M_0\otimes_{R_0} C_{j,U}
                 =H^2(\cG,D\otimes_{\Zl} C_{j,U}).
\]
Use the injective left module maps
\[
   C_{j,U}\longrightarrow C_{j',U'},\qquad
   [gU]\longmapsto \ell^{j'-j}\sum_{hU'\subset gU}[hU']
              \qquad (j'\ge j,\ U'\subset U).
\]
Write \(D_j=D/\ell^jD\), let \(\bar g\) denote the image of \(g\in\mathcal G\) in
\(\Sigma\), and let \(H_U\subset\mathcal G\) be the inverse image of \(U\). In the
convention \(F(hg)=hF(g)\) for \(h\in H_U\), with right translation on the argument, the
coinduction isomorphism is
\[
d\otimes[xU]\longmapsto\left(g\longmapsto
     \mathbf{1}_{\bar g^{-1}\in xU}\,g d\right).
\]
The transition is the inclusion of these function spaces followed on values by \(D_j\to
D_{j'}\), \(d\mapsto\ell^{j'-j}d\). Restricting cochains to \(H_{U'}\) and evaluating at
the identity therefore gives restriction of the Shapiro class with this coefficient
inclusion, even when \(H_U\) acts nontrivially on \(D_j\). The subgroups \(H_U\) are
cofinal among the open neighborhoods by subgroups of \(G_{F_\infty,S}\). Continuity of
discrete cohomology now identifies the direct limit with
\(H^2(G_{F_\infty,S},D\otimes_{\mathbf Z_\ell}\mathbf Q_\ell/\mathbf Z_\ell)=0\).

If
\(M_0\) had positive rank, a nonzero linear functional after Ore localization and common left
denominator clearing on a finite set of generators would give a nonzero right \(R_0\)-linear
map \(M_0\to R_0\). Its reduction at some \(C_{j,U}\) is nonzero since these finite group rings
separate \(R_0\). An element with nonzero image at that level
cannot vanish in the direct limit, by naturality and injectivity of the transition maps on the targets \(C_{j,U}\).
This proves torsion of \(M_0\).

For the passage from \(M/MI\) to \(M\), compare \cite[Lemma~4.9]{Lim} after passage to the
left-module convention. We give the argument with right modules. Take right generators
\(m_1,\ldots,m_a\) of \(M\). For each \(i\) take a nonzero \(b_i\in R_0\) killing \(\bar m_i\)
on the right. Use the copy of \(R_0\) in \(R\) and write
\[
                  m_i b_i=\sum_j m_j d_{ji},\qquad d_{ji}\in I .
\]
These columns define a square relation matrix acting on \(R^a\) from
the left. To prove injectivity, use coordinates \(\Sigma\times T\)
in this order. For a basis \(t_i\) of \(T\), put \(X_i=t_i-1\).
Every measure has a unique expansion in \(X^\alpha\) with coefficients
on the left in \(R_0\). Since
\(X^\alpha h=h\,\operatorname{Ad}_{h^{-1}}(X^\alpha)\) for \(h\in\Sigma\),
multiplication respects total-degree filtration in the \(X_i\).
Series of order at least \(j\) form \(I^j\), by factoring out the
finitely many degree-\(j\) monomials on the right. Thus the filtration
is separated. On the first nonzero layer of an input vector the
coefficient in component \(i\) changes by
\(a_{i\alpha}\mapsto b_i a_{i\alpha}\). This is injective because \(R_0\)
is a domain. Over the skew field the square injection is invertible,
so its cokernel, and hence its quotient \(M\), is torsion.
\end{proof}

\subsection{Specialization and localization}
\begin{proof}[Proof of Theorem~\ref{th:loc}]
For \(B=E_n\), Shapiro's lemma identifies \(H^1(P,E_n)(1)\) with \(T_\ell A_n\), with the
arithmetic action belonging to \(Y_n\). Indeed the stabilizer of zero in \(P\) is the geometric
subgroup at this level. In the function model of the permutation module Shapiro's map is
restriction to the stabilizer followed by evaluation at zero. The
arithmetic lifts chosen above preserve this coset, and evaluation there
is invariant under their linear permutation of \(T_n\). Thus the
induced action on the subgroup cohomology is the one given by lifts
in the arithmetic subgroup defining \(Y_n\), independently of inner
changes of those lifts. The geometric stabilizer computes the full first \(\ell\)-adic
cohomology of the cover. A finite \(\ell\)-group quotient of the corresponding geometric
subgroup before pro-\(\ell\) completion is detected in the ambient pro-\(\ell\) completion, by
taking the core in a group with finite \(\ell\)-group quotient. Finally Kummer theory
identifies the twist of the first cohomology with the Tate module. Also
\[
                H_1(T,E_n)=\ell^n T\simeq T
\]
equivariantly. Apply right exactness of \(H^2\) to Lemma~\ref{le:change}, and use \eqref{eq:base}. It gives
\[
 \dim_{\Ql}H^2(\cG,V_\ell A_n)
   \le \rk_{\Zl}(M\otimes_R E_n)
                 +\dim_{\Ql} H^2(\cG,T\otimes\Ql).
\]
The first term is \(o(N_n)\) by Lemma~\ref{le:tors} and Theorem~\ref{th:aff}, and the second is
fixed. Restriction and corestriction give the assertion over \(K\).

For localization, restriction embeds \(A_n(K)\otimes\Ql\)
into \(A_n(F)\otimes\Ql\) and maps the simultaneous logarithm
kernel into the one over \(F\). It thus suffices to work over
\(F\), denoted by \(K\) for the rest of this proof. This field
has no real places, including when \(\ell=2\).

The construction gives unramified \(T_\ell A_n\) outside \(S\), hence
good reduction there by \cite[Theorem~1]{ST}. For each such place
the division fibers of any rational point extend to finite \'etale
schemes over the valuation ring, since multiplication by \(\ell^j\)
on the abelian scheme is finite \'etale. Thus the global Kummer
embedding \(A_n(K)\otimes\Ql\hookrightarrow H^1(K,V_\ell A_n)\)
lands in \(H^1(G_{K,S},V_\ell A_n)\). Away from \(\ell\) the image of
the local points vanishes after rationalizing the \(\ell\)-adic
completion. At the places over \(\ell\)
the logarithm is an isomorphism on a sufficiently small open subgroup onto a lattice.
Consequently the simultaneous logarithm kernel embeds into the kernel of localization in
\(H^1\) at \(S\). By Poitou--Tate duality and \(V_\ell A_n\simeq(V_\ell A_n)^*(1)\) the latter
has dimension at most \(\dim H^2(G_{K,S},V_\ell A_n)\).

To prove the inequality integrally, set
\(L=T_\ell A_n\), \(L_j=L/\ell^jL\), and write
\[
 D^i_j=\ker\!\left(H^i(G_{K,S},L_j)\longrightarrow
                        \bigoplus_{v\in S} H^i(K_v,L_j)\right).
\]
There are no real places. The principal polarization and finite
Poitou--Tate duality \cite[I, Theorem~4.10(a)]{ADT},
\cite[Theorem~8.6.7]{NSW} identify
\((D^1_j)^\vee\) with \(D^2_j\), where the dual is Pontryagin dual.
The dual of \(L_{j+1}\to L_j\) is \(L_j\to L_{j+1}\) given by
multiplication by \(\ell\) in lattice coordinates. Hence
\[
  (\varprojlim_j D^1_j)^\vee
       \simeq \varinjlim_j D^2_j
       \ \hookrightarrow\
       \varinjlim_j H^2(G_{K,S},L_j)
       = H^2(G_{K,S},L)\otimes_{\Zl}(\Ql/\Zl).
\]
The last equality follows from right exactness in degree two.
Inverse limits compute the integral degree-one localization kernel
by finiteness at each level. Its rationalization is the desired
rational kernel, since continuous maps from compact spaces into
\(L\otimes\Ql\) have bounded image. Comparing coranks proves the
inequality and completes the proof.
\end{proof}

\paragraph{Changing the prime.}
For the dimension of closures see Poonen \cite[Question~3.3]{Poo}.
The generic matrix rank on the Lie algebra of a connected cyclic closure
is studied in \cite[Theorem~1.1 and \S2]{Ganz} and \cite[\S1.2]{HJ}.
Here we apply this construction to a restriction of scalars.
\begin{corollary}\label{cor:delta}
Set \(\delta_n=r_n-w_{n,\ell}=o(N_n)\). For every odd prime \(p\) splitting completely in the
normal closure of \(K\),
\[
                          r_n-w_{n,p}\le\delta_n .
\]
\end{corollary}
\begin{proof}
Let \(B=\Res_{K/\Q}A_n\) and take \(x\in B^{r_n}(\Q)\) given by
representatives of a free basis of \(A_n(K)\) modulo torsion.
Let \(H\subset B^{r_n}\) be the identity component of the Zariski
closure of \(\Z x\). It is defined over \(\Q\). Choose \(d_0>0\)
with \(d_0 x\in H\). Since multiplication by \(d_0\) is surjective on
\(H\), \(\Z(d_0 x)\) is dense in \(H\). Regard a vector in
\(\Lie H\subset(\Lie B)^{r_n}\) as a matrix with one column per factor.
At any rational prime \(v\) the columns of \(\log_v(d_0 x)\) are \(d_0\)
times the simultaneous logarithms, since
\[
       B(\Q_v)=\prod_{w\mid v}A_n(K_w),\qquad
       (\Lie B)(\Q_v)=\bigoplus_{w\mid v}(\Lie A_n)(K_w).
\]
This identifies \(w_{n,v}\) with the rank of a specialization of
the same algebraic matrix at every \(v\).

The rank at \(\ell\) cannot exceed the generic rank on \(\Lie H\).
At \(p\) the generic rank is attained by \cite[Theorem~1.2]{HJ}.
A minor of that rank which is nonzero on this linear space remains nonzero at
\(\log_p(d_0 x)\). The same result at \(\ell\) gives equality of the
two ranks. The zero-dimensional case is immediate.
Alternatively, the lower bound at \(p\) alone follows from
Proposition~\ref{pr:constant} with no height rows. The point \(d_0 x\)
has a rational lift to the universal vector extension, and the
projection of its generic lifted logarithm to \(\Lie H\) is generic.
\end{proof}

\section{Symmetric deck correspondences and units}\label{sec:deck}

At a fixed level suppress the index \(n\), writing \(Y,A,h,N\) for \(Y_n,A_n,h_n,N_n\), with
\(N=N_n\). Let \(d=[K:\Q]\) and fix
\[
      f:Y\longrightarrow A,\qquad z\longmapsto [b z-D_0],
           \qquad D_0\ \text{a }K\text{-divisor of degree }b>0 .
\]
For example use the canonical class. This morphism is finite onto its image, generates \(A\) by
differences, and \(f^*:\wh A\to\Pic^0 Y\) is an isogeny. Write \(\cP_A\) for the rigidified
Poincar\'e line bundle on \(A\times\wh A\). We use \({}^\times\) for removal of a zero section.
All operations on the fibers of this bundle use its two rigidified addition laws.

Let \(\lambda:A\to\wh A\) be the canonical principal polarization.
Represent the part of \(\Q[T_n]\) fixed by the involution \(t\mapsto -t\)
on the group basis by symmetric rational homomorphisms
\(\phi=\lambda u:A\to\wh A\), with \(u\in\Q[T_n]\) acting through deck
transformations. Impose zero Fourier coefficients at every character
of order at most four, including the trivial character. This is a rational condition, stable
under all automorphisms of the group. Write \(s_n\le 4^{2g}\) for the number of such
characters. Let \(W\) be the subspace obtained by also imposing
\[
                  \deg (f,\phi f)^*\cP_A=0.
\]
Write \(m=\dim W\).

\begin{lemma}\label{le:deck}
Put \(c=(N-s_n)/2\). Then \(m=\max(0,c-1)\), and the common
radical on rational first homology of the forms from \(W\) has
dimension \(2+(2g-2)s_n\).
For every geometric abelian subvariety \(i:D\hookrightarrow A\) of codimension at most one, the map
\[
             W\longrightarrow \Hom(D,\wh D)_{\Q},
                   \qquad \phi\longmapsto \wh i\phi i
\]
is injective.
\end{lemma}
\begin{proof}
The unramified Chevalley--Weil formula \cite{CheWe},
in its rational homology form \cite[Theorem~0.1]{Put},
gives the deck representation
\[
              \Q^2\ \oplus\ \Q[T_n]^{\,2g-2}.
\]
This follows by lifting a cell decomposition with one vertex, \(2g\) edges and one two-cell,
and using triviality of the action on \(H_0,H_2\). Thus the action is faithful and the adjoint
of a deck transformation is its inverse. The remaining characters
come in distinct inverse pairs, giving dimension \(c\) before
the degree condition. On the regular representation a nonzero
rational element in this space has rank at least four.
Its Fourier transform is nonzero on an entire rational orbit of a character of prime power
order greater than four, and the size of that orbit is at least four. The rank of any nonzero
\(\phi\) in the lemma on \(H_1\) is therefore at least \(4(2g-2)>4\). An alternating form zero
on a subspace of codimension two has rank at most four, by writing its matrix using a
complement. This proves injectivity. The injectivity of the rational vector space map also
persists after scalar extension.

For the trace condition compare \cite[\S2]{DHS}.
Write \(\phi=\lambda u\) and identify \(H_1(Y,\Q)=H_1(A,\Q)\)
by the Abel--Jacobi map. Up to a common sign the degree is
\(b^2\operatorname{Tr}(u\mid H_1(A,\Q))\).
Indeed translations do not affect the Chern class and the map
on homology in the first entry is \(b\) times the identification.
If \(E_\lambda\) is the symplectic pairing and \(a_i,b_i\) a
symplectic basis, the two cross terms of the Poincar\'e class
give, after removing this common factor,
\[
 \sum_i\big(E_\lambda(a_i,u b_i)+E_\lambda(u a_i,b_i)\big)
              =\operatorname{Tr}(u).
\]
Equivalently this follows from the rigidified addition formula
for a line bundle inducing the principal polarization.

Over a splitting field let \(x_1,\ldots,x_c\) be the Fourier
eigenvalues on the remaining inverse pairs.
The trace is \(2(2g-2)\sum_j x_j\). Thus
\(m=\max(0,c-1)\). If \(c>0\) then \(c\ge2\), by the orbit
size above. The trace hyperplane is therefore contained in
no coordinate hyperplane. The common radical of the forms
\(E_\lambda(-,u\,{-})\) is the common kernel of the \(u\)'s,
so consists exactly of the isotypic summands of orders at
most four. Its rational dimension is
\[
                         2+(2g-2)s_n.
\]
For \(c=0\) the same formula gives the whole homology.
These identities descend since kernels commute with extension of scalars.
\end{proof}

The construction is \(G_K\)-stable. There is a full \(G_K\)-stable lattice
in \(W\) on which one can choose \(a_\phi\in\wh A(\kb)\) and a nowhere
zero algebraic section
\begin{equation}\label{eq:q}
                 q_\phi(z)\in\cP_A(f(z),\phi f(z)+a_\phi)^\times
                 \qquad(z\in Y)
\end{equation}
additively in \(\phi\) and equivariantly for \(G_K\). Choose first a
stable lattice \(\Lambda_W\) of integral homomorphisms. For each basis
element the negative of the degree-zero class of \((f,\phi f)^*\cP_A\)
is \(f^*a_\phi\) for some \(a_\phi\), since \(f^*\) is an isogeny.
Choose trivializations and extend by the second addition law to a
homomorphism \(s\) into the abelian group of triples
\((\phi,a_\phi,q_\phi)\). Take a finite Galois group \(G'\) through
which the action on these choices and their conjugates factors. On
the lattice \(|G'|\Lambda_W\) send
\[
       |G'|\phi\ \longmapsto\ \sum_{\sigma\in G'}\sigma s(\sigma^{-1}\phi).
\]
The first coordinate is \(|G'|\phi\) and the map is equivariant.

Take \(E/\Q\) finite Galois containing the normal closure of \(K\), splitting the deck group
and defining all these data. It may be enlarged by any fixed finite list of constants at this
level. Set
\[
  \begin{gathered}
    \Omega=\Gal(E/\Q),\qquad G_0=\Gal(E/K),\\
    V=\{(v_\sigma)_{\sigma\in\Omega}: v_\sigma\in W^*,\
                   v_{\sigma a}(w)=v_\sigma(aw)\ (a\in G_0)\}.
  \end{gathered}
\]
Here and below \(W^*=\Hom_\Q(W,\Q)\). By choosing representatives for the cosets \(\sigma G_0\)
we identify \(V\) with \(\bigoplus_{\tau:K\hookrightarrow E} W_\tau^*\), with \(W_\tau\) a copy
indexed by the representative. The left action is \((c v)_\sigma=v_{c^{-1}\sigma}\).

Put \(\mathcal E=\cO_E^\times\otimes_\Z\Q\). For \(p\) split completely in \(E\), choose
\(\iota:E\hookrightarrow\Q_p\), and define
\begin{equation}\label{eq:units}
  U_p=\im\left(
    \Hom_{G_0}(W,\mathcal E)\otimes\Q_p\longrightarrow V\otimes\Q_p,\
       b\longmapsto
            (w\mapsto\log_p\iota\sigma(b(w)))_\sigma\right).
\end{equation}
Logarithms extend by linearity and \(\log_p p=0\).

For the scalar version of the unit constraint compare
Balakrishnan, Besser, Bianchi and M\"uller
\cite[Lemmas~2.2--2.3, especially (2.3)]{BBBM}.
The local linear functionals of a continuous idele class
character must annihilate the simultaneous logarithms of
global units. In fact if \(W=\Q\) with trivial action, the
source in \eqref{eq:units} is \(\cO_K^\times\otimes\Q\)
before scalar extension, by the norm. At a completely split
prime, taking the annihilator of \(U_p\) then gives exactly
their linear condition. Here \(W\) carries the deck action.
We keep the whole equivariant image and will need a bound
on its intersection with each algebraic subspace.

Let \(F_n\) be the normal closure over \(\Q\) of the minimal field over \(K\)
splitting the deck labels, and let \(H=\Gal(E/F_n)\). The space \(V\)
is inflated from \(\Gal(F_n/\Q)\), since \(H\) acts trivially on every
conjugate copy of the labels. The unit matrix itself is unchanged under
this inflation. Indeed every \(G_0\)-map from \(W\) into \(\mathcal E\)
lands in \(\mathcal E^H=\cO_{F_n}^{\times}\otimes\Q\), as follows by
averaging, or equivalently by the norm divided by \(|H|\). The formula
for its column then uses only the restriction of each embedding to
\(F_n\). For a general functional, restriction to this smaller unit
space can only decrease the transcendence defect, by extending a
rational basis. The same invariance under inflation holds for units
with denominators allowed at all places above a fixed set of rational
primes.

\begin{proposition}\label{pr:unit}
There are integers \(B_n\ll N_n/\ell^n\), depending only on
the tower and the base field, such that for every such odd
\(p\) and every subspace \(C\subset V_{\qb}\),
\[
 \kappa_p(C):=\dim_{\C_p}\im
     \big(C_{\C_p}\to V_{\C_p}/(U_p)_{\C_p}\big)
                   \ \ge\ \frac{\dim C-B_n}{2}.
\]
The embedding of the algebraic numbers in \(\C_p\) extends
\(\iota\). The same bound holds for the generic unit functional.
For sufficiently large \(n\), if \(C\) projects onto at least
one \(W_\tau^*\), then \(\kappa_p(C)\ge m/5\).
The level required is independent of \(C,p\) and of any
further finite Galois enlargement of \(E\).
\end{proposition}
\begin{proof}
In rational bases the matrix in \eqref{eq:units} is linear in the
logarithms of a basis of the units modulo torsion. The logarithms
are \(\Q\)-linearly independent because the kernel on local units is
torsion, hence algebraically independent over \(\qb\) by
\cite[Theorem~1.1]{LGK}. This also follows from
\cite[Theorem~A]{PS} after taking powers into the exponential disk.
Write \(D\) for the unit matrix and \(C_*\) for a basis matrix of \(C\).
Both ranks in
\[
            \kappa_p(C)=\rk[D\mid C_*]-\rk D
\]
are generic. Specialize the unit variables to the real log absolute
values at any embedding \(j:E\hookrightarrow\C\), keeping one fixed
complex embedding for the entries of \(C_*\). The first rank can
only decrease, and the second remains the full column rank. Indeed
\[
               u\longmapsto(\log|j\sigma(u)|)_\sigma
\]
is injective on \(\mathcal E\otimes\R\) by the unit theorem, and hence remains injective after
applying \(\Hom_{G_0}(W,-)\) and extending scalars. Its image is fixed by the left action of
\(c=j^{-1}\text{(complex conjugation)}j\). It follows that
\begin{equation}\label{eq:real}
              \kappa_p(C)\ \ge\ \rk\big((1-c)|_C\big)
\end{equation}
for each complex conjugation. The specialization uses the field
of definition \(\qb\) of \(C\).

\smallskip\noindent\emph{Two conjugations for all embeddings.}
Write \(J_\tau={}^{\tau}\Jac X\) over the normal closure
\(K^{\rm nor}\) and put \(T_\tau=T_\ell J_\tau\). In the joint
representation of \(G_{K^{\rm nor}}\) on
\(\bigoplus_\tau T_\tau\) write \(\rho_\tau\) for the component
representations and \(\rho\) for their sum. Complex conjugation
\(c\) acts on this sum by permuting the components and applying
the conjugation maps. Restrict first to the common kernel \(U_0\)
of the reductions modulo \(\ell\), modulo four for \(\ell=2\).
It is open and stable under \(c\). Take \(U\) to be the inverse
image in \(U_0\) of the identity component of the Zariski closure
of \(\rho(U_0)\) over \(\overline{\Q}_\ell\). This is again
a \(c\)-stable open subgroup, since conjugation acts algebraically
on the closure and the inverse image is closed of finite index.
Its image is Zariski dense in this component, which is irreducible.

A single \(a\in U\) gives
\begin{equation}\label{eq:commC}
 \gamma=caca^{-1},\qquad
 \rk_{\Ql}\big(\rho_\tau(\gamma)-1\big)\ge2
                         \quad\text{for every }\tau.
\end{equation}
The rank conditions are Zariski open on this component, by the
formula for \(\gamma\) using the fixed matrix of \(c\) on the sum.
It is enough to prove each condition separately on \(U\).

Fix \(\tau\), put \(J=J_\tau\), and set \(S_a=\rho_\tau(caca^{-1})\).
Write \(C_\tau:V_\ell J\to V_\ell({}^cJ)\) for conjugation. If
\(S_a=1\) for every \(a\in U\), then
\[
           C_\tau^{-1}\rho_{c\tau}(a) C_\tau=\rho_\tau(a).
\]
Thus \(C_\tau\) intertwines the two \(U\)-actions, including when
\(c\tau\ne\tau\). Under the identification of Tate modules with
completed integral first homology it is the rational matrix of the
antiholomorphic map on complex points, as one sees on the
\(\ell^j\)-division lattices for all \(j\). By Faltings'
homomorphism theorem \cite[Satz~4 and the ensuing Korollar~1]{Fa}
over the number field fixed by \(U\), it belongs to the
\(\Ql\)-span of algebraic homomorphisms. Their Betti matrices are
rational, so solving the linear equations over \(\Q\) puts it in their
rational span. It would then be complex linear on real homology with
its complex structure, whereas it is invertible and antilinear.

Suppose all \(S_a-1\) have rank at most one. Then every pairwise
difference has rank at most one, since
\[
      S_a^{-1}S_b=\rho_\tau(a) S_{a^{-1}b}\rho_\tau(a)^{-1}.
\]
Each \(S_a\) is symplectic, its multiplier being a commutator
in the abelian cyclotomic image. Hence
\(\ker(S_a-1)=\im(S_a-1)^\perp\).
Two different nonzero image lines would give independent
linear functionals as well as independent image vectors,
making the difference have rank two. There is therefore a
single common image line \(L\) for the nonzero differences
from the identity. It is fixed pointwise by all \(S_a\).
Using
\[
 \rho_\tau(a)(S_b-1)\rho_\tau(a)^{-1}
                       = S_a^{-1}(S_{ab}-S_a)
\]
with \(S_b\ne1\) shows that \(U\) preserves \(L\). Semisimplicity
over the same finite extension \cite[Satz~3]{Fa} gives a \(U\)-stable
complement. Since \(caca^{-1}\in U\), each \(S_a-1\) maps the
complement into both it and \(L\), hence to zero.
This contradicts the preceding paragraph and proves the claim.

\smallskip\noindent\emph{Counting cycles.}
Let \(\mathcal D_n\) be the disjoint union of the \(d\)
conjugate copies of \(T_n\), and let \(B_n\) count the cycles
of this one \(\gamma\) on \(\mathcal D_n\).
Use the identification of the labels with \(T_\tau/\ell^n T_\tau\).
For \(A=\rho_\tau(\gamma)-1\) and \(h\ge1\),
\[
 (1+A)^h-1=h A U_h,\qquad
 U_h=\sum_{i=1}^h\frac{1}{i}\binom{h-1}{i-1}A^{i-1}
                         \equiv1\pmod\ell .
\]
Indeed \(i-1-v_\ell(i)\ge1\) for \(i\ge2\) at odd primes,
and \(2(i-1)-v_2(i)\ge1\) at two. Let \(S\) be the maximum
over \(\tau\) of the sum of the valuations of the first two nonzero
Smith entries of \(A\) in divisibility order.
The action factors through a cyclic group of order \(\ell^n\).
For \(0<h<\ell^n\) and \(v_\ell(h)=t\), each component has
at most \(N_n\ell^{S+2t-2n}\) fixed labels under \(\gamma^h\).
Averaging over the cyclic group, including the identity, gives
\[
\begin{aligned}
 B_n
 &\le dN_n\ell^{-n}
    \left(1+\sum_{t=0}^{n-1}(\ell-1)\ell^{n-t-1}\ell^{S+2t-2n}\right)\\
 &= dN_n\ell^{-n}\big(1+\ell^S(1-\ell^{-n})/\ell\big).
\end{aligned}
\]
The permutation
representation contains \(V^*\) as a summand since it is
induced from one copy of the labels and \(W\subset\Q[T_n]\).
Each eigenvalue on \(V\) or \(V^*\) has multiplicity at most
\(B_n\), over a splitting field of characteristic zero.

Put \(c'=aca^{-1}\). The identity \(1-cc'=(1-c)+c(1-c')\) and
\eqref{eq:real} for these two conjugations give
\[
 \dim C-B_n\le\rk((1-\gamma)|_C)\le2\kappa_p(C).
\]
This applies to arbitrary \(C\), including diagonals across factors,
and works also at the generic unit functional. A surjective component
projection implies \(\dim C\ge m\sim N_n/2\), giving the stated
\(m/5\) bound. The two conjugations were chosen independently of \(n\)
and of any enlargement of \(E\).
\end{proof}
\subsection{Specializing the unit matrix}\label{sec:perturb}

For a linear functional \(\alpha\) on \(\mathcal E\) with values in any algebraically closed
extension of \(\qb\), define \(U(\alpha)\) by substituting \(\alpha\) for \(\log_p\iota\) in
\eqref{eq:units}, extending the coefficient spaces. Denote the rank of the image of \(C\)
modulo this space by \(\kappa(C,\alpha)\). Put
\[
    c(\alpha)=a-\trd_{\qb}\qb\big(\alpha(e_1),\ldots,\alpha(e_a)\big),
                     \qquad a=\dim_\Q\mathcal E ,
\]
for any rational basis of \(\mathcal E\). We need a bound when \(\alpha\) is no longer generic
and the subspace \(C\) varies with an approximation.

\begin{lemma}\label{le:perturb}
There exist integers \(b_n=o(N_n)\), independent of further Galois enlargements of \(E\), such
that under the projection hypothesis on \(C\) in Proposition~\ref{pr:unit},
\[
                        \kappa(C,\alpha)\ge m/5-b_n c(\alpha)
\]
for all sufficiently large \(n\) and all \(\alpha\).
More generally for every \(C\subset V_{\qb}\) the same
integers can be chosen with \(b_n\le B_n\) and
\[
       \kappa(C,\alpha)\ge
       (\dim C-B_n)/2-b_n c(\alpha).
\]

\end{lemma}
\begin{proof}
Over \(\qb\), take \(b_n\) to be the largest multiplicity of an irreducible constituent of
\(V^*\) as an \(\Omega\)-representation, with value zero for the zero representation. Enlarging \(E\) merely inflates this representation.
By Frobenius reciprocity the matrix with image \(U(\alpha)\) is the operator
\[
                 \Hom_{\Omega}(V^*,\mathcal E)\longrightarrow V,
                             \qquad f\longmapsto\alpha\circ f
\]
after extending scalars. Indeed \(V^*=\operatorname{Ind}_{G_0}^{\Omega}W\), and on
\(\sigma\otimes w\) the value is \(\alpha(\sigma b(w))\) for the corresponding \(b:W\to\mathcal
E\).

Write \(V^*=\bigoplus_\rho L_\rho\otimes M_\rho\), \(\mathcal E=\bigoplus_\rho L_\rho\otimes
P_\rho\) in bases over \(\qb\), with \(L_\rho\) irreducible and the other factors multiplicity
spaces. A change in a single tensor-basis coordinate of \(\alpha\) changes the matrix by rank
at most \(\dim M_\rho\). In fact every equivariant \(f\) is a sum of \(\id_{L_\rho}\otimes
f_\rho\), so the change takes values in one copy of \(M_\rho^*\). Choose a transcendence basis
among the coordinates of \(\alpha\). Replace the other \(c(\alpha)\) coordinates by independent
variables over the field of all old coordinates to obtain a generic functional. The rank of the
augmented matrix with columns of \(C\) decreases by at most \(b_n c(\alpha)\) on passing from
that generic functional to \(\alpha\). The rank of the unit matrix alone cannot increase. The
generic lower bound in the proof of Proposition~\ref{pr:unit} therefore gives the claimed
estimate. In this argument \(C\) is held fixed over \(\qb\) during the replacement and can be
chosen anew for each application.

An eigenvalue of \(\gamma\) on an irreducible constituent occurs
on \(V^*\) at least as often as the multiplicity of that constituent.
Thus \(b_n\le B_n\).

Alternatively, Northcott's theorem
\cite[Theorems~2.1,~4.4 and Proposition~4.5(a)]{Tal} gives the
qualitative estimate directly. For fixed \(L\), the labels in
orbits of size at most \(L\) are torsion points on the finitely
many conjugate Jacobians of degree at most \(dL\), so their
number is bounded independently of \(n\). There are at most
\(dN_n/L\) other orbits. Thus \(\#(\Omega\backslash\mathcal D_n)=o(N_n)\),
and
\[
 b_n^2\le\dim\End_\Omega(\qb[\mathcal D_n])
  =\#(\Omega\backslash\mathcal D_n^2)
  \le dN_n\,\#(\Omega\backslash\mathcal D_n)=o(N_n^2).
\]
\end{proof}

\section{Separate height equations at the split places}\label{sec:height}

Keep \(Y,A,W,E\) of Section~\ref{sec:deck}, and take closed commutator
subgroups. The subgroup
\(\Delta_Y=\pi_1(Y_{\kb})=\ker(\Delta\to T_n)\)
is characteristic in \(\Delta\). Thus
\[
       L_Y=[\Delta,[\Delta_Y,\Delta_Y]]\subset[\Delta_Y,\Delta_Y]
\]
is characteristic in \(\Delta\), as is the preimage of every
characteristic subgroup of \(\Delta_Y/L_Y\). In particular
these groups are normal in \(\pi_1(X)\). For a prime \(p\) write
\[
       R_{p,Y}=\ker\!\left(\Delta_Y\longrightarrow
                    (\Delta_Y/L_Y)^{(p)}\right),
\]
where the superscript denotes maximal pro-\(p\) quotient. Suppose \(y=(y_v)\) is a family of
local points matched by a global section of
\[
              \pi_1(Y)/R_{p,Y}\longrightarrow G_K .
\]
Matching at a finite place means geometric conjugacy to the projected local
point section. The family and the global section may depend on \(p\).
Choose \(P_1,\ldots,P_r\in A(K)\) lifting a basis of \(A(K)\) modulo torsion. At a
completely split prime \(p\) write \(y_\tau\) for the point at the embedding of \(K\)
determined by \(\iota\sigma\), in the copy of \(Y\) with index \(\tau=\sigma|_K\).

For a nonarchimedean local field \(L\) of characteristic zero, use the
additive unramified splitting \(H^{\ord}\) of the Poincar\'e biextension
extending the normalized valuation of \(L\)
\cite[Theorem~1.5, case (1.5.2)]{MT}, \cite[\S2, case I, p.~303]{We}.
The valuation vanishes on \(\cO_L^\times\), and the target
\(\Q\) is uniquely divisible by the orders of the component groups.
On the identity components of the N\'eron models the splitting vanishes
on integral vectors of the extended biextension. Multiply the two arguments
into those components and divide the resulting value by the product of
the multipliers. This gives a locally constant rational-valued splitting,
including at places of residue characteristic \(p\).
For \(L=\Q_p\) take also the splitting \(H_p\) extending
\(\log_p\), defined by a \(K\)-linear splitting of the Lie sequence for \(\wh A^\natural\), transported
to each place. Here \({}^\natural\) denotes the universal vector extension. We define this
splitting by \eqref{eq:split} in Section~\ref{sec:analytic}. In particular the splittings are
additive under both biextension laws. For \(q\) in a fiber,
\[
        H_p(cq)=\log_p c+H_p(q),\qquad
        H^{\ord}(cq)=\ord(c)+H^{\ord}(q).
\]
All bases and linear splittings used in comparing these values are algebraic. Define
\(R_p(y)\in V_{\Q_p}\) by
\[
          R_p(y)_\sigma(w)=
                  H_p\big(({}^\sigma q_w)(y_\tau)\big)
\]
with the understood embedding into \(\Q_p\), first for the lattice of Section~\ref{sec:deck}
and then by linear extension. Equivariance gives precisely the rule defining \(V\).

For the local height coordinate compare Duque-Rosero, Hashimoto and
Spelier \cite[\S3.3, Proposition~3.10]{DHS} and Edixhoven and Lido
\cite[\S9.3]{ELid}. The comparison with the cohomological quadratic
Chabauty set in \cite[Theorem~A]{DHS} assumes in particular rank
equal to the genus. The following equations use the matching condition
on the cover.

\begin{proposition}\label{pr:height}
For every sufficiently large \(p\) split completely in \(E\) with \(T_p\shag(A/K)=0\), there is
for each family as above a common vector \(c_p\in\Z_p^r\) with
\begin{align}
        (\log f(y_\tau))_\tau&=\mathcal L_p c_p,
             &(\mathcal L_p)_{\tau j}&=\log ({}^\tau P_j),\label{eq:lin}\\
                    R_p(y)&\in B_p(c_p)+U_p .\label{eq:ht}
\end{align}
The vector polynomial \(B_p\) has degree at most two. Its coefficients are algebraic linear
combinations of local \(H_p\)-values at algebraic vectors over \(({}^\tau
P_j,{}^\sigma\phi\,{}^\tau P_l)\) or \(({}^\tau P_j,{}^\sigma a_\phi)\), and logarithms of
algebraic scalars. The underlying algebraic data can be fixed before \(p\) varies. The excluded
places are independent of the family. The rational factors in the scalar coefficients are drawn
from a fixed finite set, also when the family varies with \(p\).
\end{proposition}

Betts \cite[Theorems~1.1.6 and~1.2.3, (3.0.1)]{Bet} recovers local
metrics from punctured line bundles using unipotent coefficients
away from the residue characteristic and a Bloch--Kato quotient in
matching characteristic. The scalar character in both results is
the valuation. Here the integral pro-\(p\) group gives a central
comparison class on which we also evaluate the logarithm at \(p\).

\begin{proof}
\emph{Abelian projection.}
Using the origin on \(A\), the section pushed along \(f\) gives a class in \(H^1(K,T_p A)\).
The Kummer sequence and the local conditions put it in the pro-\(p\) completion of \(A(K)\).
Indeed at each exponent the image in \(H^1(K,A)\) is locally trivial and the compatible images
lie in \(T_p\shag(A/K)=0\). At the archimedean places local triviality follows from oddness of
\(p\),
since the real cohomology group is killed by two and the complex group
vanishes. Inverse limits on the finite torsion modules have no extra term, since their
invariants are finite. Take \(p\) odd and away from the order of \(A(K)_{\mathrm{tors}}\), so
the class has free coordinates \(c_p\in\Z_p^r\).

Let \(e_p\in\wh\Z\) be one at \(p\) and zero at all other primes. For a finite place \(v\), the
compact group \(A(K_v)\) is profinite, with pro-\(p\) factor \(e_p A(K_v)\). Indeed it has an
open subgroup isomorphic to a lattice over the residue-characteristic integers. Its pro-\(p\)
factor agrees with its completion for multiplication by powers of \(p\). The local Kummer
injection now gives
\[
             e_p f(y_v)=\sum_j c_{p,j}\,e_p P_j .
\]
The local logarithm at \(v\mid p\) is unchanged by \(e_p\), giving \eqref{eq:lin}. These
assertions remain true on base change to \(E\).

\smallskip\noindent
\emph{Target for the comparison.}
Work over \(E\), and use the full Poincar\'e torsor
\(
               \mathcal P_A^\times\longrightarrow A\times\wh A,
\)
based at the rigidified origin. Its geometric pro-\(p\) fundamental group
\(N\) sits in a \(G_E\)-equivariant central extension
\[
 1\longrightarrow Z=\Z_p(1)\longrightarrow N\longrightarrow
                    T_p(A\times\wh A)\longrightarrow 1 .
\]
Indeed in complex topology the homotopy sequence is exact on the
left since \(\pi_2(A\times\wh A)=0\), and the structure group acts
trivially on the fundamental group of the fiber. Ordered lifts of a
lattice basis, together with a fiber generator, give integral coordinates.
Collecting terms in a product adds a bilinear correction to the central
coordinate. Reduction of all coordinates modulo \(p^a\) therefore gives
finite \(p\)-groups. These quotients are cofinal since each generator
has finite \(p\)-power order in any finite \(p\)-quotient. Comparison
with the \'etale fundamental group gives the sequence, including
injectivity of the full fiber group. Equivariance follows from the
maps of pointed varieties over \(E\). The same calculation works for
graph pullbacks and their fiber products over a common abelian base,
with one central factor per torsor.

Fix a lattice element \(w\). For each positive integer \(m\) take the map
\[
   y\longmapsto
    \big(m f(y),\,m(w f(y)+a_w),\,q_w(y)^{m^2}\big)
                 \ \in\ \cP_A^\times .
\]
The powers of vectors throughout this proof use the rigidified addition laws. On the geometric
fundamental group the map to the pro-\(p\) target kills \(R_{p,Y}\). To see this, the
commutator of the images of \(u,v\in\Delta_Y\) is the alternating form on the base Tate module
evaluated on the two abelianized images. The form is given by the Chern class of the Poincar\'e
bundle, as is seen by evaluating the circle extension on the boundary of a parallelogram of two
lattice generators. For the explicit Heisenberg commutator
\(xy'-x'y\) and the identification with the Poincar\'e
torsor see Bertrand and Edixhoven \cite[\S4.5 and
Propositions~4.6 and~4.8]{BE}. On the graph put \(x=w y\)
and \(x'=w y'\) in these coordinates. Since \(w\) is symmetric
and duality acts by negative transpose on the lattices,
\((wy)(y')=-(wy')(y)\). The commutator is twice the alternating
form of \(w\), up to the common sign. Translation by \(a_w\)
does not affect the computation. Pulling back the form on base
homology by \(f_*\) and multiplying both arguments by \(m\)
introduces the factor \(b^2m^2\) in the Abel--Jacobi identification.

Conjugation by an element of \(\Delta\) acts on the abelianization of \(\Delta_Y\) by a deck
transformation, possibly its inverse according to conventions. The deck transformation
preserves the principal polarization and commutes with the group-algebra endomorphism defining
\(w\) since \(T_n\) is abelian. Thus for every \(d\in\Delta\) the images of \(d[u,v]d^{-1}\)
and \([u,v]\) coincide. Their images are central, so equality extends to the closed subgroup
generated by these commutators. This kills \(L_Y\), hence \(R_{p,Y}\) by the pro-\(p\)
property. Each map thus pushes the given section restricted to
\(G_E\) to a section of \(N\rtimes G_E\to G_E\), up to \(N\)-conjugacy.

\smallskip\noindent
\emph{Integral data.}
For each lattice basis element \(w\), choose nonzero \(E\)-vectors in the fibers over
\((P_j,wP_l)\) and \((P_j,a_w)\). With \(P(n)=\sum_j n_j P_j\) use their products with
exponents \(n_j n_l\) and \(m n_j\), respectively, to obtain a point \(t_w(n,m)\) in the full
torsor over
\[
                   \big(P(n),\,wP(n)+m a_w\big)
                  \qquad(n\in\Z^r,\ m\in\Z).
\]
Extend the resulting height formulas linearly from the chosen basis.
All vectors, the maps for \(m=1\) and both addition laws spread out away
from a fixed finite \(G_0\)-stable set \(S_0\) of finite
places of \(E\). Include the bad places. All the points \(t_w(n,m)\) and the images of every
local point under the indicated maps are integral there, for all \(n,m\), by properness of
\(Y\) and the integral addition laws.

\smallskip\noindent
\emph{Two sequences of sections.}
By simultaneous congruences choose positive integers \(m_i\to e_p\)
and integer vectors \(n_i\to e_p c_p\) in the full profinite
completions, with zero components away from \(p\) in both limits.
Compare two sequences in the fixed target.
\begin{enumerate}[leftmargin=*]
\item Push the given section along the map for \(m_i\).
\item Take the point section of \(t_w(n_i,m_i)\).
\end{enumerate}
Choose representatives for the two sections at each \(i\).
Since \(N\) is topologically finitely generated, intersections of open
normal subgroups of bounded index give a countable characteristic
neighborhood basis. For each resulting quotient \(N'\), the finite
\'etale \(N'\)-torsor defined by the origin section and the
\(G_E\)-action on \(N'\) spread out away from finitely many
places. Enlarge this exceptional set to include \(S_0\).
Everywhere else both sections in the quotient are locally represented
by integral points, hence their classes are unramified. Inertia acts
trivially on \(N'\), so every cocycle representative is unramified
there. The homomorphisms to \(N'\rtimes\im(G_E\to\Aut N')\)
encoding the cocycles thus form a finite set by Hermite--Minkowski.
The exceptional set here is independent of \(i\). Diagonal selection,
simultaneously over a basis of \(W\), gives limits \(s_1,s_2\) for
each pair of sequences. They are continuous sections since every
finite projection is eventually constant as a homomorphism.

On the abelian base the limiting classes agree at every exponent
by Kummer functoriality, since \(m_i\to1\) and \(n_i\to c_p\)
over \(\Z_p\). The second coordinate uses \(w\) applied to the
first, plus \(m_i a_w\). Compactness of \(N/Z\) gives a single
conjugator on the base, by intersecting the nested closed
conditions at finite exponents. Lift it to \(h\in N\). Then
\[
             g\longmapsto s_1(g)\big(hs_2(g)h^{-1}\big)^{-1}
\]
takes values in \(Z\), central in \(N\) with cyclotomic action
by either section. It is a cocycle defining
\[
        u_w\in H^1(E,\Z_p(1))=
                  \varprojlim_j E^\times/E^{\times p^j}.
\]
The class is independent of the matching. Indeed if \(h'\) also
matches the projections then the image of \(h'h^{-1}\) lies
in \((N/Z)^{G_E}=0\) by finiteness of torsion. Thus changing \(h\)
contributes only a central coboundary. Conjugating the representatives
by \(g_1,g_2\in N\) replaces \(h\) by \(g_1 h g_2^{-1}\) and
leaves the ratio unchanged. At every finite completion the same argument
works, since the local Tate module invariants also vanish at the
full inverse limit.

The use of the full profinite limits for the \emph{integers} now matters. At each finite place
\(v\) of \(E\) both sequences of abelian base points converge in the actual local group to
\[
                     \big(e_p f(y_v),\ e_p(w f(y_v)+a_w)\big)
\]
by the abelian projection calculation. Take a local trivialization of the full torsor near this
common point. Let \(d_i,d_i'\) be the two scalar coordinates and \(r_i,r_i'\)
the two values of the trivializing section. Write \(r\) for their
common limit. We claim that \(d_i/d_i'\) converges in the pro-\(p\)
completion of \(E_v^\times\) to \(u_{w,v}\). Pass to a subsequence
with scalar limits \(d,d'\) in this compact completion. At each finite
characteristic quotient the classes of \(r_i,r_i'\) eventually equal
the class of \(r\), by local constancy of evaluation on a finite
\'etale torsor. The action
\(\Gm\times\cP_A^\times\to\cP_A^\times\) induces multiplication
by the central Kummer cocycle in the first variable. Thus the limiting
sections are conjugate, at every finite level, to the section of
\(r\) twisted by the Kummer classes of \(d\) and \(d'\), respectively.
For each section the closed conditions on a geometric conjugator have
the finite intersection property, by passage to a common finer quotient.
Compactness gives a conjugator at all levels. The two resulting twists
have identical base projection. The vanishing of the local Tate-module
invariants proved above makes their central ratio independent of the
matching. It is therefore the Kummer class of \(d/d'\). Every convergent
subsequence of pairs gives this same ratio, proving the claim.

For the scalar character \(\lambda\) of either splitting \(H\)
the two addition laws give
\[
 \lambda(d_i/d'_i)=m_i^2H(q_w(y_v))-H(t_w(n_i,m_i))
                              -H(r_i)+H(r'_i).
\]
The last two terms cancel in the limit. The subsequences used
to compute the scalar limits may depend on \(v\), since they
all give the localization of the same global class \(u_w\).

For either splitting \(H\) of the biextension, let \(H(t_w)(c_p)\) mean evaluation at
\((n,m)=(c_p,1)\) of the polynomial obtained from \(H(t_w(n,m))\) by the two addition laws. For
all finite \(v\), local constancy of \(H_v^{\ord}\) on the trivializing vectors and
\(m_i^2\to1\) in \(\Z_p\) give
\begin{equation}\label{eq:ord}
        \ord_v(u_w)=H^{\ord}_v(q_w(y_v))-H^{\ord}_v(t_w)(c_p).
\end{equation}
Here the normalized valuation extends to the local pro-\(p\) completion with values in
\(\Z_p\), and the equation is read in \(\Q_p\). The valuations vanish off \(S_0\) by
integrality. At \(v\mid p\), use continuity of \(H_p\) and the logarithm on the scalar
completion to get
\begin{equation}\label{eq:ordp}
              H_p(q_w(y_v))=H_p(t_w)(c_p)+\log_p u_{w,v}.
\end{equation}

For the divisor argument take \(p\)-power completions
\(D\mapsto \varprojlim_j D/p^jD\), even for groups of infinite
rank. In \(\varprojlim_j E^\times/E^{\times p^j}\) each \(u_w\)
comes from the completion of the \(S_0\)-unit group.
Indeed the divisor map outside \(S_0\)
has free image of finite index in the free divisor group.
It splits onto its image and the inclusion of the image
has an inverse up to multiplication by the class number.
The completed divisor group embeds into the product of the
individual \(\Z_p\)'s, by injectivity of the coordinate map
at each finite exponent. The same holds for the completion
of any free abelian group, which is therefore torsion free.
Thus the inclusion remains injective on completions, and
the vanishing outside \(S_0\) proves the assertion.

On \(S_0\)-units the valuation map to \(\Z^{S_0}\) has finite
cokernel by finiteness of the class group. Take a rational right
inverse \(s\) after tensoring with \(\Q\) and average over \(G_0\)
to make it equivariant. For \(v_\sigma\mid p\) corresponding to
\(\iota\sigma\), identify \(E_{v_\sigma}\) with \(\mathbf Q_p\) by that embedding. Set
\(D_w(c)_v=H_v^{\ord}(q_w(y_v))-H_v^{\ord}(t_w)(c)\) for \(v\in S_0\). After tensoring with
\(\mathbf Q_p\), write \(b(w)=u_w-sD_w(c_p)\) in additive notation. Then \(b(w)\in\mathcal
E\otimes\mathbf Q_p\). With \(\lambda_\sigma=\log_p\circ\iota\sigma\) extended linearly,
the identity at \(v_\sigma\) is
\[
R_p(y)_\sigma(w)=H_{p,v_\sigma}(t_w)(c_p)+
     \lambda_\sigma(sD_w(c_p))+\lambda_\sigma(b(w)).
\]
After extending linearly in \(w\) from the lattice basis,
average with the operator
\[
  (\mathrm{Av}\,v)_\sigma(w)
    =|G_0|^{-1}\sum_{a\in G_0}v_{\sigma a}(a^{-1}w).
\]
The left side is fixed. Since \(\lambda_{\sigma a}=
\lambda_\sigma\circ a\) and \(\sigma a|_K=\sigma|_K\) for
\(a\in G_0\), the averaging preserves both the component
of the tuple and the Mordell--Weil coordinates \(c_p\).
The first two terms on the right thus give \(B_p(c_p)\)
after averaging. The last term gives the logarithms
of \(|G_0|^{-1}\sum_{a\in G_0}a\circ b\circ a^{-1}\),
hence lies in \(U_p\). Both \(s\) and \(\mathrm{Av}\) have
fixed rational matrices. Thus \(B_p\) has degree at most two.
The only numbers in its coefficients depending on
\(y\) are the \(H^{\ord}_v(q_w(y_v))\) at the fixed finite set \(S_0\). They have finite image
by local constancy and compactness of the proper local curves. Avoiding the primes below
\(S_0\) and the order of the torsion in \(A(K)\) suffices for these calculations. This proves
\eqref{eq:ht} with the stated uniformity.
\end{proof}

\begin{remark}[The commutator needed in the descent test]\label{rem:meta}
The maps to the Poincar\'e torsor detect elements of the second derived subgroup.
For any nonzero lattice element \(w\) as above the homomorphism on geometric fundamental groups
induced by \(q_w\) is nontrivial on
\(
             [[\Delta,\Delta],[\Delta,\Delta]] .
\)
Indeed \(\Delta'=[\Delta,\Delta]\subset\Delta_Y\), and its image in \(\Delta_Y^{\ab}\) is
exactly the kernel of the map to \(\Delta^{\ab}\). On first homology over \(\Q_p\) this kernel
is the sum of the nontrivial isotypic components, by transfer. The Chern form in the proof
annihilates the invariant component because \(w\) has augmentation zero. Its restriction to the sum of the nontrivial
isotypic components is nonzero by faithfulness and nondegeneracy
of the polarization. Thus one can choose
two elements of \(\Delta'\) pairing nontrivially in the central \(\Z_p(1)\) of the pro-\(p\)
target. Their commutator has nontrivial image, so the map on
\(\Delta_Y\) does not factor through its image in the maximal
metabelian quotient of \(\Delta\).
\end{remark}

\section{Uniform support in the algebraic case}\label{sec:alg}

For the finite-support question see \cite[Conjecture~9.5]{St8}
and \cite[Conjecture~1.2]{BetSt}. For an approach using quadratic
torsion packets compare \cite[Theorems~A\({}'\) and~D]{BetSt}.
Here the height equations constrain the algebraic subgroup generated
by each tuple of arguments, allowing an application of \cite{HP}.

For this section and Section~\ref{sec:exclude}, fix a level,
its curve \(Y\) and its correspondences, subject to
\begin{equation}\label{eq:gap}
               \frac{m-B_n}{2}\ \ge\ \frac m5\
                    >\ \delta_n+d+d b_n.
\end{equation}
Here \(B_n\) is the cycle bound of Proposition~\ref{pr:unit}
and \(b_n\) the multiplicity bound of Lemma~\ref{le:perturb}.
The first inequality gives the required projection estimates
at this individual level by the general bounds in those results.
Both inequalities hold eventually on each infinite branch by
Corollary~\ref{cor:delta} and the estimates of Section~\ref{sec:deck}.

\begin{proposition}\label{pr:alg}
There is a finite closed reduced \(K\)-subscheme \(Z\subset Y\) with the
following property. At any sufficiently large prime split completely in
\(E\), let \(y_\tau\in{}^\tau Y(\Q_p)\) be algebraic over \(\Q\)
for every \(\tau\). If this tuple satisfies \eqref{eq:lin}
and \eqref{eq:ht} for a common \(c_p\) and one of the coefficient
lists of Proposition~\ref{pr:height}, then \(y_\tau\in{}^\tau Z\)
for every \(\tau\).
\end{proposition}
\begin{proof}
Form a fixed tuple \(\mathbf P\) of constant abelian arguments
in \eqref{eq:lin}--\eqref{eq:ht}, including the \(P_j\), the \(a_\phi\)
for a lattice basis, all arguments of the height coefficients and
all conjugates of these points. Take the union of these lists
over the finitely many possible valuation data at \(S_0\),
before varying \(p\). Write \(H_0\) for its connected
cyclic closure, the identity component of the Zariski closure of the
cyclic group it generates. Set \(z_\tau={}^\tau f(y_\tau)\).
With \(H\) the connected cyclic closure of
\((\mathbf P,(z_\tau)_\tau)\), put
\[
       D=\ker(H\to H_0)^\circ,\qquad
       i_\tau:D\longrightarrow {}^\tau A,\qquad
       D_\tau=i_\tau D .
\]
Projection onto any subtuple maps a connected cyclic closure onto
the corresponding connected cyclic closure, since the image is
closed and has finite index in the full image. In particular
\(H\to H_0\) is surjective. For the subtuple \((\mathbf P,z_\tau)\)
the kernel over \(H_0\) is the image of \(\ker(H\to H_0)\),
so its identity component identifies with \(D_\tau\).
All points and connected closures here are defined over
\(k_p=\qb\cap\Q_p\) in the chosen embedding. Indeed \(p\) splits
in \(E\), the \(y_\tau\) are algebraic and the closures of the
cyclic point sets and their identity components descend to this field.
Lifts of the points in vector extensions exist over the same field
since torsors under vector groups over fields are trivial.

The subspace \(C\) of \(V\) to be tested is the transpose image of the map
\begin{equation}\label{eq:Calg}
             V^*=\bigoplus_\tau W_\tau
               \longrightarrow\Hom(D,\wh D)_\Q^{\sym},
          \qquad (\phi_\tau)\longmapsto
                     \sum_\tau\wh i_\tau\,{}^\tau\phi_\tau\,i_\tau .
\end{equation}
Here each copy is transported by the chosen lift of \(\tau\).
If some \(D_\tau\) has codimension at most one, then the restriction
to \(W_\tau\) in \eqref{eq:Calg} is injective by Lemma~\ref{le:deck}
and surjectivity of \(D\to D_\tau\). Indeed pullback by a surjective
map of abelian varieties is injective on rational forms. Thus \(C\)
projects onto \(W_\tau^*\) and \(\kappa_p(C)\ge m/5\)
in this case.

\smallskip\noindent
\emph{Height coordinates.}
Take the joint list of all elementary Poincar\'e vectors \(Q\)
occurring in the coefficients of \(B_p\) and in the coordinates
of \(R_p(y)\), using the chosen lattice bases. Apply the construction
of Section~\ref{sec:const} over \(k_p\) with base \(H\), including
the scalar logarithms in \(B_p\) and the unit matrix. Write
\(x=e(\mathbf P,(z_\tau)_\tau)\in H\), with \(e>0\) a common
multiple as in that construction. Thus \(x\) generates \(H\) as
a closed subgroup. Scaling both arguments of \(Q\) by \(e\)
gives \(Q^{e^2}\) over \((a x,t x)\), with homomorphisms
\(a:H\to B\) and \(t:H\to\wh B\). Associate to \(Q\) the map
\[
                  M(Q)=\wh a t+\wh t a .
\]
First select a basis from among the maps for the coefficients
of \(B_p\), then extend it using the entire list. Denote this
basis by \(M(Q_\nu)\) and the corresponding heights by
\(\theta_\nu=H_p(Q_\nu)\), in the respective splittings.

Let \(k_{\rm low}\) be the algebraic closure in \(\C_p\) of the
field generated over \(\qb\) by the lifted abelian logarithm of
\(x\) and all scalar logarithms of the construction, including
the ratios for the relations among the \(M(Q)\).
Modulo this field the first horizontal logarithm of the doubled
basis vector is \(2e^2\theta_\nu\). Indeed doubling tensors the
scaled vector with its transpose, and the correction from the
pairing and the chosen splittings in \eqref{eq:split} uses only
the lifted abelian logarithm and algebraic constants.
Here \(e\) includes further common multiplications for smallness,
and rescaling a vector by a power of \(p\) contributes zero.
Consequently Proposition~\ref{pr:constant} gives algebraic
independence of the \(\theta_\nu\) over \(k_{\rm low}\). Moreover
\[
 M(Q)=\sum_\nu h_\nu M(Q_\nu)\quad(h_\nu\in\Q)
 \quad\Longrightarrow\quad
 H_p(Q)-\sum_\nu h_\nu\theta_\nu\in k_{\rm low}.
\]
Indeed clearing denominators in the doubled vectors leaves a
scalar ratio already included in the field.

\smallskip\noindent
\emph{Restriction and rank.}
The maps for the coefficients of \(B_p\) factor through the
constant arguments and restrict to zero on \(D\). For a vector
in \(R_p(y)\) the parameter \(a_\phi\) also vanishes on restriction,
so \(M(Q)|_D\) is twice the corresponding map in \eqref{eq:Calg}.
The unit matrix has entries in \(k_{\rm low}\). Put
\(\kappa=\kappa_p(C)\). By row reduction over \(k_{\rm low}\),
choose \(\kappa\) rows annihilating \(U_p\) whose restrictions to
\(C\) are independent. The corresponding linear combinations of
\(R_p(y)\) have rank \(\kappa\) in the basis heights outside the
initial block for \(B_p\). Indeed any relation on these remaining
coordinates would give a combination of maps belonging to the
initial block and hence vanishing on \(D\). By \eqref{eq:Calg}
that row would vanish on \(C\). This argument uses scalar
extension on the space of rational symmetric maps.

It follows that the \(\kappa\) combinations are algebraically
independent over \(k_{\rm low}\) with the initial block of heights
adjoined. This field contains every coefficient of \(B_p\).
The matrix and prescribed logarithms of \eqref{eq:lin} belong
to \(k_{\rm low}\), so \(c_p\) contributes at most
\(r-w_{n,p}\le\delta_n\) to the transcendence degree. By
\eqref{eq:ht} the \(\kappa\) combinations lie in the resulting
field. Thus \(\kappa\le\delta_n\), excluding codimension at most
one by \eqref{eq:gap}.

\smallskip\noindent
\emph{Uniformity in the prime.}
Every \(D_\tau\) now has codimension at least two.
Choose \(b_0>0\) depending only on \(\mathbf P\) such that
\(b_0\mathbf P\in H_0\). The curve
\[
        \{b_0\mathbf P\}\times [b_0]\,{}^\tau f({}^\tau Y)
                         \subset H_0\times{}^\tau A
\]
is geometrically irreducible and lies in no proper algebraic
subgroup. Its differences generate the second factor and
\(b_0\mathbf P\) generates the first. These are the hypotheses
on containment in Habegger and Pila \cite[Theorem~1.1]{HP},
which allow translates of proper abelian subvarieties.
Multiplication by \(b_0\) preserves the identity component of
the cyclic closure by surjectivity of multiplication on abelian
varieties. The full cyclic closure of
\((b_0\mathbf P,b_0 z_\tau)\) therefore has dimension
\(\dim H_0+\dim D_\tau\) and codimension at least two, even
when disconnected.

The ambient variety and the curve are defined over a single
number field independent of \(p\), since the multiple \(e\)
used in the height calculation does not enter here. The cited
theorem gives a finite set on this curve. Pull it back under the
finite map from \({}^\tau Y\), transport the resulting sets back
to \(Y\) for the finitely many embeddings, and take their union
and all \(G_K\)-conjugates with the reduced structure.
\end{proof}

\smallskip\noindent\emph{A stronger bound on the algebraic tuples.}
Independently of the last finiteness step, the same argument
gives a uniform bound for the dimensions of the projected kernels.
By Proposition~\ref{pr:unit}, \(\dim C\le 2\delta_n+B_n\).
On first homology over \(\qb\), write the identity as the sum of
the projector onto the characters of order at most four and the
projectors onto the remaining inverse pairs. Their ranks are
\(2+(2g-2)s_n\) and \(4(g-1)\) per pair, respectively.
Multiply by the principal polarization and restrict the resulting
forms to \(D_\tau\). The span of the restricted pair forms has
dimension at most \(\dim C+1\). Indeed the degree condition costs
at most one dimension, and pullback along \(D\to D_\tau\) is injective
on forms. The sum of all restricted forms is a polarization on
\(D_\tau\), hence nondegenerate. Expressing the sum of the pair forms
in a basis chosen from them and using subadditivity of rank gives
\[
        2\dim D_\tau\le 2+(2g-2)s_n+
                 4(g-1)(2\delta_n+B_n+1).
\]
Along each infinite branch the right side is \(o(N_n)\),
uniformly in the algebraic tuple at that level.
With additional unit columns of total number \(b_{\mathcal B,n}\)
in Section~\ref{sec:outside}, replace \(\delta_n\) in this bound
by \(\delta_n+b_{\mathcal B,n}\).

\section{An ordinary path comparison for several quotients}\label{sec:transfer}

\paragraph{Method and inputs.}
We compare the dimension of an approximation with the growth of
an arithmetic orbit in a truncated path module. The arithmetic
tensor method and the adelic and monodromy estimates are due to
OpenAI \cite{AT,AC,MP}. The approximation, flag sizes, scalar
preparations and guards come from \cite{PS}. Davidson
\cite[\S4 and \S\S9--19]{Dav} compares a common algebraic point
with an analytic arc, uses conjugate readings and sums over
consecutive short digit intervals. We follow that strategy. The
author's related work \cite[\S\S9--18]{CMT} treats paired
equations and finite lists for paths on punctured lines.
The two endpoint tests, auxiliary equations and arithmetic
realization share their construction and parts of their
exposition with the author's \cite[\S\S5--8,11]{ChA}.
Here we include the full arithmetic comparison for fixed
path modules and compute the contribution of a class-two
orbit to the dimension estimate.

\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=2pt]
\item The approximation and sampling results of
\cite[Propositions~6.1 and~6.5]{PS} give a variety, a distinguished
analytic sheet and algebraic candidates. The same sheet is used
again in Section~\ref{sec:special}.
\item Section~\ref{sec:seeds} gives a geometric presentation of
the entire truncated path module at fixed endpoints, including
the extensions between successive lengths, for
\cite[Proposition~8.2]{MP}. Sections~\ref{sec:compare}--\ref{sec:gate}
give the arithmetic preparation and the two endpoint transports.
\item For the comparison of sizes we use \cite[\S\S7--9]{PS}.
The lower estimate for a restriction always applies to the
subspaces under consideration. For the equalities we construct
simultaneous frames in Section~\ref{sec:gate}.
\end{enumerate}

The labels are dyadic since \(p\ne2\). We use the conventions
of \cite[\S\S7--9,12]{PS} for finite groups of labels,
images, restriction, grading and size. All path preparations
are on the affine curves. The orders of the moments stay fixed
as the number of digits grows. We require a bound uniform in
these orders only in the last dimension estimate.

\subsection{Systems and moment spaces}
Take a fixed finite list of smooth geometrically connected affine
curves over \(\Q\) with rational starts \(o_i\). Use parameters
\(T_i\) vanishing there, induced by finite maps from the smooth
compactifications to \(\PP^1\). Require that the closed unit disk,
with a margin, avoid branch values and the images of deleted points.
The distinguished branch passes through \(o_i\), and all inverse
branches split after a finite local extension. On each curve require
at least two independent puncture loop classes at distinct parameter
values. Over each such value the entire fiber is unramified and
exactly one point of it is deleted.
The terminal points \(z_i\) on the distinguished branches
satisfy \(T_i(z_i)\in p\Z_p\). Use representatives of a
rational de Rham basis with integral expansions at zero
after fixed scalings of charts and bases. Ordinary iterated
integrals are the coefficients of horizontal transport for
the word connection with initial value one. The terminal
path acts on the left.

Some factors have based maps over \(\Q\) to torus torsors
over abelian varieties, trivialized at zero, with fundamental
group a central extension of a lattice by a lattice. We require
surjectivity on rational Malcev groups and full rank of the
commutator subgroup in the fiber lattice. The torus may be
nonsplit. We retain the two-step quotient with
base coordinates of word degree one and fiber coordinates of word degree two, allowing a
linear change of splitting. On the remaining factors use based maps \(g_i\) to a fixed
semi-abelian variety \(G\) over \(\Q\), each surjective on rational first homology, and add
their values. Use regular lifts to \(G^\natural\) on the affine curves, normalized at their
origins. The pullbacks of a basis of invariant differentials on \(G^\natural\) are linearly
independent in de Rham cohomology on each curve. Indeed the invariant forms give the full first
cohomology as proved in Section~\ref{sec:analytic}, and the map on first homology is onto.
Complete these representatives to the word basis on each curve, allowing fixed rational
scalings. We retain its abelian fundamental group. We allow either list to be empty.

For a positive integer \(j\), take on each two-step quotient the group algebra through
augmentation degree \(j\), over \(\Q\). On the sum factor use the symmetric truncation through
\(j\). Denote their tensor product by \(V(j)\). We use integral image lattices up to saturation
in Betti and \(2\)-adic realizations. At fixed \(j\) all commensurabilities used for the
quotients are fixed. In the dual of a two-step factor the moment functions are polynomials of
weighted degree at most \(j\) in logarithm coordinates, with the indicated degrees one and two.
For precision, write \(\mathfrak n\) for the rational
two-step Lie algebra, \(L\) for the rational fiber lattice,
and \(V=\mathfrak n/L\) for the base. The hypothesis gives
\([\mathfrak n,\mathfrak n]=L\). For the alternating bracket
\(\omega:\bigwedge^2 V\to L\) one has
\[
 Z(\mathfrak n)/L=\{v\in V:\omega(v,V)=0\}.
\]
In particular a lift of a vector in this radical is central
but its nonzero base coordinate still has word degree one.
The degree-two coordinates in this argument are precisely
the fiber coordinates. The expressions \emph{central coordinate}
and \emph{pure central translation} below refer to this fiber.
Every bracket belongs to the square of the augmentation ideal.
Conversely the spanning hypothesis expresses every generator of
\(L\) as a linear combination of such brackets.
Choose lifts of a basis of \(V\), including any radical, then
a basis of \(L\). The Poincar\'e--Birkhoff--Witt basis in this
order identifies the augmentation powers with the spans of
monomials of at least the corresponding weighted degree.
To see both inclusions, reordering a product replaces two
degree-one letters by their interchange plus a bracket of
degree two, while each degree-two letter can conversely be
expanded into products of two degree-one letters. This also
applies in the completion after any fixed truncation.
Equivalently, expand the exponential of the Lie coordinates
and use symmetrized monomials. On an abelian factor all
degrees are one. These word degrees are separate from the
weights of the mixed Hodge structure.

For example, base the homology tower at a rational point of a
curve over \(\Q\) and use the based Abel--Jacobi map on a cover
\(Y\) with its lifted point. Since
\(\wh A\to\Pic^0 Y\) is an isomorphism for \(A=\Jac Y\), the degree-zero condition
on \(W\) permits normalization by a constant dual parameter.
The rows of Section~\ref{sec:deck} omit the trivial character,
so the homology of the pullback of \(\Jac X\) lies in their
common radical. For \(g=2,\ \ell=5,\ n=1\) the trace
calculation of Lemma~\ref{le:deck} gives \(311\) independent
rows and four additional central directions of word degree one.

In each such quotient use the coordinates \(\xi_i\) of
the ordinary short path in the rational de Rham word frame.
Thus one uses the homomorphism of completed enveloping
algebras induced by the based de Rham map. The
description for the graph torsors is given in
Section~\ref{sec:analytic}. Let \(L^*\) be the sum of the
integrals of the chosen invariant forms on the semi-abelian
factor. The list \(\mathbf x\) consists of the endpoints with
their chart coordinates, the \(\xi_i\), and \(L^*\). We may
include further algebraic coordinates in \(\Q_p\). The
ordinary paths give values in \(\Q_p\) since the branches
at the rational starts and the chosen word connection have
rational expansions. Put
\[
                r_*=\trd_{\qb}\qb(\mathbf x).
\]
For each \(j\), all moment vectors are polynomial in this same
list. If no endpoint parameter is transcendental, adjoin for
approximation one auxiliary coordinate in \(\Q_p\) algebraically
independent of the list. We exclude it from \(\mathbf x\)
and \(r_*\).

\subsection{Arithmetic realization at distinct endpoints}\label{sec:seeds}
For a smooth geometrically connected affine curve \(C\),
we use Beilinson's construction in the form of
\cite[Propositions~3.4 and~3.10 and \S\S3.11--3.12]{DG}.
For the punctured line see \cite[\S3.13]{DG} and the
comparisons and simultaneous suspension of
\cite[Proposition~3.2 and Lemma~3.3]{OZ}. We use the signs
and normalization of that proof. For general \(C\) we give
the arithmetic identification on the full module, the
filtration calculation with mixed \(H^1\), and the suspension
for divisors that need not be principal.

Take distinct ordinary points \(o,r\) on \(C\),
defined over a number field after a fixed extension. For \(D\ge1\) form \(C^D\) with the union
\(D_*\) of the faces given by consecutive equalities in
\[
                       o,x_1,\ldots,x_D,r .
\]
Use the convention in which the simplex parameters satisfy \(0\le t_1\le\cdots\le t_D\le1\).
The simplex of a path is obtained by evaluating the path at all these parameters. The resulting
map from the integral group module of paths modulo the \((D+1)\)-st augmentation power to
\(H_D(C^D,D_*;\Z)\) is an isomorphism by \cite[Theorem~1.1]{Loo}. We need its compatibility
with the \emph{whole} arithmetic path representation.
For \(o=r\) the map of that theorem has kernel
\(\Z\mathbf 1_o\). We keep the unit, using distinct endpoints
in this construction and the path variation on the diagonal below.

\smallskip\noindent
\emph{Finite coefficients and the path groupoid.}
Fix coefficients \(\Z/2^\nu\). Over the geometric curve consider the \'etale fundamental
groupoid on the two objects \(o,r\). Take a cofinal family of characteristic open normal
subgroups \(N\) at \(o\), transported to the other object along any path. These are independent
of the choice of path by normality and are stable under the arithmetic action. Let \(\Pi_N\) be
the quotient groupoid. Take the disjoint union of the two finite covers whose fibers at \(x\)
are paths to \(x\) modulo \(N\) from each of the two objects. This cover and the identity lifts
at the two points have descent data from the given points. The connected components in
simplicial degree \(m\) of its \v Cech nerve are indexed by strings of \(m\) composable arrows
of \(\Pi_N\). Indeed a tuple \((\gamma_0,\ldots,\gamma_m)\) of paths to the same point gives
successive arrows \(\gamma_i^{-1}\gamma_{i-1}\). Simultaneous translation at the terminal end
is transitive on each fiber of these labels. Dropping and repeating entries gives the nerve
operations, equivariantly for Galois.

Use product covers on each power of \(C\). In the face diagram, repeating a coordinate uses the
diagonal of its cover and inserting an endpoint uses the identity lift. In the filtered limit
over \(N\), the positive-degree cohomology of the covering nerves
vanishes term by term. For one curve each connected term is a finite
\'etale cover of an affine curve, hence has geometric cohomology
only in degrees zero and one by
\cite[Expos\'e XIV, Corollaire~3.2]{SGA4}.
A degree-one class is killed by its finite torsor. A single
characteristic level dominates the finitely many covers required
at a given stage, by finite generation of the geometric group.
For products use K\"unneth over \(\F_2\) by the singular
comparison below, then the exact sequences of coefficients.

In a nonnegative functorial cochain resolution, the degree-zero
cocycles form a subcomplex concentrated in degree zero.
After passage to the filtered limit its inclusion in each
\v Cech column is a quasi-isomorphism by the preceding vanishing.
Only finitely many columns occur in each total degree. Thus
cohomological descent computes cochains of the powers, with all
face maps, by continuous cochains of the component nerves.
For the relative diagram use the alternating resolution of the
closed cover by faces, exact on stalks by the simplex complex.

A path \(\gamma:o\to r\) gives a relative simplex in the nerve of the product groupoid. Start
at \((o,\ldots,o)\) and change one coordinate at a time along \(\gamma\), taking the last
coordinate first. The first and last faces belong to endpoint faces and the inner faces repeat
adjacent coordinates. This simplex with its faces is compatible in all finite quotients. Its
pairing with the relative cochains is Galois equivariant.

Number the faces from \(0\) to \(D\) in chain order. For a set \(B\) of imposed faces use the
alternating restriction differential and vertical differential \((-1)^{|B|}d\). In the relative
chain take the subface omitting vertices \(D-i\), \(i\in B\), in the indicated
last-coordinate-first order, with coefficient
\[
   (-1)^{D(D-1)/2+\sum_{i\in B}(D-i+1)}.
\]
Indeed, for \(i\notin B\) the position of the deleted vertex is \(D-i-\#\{b\in B:b>i\}\). The
two resulting boundary terms therefore cancel. The initial sign gives the orientation in
increasing parameter coordinates.

For the comparison with the singular simplex apply
\cite[Expos\'e XVI, Corollaire~1.6 and
Th\'eor\`eme~4.1(ii)]{SGA4} on the terms of
the diagram. In the bisimplicial singular set of a covering
nerve the augmentation is an equivalence on diagonals.
Indeed for a fixed singular simplex the horizontal fiber
is the nerve of the nonempty set of its lifts, with one
arrow between any two. The diagonal computes the total
complex by Eilenberg--Zilber. A section on diagonals can
be obtained by choosing a path lift for every point of
\(C(\C)\), with the identity lifts at \(o,r\). Extend
the lift at each vertex over the whole simplex, producing
a tuple of lifts. Omission and repetition of vertices give
the corresponding operations on these tuples. One choice
in the topological path groupoid, used in every product
coordinate, works for all levels, diagonals and insertions
of endpoints.

On the simplex of a path the arrows in the component nerve
are consequently the successive last-coordinate-first changes
described above, also on every subface. Thus the pairing from
the component nerves agrees under comparison with the singular
simplex map. Equivariance holds on the component nerves and
requires no equivariance of the chosen section.

Topological paths are dense in the \'etale path torsor. Evaluation against finite cochains in
this description is continuous, and the map of paths to the truncated group module modulo
\(2^\nu\) is continuous for the profinite topology. In fact the group \(1+I\) of a finite
truncated augmentation algebra with nilpotent augmentation ideal \(I\) is a finite \(2\)-group,
by its successive additive quotients. The topological simplex isomorphism thus identifies the
arithmetic action on the path lattice with the dual relative cohomology action, by passage to
the inverse limit and tensoring with \(\Q_2\). In making this passage one may also use
finite-coefficient homology. The relative homology in degrees below \(D\) vanishes and the
integral group in degree \(D\) is free by \cite[Theorem~1.1]{Loo} and freeness of the
fundamental group of the affine curve.

\smallskip\noindent
\emph{Filtered realizations and suspension.}
For the path mixed Hodge structure see
\cite[Theorems~10.6 and~10.9]{Hai}. Each nonempty intersection
of path faces is \(C^s\), with one coordinate per unfixed block
in the chain. Resolve the union by the proper cover by the
faces. Restricting its nerve to weakly increasing face labels
still resolves the constant sheaf, by the stalkwise simplex
calculation. Normalization gives the alternating resolution.
Take the powers of the smooth compactification of \(C\) with
their normal-crossing complements. Repetition and deletion of
coordinates and insertion of ordinary endpoints pull back
logarithmic forms. This is the filtered descent construction of
\cite[Theorem~8.1.15, Remark~8.1.16, Proposition~8.1.20
and \S\S8.3.3--8.3.9]{DelIII}, as applied in
\cite[proof of Proposition~3.2]{OZ}. Shift the relative
complex by \([D]\), so that an intersection \(C^s\)
occupies column \(-s\). Multiply its summand for imposed
faces \(B\) by
\((-1)^{\sum_{i\in B}i+\binom{|B|}{2}}\), then sum within
each column and project off degeneracies. This map to the
normalized bar complex preserves both filtrations, with the
same column shift on each side.

To see that the map is a quasi-isomorphism, filter the
Dold--Kan decomposition by normalized degree \(h\).
In the associated graded a summand in column \(-s\)
is a copy of the normalized degree-\(h\) complex indexed
by a subset of size \(s+1\) in \(\{0,\ldots,D\}\), labeled weakly
increasingly and surjectively by \(\{0,\ldots,h\}\).
Deletion preserves this degree exactly when no label is
lost. If a new face \(\iota\notin B\) is imposed, its
position among the remaining indices, starting at zero, is
\(i=\iota-\#\{b\in B:b<\iota\}\). The shift and the two
summand signs change the alternating exponent to
\[
 D+\#\{b\in B:b<\iota\}+\iota+|B|
       \equiv s+i\pmod 2.
\]
The vertical differential is now \((-1)^s d\), as in
\cite[proof of Proposition~3.2]{OZ}. Set aside the subcomplex in which
only \(D\) has label \(h\), with \(D\) required to be present.
On the quotient append \(D\) with label \(h\) when absent,
and use zero when present. This contracts the quotient. Indeed
the appended term deletes with sign one, the other terms cancel
in pairs modulo the subcomplex, and the internal differential
changes sign. Removing this last label on the subcomplex gives
the same induction with both indices decreased by one, up to
the shift. For \(h=0\) only the singleton \(\{D\}\) remains.
The surviving copy maps isomorphically to the normalized one.
By K\"unneth, simplicial normalization on cohomology removes
the summands containing any \(H^0(C)\) factor. Since \(C\)
is affine, this leaves \(H^1(C)^{\otimes s}\) in cohomological
degree \(s\) in column \(-s\). All surviving terms have total
degree zero.

For the underlying de Rham map restrict the logarithmic
complexes to the affine powers. This gives a quasi-isomorphism
on each column by \cite[Proposition~3.1.8]{DelII},
\cite[II, Theorem~6.2 and Corollary~6.10]{DelRS} and affineness,
hence also on the total complexes. Restriction commutes with
the coordinate maps. A regular differential used in a word
may have higher poles at infinity. Its class receives the
filtrations from the logarithmic complex.

Regular forms representing the de Rham basis give the iterated integrals in the simplex
pairing, since wedges between the one-forms on the curve vanish.
For an explicit sign check let \(b=|B|\), \(s=D-b\).
On a single intersection \(C^s\) a product of \(s\) pulled-back
regular one-forms, one on each free coordinate in order, is closed
in the relative complex. Its integral over the corresponding face
has the orientation sign \((-1)^{s(s-1)/2}\) in addition to the
coefficient above. Modulo two the resulting exponent is
\[
 \binom D2+\binom s2+\sum_{i\in B}(D-i+1)
              \equiv \sum_{i\in B}i+\binom b2 .
\]
This is precisely the summand sign of \cite[proof of Proposition~3.2]{OZ}.
For the transport equation \(dU=(\sum_i X_i\omega_i)U\),
the simplex with entries \(\omega_{i_1},\ldots,\omega_{i_s}\)
in increasing time order reads the coefficient of
\(X_{i_s}\cdots X_{i_1}\). This fixes the multiplication order
at both endpoints. The empty word has coefficient one.

For the filtered calculation let \(A\) be the global Dolbeault
complex of logarithmic forms on the compactification with its
two endpoint augmentations. On every power take the filtration
on \(\Omega^p(\log)\otimes_{\cO}\mathcal E^{0,q}\) induced
from the holomorphic forms. The sheaf \(\mathcal E^{0,q}\)
is locally free over the sheaf of smooth functions, which
is faithfully flat over \(\cO\) by \cite[Corollary~5.13]{BonRos}. Thus passing to each graded
piece commutes with this tensor product. It gives a fine
resolution of the coherent graded sheaf in each holomorphic
degree. Indeed take a local finite free resolution of the
sheaf and tensor with the Dolbeault complex. Computing first
in the free resolution gives the asserted complex by flatness,
and computing first in Dolbeault degree recovers the coherent
sheaf. This applies in particular to sheaves supported on
a boundary stratum.

The exterior product \(A^{\otimes s}\) to the corresponding
complex on the \(s\)-th power is a quasi-isomorphism on
each Hodge step and on each logarithmic weight step.
For the Hodge graded pieces apply coherent K\"unneth to the
logarithmic forms. For the weight graded pieces use the
residue isomorphism \cite[(3.1.5.2)]{DelII} and K\"unneth
on the boundary strata, with the compactification in degree
zero. The exterior products commute with faces and
degeneracies. Normalization is a direct summand in each
simplicial degree, so the comparison persists after
normalization and finite totalization.

In particular, before projecting to normalized cochains
one can represent a class of either filtration by a cocycle
of exterior tensors in the corresponding step of the relative
complex. A total boundary pairs to zero with the relative
cycle. In column \(-s\) the form degree is \(s\), so a tensor
with a function in one slot has degree at least two in another
and pulls back to zero on the path simplex. This includes all
discarded unit slots. Only one-forms in every slot contribute.
Thus the signed sum and normalization give exactly Chen's
integration map \cite{KChen}.

We specify the signs of this second passage. For homogeneous
entries of degrees \(d_i\), put \(e_i=d_i-1\) and multiply
the external tensor by
\[
             (-1)^{\sum_{i=1}^s (s-i)e_i}
\]
when writing it as a suspended bar tensor. With the shifted
differentials above, the signs on \(da_i\) and on the
product in slots \(i,i+1\) are now respectively
\((-1)^{1+\sum_{j<i}e_j}\) and
\((-1)^{1+\sum_{j\le i}e_j}\).
The endpoint evaluations, when nonzero, have signs
\(-1\) and \((-1)^{\sum_{j<s}e_j}\), respectively.
These formulas follow by subtracting the exponents before
and after each face or internal differential. There is
no sign change on a word of one-forms.

The simplicial normalization removes constant unit slots.
To pass to the reduced bar, further divide out tensors with a
degree-zero entry and their total differentials. For the two
normalizations compare \cite[\S3.11]{DG} and the explicit relations
of \cite[\S7]{HaiBar}. This quotient of complexes preserves
the length bound. In particular the image of a total cocycle
is closed. For our ordering of the simplex the endpoint signs
also follow directly by integration by parts. For a nonempty
word \(w=[\omega_1|\cdots|\omega_j]\), appending \(df\) gives
\[
 \int_\gamma[w|df]=f(r)\int_\gamma w-
        \int_\gamma[\omega_1|\cdots|f\omega_j] ,
\]
where the last entry alone is multiplied by \(f\).
For the empty word the answer is \(f(r)-f(o)\).
The filtered comparison here needs only this map to the
reduced bar on degree-zero cohomology.

The Hodge step counts holomorphic degrees. In column
\(-s\), weight at most \(m\) permits logarithmic weight
at most \(m-s\), by the column shift and d\'ecalage in
total degree zero. On the bar side the convolution of the
length and tensor product weight filtrations assigns a
word of length \(s\) with entries of logarithmic weights
\(b_i\) the bound \(s+\sum_i b_i\). Thus its image lies
in the same step of the two-sided logarithmic bar
construction. For the convolution see
\cite[earlier manuscript, start of \S9]{HaiDR}, and for
the two augmentations see \cite[proof of Theorem~13.3
with trivial reductive group]{HaiBar}.
The rational dual of the simplex map preserves both filtrations.
It is therefore an isomorphism of mixed Hodge structures by
strictness \cite[Theorem~2.3.5]{DelII}.

This identifies the filtration in ordinary word coordinates
at distinct algebraic endpoints over their field of definition.
Section~\ref{sec:twomoves} treats the extension over coincident
endpoints using the two-endpoint variation of Hain--Zucker
\cite{HZ}, in the form of \cite[Theorem~10.9]{Hai}, and
regular singular comparison \cite[II, Theorem~5.9]{DelRS}.

To get the absolute presentation required in \cite[\S8.1]{MP}, for each component \(D_i\) of
\(D_*\) use a scalar \(u_i\) and a coordinate \(v_i\) in the line bundle \(\cO(D_i)\) with
\[
                             u_iv_i=s_{D_i}.
\]
This combines the single line-bundle construction of
\cite[proof of Lemma~8.1]{MP} with the simultaneous projector
of \cite[Lemma~3.3]{OZ}. The line-bundle version is needed
because the diagonals may be nonprincipal. For the antecedent
with a smooth hypersurface in affine space see
\cite[Lemma~4.1 and Proposition~4.1]{KZ}.
The total space is
affine over an affine base and smooth. At simultaneous zero pairs the required differentials of
the \(s_{D_i}\) are independent, by the chain of equalities with distinct endpoints. The
retractions setting \((u_i,v_i)=(1,s_{D_i})\) commute. The product of the complementary
cohomological projectors cuts out the relative group twisted by \(-(D+1)\) in the absolute
cohomology of degree \(2D+1\). Indeed on any intersection containing \(D_i\) as one of the
imposed equalities, contract that zero-product pair to zero and
then move \(u_i\) to one. The \(i\)-th retraction thus induces
the identity on this intersection. To pass to the union, use
the finite spectral sequence of the closed cover by the inverse
images of the \(D_i\). All retractions lie over the identity
on the base. Their complementary product is therefore zero
on every term of the first page, since at least one such \(i\)
is present. It is nilpotent on the abutment by the finite
filtration and idempotent by commutativity, hence zero.
The long exact sequence of the pair now identifies the
projector summands in relative and absolute cohomology.

For the relative pair one can remove all \(u_i=0\).
This particular restriction is justified on the base as follows.
Locally trivialize the lines at an intersection, using the
vanishing \(s_{D_i}\) as part of a coordinate system. Contract simultaneously by
\((u_i,v_i,s_{D_i})\mapsto (t u_i,t v_i,t^2s_{D_i})\) for the vanishing coordinates and vary
\(v_i=s_{D_i}/u_i\) for the others. On the open with all \(u_i\ne0\), contract the base
coordinates keeping all \(u_i\) fixed. Both relative direct images therefore have zero stalk
cohomology at the intersection. Off the boundary the comparison is the identity. The open pair
is the product of the original pair with a torus and the projector selects degree one on each
torus factor. These comparisons are induced by the algebraic restriction maps and products, so
they hold in the three realizations.

For the dual, let
\(g_C\) be the genus of the compactification, \(b_C\) the
number of geometric punctures and \(h_C=2g_C+b_C-1\).
Over a field splitting the punctures, the residue sequence
and the polarization identify
\(\det H^1(C)\) with \(\Q(-(g_C+b_C-1))\).
For \(h_C>0\), length \(j>0\) on the cohomological side
contributes the \(j h_C^{j-1}\)-st power of this determinant,
by the tensor-power determinant formula. The length quotients
are tensor powers in all the realizations, by the free group
calculation, the path pair and the filtered comparison. Taking
determinants needs no splitting between lengths. Length zero
and the case \(h_C=0\) give the trivial determinant.
Thus the dual of a rank-\(n\) realization is presented by
its \((n-1)\)-st exterior power times the inverse Tate
determinant, with compatible maps. Clear the fixed denominators
of rational projectors when comparing lattices. Choose two distinct
ordinary rational parameter values outside the disks and the finite
exceptional set, and take all points over them after a fixed field
extension. Each ordered pair so obtained, with one point over each
value, has the presentation required by
\cite[Proposition~8.2]{MP}. The resulting subquotient at the cusp
has trivial inertia and carries the specified arithmetic action.

Over a field of definition \(L\) of the start \(o\), the product
formula with base point \((o,o)\) gives
\[
        \pi_1(C^2,(o,o))=(\Pi\times\Pi)\rtimes G_L,
        \qquad \Pi=\pi_1(C_{\overline L},o).
\]
On the truncated module at coincidence the two geometric factors act by right multiplication by
the inverse and by left multiplication, respectively, and the splitting acts on the group
algebra. This describes the finite arithmetic systems on the whole product, including the
diagonal. Transport off the diagonal gives the arithmetic
path action computed above.

\subsection{The arithmetic hypothesis on columns}
Apply \cite[Proposition~6.1]{PS} to the rational locus \(\cW\) of \(\mathbf x\) with one
transcendental parameter designated. In the auxiliary case use \(\cW\times\A^1\) with the new
coordinate designated. We use the smooth open through the numerical point after adjoining fixed
algebraic constants and selecting the geometric component there. Any fixed algebraic open
condition satisfied at the point may be imposed, by including inverse coordinates or shrinking
the charts. On the sequence of approximations write \(\cS\) for the geometrically integral
variety finite \'etale over the independent-coordinate open, \(E_0\) for the constant field
enlarged by the fixed data, and \(k\) for the rescaled size parameter.
At each fixed truncation enlarge \(E_0\) by the number field
\(K_R\) for the sources and comparisons, including \(t_*\)
below, and by \(\sqrt{-1}\) for \cite[Theorem~A.1]{AC}.
This precedes the choice of marking component and the column
hypothesis. The scalar extension preserves geometric integrality,
the distinguished sheet, dimension and approximation exponents.
Part (iii) of \cite[Proposition~6.1]{PS} then allows any subsequent
number field. The growing marking fields enter at this later stage.

The independent-coordinate equations, cover and constant field
have subpower complexity by part~(i). The degrees and
logarithmic heights of the coordinate equations, the degree
of the cover, the degree of the complement of the principal
open in the independent coordinates and \([E_0:\Q]\)
are all \(k^{o(1)}\). Where the leading coefficients
are invertible the common zero locus is finite over the independent
coordinates. The coordinate image of \(\cS\) has full base dimension,
so its closure is a component of the closure of this locus.
Its degree is \(k^{o(1)}\) by B\'ezout. Heights at specializations
will use the individual equations. The image lies in \(\cW\) and
fixed algebraic coordinates may be held at their prescribed values
by part (ii). Its dimension may be smaller than that of \(\cW\).

In the case without an auxiliary variable let \(r_{\rm use}\) be \(\dim\cS\), passing to a
subsequence of constant dimension. In the case with the auxiliary variable put \(r_{\rm
use}=r_*\).

In the former case take for each coordinate outside the
independent tuple \(A\) a primitive irreducible factor
\(F_{j,k}(A,X_j)\) of an integer equation of
\cite[Proposition~6.1(i)]{PS} vanishing on the approximation.
The factor still has subpower complexity. Indeed if \(d\ge1\)
bounds each variable degree and \(H\) the coefficient moduli in
the original polynomial in \(n\) variables, the substitution
\(Z_i=T^{(d+1)^{i-1}}\) preserves the coefficient lists up to
zeros, also on the integer factors by additivity of partial
degrees. The new degree is less than \((d+1)^n\). The root
bound \(1+H\) and the leading coefficient bound \(H\) give the
coefficient bound \(H(2+H)^{(d+1)^n}\) for each factor.
Dominance over \(A\) rules out a factor in \(A\) alone.
The partial derivative in \(X_j\) is generically nonzero by
separability, and the candidate can avoid its zero set by part (iii) of that proposition. The
germ of the coordinate image of \(\cS\) is cut out by these equations at each conjugate of the
chosen candidate. Indeed the implicit function theorem gives a unique graph there and the
independent coordinates are \'etale coordinates. In the auxiliary case simply use a fixed list
of generators of the ideal of \(\cW\) over \(\Q\), pulled back to the product with the line. In
both cases the number of equations is bounded independently of \(k\).

\smallskip\noindent\emph{Keeping the disk in the sampling open.}
Write
\(K_{\rm ap}\) for the original scale and \(\Omega_{K_{\rm ap}}\) for the open disk of
radius \(\exp(-K_{\rm ap})\) about the independent tuple in the numerical list.
In this paragraph use irreducible factors of the approximation
equations also in the auxiliary case, solely to construct the open.
A nonzero polynomial \(g_k(A)\) of subpower complexity in the
independent coordinates, with coefficients in a fixed number field,
cannot vanish anywhere on \(\Omega_{K_{\rm ap}}\) for infinitely many retained
scales \(K_{\rm ap}\) of \cite[Proposition~6.1]{PS}. Indeed its oscillation there
is at most \(\exp(-K_{\rm ap}+K_{\rm ap}^{o(1)})\) by the coefficient bound and boundedness
of the coordinates. A zero would make its value at the center small
in the sense of part (ii), forcing an identity on \(\cS\) along that
subsequence. This contradicts dominance over the independent coordinates.
The same applies to finitely many such tests by taking their product.

In particular we may invert the leading coefficients and discriminants
of the irreducible coordinate equations. The joint equation algebra is
then finite \'etale, of subpower rank, and the coordinate image is a
component after a further restriction to the given open. To exclude a
polynomial denominator \(D\) nonzero generically on this component, form
the characteristic polynomial of multiplication by \(D\) in the joint
algebra. Remove its maximal generic power of the polynomial variable
and invert the remaining constant term. This is a nonzero rational
function of \(A\). After clearing the leading coefficients it has
subpower complexity when \(D\) does. Indeed reduction of monomials in
the power bases uses the individual equations, and the determinant has
subpower order in a fixed number of variables. At any geometric point
of the resulting open, precisely the generic number of roots have
\(D=0\), counted over the whole finite \'etale fiber. The components on
which \(D\) vanishes identically already account for that number. Thus
the designated component avoids this divisor throughout the remaining
open. This argument applies to the fixed chart and branch exclusions
needed for all the path markings. The open still contains the entire
disk, including after each embedding fixing the chosen coefficient
field. The finite marking covers themselves require no further removal
of divisors there.

At the geometric generic point take compatible markings of the paths, initially from actual
paths and based loop markings. Include the initial and terminal data of the complete
affine-curve systems. At precision
\[
                        b_k=\lfloor\epsilon\log_2 k\rfloor
\]
with fixed additional digits if needed, use a connected component over \(E_0\) of the joint
finite frame torsor. Its right stabilizer is the conjugate of the arithmetic image defined by
the initial marking. At a sheet \(S\) over the distinguished analytic disk read the local small
paths in the markings of \(S\), and call their product moment column \(v(S)\in V(j)\) modulo
the stated precision. This is an inverse reading of the marking. In particular a right
translate by \(h\) gives the inverse action \(h^{-1}\) on the column. Up to the fixed lattice
denominators, all of this can be done on the original path registers through a fixed length.
The assumptions on the columns in the following lemma are made only at this logarithmic
precision.

\begin{lemma}[From orbit minors to the dimension of the approximation]\label{le:transfer}
Suppose that for each sufficiently large fixed \(j\), for all sufficiently large \(k\) on the
sequence, one can request a finite list of right translates of a common uniform sheet in this
component. The list has length bounded for fixed \(j\), the maps permute the sheets, and among
the resulting \(v(S)\) there are
\[
                         B\ \ge\ c j^e
\]
columns with a \(B\)-row minor of \(2\)-adic valuation \(o(\log k)\), uniformly in the starting
sheet. Here \(e>0\) is an integer, \(c>0\) is fixed, and the assertion holds for arbitrarily
small fixed \(\epsilon>0\) after the finite ranks are chosen. In both
orientations use the same requested list and the same selected subset
of \(B\) columns, allowing the witnessing row sets to differ. We may
select the subset after comparing the whole list. It suffices to read
the columns after bounded lattice changes and up to \(b_k-O_j(1)\)
digits. The hypothesis is imposed after adjoining the fixed
fields for the chosen truncation to \(E_0\), with \(c\)
independent of the truncation. Then
\[
                              r_{\rm use}\ge e .
\]
\end{lemma}

\paragraph{Proof of Lemma~\ref{le:transfer}.}
Compare one prescribed column at each receiver with the span
of all columns at one complex place. Fix the approximation
sequence and the ranges of scale exponents in
Section~\ref{sec:compare}. For a large Taylor order \(R\) take
\(j=\lfloor R^{1-1/(2e)}\rfloor\). The retained degree \(d_0\)
is then \(o(R)\). At this \(R\), fix the larger word length
\(D\), the scalar order \(M\), the auxiliary fields for the
fixed data and the precision exponent \(\epsilon\), in that
order. At each \(k\) use a finite initial part of the resulting
countable list of tests. Section~\ref{sec:markings} specifies
how these finite parts increase and how to make one common
choice of exponents from the prescribed ranges. All limits
in \(k\) precede the final limit in \(R\).

Sections~\ref{sec:twomoves} and~\ref{sec:jetrows} use both
endpoint actions to reduce all but the first \(d_0\) active
steps to distributions on a smooth germ of dimension
\(r_{\rm use}\). Section~\ref{sec:guarded} constructs
solutions on one analytic arc and bounds the cost of their
auxiliary variables. Sections~\ref{sec:compare}--\ref{sec:markings}
realize the comparisons arithmetically. Section~\ref{sec:costs}
transports two subgroup readings per interval, adds the
contributions and takes the limit in \(R\).

The estimate towards which we work is
\[
       \eta_s R\ \le\
       2d_0+\frac{\eta_s}{B}
                      \binom{R+r_{\rm use}}{r_{\rm use}+1},
       \qquad d_0=O(j).
\]
Here \(d_0\) is the total retained word degree. The left
side counts steps contributed by one line, with coefficient
\(\eta_s\) bounded below independently of \(R\). The
binomial counts the available jets after summing all lines
in one space. The two contributions of \(d_0\) come from
the weight range and the first \(d_0\) active steps.
The three estimates producing this inequality are the lower
bound for one line in \eqref{eq:one-line}, the comparison of
the sum with one projected image in \eqref{eq:line-sum},
and the upper bound from the jets in \eqref{eq:projection-cost}.
The dimension of the jet space is counted just once.

\paragraph{Sizes and flags used in the proof.}
We record the normalization, since the two occurrences of a factor of two in the argument have
different origins. A wire is a linear coordinate. A complex wire uses two real copies of the
lattice. The pairing on the dual labels is the real part of the complex bilinear pairing, so
that the label change for a wire matrix is its inverse transpose. On one real copy a finite
band of labels is \(2^u\Z/2^v\Z\). A digit \(q\) has position \(q\log 2/\log k\). Real changes
of frame are made before restriction to a band, as in \cite[\S9.1]{PS}.

Give coordinate \(i\) marker \(m_i\), so that the increasing filtration at weight \(d\) is
spanned by the coordinates with \(2m_i\le d\). To measure frames use \(D_{\rm sc}^{-1}x\),
where the \(i\)-th diagonal entry of \(D_{\rm sc}\) is a power of two comparable to
\(k^{-m_i}\). The markers will combine a scalar shift with half the weight of a path. For a
descending flag \(F\) write
\[
                 h(F)=\sum_a a\dim_{\C}(F^a/F^{a+1}).
\]
For the three flags \(F_1,F_2,F_3\) of \cite[Proposition~9.1]{PS}, on a sufficiently wide band
with limiting right endpoint \(J\), the normalized size is
\[
  2\sum_i(J-m_i)+
  2\big\{\eta_s h(F_1)+(\eta_a-\eta_s)h(F_2)+(1-\eta_a)h(F_3)\big\}.
\]
The marker term counts the two real copies. Each flag increment occurs in both conjugate
orientations. Section~\ref{sec:compare} fixes the ranges of the two scale
exponents \(s_{\rm sc}>a_{\rm sc}\). The coefficients satisfy \(0<\eta_*(s_+)\le\eta_s\le\eta_a\le1\),
where \(s_+<1\) is a fixed upper bound for \(s_{\rm sc}\). The lower bound is independent of
the ranks and the range of the flags. We call \(F_1\) active and refer to the last two factors
together as dormant relative to the larger exponent.
A rational subspace with a basis of numerators and denominators
\(k^{o(1)}\) in lattice coordinates gives, via its induced flags,
a lower bound for the size of the restriction. Equality follows
if for each flag separately one frame exhibits all steps and
the subspace as coordinate spans. For successive restrictions
the frame must exhibit the entire chain. The norms of the
frames and their inverses in moving coordinates must be bounded,
respectively, by
\[
 \exp(O(k^{s_{\rm sc}})),\qquad
 \exp(O(k^{a_{\rm sc}})),\qquad k^{o(1)} .
\]
A frame meeting the last bound is called tempered. In
\cite[Proposition~9.1]{PS} each occurrence of \(k^{s_{\rm sc}}\)
or \(k^{a_{\rm sc}}\) in a frame or perturbation bound permits
its own positive factor \(k^{o(1)}\). This includes the cost
\(\exp(O(Q_{\rm cl}k^{a_{\rm sc}}H_k))\) of the middle frame
for the guard below. Stability is applied to the ambient flags
before restriction, since perturbing a flag may change the
dimension of an intersection.

\subsection{Two endpoint actions and the retained quotient}\label{sec:twomoves}
Put \(d_0=j\) times the number of retained factors, counting the whole semi-abelian sum once.
Take \(R>d_0\) as in the final choice below. We will choose a larger length \(D\) on each of
the \(b_0\) affine curves and put \(D_{\rm tot}=b_0D\). Write \(E_i(u,z)\) for the linearized
space of paths from \(u\) to \(z\) through length \(D\). The length filtration in factor \(i\)
specifies a minimum augmentation degree in that factor. We keep all these filtrations
separately. By freeness for an affine curve, multiplication identifies the length-\(l\) graded
of its based algebra with \(H_1^{\otimes l}\).

We first describe two frames. For background on unipotent variations see \cite{HZ}. The
ordinary word frame uses regular algebraic differentials representing a de Rham basis. Its
transport acts by left multiplication at the terminal end and by right multiplication by the
inverse at the initial end. This frame is defined over \(\Q\). The weight filtration \(W\) and
Hodge filtration \(F\) in it are algebraic over \(\Q\) as well. Indeed the two-endpoint
variation of \cite[Theorems~10.6 and~10.9]{Hai}, dualized and truncated, is admissible on the
full product.

To justify the truncation, let \(\mathscr P\) denote the completed
path module in the pro-category and let \(\mathscr I_u\) denote the
augmentation ideal in the completed loop algebra at its initial end.
Composition is horizontal and is a morphism on the mixed Hodge
structures of the fibers by \cite[Theorem~10.6]{Hai}. Hence the
length-\(D\) quotient is the cokernel of
\[
 \mathscr P\otimes\mathscr I_u^{\otimes(D+1)}
             \longrightarrow\mathscr P
\]
given by composition. Dually one takes the kernel in the ind-category
of admissible variations. It has finite rank by the word count.
Indeed the image in the completed module is the closed
augmentation power, as can be checked at every finite
augmentation level. On the dual side a finite basis at one
fiber is contained in a finite subobject of the kernel, which
then exhausts it by flatness. Here we use the admissible
category of \cite[\S10.3]{Hai}.

The construction in each length gives strict subobjects for
both filtrations, by functoriality of composition.

The monodromies around the boundary of the product
compactification are unipotent, since endpoint translations
act trivially on the length quotients. The Hodge bundles
extend to subbundles of the canonical extension by admissibility
\cite[\S10.3, condition~(i)]{Hai}. The flat weight subbundles extend
as well, by the same unipotent monodromy formula. GAGA
makes both filtrations algebraic over \(\C\). The comparison
with the word connection is algebraic
by \cite[II, Proposition~4.6(i) and Theorem~5.9]{DelRS},
since the word connection is an iterated extension of trivial
connections. To see the field of definition, write \(\mathcal B\)
for any step of either filtration in that frame. At distinct
algebraic endpoints \(x=(u,z)\) the alternating relative complex,
the algebraic logarithmic complexes on the compactified powers
and their filtrations are defined over the field of the endpoints.
The map to ordinary word coordinates is computed by restriction
and the algebraic representatives of words in
Section~\ref{sec:seeds}. It is therefore defined over that field
as well. In particular, for every
\(\sigma\in\operatorname{Aut}(\C/\Q)\),
\(\sigma\mathcal B_x=\mathcal B_{\sigma x}\)
by the algebraic comparison. The two
Grassmannian maps for \({}^{\sigma}\mathcal B\) and
\(\mathcal B\) agree on a Zariski dense set and hence throughout
the product, including the diagonal. On any nonempty standard
chart their coordinate ratios are fixed rational functions,
so lie in the function field over \(\Q\). Indeed write such a
function as a ratio of elements of \(H\otimes_\Q\C\), where
\(H\) is a finite-dimensional rational span of monomials.
The space of pairs satisfying the cross-multiplied identity
is stable under every \(\sigma\). Its reduced row echelon
basis is rational, and at least one basis vector has nonzero
denominator. Taking the graph closure gives descent on the
full product.

For the second frame take at the rational start a de Rham
basis of \(I/I^2\) adapted to \(W,F\). Each basis vector
in \(W_w\cap F^p\) has a lift in the same intersection in
the augmentation ideal \(I\). Over \(\C\) this follows from
the functorial bigrading of \cite[Lemma~1.2.11]{DelII}.
The lifting equations are linear over \(\Q\), hence have
rational solutions. Products give a basis adapted to
both filtrations and length by strictness on successive
length quotients. The first
homology letters have weights \(-1,-2\) and Hodge indices \(0,-1\). Call an index-zero letter
hidden and an index-\((-1)\) letter visible. For a tensor word of total length \(J\), let
\(\kappa\) count hidden letters and \(\rho=J-\kappa\) visible letters. Its Hodge index is
\(-\rho\). In the complex argument we can include the two independent puncture classes in each
factor among the visible letters, since these classes lie in a Tate subspace of first homology.

In the equations we retain a rational adapted basis. The
puncture letters can be used after complexification because
the following ideals are independent of the adapted frame.
Over the affine curve choose a regular section \(t_z\) of
\(F^0 E_i(o_i,z)\) of augmentation one, defined over \(\Q\).
Indeed the augmentation is onto on this step by strictness,
so it splits over the affine base. Any augmentation-one
element has an inverse for composition in the truncated
path modules. Compose it with its reversal and invert
the resulting unit by a finite geometric series. These
operations preserve \(F^0\). Normalize \(t_{o_i}=1\) by
right multiplication by a constant inverse. Thus
\(x\mapsto t_z x t_u^{-1}\) transfers the second frame to \(E_i(u,z)\) with both filtrations,
since composition is filtered and all weights are nonpositive. Both frames preserve the length
filtrations.

Define \(K^a\) by the words having at least \(a\) hidden letters in total, with \(K^a\) the
entire space for \(a\le0\). This does not depend on the adapted lifts. A hidden lift of
augmentation zero expands in nonempty words consisting entirely of hidden letters in any other
adapted frame at the origin. At the origin \(K^a\) is a two-sided ideal. Changes from the
chosen sections to flat path markings act by units on the left and right, so the resulting
filtration of path spaces is horizontal. Its intersections with the Hodge and length bounds in
the adapted frame have dimensions given by word counts. We use \(K^a\) in the flag computation
only.

At the original starts the map to \(V(j)\) induced by the specified morphisms and addition is
an epimorphism of mixed Hodge structures. Surjectivity follows on the augmentation quotients
from the generation hypotheses, using the symmetric algebra on the sum factor. The based map is
an algebra map with two-sided kernel. At a terminal point the map of path torsors is
equivariant for the based action. In the ordinary word frame one can use the image of the
word-frame unit as target section. The source is the regular right
module, so the projection then has the constant based matrix.

We spell out why the kernel in ordinary de Rham words is
defined over \(\Q\). At a rational base point \(o\) of either
the curve or the target \(X\), take the face pair of
Section~\ref{sec:seeds} with both ends \(o\) and length \(j\).
By \cite[Theorem~1.1]{Loo} the simplex map identifies
\(I_o/I_o^{j+1}\) with relative \(H_j\), since its kernel
on the full truncation is exactly the unit line. Adjoin that
line separately. For the relative complex retain all face
labels, even the two equal faces for \(j=1\), and their
common intersection, a point. The alternating resolution
of the closed cover is still exact, by the simplex at each
stalk. On a nonaffine target take algebraic de Rham
hypercohomology on the smooth intersections. On the curve
each nonempty word of length
\(s\le j\) is still represented on a single \(s\)-dimensional
face intersection by a product of regular forms, with the
sign computed above. Its restrictions vanish, including at the
common intersection of all the faces. The simplex pairing
gives the ordinary word coefficient on loops. These classes
are a basis by freeness, or by the invertible first period
matrix and its tensor powers on successive lengths.
The based morphism induces a morphism of face pairs over
\(\Q\). Pulling back relative algebraic de Rham cohomology
and dualizing now gives the rational kernel in this basis.
The construction is compatible with the Betti map by the
simplex pairing. In particular the ideal property descends
from the complexification.

For the graph torsors this is also checked explicitly in
Section~\ref{sec:analytic}, including the change to horizontal
logarithms. On the semi-abelian factor the chosen pullbacks give
the sum of invariant integrals directly.

When the starts move, first prepend the short initial paths from the original starts and then
project. Write \(\pi\) for this flat map on the selected tensor. It remains strict for weights,
since translations act identically on weight gradeds. Give each retained factor the image
filtration for \(K\), taking the image from the entire group of summands for the semi-abelian
sum. Use the tensor filtration on their product. These are independent of the translations by
the ideal property and surjectivity. Consequently
\begin{equation}\label{eq:hidden}
               \pi K^a=K_{V(j)}^a,\qquad K_{V(j)}^{d_0+1}=0 .
\end{equation}
Indeed any word of total length \(>d_0\) maps to zero by the separate truncations, and the
hidden count is bounded by length. The target weights are in \([-2d_0,0]\) and its Hodge
indices in \([-d_0,0]\) by the augmentation quotients. Simultaneous strictness for \(W,F\) is
used at the original starts.

\subsubsection{Testing the two ends}
The two-ended test extends the punctured-line argument of
\cite[Lemmas~11.1--11.2]{CMT}. Here components of high
length can have Hodge index zero, and the terminal fiber
may contain several sheets. We filter by the number of hidden
letters and use loops supported on a single sheet.

Let \(Y=(e',X',t,v)\) be independent germ variables, with
terminal parameters \(e'_i\), a copy \(X'\) of the affine
coordinates of the numerical locus (including the auxiliary line
when present), and two further variables \(t,v\). Write \(y\) for a center. Start with the full finite
direct image
\[
       \bigotimes_i\bigoplus_{T_i(u)=v,\ T_i(z)=e'_i} E_i(u,z)
\]
on the open of unramified fibers avoiding the punctures. The path modules continue to refer to
the original affine curves. The output variables are restricted in flat Betti coordinates after
transport to the selected initial and terminal sheets. Denote this selected tensor by \(E_{\rm
sel}\). For the de Rham domain \(\mathscr D\) of an operator take the selected initial sheets
and \emph{all} terminal sheets. At a terminal fiber use a basis of the finite algebra
containing \(1\), by trace splitting over a localization of the principal ideal domain
\(\Q[e'_i]\). Use it with both frames above.

For an index \(h\) make the independent displacements
\[
        (v,e'_i)\longmapsto ((1+\beta_{hi})v,e'_i+\gamma_{hi}v).
\]
Include the zero displacement. Write \(\Theta_h\) for the transport on the domain, \(F_h\) for
its Hodge flag at the displaced point and \(\mathcal H_h\) for the displaced flag on the
selected output pulled back to the reference fiber. We identify Betti and de Rham fibers at the
reference point by comparison when writing maps between them. Write \(P_{\rm sel}\) for
projection onto the designated terminal summand under this identification. In the two domain
frames \(\Theta_h^{\pm1}\) have \(v\)-expansions over \(\Q(e')\) for integer displacements. In
fact, in the terminal finite algebra the connection has rational coefficients, while the
selected initial motion is on a rational ordinary branch at zero. Taylor recursion gives the
assertion. This is the reason for retaining every terminal summand in \(\mathscr D\).

At positive steps put
\[
  1\le a\le R+D_{\rm tot}+1,\qquad m=R-a,\qquad 0\le l<R .
\]
In a quotient write \(K^s/K^a\) for the image of \(K^s\). We claim that one finite list of
integer displacements works at the common and arc centers for all the following tests.
\begin{enumerate}[leftmargin=*]
\item For \(0\le c\le D_{\rm tot}+1\),
\[
            \bigcap_h\mathcal H_h^{-D_{\rm tot}+c}=K^c .
\]
\item Let \(C:\mathscr D_y\longrightarrow E_{\rm sel}/K^a\) preserve every length filtration,
have image in \(K^{l-m}/K^a\), and satisfy
\[
      C(\Theta_h^{-1}F_h^i)
          \subset (\mathcal H_h^{i-m+l}+K^a)/K^a
                                  \quad\text{for all }h,i .
\]
After discarding output lengths above \(d_0\) in total, \(C\) is a scalar times \(P_{\rm sel}\)
modulo \(K^a\). The scalar is zero if \(l>m\) and arbitrary if \(l\le m\). Both the full
dimension of the solution space and the dimension of the kernel of passage to this scalar agree
at the two centers.
\end{enumerate}

\smallskip\noindent\emph{Continuation and the intersection test.}
Let \(C_i^\circ\) be the inverse image of the unramified parameter open with all deleted images removed. Work over the connected product
\[
             P=\prod_i(C_i^\circ\times C_i^\circ).
\]
It marks one initial and one terminal sheet in each factor. On this product the domain with
the selected starts and all terminal sheets is a local system, and projection onto the
selected output is horizontal. At any fixed nonzero \(v\), allowing the
\(\beta_i,\gamma_i\) to vary independently near zero gives an open neighborhood in \(P\).
In parameter coordinates the Jacobian determinant is \(v^{2b_0}\), up to sign.

Trivialize both systems on the universal cover by parallel transport from a fixed center.
Hold a single complex linear map \(C\) constant in these flat frames. For each \(i\), its
loss condition is the vanishing of the holomorphic composite
\[
  F^i_{\rm in}\hookrightarrow\mathscr D
    \xrightarrow{C} E_{\rm sel}/K^a
    \longrightarrow E_{\rm sel}/(F^{i-m+l}_{\rm out}+K^a).
\]
The last quotient is a vector bundle by the adapted word counts. The identity theorem
therefore extends every condition from the neighborhood to the entire universal cover with
the same coefficients of \(C\). The first test uses the same argument for a fixed vector.
Length bounds and the image bound in \(K^{l-m}/K^a\) are horizontal.

Inserting a based loop before any path replaces the flags pulled back to the center by
\(g_{\rm in}^{-1} F_{\rm in}\) and \(g_{\rm out}^{-1} F_{\rm out}\). Applying the continued
condition on this path shows that \(g_{\rm out} C g_{\rm in}^{-1}\) belongs to the complete
solution space. Transport between centers identifies these spaces. We will pass to finitely
many integer displacements only after computing the complete ranks.

In one endpoint factor the loops fixing all sheets still span first homology rationally on the
selected curve. Perturb a loop to avoid the extra removed fibers and raise its projection to a
positive power fixing all sheets. Its selected lift gives that power of the original class.
Thus on the selected output the span of the terminal monodromies contains left multiplication
by the whole truncated algebra. Indeed the span is an algebra, and subtracting the identity and
taking products spans each length graded in succession. For the first test every word of hidden
count at least \(c\) remains in the indicated step under all motions. Conversely multiply a
component of any specified multidegree by visible words in each factor to reach multidegree
\((D,\ldots,D)\). In this multidegree no other input multidegree contributes. The
multiplication is injective on the prescribed component and preserves its hidden count. A
nonzero part with fewer than \(c\) hidden letters would now have visible count \(>D_{\rm
tot}-c\), which is impossible. This proves the intersection assertion for all motions.

\smallskip\noindent\emph{Vanishing of the infinitesimal difference.}
Restrict to loops fixing every sheet. The joint monodromy
on domain and output is then unipotent. If \(g\) is such a
pair of matrices, its integral powers act on the complete
solution space. Since \(\exp(t\log g)\) is polynomial in
\(t\), this holds for all \(t\in\C\). Differentiating the
action on operators and taking Lie brackets gives stability
under
\[
        C\longmapsto A_{\rm out}C-CA_{\rm in}
\]
for elements \(A=(A_{\rm in},A_{\rm out})\) of the resulting
Lie algebra. Consider such an element acting in one factor
by multipliers of order at least \(L\) on every sheet, with
\(L\ge L_0=R+2\).
The displayed difference is a solution. On an adapted word
of length \(J\) it has length at least \(J+L\). Modulo
\(K^a\) every surviving word thus has at least \(J+L-a+1\)
visible letters. At zero displacement the input lies in
\(F^{-J}\), so the loss bound permits at most \(J+m-l\).
Their difference is \(L+1-R+l>0\), proving vanishing
in the quotient.

Take a small terminal loop about the parameter image of
one of the specified punctures and conjugate it by a path
taking the selected sheet to that puncture. The entire
fiber is unramified. Every other lift encircles a point
retained on the original affine curve, so acts trivially on
its path space. The logarithm is supported on the selected
terminal sheet of that factor. Denote the two independent
visible leading letters by \(X_1,X_2\). Bracketing gives left
multipliers with leading homogeneous parts
\[
               Z_q=(\ad X_1)^{q-1}X_2,\qquad q=L_0,L_0+1 .
\]
By the first-homology spanning property, further brackets
with linear combinations of loop logarithms give any
iterated bracket of \(Z_q\) with individual letters in
the prescribed homogeneous degree, possibly zero. All
lower terms vanish and the support remains on the chosen
terminal sheet. Initial loops likewise give right multipliers
on the selected summand, taking the signs for the opposite
multiplication. The two actions use the same letters there.
Indeed one can first choose actual paths to identify the
based loop algebras. Transport then identifies the first
homology classes. Replacing those paths by \(t_z,t_u\)
conjugates the respective loop multipliers by augmentation-one
elements, leaving all leading terms unchanged.

Put \(B_{d_0}=d_0\) and \(B_{u-1}=B_u+L_0+1+d_0\)
for \(1\le u\le d_0\). Choose \(D>B_0+L_0+1+d_0\).
Split \(C=\sum_\delta C_\delta\) by multidegree increase.
Every \(\delta_i\ge0\) by length preservation. Induct on
\(u=|\delta|\) from zero to \(d_0\), proving vanishing
on inputs of total length at most \(B_u\), after subtracting
the scalar projection at increase zero.

Write \(A_{*,L+r}\) for the order-\((L+r)\) part of a
multiplier in factor \(i\). On input of multidegree
\(\mathbf j\) and total length \(J\), the equation in
degree \(\mathbf j+L\mathbf e_i+\delta\) reads
\[
 \begin{split}
 A_{{\rm out},L}C_\delta-C_\delta A_{{\rm in},L}
   =\sum_{r=1}^{\delta_i}\big(
          C_{\delta-r\mathbf e_i} A_{{\rm in},L+r}
        - A_{{\rm out},L+r} C_{\delta-r\mathbf e_i}\big).
 \end{split}
\]
Here the parts are taken in adapted word coordinates, so the
hidden quotient is homogeneous. We use this identity only for
\(J+L\le B_u+L_0+1\). The right side is empty for \(u=0\).
For \(u>0\), the smaller increases are applied in lengths at
most \(B_u+L_0+1+d_0=B_{u-1}\), hence vanish by induction.
All lengths in this calculation are below \(D\). Thus
\(C_\delta\) intertwines the prescribed leading multipliers.

On an unselected terminal input take a factor where the sheet differs. The supported left
multiplier with leading term \(Z_{L_0}\) kills that input and is injective on the allowed
output degrees modulo \(K^a\). Indeed \(Z_{L_0}\) is purely visible, and multiplication by a
nonzero homogeneous polynomial in a free algebra is injective, separately at each hidden count.
Hence \(C_\delta\) vanishes there. On the selected unit the left and right identities show that
\(C_\delta(1)\) commutes with both \(Z_q\) in each factor.
Their common centralizer in the available degrees consists
of constants. In lexicographic order with \(X_1>X_2\)
the leading words are \(X_1^{q-1}X_2\). A nonempty word
commuting with either must be a power of it, since each
contains just one \(X_2\) and is primitive. Indeed comparing
the prefixes of two commuting words and removing the shorter
one repeatedly gives a common word root. The two displayed
words have different lengths and no common root. Apply this
argument to a leading monomial, coefficientwise in the other
factors. It works modulo \(K^a\) since visible multiplication
preserves hidden count. This gives zero for \(u>0\).
At \(u=0\) the scalar vanishes if \(l>m\) by the image bound.
If \(l\le m\),
\(P_{\rm sel}\) itself passes every test, since the domain summand and output move together.
Subtract the scalar multiple of this full projection.

For a selected word \(w\) of positive length at most \(B_u\) now argue by induction on its
length. In every factor we have
\[
                [Z_q,C_\delta(w)]=C_\delta([Z_q,w]).
\]
Expand the bracket on the right by the product rule. Move each new bracket to the left across
the preceding letters by \(xZ=Zx+[x,Z]\). Each term becomes an admissible iterated Lie bracket
acting on a strictly shorter word. Its combined length is unchanged, at most \(B_u+L_0+1\). The
leading left identities and the shorter-word induction give zero. The common centralizer
argument forces \(C_\delta(w)=0\). This finishes both inductions. It proves the scalar
assertion through total output degree \(d_0\), since higher input degrees cannot decrease. The
scalar is read by augmentation on the selected unit, as \(a>0\).

\smallskip\noindent\emph{A common finite set of displacements.}
It remains to obtain a single finite list. At fixed centers the complete ranks are witnessed by
finitely many tests, since the ambient linear systems have finite dimension. Write these
systems in the reference de Rham frames, so that constant period matrices drop out. Local
output formulas may use the selected terminal sheet coordinates. The coefficients of the minors
in powers of \(v\) are regular functions in a fixed localization of the terminal chart algebras
and are polynomial in the displacement multipliers. This follows by Taylor recursion for the
connection and the algebraic frames, using the same assertion for inverse transports. At the
terminal origins, and separately at a complex embedding of the field of the numerical terminal
points with their sheet coordinates, some minors of each complete rank have nonzero power
series. Indeed at sufficiently small nonzero \(v\) even multipliers in an open neighborhood of
zero give the complete tests by analytic continuation. Take the union of the witnessing lists
and choose integer multipliers avoiding the zeros of the finite product of the corresponding
nonzero coefficient polynomials. The same coefficients are nonzero at the numerical \(p\)-adic
point, hence at all sufficiently close algebraic candidates and at their conjugates.

The first nonzero order in \(v\) is uniformly bounded.
Indeed the ideal of the coefficients in the fixed Noetherian
localization is generated by a finite initial segment. At any
specialization annihilating this segment the entire series
vanishes. Every nonzero specialized series therefore has
a nonzero coefficient in that segment. At the retained
common embeddings the absolute log moduli of the nonzero
coefficients in these finite initial segments are
\(O(k^{\alpha+10a_++o(1)})\) by the height bounds below. On disks in \(v\) of radius \(\exp(-C
k^{\alpha+10a_++o(1)})\) the rational connection matrices and the frames have bounds of this
reciprocal size, increasing \(C\) as necessary. Shrinking by another such factor gives the same
bounds on the transports by the differential equation. Cauchy estimates thus give dominance of
the first nonzero term at \(|v|=\exp(-k^{s_{\rm sc}})\), since \(s_{\rm sc}>\alpha+10a_+\). On
the arc substitute the fixed analytic series \(e'(t)\) through the origins. Take the first
coefficient in \(v\) that is nonzero as a germ in \(t\), then its first nonzero
\(t\)-coefficient. The former exists by specialization at the origins. The resulting leading
term dominates for \(-\log|t|=c_*k^{a_{\rm sc}}\), since \(s_{\rm sc}>a_{\rm sc}>0\).

Perturbing the endpoint centers by \(O(\exp(-Ck))\),
in particular truncating their series at \(k^2\), preserves
these witness minors up to errors smaller than their moduli.
The exact flags at the new centers still belong to the
same family. The finite system contains the complete
solution space there and the minors give equality of
codimensions. Consequently every finite solution satisfies
the infinitesimal identities. Transport identifies the two
complete spaces, and the scalar images have the dimensions
specified in the second test. For perturbations of matrix
entries by coding, we instead use stability of ambient flags
before restriction as in Section~\ref{sec:scalarcode}.

\begin{remark}\label{rem:oneend}
The initial displacements cannot simply be omitted from the
operator test. Take one factor, \(d_0\ge1\), \(R>d_0\),
\(a=1\) and \(l=0\), so the permitted Hodge loss is \(R-1\ge1\).
Keep the initial point \(u\) fixed. In its loop algebra choose
\(x\in F^{-1}I_u\) with a nonzero visible leading letter.
For every terminal motion, the map
\[
              w\longmapsto P_{\rm sel}(w)x\pmod {K^1}
\]
passes the tests. Right composition by \(x\) commutes with
terminal transport, respects length and loses at most one Hodge
step by filtered composition. The image condition is vacuous.
On a selected path of augmentation one it has augmentation zero and a
nonzero part of length one. It therefore survives the truncation
and is not a scalar projection.

Nor does transport confined to the diagonal suffice in general.
On the coincidence locus with both points moving together on the
same sheet, compose selected projection with augmentation and
the inclusion of the empty loop. This map is horizontal there
and preserves both filtrations. With \(a=1\), \(l=m=R-1\),
it fixes the unit and kills the visible letters. The independent
variations above exclude both extra operators.
\end{remark}

\subsection{Equations for the path variables and their moments}\label{sec:jetrows}

We adapt the auxiliary rows of \cite[\S12]{CMT} to the
hidden-letter filtration. Put \(M=R+2D_{\rm tot}+2\).
In the conventions of \cite[\S9.3]{PS}, let
\(\varpi=2\pi\mathrm i\) and
\(\ell_j=\varpi^{-1}\log q_j\) for the independent torus
parameters. A polynomial output of offset \(i_0\) in the
integral monomial basis has centered vectors
\((Z-\ell)^\alpha\) of index \(i_0+|\alpha|\). An input
of index \(M\) has lift \((-T_{<M-i_0}F,1)\), with the
Taylor polynomial in \(Z-\ell\). For the single
polylogarithm see \cite[\S2, Propositions~2.1--2.2]{HaiPL}
for the period matrix and monodromy, \cite[proof of
Theorem~(a), pp.~597--598]{RamPL} for the monodromy calculation,
and \cite[\S5, (117)]{GonPL} for the variation due to Deligne.
We use the integral extension and branch changes of
\cite[Lemmas~9.3--9.4]{PS}.

For a row of scalar germs \(f_\lambda\) on vector variables
\(z_\lambda\), use the ordinary scalar extension of order \(M-i_0\) with offset \(0\le i_0<M\),
tensored initially with the entire displaced path system. Impose the input diagonals in flat
coordinates and set its outputs to zero. The indices of the input and of a polynomial output of
degree \(s_0\) are \(M\) and \(i_0+s_0\), reduced by the visible count \(\rho\) of the path
word. With weight \(w\), the markers are \(I+w/2\) and \(200(i_0+s_0)+w/2\), where
\(I=200M+E_+\) with \(E_+\) sufficiently large in terms of the fixed orders. All input
components are present at the relevant steps since \(a+D_{\rm tot}\le M\).
For visible count \(\rho\), the output step of index \(a\)
requires scalar vanishing to order \(a-i_0+\rho\), at most
\(M-i_0\). Thus \cite[Lemma~9.3]{PS} gives
\[
   \sum_\lambda \partial^\gamma f_\lambda(y)\,z_\lambda
       \in\mathcal H_h^{a-i_0-|\gamma|}
                   \qquad\text{for every }\gamma .
\]
For \(|\gamma|\ge M-i_0\) the step is automatic.
The derivatives are in all independent variables and act on the scalar germs alone, with the
output basis held fixed at the center. An invertible change of local coordinates or
multiplication of a row by an analytic unit preserves these conditions by triangularity.

Use a separate family of the following variables and tests for each lift of a target basis
element, specified below. Write \(\operatorname{Tay}_{<R,u}\) for Taylor expansion in the
formal variables \(Y\) about the variable center \(u\) through degree \(R-1\). When extracting
\(Y\)-coefficients it is \(u\) that serves as germ variable and is differentiated at \(y\).
\begin{enumerate}[leftmargin=*]
\item For the ordinary word-frame basis \(u_j\) of \(\mathscr D\) take \(z_{Y^\alpha u_j}\),
\(|\alpha|<R\), with output lengths at least those of \(u_j\) in each factor. Also take
degree-\(R\) variables without length bounds. For every displacement \(h\) and displaced Hodge
basis member \(f_j\) put \(a_{hj}=\Theta_h^{-1}f_j\). Add \(z_{Y^\alpha a_{hj}}\),
\(|\alpha|<R\), with distinct labels even if germs coincide.
\item Give every variable the constant row \(1\) at offset \(R+D_{\rm tot}\) for all
displacements. The intersection test gives the cap \(K^{-m}\), with no restriction when
\(-m\le0\). At \(a=R+D_{\rm tot}+1\) every variable is zero, and hence also above by nesting.
\item For each degree-\(R\) or additional Hodge-frame variable
\(z_f\), use at every displacement the reverse row at offset
\(D_{\rm tot}\)
\[
             z_f-\sum_{|\alpha|<R,j}
                [Y^\alpha u_j]\operatorname{Tay}_{<R,u} f(Y)
                                            \,z_{Y^\alpha u_j}.
\]
\item At its own displacement \(h\) give the additional frame the centered rows
\[
             \sum_{\beta\le\alpha}
                [Y^\beta](Y-u)^\alpha z_{Y^\beta a_{hj}}
             \qquad (|\alpha|<R)
\]
at offsets \(R+\rho(f_j)-|\alpha|\). These lie between \(1\) and \(M-1\).
\end{enumerate}

\smallskip\noindent\emph{Elimination modulo the hidden-letter filtration.}
Let \(\mathcal D\) send ordinary-frame polynomials of degree
\(<R\) to the lower variables by linearity. Extend it to germs
by the Taylor polynomial at \(y\). By the intersection test,
each derivative of order \(q\) of a reverse row lies in
\(K^{a-q}\). The statement is automatic for \(a-q\le0\)
and requires zero for \(a-q>D_{\rm tot}\), by the last
intersection test and nesting. Thus for hidden count
\(\kappa<a\) the tested orders are \(0,\ldots,a-\kappa-1\).
For \(\kappa<-m\) the cap already forces zero. Otherwise
\(0\le m+\kappa<R\). At order zero the extra variable is
\(\mathcal D(f)\) in this component. For \(f=Y^\beta u_j\)
of degree \(R\) the remainder is exactly
\((Y-u)^\beta u_j\). Its positive derivatives in the tested
range force the functional
in this component to kill all centered monomials of degrees
\[
                             m+\kappa<r<R .
\]
Indeed any prescribed multi-index of degree \(r\) is obtained by differentiating a degree-\(R\)
centered monomial \(R-r\) times, with nonzero coefficient. Conversely, for any extra germ \(f\)
the derivative of positive order \(s\) of its Taylor polynomial with respect to \(u\) has
centered order at least \(R-s\) at \(u=y\). This follows by differentiating its remainder in
\((Y-u)^R\), since \(f(Y)\) is independent of \(u\). For \(s\le a-\kappa-1\) one has \(R-s\ge
m+\kappa+1\). Hence no further conditions are imposed.

Writing \(\Phi_E\) for the selected Betti-to-de Rham comparison and \(\nabla\) for the domain
connection, we have obtained
\[
          \Phi_E(y)\mathcal D(f)
              =\sum_{|\alpha|<R} C_\alpha(\nabla^\alpha f)(y)
                                             \pmod{K^a}.
\]
These equations impose precisely length preservation and
\(C_\alpha(\mathscr D_y)\subset K^{|\alpha|-m}/K^a\).
For ordinary derivatives these are the component bounds
just proved. To change to covariant derivatives, expand
\(\nabla^\alpha=\partial^\alpha+
\sum_{|\beta|<|\alpha|} A_{\alpha\beta}\partial^\beta\).
All the \(A_{\alpha\beta}\) preserve the individual length
filtrations since the connection does. For such \(\beta\)
one has \(K^{|\alpha|-m}\subset K^{|\beta|-m}\), so a
higher coefficient composed with \(A_{\alpha\beta}\)
satisfies the bound for \(\beta\). The inverse triangular
change has the same property.

A positive derivative of a centered row is zero or a
constant multiple of the centered row of the corresponding
lower degree, at the shifted step. Test the values at \(u=y\).
They require \(\mathcal D((Y-y)^\alpha a_{hj})\) to lie in
the displaced step \(-\rho(f_j)+|\alpha|-m\) modulo \(K^a\).
Transport intertwines the reference and pulled-back connections,
so \(\Theta_h^{-1}F_h\) satisfies Griffiths transversality for
\(\nabla\). In particular
\[
 \nabla^\beta\!\left((Y-y)^\alpha a_{hj}\right)(y)
 =\begin{cases}
  \dfrac{\beta!}{(\beta-\alpha)!}
       (\nabla^{\beta-\alpha}a_{hj})(y), & \beta\ge\alpha,\\[4pt]
  0, & \text{otherwise}.
 \end{cases}
\]
The inequality is componentwise. An excess of \(l-|\alpha|\)
derivatives can lower the input step by at most \(l-|\alpha|\).
Hence a coefficient of order \(l\) passing the loss test gives
an allowed contribution. Descend by order, subtracting these
terms. At order \(|\alpha|\) only \(\alpha! C_\alpha\)
acting on \(a_{hj}(y)\) remains. This proves in both directions
that the conditions on the quotient are precisely
\[
 C_\alpha(\Theta_h^{-1}F_h^i)
   \subset(\mathcal H_h^{i-m+|\alpha|}+K^a)/K^a
                     \quad\text{for all }h,i .
\]

\smallskip\noindent\emph{Lifting the solutions.}
The adapted words make \(K^a\) and all the length bounds
coordinate subspaces in the same basis. Hence passing to
the quotient by \(K^a\) commutes with intersection of these
bounds. Each lower variable lifts within all its length
bounds, with independent increments in their intersection
with \(K^a\). Degree-\(R\) increments are arbitrary in \(K^a\). For the additional
variables pass to the centered basis, an invertible triangular change. Each quotient value
lifts into its prescribed displaced step and the increments are precisely the intersections of
that step with \(K^a\). All these lifts preserve the cap because \(K^a\subset K^{-m}\). The
reverse rows impose no coupling on the increments, since derivatives of their scalar
coefficients still multiply vectors in \(K^a\). The dimensions of the increments agree at the
two centers by horizontality of \(K^a\) and the adapted word counts. By the second finite test
every coefficient through total output length \(d_0\) is scalar times \(P_{\rm sel}\) modulo
\(K^a\). The scalar is zero for \(|\alpha|>m\), and all others are independently arbitrary. The
dimensions of the kernels of passage to these scalars agree as well.

\subsubsection{The numerical rows}
Choose lifts \(e_\lambda\) of a basis of \(V(j)\) from individual ordinary words with terminal
finite-algebra coefficient \(1\). This is possible by extracting a basis of images on each
successive augmentation graded, using the invariant representatives on the sum factor. There is
one empty lift \(e_\varnothing\) and the others have positive length. Write \(\pi_{\dR}\) for
the projection in the ordinary frame including the initial segments, and \(\pi_B\) for the
projection in flat Betti coordinates. Write \(\Phi_V(e')\) for the Betti-to-de Rham comparison
in this quotient at the terminal parameter \(e'\). The matrix \(B_v=(\pi_{\dR}
e_\lambda)_\lambda\) in this target basis acts by right multiplication by the projected short
initial segments. It is triangular unipotent in augmentation order. Both \(B_v\) and its
inverse have rational series in \(v\) alone.

Write \(z_{\lambda,f}\) for the variables of family \(\lambda\). Keep the output \(c_0\) in the
full \(V(j)\) and identify separate ordinary scalar inputs \(w_{\lambda,\alpha}\) by the
equations
\[
    c_0=\sum_\lambda\pi_B z_{\lambda,e_\lambda},\qquad
    w_{\lambda,\alpha}=\aug z_{\lambda,Y^\alpha e_\varnothing}
                                      \quad(|\alpha|<R).
\]
The length bounds give \(\aug c_0=w_{\varnothing,0}\). For each family the scalar coefficients
form a distribution \(P_\lambda\) at \(y\) of order at most \(R-a\), with negative order
meaning zero. In positive steps the equations become
\[
   w_{\lambda,\alpha}=P_\lambda(Y^\alpha),\qquad
   c_0=\sum_\lambda P_\lambda\big(\Phi_V(e')^{-1}\pi_{\dR}e_\lambda\big)
                                            \pmod{K_{V(j)}^a}.
\]
To see this let \(c_{\lambda,\beta}\) be the scalar obtained
for \(C_\beta\) in family \(\lambda\) and put
\(P_\lambda=\sum_{|\beta|\le R-a}c_{\lambda,\beta}
\partial^\beta|_y\). For a local input \(f\) let
\(\pi_{\dR} f\) include terminal selection. Horizontality gives
\[
 \Phi_V(e'(y))^{-1}\pi_{\dR}(y)(\nabla^\beta f)(y)
       =\left.\partial^\beta
          \big(\Phi_V(e')^{-1}\pi_{\dR} f\big)\right|_y.
\]
The projection kills all terms of total length \(>d_0\).
Augmentation is horizontal, kills \(K^a\) for \(a>0\),
and reads one on the empty lift. Conversely every collection
of distributions is realized by scalar projections.
All corrections in \(K_{V(j)}^a\) can be
made by the free \(K^a\)-increment of \(z_{\varnothing,e_\varnothing}\) by \eqref{eq:hidden},
without changing any scalar moment. Finally the \(w_{\lambda,\alpha}\) determine the
distributions since \(R-a<R\). On their joint kernel the \(c_0\)-image is exactly
\(K_{V(j)}^a\). Thus the kernel of the moments together with \(c_0=0\) has the same dimension
at both centers.

The copies \(X'\) include all the parameters \(T_i\). Form a vector \(b(Y)\) by taking the
moment at the group coordinates of \(X'\) and acting on the left by the Taylor polynomial of
the transport from \(T_i\) to \(e'_i\) on each local branch. Use order \(J_0>2M+2R\), with the
scalar order \(M\) as above. In the sum factor use the exponential of the sum of invariant
primitives, truncated at \(j\). All Taylor coefficients here are rational functions on the
algebraic charts. The group entries of \(X'\) are ordinary de Rham coordinates. One may extend
the coefficients to ambient coordinates with denominators regular and nonzero at the chosen
origins and numerical point, since the parameter maps are \'etale there. In the required jets
on the locus the identity is
\begin{equation}\label{eq:cancel}
      \Phi_V(e')^{-1} b(Y)=\Phi_V(T)^{-1}b(T,X').
\end{equation}
On the selected branch let \(H(e',T)\) be the product of the
short transports from \(T\) to \(e'\). In the same local flat
marking one has
\(\Phi_V(e')=H(e',T)\Phi_V(T)\), whereas
\(b(Y)=H(e',T)b(T,X')\) modulo the ideal generated by
\((e'_i-T_i)^{J_0+1}\). The error vanishes in the required
jets at \(e'=T\). The factors cancel in this order, also
in a noncommutative two-step quotient.

Use ordinary scalar rows with coefficients \(p_\lambda=(B_v^{-1}b)_\lambda\) and the equations
specified above. Explicitly, for each chosen equation \(F\), with \(|\alpha|<R\), the rows at
offset zero and order \(M\) are
\[
 \begin{split}
 w_{\lambda,\alpha}
     &=\sum_{|\delta|<R}[Y^\delta]\operatorname{Tay}_{<R,u}
                (Y^\alpha p_\lambda)\,w_{\varnothing,\delta},\\
 0&=\sum_{|\delta|<R}[Y^\delta]\operatorname{Tay}_{<R,u}
                (Y^\alpha F(X'))\,w_{\varnothing,\delta}.
 \end{split}
\]
Use the first set of rows once, also when the ideal is zero. Clear the fixed denominators on
whole rows. To verify the effect of these equations let \(\Lambda=P_\varnothing\). For an
analytic \(g\), the difference
\[
        g(Y)-\operatorname{Tay}_{<R,u}(g)(Y)
\]
lies in the \(R\)-th power of the diagonal ideal. Differentiating in \(u\) fewer than \(a\)
times and setting \(u=y\) leaves a germ of order at least \(R-a+1\). It is killed by
\(\Lambda\). At order zero the first equation thus says
\(P_\lambda(Y^\alpha)=\Lambda(Y^\alpha p_\lambda)\).
At every higher tested order it imposes no further condition since \(g(Y)\) is independent of
\(u\). The same calculation on the second equation gives \(\Lambda(Y^\alpha F)=0\). The
monomials span the required jets, so these conditions amount to
\[
            P_\lambda=p_\lambda\Lambda,\qquad
            \Lambda(\mathcal I_y)=0 ,
\]
where \(\mathcal I_y\) is the ideal generated by the equations in the local jet ring.
Substituting in the expression for \(c_0\) and using \(B_v(B_v^{-1}b)=b\) gives
\(\Lambda(\Phi_V(e')^{-1}b)\) modulo \(K_{V(j)}^a\). For \(d_0<a\le R\) the latter filtration
step vanishes. By \eqref{eq:cancel} the dimension of the image on \(c_0\) is at most
\begin{equation}\label{eq:jet}
                             \binom{R-a+r_{\rm use}}{r_{\rm use}}.
\end{equation}
Indeed only the jets in \(X'\) on the smooth approximation of dimension \(r_{\rm use}\) remain
in the first case. The monomial multiples of the graph equations through the indicated order
generate their ideal in the jet ring. In the auxiliary case the right side of \eqref{eq:cancel}
is pulled back from the fixed smooth locus on \(\cW\). The jet image factors through the jets
on \(\cW\) alone, so the auxiliary coordinate does not cost a dimension. For \(a>R\) the scalar
distributions are zero and \(K_{V(j)}^a=0\) by \(a>d_0\), so the image vanishes. For \(1\le
a\le d_0\) we will simply bound its dimension after projection.

\subsection{The analytic arc and its auxiliary variables}\label{sec:guarded}
To get a lower bound after projecting the solutions on the arc,
we will bound the kernel of the projection separately. The second
family of auxiliary variables below is used in that bound.

Choose an integer delay \(b_{\rm arc}\) as specified below
and put
\[
 \upsilon=t^{b_{\rm arc}},\qquad
 t_*^{b_{\rm arc}}=p,\qquad G(t)=t^{b_{\rm arc}}-p .
\]
In the base-\(p\) expansion of \(T_i(z_i)\in p\Z_p\),
replace each \(p^j\) by \(\upsilon^j\), as in
\cite[Lemma~11.1]{PS}. The resulting series \(e'_i(t)\)
has zero constant term. Use \(1+e'_i\) in the scalar
logarithms and \(e'_i\) for the path connection. This
accommodates \(T_i(z_i)=0\), gives a unit at the receiver
and has constant term one on the complex arc. Include
\(1+e'_i\ne0\) among the open conditions at the algebraic
centers. After a displacement substitute
\(e'_i=(1+e'_i)-1\) in the transport coefficients.
For degree \(l\) this integral translation costs \(O(l+1)\)
in logarithmic coefficient size and preserves jet orders.

For the independent copies of numerical coordinates use the
invertible affine recoding
\[
                 X_j\longmapsto 1+p^{c'}(X_j-X^0_j).
\]
Take the rational ambient origin \(X^0\) at the starts with
empty path values, taking rational origins also for any
additional coordinates and for the auxiliary line. To impose constant jets at all roots, use the ring
\[
 \mathcal A=\Z_p[\upsilon]/(\upsilon-p)^{J_0+1},\qquad
 \mathcal A/\upsilon\mathcal A=\Z/p^{J_0+1}\Z.
\]
Multiplication by \(\upsilon\) is injective because
\(\mathcal A\) is torsion-free over \(\Z_p\) and
\(\upsilon\) is invertible after inverting \(p\).
Its powers tend to zero by the binomial formula. Choose
\(c'\) so all recoded values are integral and congruent
to \(1\) modulo \(p^{J_0+1}\). Starting with the digit
\(1\), repeatedly subtract the representative of the
current residue in \(\{0,\ldots,p^{J_0+1}-1\}\) and divide
by \(\upsilon\). The resulting bounded integer series
represents the prescribed constant in \(\mathcal A\).
Undoing the recoding gives \(X'(t)\) with the numerical
values at each root of \(G\) and vanishing derivatives of
orders \(1,\ldots,J_0\) there. Keep the recoded variables in
all equations of growing degree.

Let \(\gamma(t,v)=(e'(t),X'(t),t,v)\) in the independent variables. Let \(b_*(t)\) be the
actual product moment of the ordinary short paths from the rational origins to \(e'(t)\). In
the sum factor take the actual invariant integrals. The rational series represent paths at the
complex origin and give the specified numerical values at the \(p\)-adic interpolation points.
The jets of \(b_*(t)\) and \(b\circ\gamma\) agree through \(J_0\) at those points by the Taylor
transport. With \(P_0(X')\) a fixed clearing denominator for \(b\), use
\[
 \begin{split}
 B&=P_0 b,\qquad
 b_{\rm corr}=\big(B+P_0(X'(t)) b_*(t)-B\circ\gamma\big)/P_0(X'),\\
 p'&=B_v^{-1}b_{\rm corr},\qquad F'=F(X')-F(X'(t))
                    \quad(F\text{ a chosen equation}).
 \end{split}
\]
Use the same denominator clearings in the ordinary and corrected rows, also after the
prescribed derivatives. The empty coefficient is still one. On the arc,
\(p'\circ\gamma=B_v^{-1}b_*\), and \(\Phi_V(e'(t))^{-1}b_*(t)\) is the flat empty column in its
own marking.

The moving graph polynomial \(F\) can have
\(F(X'(t_*))\ne0\). We use finite division as in
\cite[Proposition~11.3]{PS} and
\cite[Lemmas~4.1--4.2]{Dav}.
Passing to the recoded variables and clearing to primitive
integer coefficients increases logarithmic height by at
most a constant times the degree. The recoded series are
integral with constant term one. By Cauchy's estimate
on a fixed small complex disk the logarithmic coefficient
bound for \(F(X'(t))\) in degree \(l\) is \(k^{o(1)}+O(l)\),
with no new finite
denominators. At the roots of \(G\) its low jets through \(J_0\) have norm at most
\(\exp(-k^{1+\delta'})\) for a fixed \(\delta'>0\). Indeed the jets of the coded variables are
constant to this order and the graph polynomial vanishes at the exponentially close candidate.
An integral polynomial on the integral polydisk is nonexpanding. Hermite interpolation gives
the same estimate up to a fixed factor for the remainder in division by \(G^M\), including the
requisite smaller orders after derivatives. The reciprocal at the origin costs only \(O(l+1)\)
in log norm up to degree \(l\). Thus the remainder does not affect the coefficient estimates
through \(Ck\) for any fixed \(C\), by the reciprocal calculation in the proof of
\cite[Proposition~11.3]{PS}. The part divisible at the roots uses division from the high
degrees. At a root \(\theta\), for \(A(\theta)=0\), one has
\[
       [t^l]\frac{A(t)}{t-\theta}
                    =\sum_{h\ge0} [t^{l+1+h}]A(t)\,\theta^h.
\]
Since \(|\theta|_p<1\), a bound polynomial in \(l+2\) for the coefficient norms as supplied by
the least-common-multiple estimate below is preserved up to a constant. Divide at all roots
with multiplicities. At other finite places \(G^{-M}\) has integral coefficients at zero. For
the moment correction the vanishing of the low jets is exact. All quotients below are used in
finite coding at the origin. No value of a quotient at an interpolation root is used.

\subsubsection{Guarded rows}

Compare \cite[\S\S8.2--8.3]{ChA}. For an ordinary scalar
input \(D_w\) in the numerical rows,
both the last index and the operation order are \(M\). Let
\(Q_{\rm cl}\) bound the logarithmic degree in the clock construction of
Section~\ref{sec:scalarcode} and put \(D_g=M+Q_{\rm cl}\). The guard \(U_g\) is the line of the
top monomial in the logarithmic polynomial system of degree \(Q_{\rm cl}\) in \(1+g\), with
offset \(M\), in the marking at one. Its marker is \(m_g=200D_g+E_+\). By \cite[Lemma~12.4]{PS}
its three indices are \(M,M,D_g\). In particular
\[
         |U_g|=2(J-m_g)+2\{\eta_a M+(1-\eta_a)D_g\}.
\]
A clock monomial of degree \(j\) uses operation order
\(D_g-j\). The one guard coordinate determines every
input copy and has last active index \(M\).

For a multi-index \(\nu\) of degree \(j\) take the block of
clock polynomials through degree \(j\) with offset \(D_g-j\).
Pull back to the monomial \(Z_\xi^\nu\) by the simultaneous
arrows of \cite[Lemma~12.4]{PS}. For ordinary and guarded
columns sharing an output, including the unit columns, take
the full polynomial output of offset zero through degree
\(D_g-1\). The smaller output in Common~2 has the same degree
bound in the logarithms of \(u,B_{\rm dig}\) alone. The lifted
monomial can have degree \((D_g-j-1)+j=D_g-1\), though the
active test examines only degrees below \(M\). Separate
zero-output rows at offset \(i_0\), including scalar caps,
use the Tate shift by \(i_0\) of the system of order \(M-i_0\),
before adjoining any path factor. This preserves all marker
differences.

Write \([f]\) and \(\langle f\rangle\) for ordinary and guarded columns into the same output
modulo the output object, with all components of a vector germ on a single input. Put
\(\eta=\eta_s\) as in \cite[Proposition~9.1]{PS}.
The ordinary and guarded unit columns each have rank \(2\eta M\).
For the guard we use the separate common comparison below.
For a joint list with independent inputs on the arc the
upper bound is \(2\eta\) times the sum, for \(1\le a\le M\),
of the dimensions of the spans of the jets of order \(<a\),
by the proof of \cite[Proposition~12.5]{PS}. For the ordinary
unit and the complete monomial lists the simultaneous frames
below give equality by \cite[Lemma~12.2]{PS}.

As in \cite[\S19.2]{Dav} and \cite[\S13.1]{CMT} the ramp
is part of the jet variables, here the coordinate \(v\).
Write \(J_a(Y)\) for the local
ring truncated modulo the \(a\)-th power of its maximal ideal.
The recodings of \(e',X'\), the unchanged \(t\), and \(u=v\)
give a local change of coordinates. At the nonzero centers its
composition with the changes to logarithmic coordinates is invertible.
Adjoining the clock and digit variables injects \(J_a(Y)\) into the
ambient jet ring. Evaluation of their increments at zero gives a
retraction. In particular we take just one derivative direction for
the ramp. Any equalities among the values of distinct endpoint and
coordinate copies are imposed only at the center. Multiplication by
the common ramp unit is invertible on the jet ring even for germs
depending on \(v\).

In detail, let \(\varpi=2\pi\mathrm i\) and let \(\mathfrak m_k\)
be the common integer in the digit prescription.
In the independent log coordinates the two vector effects
on step \(a\), after ambient correction, are
\[
 \varpi^{-M}\mathfrak m_k\,v\, j_a(\mathbf f),\qquad
 \varpi^{-D_g}\mathfrak m_k\,v\,j_a(\mathbf f),
\]
where \(v\) denotes the full jet of the ramp. This follows
from \cite[(12.7)]{PS} since each clock term has total
normalizing order \((D_g-j)+j=D_g\). All columns share
the same invertible jet of \(v\), up to nonzero constant
multipliers. Their span therefore has the required dimension.

Let \(O\) be the output kernel. To match the attached
components by the unit test \([1]w=\langle1\rangle w'\)
modulo \(O\), take the vector column
\[
 E(w,w')=\big([1]w-\langle1\rangle w',
          ([f_i]w-\langle f_i\rangle w')_{i=1}^h\big)
                  \pmod{O^{h+1}},
\]
with the prescribed ordinary and guarded codes. Sums and projections here are those of
\cite[Lemma~7.7]{PS}. At each active order the two vector jets are proportional by the
common normalization within each column, including their common unit entry, so \(\rk E\le
2\eta M\) by \cite[Proposition~12.5]{PS}. Its first component \(E_1\) already has rank at
least \(2\eta M\) by restriction to the ordinary input. Hence \(\ker E\le\ker E_1\) has
equality of sizes by the column formula, and the two kernel objects agree. Pulling this
equality back along any further matching of the inputs preserves it. Thus every attached
equation holds on the unit match. Here and below these are equalities in the limiting
calculus.

For each cleared coefficient \(f\) in the ordinary numerical
rows let \(f'\) be the corresponding coefficient after the
primed replacements. Form \(q_f=(f'-f)/G(t)^M\) as a complex
germ at the arc origin. The fixed derivatives in the Taylor
coefficients have order at most \(R-1\). Thus at an interpolation
root they leave at least \(J_0+1-(R-1)>M\) orders of exact
vanishing in the moment correction, or the same range of
exponentially small jets for a graph correction. The common
clearings are identical on both sides. Apply the paired-image
argument of \cite[Lemma~5.2]{PS}, \cite[(10.1) and Lemma~10.1]{Dav}
and \cite[Lemma~13.1]{CMT}. Take all ordinary pairs
\[
             [P,G(t)^M P]\qquad (P=Y^\alpha,\ |\alpha|<M).
\]
At the common point the first entries span all \(J_a(Y)\),
and the second entries are zero in these jets since \(G(t_*)=0\).
Let \(T\) denote the image of the ordinary pairs at the receiver
and \(T'\) the enlarged image after adjoining
\(\langle q_f,G^M q_f\rangle\) on a fresh input. Both contain
\(O\oplus O\). On the arc the pairs lie in the graph of
multiplication by \(G^M\) on \(J_a(Y)\), since the corrected jets
are independent of the artificial clock and digit variables.
Writing \(d=2\eta\sum_{a=1}^M\dim_{\C}J_a(Y)\), the common first
projection and the arc upper bound at the same receiver give
\[
          d\le |T|-2|O|\le |T'|-2|O|\le d .
\]
Strict increase of size under proper inclusion yields \(T=T'\).
The common second projection of \(T\) is \(O\), hence
\(\langle G^M q_f\rangle\) has rank zero.

To compare the three expressions on a single guard, place their
operations in one output row with signs \(+,-,-\) for
\(f',f,G^M q_f\), respectively. The guard forces the three
sets of designated inputs. By the row rule the difference
column maps into this pullback and equality follows from the
common domain and vertical kernel. Its jet vanishes at every
tested order, so the column has rank zero
\cite[Proposition~12.5 and Lemma~12.6]{PS}. Consequently
\(\langle f'\rangle=\langle f\rangle\) even for different digit
expressions.

Let \(H\) be the kernel of the unit match and \(K_i\) the kernel
of the difference of the \(i\)-th attached entries. The kernel
equality for \(E\) gives \(H\le K_i\). For any map \(r\) from
a larger wire to these inputs and any object \(W\) on that wire,
\cite[Lemma~7.6]{PS} gives
\(W\wedge r^!H\le W\wedge r^!K_i\). Thus a solution of the
primed scalar rows with matched guards projects to an ordinary
solution at the receiver, also in the presence of the literal
zero-output conditions on the path systems.

\subsubsection{A second family of witnesses}

To bound the kernel of the projection onto \(c_0\), introduce
an ordinary scalar system \(A_{\rm jet}\) in two variables
\(s=(t,v)\), with unknowns \(\mu_\delta\) for \(|\delta|\le R\)
in the same domains as the \(w\)'s.
The cap on every coordinate has scalar germ \(1\) and offset
\(R\). In degree \(|\beta|=R\) impose at offset zero the row
\[
  \mu_\beta-\sum_{|\delta|<R}
       [s^\delta]\operatorname{Tay}_{<R,s_0}(s^\beta)\mu_\delta .
\]
At \(1\le a\le R\) the reverse-row calculation gives precisely
the distributions \(\mu\) of order at most \(m=R-a\) at \(s_0\),
with \(\mu_\delta=\mu(s^\delta)\). The cap forces zero at the
higher active steps. Nonpositive active steps and dormant steps
through \(M\) are free. Write \(A_{\rm jet}^0\) for the literal
restriction \(\mu_0=0\). Both sizes are common measurements
with ordinary rows independent of the candidate.

Let \(Z^{\rm base}\) consist of the vector system, the ordinary
scalar domains and all the defining equations for \(c_0,w_{\lambda,\alpha}\),
with \(c_0=0\). Replace the Taylor rows in \(p_\lambda,F\)
by the separate conditions \([1]w_{\lambda,\alpha}=0\) modulo
the output object. The latter test differs at the receiver from
setting the input wire to zero. At each positive active step
it forces all \(P_\lambda=0\), leaving the vector witnesses
with \(c_0=0\) of Section~\ref{sec:jetrows}. Its size is an
exact common measurement.

On the arc form \(Z^+\) from the vector equations,
\(A_{\rm jet}\) and the primed numerical equations. Use
guarded columns for the latter and match the units on
every \(w\). Impose the wire restrictions
\[
             c_0\in\Q\mathbf 1_{\rm arc},
             \qquad \mu_0=\aug c_0 .
\]
At degrees \(|\delta|<R\) also match each \(\mu_\delta\)
to a new guard \(\mu'_\delta\) by the unit columns. Couple
these variables to the \(w\)'s by the rows
\begin{equation}\label{eq:auxrow}
 [1]w_{\lambda,\alpha}
   =\sum_{|\delta|<R}
       \langle g_{\lambda,\alpha,\delta}\rangle \mu'_\delta,\qquad
 g_{\lambda,\alpha,\delta}(s_0)
       =[s^\delta]\operatorname{Tay}_{<R,s_0}
                 \left(\gamma(s)^\alpha p'_\lambda(\gamma(s))\right).
\end{equation}
On the arc \(p'\circ\gamma=B_v^{-1} b_*\), which expresses
these coefficients without inverting the series \(P_0(X'(t))\).

Fix \(1\le a\le R\) and any such distribution \(\mu\). Set
\[
 \Lambda(f)=\mu(f\circ\gamma),\qquad
 P_\lambda(f)=\mu((f p'_\lambda)\circ\gamma).
\]
These distributions have order at most \(m\) since composition
with \(\gamma\) preserves the powers of the maximal ideals.
We have \(P_\varnothing=\Lambda\), \(P_\lambda=p'_\lambda\Lambda\)
and \(\Lambda(F'h)=0\) for every germ \(h\), as \(F'\circ\gamma=0\).
This verifies all the primed numerical rows, including their
tested derivatives, by the diagonal-ideal calculation of
Section~\ref{sec:jetrows}. For \eqref{eq:auxrow} apply the
same calculation in \(s\) to
\(g(s)=\gamma(s)^\alpha p'_\lambda(\gamma(s))\).
After fewer than \(a\) derivatives in \(s_0\) the remainder
still has order at least \(R-a+1\) at the center, so
\(\mu\) kills it. Both effects have the common jet multiplier
\(v\), and the unit matches absorb the ratio of the two
normalizing constants in \cite[(12.7)]{PS}.

In the target, \((B_v p')\circ\gamma=b_*\) and therefore
\[
 c_0=\mu\big(\Phi_V(e'(t))^{-1} b_*(t)\big)
       =\mu(1)\mathbf 1_{\rm arc}\pmod{K_{V(j)}^a}.
\]
Use \eqref{eq:hidden} to lift to equality without changing
any \(w\). All positive-step witnesses of \(Z^{\rm base}\)
can be added. For \(a>R\) retain these witnesses alone.

Let \(N_g\) be the total number of added guard coordinates.
At a receiver, with \(|\cdot|\) denoting length, the following
upper bound will be proved in the size calculation below.
\begin{equation}\label{eq:kernelbound}
 |Z^+|_{c_0=0}\ \le\
 |A_{\rm jet}^0|+|Z^{\rm base}|+
                      N_g(|U_g|-2\eta M).
\end{equation}
Here the left side denotes the length of the restriction.

\subsection{Scales and arithmetic preparation}\label{sec:compare}
For \cite[Theorem~8.1 and Propositions~8.2, 8.5, 8.6]{PS}
fix the ranges of the two scale exponents before \(R,j,D\).
With the \(\gamma\)
of \cite[Proposition~6.1]{PS}, take
\(k\asymp K_{\rm ap}^{1-\gamma/4}\), \(\alpha=1-\gamma/4\),
\(\delta=\gamma/8\) and
\(0<a_-<a_+<\min(1-\alpha,\delta)/100\). The inequalities
\((1-\gamma/4)\alpha>1-\gamma\) and
\((1-\gamma/4)(1+\delta)<1\) absorb the subpower losses. The height and proximity
bounds are
\[
          1+\operatorname{ht}(b')+\log k\le \rho k^\alpha,\qquad
         \|b'-\mathbf x\|_p\le \exp(-k^{1+\delta})
\]
for the candidates \(b'\) at the designated embeddings, with the sampling factor \(\rho\) of
\cite[\S6.4]{PS}. We denote by \(\mathcal D_1=k^{C'\epsilon+o(1)}/\rho\) and \(\mathcal
D_2=[E_0:\Q]=k^{o(1)}\) the two bounds for conditioning in \cite[Proposition~6.5]{PS}. The
first is used for candidate-dependent tests. The second is for tests independent of the
candidate and sheet, with a vanishing additive error. Here \(\rho\) denotes a sampling
parameter and is unrelated to the number of visible letters used in the preceding flag
calculation. Reserve strict margins for fixed rescalings. The active proportion in the flag
calculation is bounded below independently of the later ranks. After the orders and the list of
curves are fixed take \(\epsilon\) small enough that every frame-count loss \(k^{C\epsilon}\)
fits these margins.

More precisely, let \(a_-\le a_{\rm sc}\le a_+\) and \(1-3a_+\le s_{\rm sc}\le1-2a_+\) be the
two scale exponents of the comparison. The first is different from the integer step \(a\) in
the flags. For replica and cloud sizes \(n_*,B_{\rm cl}\) use
\[
  R_*=k\sqrt{\log k},\qquad
  \lambda=(n_*B_{\rm cl})^{-1/2},\qquad
  \lambda_p=k^{a_{\rm sc}}\lambda .
\]
We specify the centers separately, following \cite[\S\S10.3 and 12.1]{PS}.
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item At infinity take \(-\log|v|=k^{s_{\rm sc}}\) throughout. In \emph{both common
comparisons} take \(t=t_*\) under the chosen embedding. In Common~1 center \(X'\) at the
candidate and \(e'_i\) at its \(T_i\)-coordinate.
\item Only on the archimedean arc set \(-\log|t|=c_* k^{a_{\rm sc}}\), where
\(0<c_*<-\log|t_*|_p\). Add separate errors to the truncated series for the endpoint and the
independent coordinate copies.
\item At the receiver use \(t=t_*\) in all three comparisons and choose the errors so that the
arc and common centers coincide in the shared coordinates.
\end{itemize}
Use \(1+e'_i\) and the recoded copies of \(X'_j\) as torus
coordinates. Evaluate the clocks at \(\xi_d=1-t^d\) and the
digit variable at one fixed integer at least two prime to
\(p\). These are evaluations of centers. The jets use independent
variables \(e',X',t,v\), with one logarithmic coordinate for the ramp \(v\). In particular
\(G^M\) vanishes to order at least \(M\) at the common center, whereas \(G(0)=-p\) permits
division at the arc origin. Choose the guard depth \(k^{a_{\rm sc}}H_k\) with
\[
 H_k=(1+[E_0:\Q])^2\exp(\sqrt{\log k}),
\]
using the field before adjoining the moving frames. Then \(H_k=k^{o(1)}\)
and \([E_0:\Q](1+\log k)^C/H_k\to0\) for every fixed \(C\).
The errors and the separate deep starting ramp
\(u_0\) have depths given by sufficiently large fixed multiples
of \(k\). All displacements of the path endpoints use the final
\(v\) of depth \(k^{s_{\rm sc}}\). The endpoints stay fixed
during the scalar ramp. Use the same roots and errors wherever
the corresponding variables are shared.

A pure translation between equal or very close logarithmic
endpoints can be factored through a fixed separated intermediate
value, as in \cite[proof of Proposition~10.4]{PS}. Choose, for
example, an integer \(c>1\) prime to \(p\), different from the
digit value and all fixed or numerical endpoints of these
logarithmic motions. At the retained complex embeddings separation
from a varying algebraic endpoint follows by applying the same
height bound to its difference from \(c\), and on the arc the
series units tend to one. Use the same intermediate root throughout
each shared calculation. This also treats a translated torus
coordinate \(1+e'_i\) identically equal to one.

Use additive rounding of the path markers. For integer \(w\) set
\[
        d_k(w/2)=-w\lfloor(\log_2 k)/2\rfloor .
\]
To extend the integer-marker convention in
\cite[Proposition~9.1]{PS} to half-integers, observe that for
\(m=w/2\) in a fixed bounded range,
\[
       -d_k(m)\frac{\log 2}{\log k}=m+O(1/\log k),\qquad
       2^{d_k(m)-d_k(m')} \asymp k^{m'-m}.
\]
The first estimate puts the reference step at the prescribed limiting position and keeps the
shifts of the preimage bands bounded in position units. For the second, a filtration-preserving
entry from \(m\) to \(m'\) has \(m'\le m\). Thus conjugating the associated shear by the
diagonal change to moving coordinates preserves the subpower bound. The same argument applies
to the weight-adapted changes to sublattices of subpower index used for residues. The stability
estimates absorb the polynomial cost of the diagonal change. The flag indices on the Hodge grid
itself remain integral. Finally \(d_k(m+m')=d_k(m)+d_k(m')\), so tensor products and uniform
shifts on a path copy are exact at the digit level. The latter shifts commute with the full
arithmetic action on that copy.

\subsubsection{The fixed fibers and their arithmetic labels}
At the distinct ordinary endpoints of Section~\ref{sec:seeds}
apply \cite[Lemma~8.1 and Proposition~8.2]{MP} to the full
cohomological presentation with its fixed Tate shifts,
as in \cite[\S16.1]{CMT}.
This gives the one-variable polarized weight-zero block with its generating sections and an
arithmetic pair \(U_0\subset U_1\) in its limiting fiber. Each is a sub-mixed Hodge structure
and inertia acts trivially on \(U_1/U_0\). The isomorphism from this quotient to the path
module is compatible with the full arithmetic dyadic representation. Use the saturated lattices
of this pair. We take rational images and saturated lattices before
reducing modulo any power of two. To pass to the group-ring lattice
use the isogeny construction of \cite[\S\S5.2b and~8.4]{MP}. For the
comparison isomorphism \(\varphi\) of rational fibers take a common
nonzero integer \(d\) so that \(f=d\varphi\) maps the first lattice
into the second. Take the product with a cold anchor on the target
wires and the quotient residue along \([f,1]\). The band map induced by \(f\) alone
has kernel and cokernel of bounded order, by the
fixed elementary divisors in the two copies. It preserves weights and
identifies the Hodge flags after extension to \(\C\). The arrow
and equality of sizes give precisely the target object, first on a
large band and then on every graded band by additivity. The cleared
map intertwines the arithmetic actions. This argument allows different
elementary divisors, including even ones. All subsequent path gates
use the actual integral path lattice.

Write \(L\) for the target lattice and \(A_i\) for the saturated
lattice of \(U_i\). On wires the two operations together are the
residue of the product with the cold target along
\[
  \ker q\ \subset\ A_1\oplus L,\qquad
  q(a,b)=f(a\bmod A_0)+b .
\]
The map \(q\) is split surjective on lattices, so this description
commutes with reduction at every level. On labels use the dual
chain. Choose the same marked path lattice for all the twists,
using a common compatible generator of the Tate modules. In a
copy of index \(i\) a change \(S\) on the path lattice and a change
\(\chi\) of the Tate generator act on the wires by
\(\chi^{-i}S\). This identity uses the whole quotient.

Choose one grid range covering the pure blocks and all the
quotients. The even integer in \cite[Lemma~8.1]{MP} is the
dimension of an auxiliary variety. The moving frame of
\cite[\S5.2a]{MP} uses a multiplier comparable to \(k^{-m/2}\)
at every integral weight \(m\). For the twist by \(\Q(-i)\)
take \(m=w+2i\), also for odd \(w\). The equal-flag construction
of \cite[proof of Proposition~9.1]{PS} recombines to the same
unsplit Hodge assignment as \cite[\S9.3b]{MP}.

The geometric part of \cite[Theorem~5.4 and \S9.3]{MP} applies to this pair and gives the
limiting Hodge flag with its natural weights at cusp radius \(\exp(-C_{\rm cusp}k)\), uniformly
over phases and continuations. In a copy with scalar index \(i\) the natural markers \(i+w/2\)
must be moved to \(200i+w/2\), with the additional \(E_+\) on an input. Translate the preimage
band by the difference of the desired and natural digit shifts and then relabel, as in the
proof of \cite[Proposition~9.2]{PS}. That difference is independent of \(w\). The relabeling
commutes with the entire arithmetic change of basis.

Use \cite[Proposition~10.4, Lemma~11.1 and the final paragraph of \S11.7]{MP} for the finite
expressions. The additional disk can be constant with value the capped representative of the
preceding residue. Its base has bounded height, the fraction of embeddings extending the chosen
embedding of the fixed field is fixed and positive, and its oscillation is zero. For instance
take the exponent of the disk radius strictly between \(7/10\) and \(1\) and the height
exponent positive and smaller than twice that exponent minus one. At each fixed accuracy the
constant-disk assertion before clipping therefore gives a single representative for all points
of the phase net, with a common passive factor. Additional finite simultaneous tests are
allowed there. As in the proof of \cite[Proposition~9.2]{PS}, take a net with mesh small enough
for the uniform continuity of \cite[Lemma~11.3]{MP}, recover the block seeds before taking the
residue and use the same representative also when passing from the net to the actual phases.
This gives the root mean square approximation required by \cite[Proposition~8.6]{PS}. These
preparations are fixed before sampling candidates and moving frames.

In this constant-disk argument pull all the data back from the point, including the frames,
auxiliary sections and vertices. The matrices in
\cite[\S11.1]{MP} are then independent of the additional disk
variable. The only seed variable is the private cusp parameter.
The packet at infinity consists of all lifts of the fixed
ground-field embedding. The higher Puiseux markings impose no
further condition on this packet.

Write \(D_*\) for the number of modes of the motion under
consideration. The seed, endpoint and scalar motions have
separate mode spaces. For a seed use a dyadic count with \(\lambda D_*\asymp\theta_{\rm
seed}\sqrt{\log k}\), where the dyadic amplitude tends to zero sufficiently slowly. The
matrices are products of determinant-one shears and signed permutations. By
\cite[Proposition~11.2 and \S11.2]{MP}, the mesh has logarithmic denominator \(O(1+\log k)\),
pole orders are \(O(D_*)+O_k(1)\) and the weighted slope sum is \(O(1+\log k)\), with this
bound also at the individual places over \(p\). Thus the normalized pole term of
\cite[(8.2)]{PS} is bounded. At the fixed centers the normalized error in \cite[(8.3)]{PS} is
\(O((1+\log k)/k)+o_{B_{\rm cl}}(1)\). It satisfies even the first common conditioning bound.

The subsequent endpoint motions and scalar transports are together a bounded composition
constituting a single final gate in the sense of \cite[\S8.1]{PS}. No geodesic interpolation is
interposed between them. For a product take the sums of the offsets and pole bounds and the
maximum of the coefficient slopes. The archimedean convolution on the root mesh adds a bounded
slope and an offset depending only on the fixed mesh at \(k\), as in the calculation preceding
\cite[Theorem~8.1]{PS}. Thus it suffices to check the separate factors. In particular the
arc-dependent endpoint motions are not seed preparations.

\subsection{Scalar coding with growing degrees}\label{sec:scalarcode}
We adapt the scalar prescriptions in
\cite[\S14.2]{Dav} and \cite[\S\S15.4--15.5]{CMT}.
For the abelian case see \cite[\S11.2]{ChA}.
In the finite algebra basis on the terminal direct image the
connection matrix has entries in \(\Q[e',1/P(e')]\) for a
fixed polynomial \(P\) invertible at the chosen centers. In
the initial variable use the ordinary branch at the rational start. In the coefficient of
\(v^l\) a fixed-order derivative of a transport, its inverse, or the displaced frame change has
denominator dividing \(P(e')^{C(l+1)}\) times an integer of log size \(O((l+1)\log(l+2))\). One
can take a common integer for all orders up to \(l\) with this bound. To see this, generate
derivatives by the recurrence obtained by differentiating the rational connection, with
factorial denominators for divided derivatives. After clearing the indicated power of \(P\),
each recursion multiplies the coefficient norm by at most a fixed polynomial in the order and
adds bounded degree. The initial algebraic series have at most geometric denominators. Products
of a fixed number of these series, and the polynomial inverse of the triangular \(B_v\),
preserve the bounds with larger constants.

Truncate at \(K_0=\lceil k^{4a_+}\rceil\). The tail at \(|v|=\exp(-k^{s_{\rm sc}})\), even
after the fixed differentiations, is \(O(\exp(-K_0 k^{s_{\rm sc}}/2))\). Indeed the inverse
radii at the retained common centers cost at most \(\exp(o(k^{s_{\rm sc}}))\) by the distance
estimates below. At the arc origin all centers are ordinary. Clear the vector rows after
truncation by the common integer and power of \(P\), with degree \(O(K_0)\) and log coefficient
bound \(O(K_0\log(2K_0))\). For the numerical rows the powers of \(P_0\) needed to clear
denominators after differentiation are fixed independently of \(K_0\). All multipliers are
units in the complex jet rings. The same clearings are used for the associated paired rows.

At length \(l\) the coefficient of degree \(j_1\) of an ordinary path integral has denominator
dividing \(\operatorname{lcm}(1,\ldots,j_1)^l\) after the fixed scaling. Multiply by integral
series and integrate once for the induction. Products use the sum of the exponents.
Substitution of bounded integral digits of zero constant term preserves divisibility, and all
series have positive complex radius. For the graph polynomials we substitute the independent
recoded series with integral coefficients, even when the degrees grow. Thus they add no new
finite denominators. No period matrix occurs as a scalar coefficient.

For \cite[Proposition~11.8]{PS} choose \(\sigma=a_-/4\)
and fix an exponent \(C\) in the denominator bound large
enough for all fixed products. Use the corresponding
\(b_{\min}\), then choose \(b_{\rm arc}\ge b_{\min}+C_0+1\),
where \(C_0\) bounds the number of derivatives of the free
arc series. At degree \(j_1\) in \(t\) only coefficients
through degree \(\lfloor(j_1+C_0)/b_{\rm arc}\rfloor\)
in \(\upsilon\) can occur. This bound is at most \(j_1\)
and is below \(q'\) when \(j_1<b_{\min}q'\). A primitive
of an integral series has no \(q'\)-denominator below
degree \(q'\) in \(\upsilon\), and \(G^{-M}\) is integral
away from \(p\). After the finite \(p\)-clearing below
and clearing fixed constants, this gives the required
bounds at every prime \(q'\),
\[
       v_{q'}(a_{j_1})\ge -C\lfloor\log_{q'}\max(1,j_1)\rfloor,
       \qquad v_{q'}(a_{j_1})\ge0\quad(j_1<b_{\min}q').
\]
These statements concern the free \(t\)-coefficients through the coding cutoff. They hold
separately for each monomial in the other variables. The exponent \(C\) is fixed before the
delay. The independent-clock correction of \cite[proof of Corollary~11.9]{PS} is applied to
this finite series, through the fixed order \(M\). It replaces each clock logarithm on the
graph by its Taylor expression in the independent clock variables to that order, with the same
fixed denominator allowances.

The delay \(b_{\rm arc}\) is independent of the multiple
of the auxiliary sum point in Section~\ref{sec:const}.
Fix the curves, their ordinary frames and the numerical
tuple, then the two scale intervals. At fixed \(R\) take
\(j,D,M,J_0\) and the finite displacements. The moment
degrees bound the number of primitive factors in products
of free series, and the growing equations use only integral
recoded digits. This fixes \(C\), hence the clocks,
\(Q_{\rm cl}\) and \(D_g\). Choose the delay after the
differentiation orders and clock threshold, then adjoin
\(t_*\) to the fixed comparison field for this order.

\smallskip\noindent\emph{One multiplier for all columns.}
The displaced vector rows allow larger exponents than \cite[(10.4)]{PS}. We therefore apply the
digit identity of \cite[Lemma~11.5]{PS} directly. Truncate the free \(t\)-coefficients through
degree \(\lfloor k\rfloor\) for coding and the analytic substitutions through degree \(\lfloor
k^2\rfloor\) for the physical endpoints. Before the clock step multiply through by a common
power \(p^{O(1+\log k)}\) to make the relevant free coefficients through degree \(k+O(1)\)
integral at \(p\). This costs \(O(1+\log k)\) in log height and leaves the valuations at other
finite primes unchanged.

Only the guarded corrections and auxiliary guarded rows need the
clock construction. Indeed the ordinary equations involve the
independent center variables before substitution on the arc.
After the displacement truncation and row clearings these are
polynomials, including the ordinary monomials and their
\(G^M\)-multiples. Substitution of the arc in their torus
coordinates takes place only in the physical evaluations.

In particular if a prescribed numerical equation requires
a denominator, its ordinary and guarded versions are defined
using the same polynomial clearing on the whole row.
The removal of this unit belongs to the jet calculation at
infinity. At a receiver the compared rows remain cleared.
The separate unit matches use the code for \(1\) throughout.

Choose a single integer \(L_k\) absorbing the fixed
denominators, the initial and displacement denominators through
\(K_0\), and the preceding \(p\)-power, with
\(\log L_k=O(K_0\log(2K_0)+\log(2k))+k^{o(1)}\).
Use it also on entries not requiring these clearings. The
clock construction for the free coefficients then allows
\(h_0=O(K_0\log(2K_0)+\log(2k))+k^{o(1)}\), \(h_1=O(1)\)
in \cite[Proposition~11.8]{PS}, uniformly for the separate
monomials. Here the fixed-radius estimate for the free series
and division by \(G^M\) contribute at most linearly in the
free degree to the log bound. On the circle
\(|t|=\exp(-c_*k^{a_{\rm sc}}/2)\), the log bound in the
proof of \cite[Corollary~11.9]{PS} becomes \(h_0+O(k^{a_-/4})\).
Hence at the arc radius the differentiated Taylor tail is bounded
by \(\exp(h_0+O(k^{a_-/4})-c_*k^{1+a_{\rm sc}}/4)\).
Use the branches of the clock logarithms based at one. The corrected
clock logarithm differs from \(\log(1-t^d)\) by a multiple of
\((\xi_d-(1-t^d))^{M+1}\), so this estimate holds for the required
independent jets after summing the clock terms.

Clear the clock polynomials by \((M!)^{Q_{\rm cl}}D_k^{\rm cl}\)
from that corollary, with the same integer on all entries without
clocks. Denote the universal integer in the digit lemma by \(U\), take \(r_{\max}=D_g\) and multiply
its output coefficients by \(D_g!\) for the integral lattice
condition. Thus the common multiplier apart from \(u\) and the
Tate normalization can be taken to be
\[
       D_g!\, U\, L_k (M!)^{Q_{\rm cl}}D_k^{\rm cl}.
\]
All factors are chosen before sampling. In particular the digit
expression for the unit is fixed independently of the candidate
and marking. Its occurrence in the smaller output uses only
\(u,B_{\rm dig}\). The logarithm of the common multiplier is
\[
       O(K_0\log(2K_0)+k^{a_-/4}+\log k)+k^{o(1)}
                        =o(k^{5a_+}).
\]
The subpower term includes the logarithmic heights of the integer sheet equations.

\smallskip\noindent\emph{Degrees after coding.}
Use \(u=v\) and denote the digit variable by \(B_{\rm dig}\).
A coded term is a polylogarithm of a monomial
\[
      u^l B_{\rm dig}^{r} X^\mu(1+e')^{\mu'}t^j \xi^\nu
\]
in normalized coordinates with \(l\ge1,\ j\ge0\), and
\[
 \begin{split}
   |\mu|+|\mu'|+|\nu|&\ll l k^{4a_++o(1)},\\
   |r|&\ll l k^{6a_+}+j k^{a_-/2},\\
   j&\ll l k^{4a_++o(1)}\qquad\text{in common expressions}.
 \end{split}
\]
To verify these bounds, consider a term of ramp degree \(l_0\)
and \(t\)-degree \(j_0\) before the digit operation. For the
\(i\)-th part of \cite[Lemma~11.5]{PS},
\[
 l=i(l_0+1),\qquad j=i j_0,\qquad 1\le i\le K_0 .
\]
The endpoint and clock exponents are multiplied by \(i\le l\).
Their initial absolute values are \(O(K_0)+k^{o(1)}\) after
clearing. The same estimate applies to \(j_0\) in both common
calculations. On the arc use instead the digit bound
\[
  |r|\ll i\big(K_0\log(2K_0)+k^{a_-/4}
                    +k^{o(1)}+j_0 k^{a_-/3}\big).
\]
This proves the asserted estimates in both settings. The number of terms, the exponents and
the absolute values of the resulting integer coefficients
are polynomially bounded in \(k\). The numbers of input and output coordinates
are fixed. All operations on one input belong to one gate.

With these exponents the common estimates for slopes and
the corresponding offsets in \cite[(10.5) and proof of Lemma~10.3]{PS}
use the bound
\[
    H(u)+H(u_0)\ll (1+\mathrm{ht}(b')) k^{4a_++o(1)}
                         +k^{6a_+}+O(\log k),
\]
where \(H\) is the weighted sum of coefficient slopes.
On the arc \(j/l\) can grow. Let \(N\) denote the dyadic
root denominator. A term of order \(h\) in the root of
the argument has factors \(u^{lh/N}t^{jh/N} B_{\rm dig}^{rh/N}\). Hence
\[
   |r|h/N\ll (lh/N)k^{6a_+}+(jh/N)k^{a_-/2}.
\]
Charge the first term to the ramp and the second to \(t\). This uses \(j\ge0\) after collecting
all powers. On a fixed small complex polydisk the series units stay within distance \(1/2\) of
one. Their powers cost \(O((lh/N)k^{4a_++o(1)})\) in log norm, which the first allowance
absorbs. At finite places the binomial estimate depends only on the dyadic denominator of the
exponent. The slopes at \(p\) remain zero by integrality and \(p\nmid NB_{\rm dig}\). This
proves the bounds of \cite[(10.6)]{PS} for the enlarged exponent range. The conditioning
bound for Common 1 is at most
\[
             k^{\alpha-1+10a_++C_2\epsilon+o(1)}=o(1)
\]
using the height and proximity bounds above and \(a_{\rm sc}-s_{\rm sc}\le4a_+-1\).
The guard in Common~2 requires only the fixed unit, and the
factor \(H_k\) absorbs \(\mathcal D_2\). For the scalar gates take
\(\lambda D_*\asymp R_* k^{-9}\) and hole radius \(\exp(-k^4)\)
as in \cite[(9.13)]{PS}. At the retained archimedean places
the absolute log moduli of the nonzero algebraic coordinates
are at most \(k^{\alpha+10a_++o(1)}\), by Markov's inequality
applied to their heights. Consequently the cost in log modulus
from the endpoint powers is at most
\(l k^{\alpha+14a_++o(1)}=o(l k^{s_{\rm sc}})\). On the
arc \(-c_*j k^{a_{\rm sc}}\) absorbs the contribution of
\(j k^{a_-/2}\) from the digit base. The resulting arguments
have modulus at most \(\exp(-l k^{s_{\rm sc}}/2)\). At the
starting ramp replace \(k^{s_{\rm sc}}\) here by its greater
depth.

For the preceding estimate on Common 1, \(k^{a_{\rm sc}-s_{\rm sc}}\le k^{-1+4a_+}\) and
\((1+\mathrm{ht}(b'))/\rho\ll k^\alpha\). The height term
thus contributes at most \(k^{\alpha-1+8a_++C_2\epsilon+o(1)}\)
and the digit term at most \(k^{\alpha-1+10a_++C_2\epsilon+o(1)}\).
The \(t\)-slope on the arc loses at most
\(O(k^{-a_-/2})\) after division by its depth.

For the coefficients in the gate and its inverse there is no
factor equal to the number of occurrences in front of a
slope. At a finite place, add degrees and take the maximum
of local slopes in the product. At infinity use one smaller
polydisk for the entire product as in \cite[Lemma~10.3]{PS}.
Its fixed-\(k\) bound contributes to the offset, before
multiplication by a factor tending to zero in the cloud limit.
Taylor expansion in the relative ramp variable is applied once
to the product. In particular its binomial factor uses the
\emph{total} ramp degree. Reexpansion involves the ratio of
the two nonzero ramp endpoints to powers of modulus \(<D_*\)
and an absolute coefficient sum bounded by \(4^{D_*}\).
Interchanging the endpoints gives the inverse estimate. These
bounds introduce no reciprocal of the distance between the
two endpoints. For the separate estimates of transport across
two disks we still use separated endpoints.

Here the ramp is also one of the jet coordinates. For an integer coefficient \(a_0\) and an
operation of order \(r_0\) apply \cite[Lemma~11.5]{PS} with \(T=u^{1+l_0}m\), where \(m\) omits
the ramp and the digit variable. The coded sum is congruent to \(U a_0 T\) modulo
\[
                  (T^{K_0+1},(B_{\rm dig}-b_{\rm dig})^{r_0}),
\]
where \(U\) is common to all the coefficients and \(b_{\rm dig}\) denotes the chosen digit
value. Since \(T\) is independent of \(B_{\rm dig}\), all mixed derivatives of total order
below \(r_0\) annihilate the second error at this value. Specializing \(u=v\) leaves the first
error of ramp order at least \(K_0+1\). In fact a term with polylogarithm summation index \(d\)
and digit multiplier \(i\) in the tail has \(id>K_0\). Fixed logarithmic derivatives cost at
most \(k^{O(1)}(1+d)^{O(1)}\), so the geometric bound for the tail is \(O(\exp(-K_0 k^{s_{\rm
sc}}/3))\).
Since \(4a_++s_{\rm sc}>1\), the tails permit ambient
correction by \cite[Lemma~12.1 and Proposition~12.5]{PS}.
Cancel the shared integer and the ramp jet in the local rings
before testing individual components.

For the replacement of jets, first take the fixed derivatives
defining the rows in the independent variables. Truncate the
displacements with these derivatives
included and clear each entire row. At the common center a power \(P^{O(K_0)}\) and its inverse
have log norm at most \(k^{\alpha+14a_++o(1)}\) on the required jets. At the arc origin \(P\)
and \(P_0\) are nonzero by the choice of the two charts. Even after the changes to logarithmic
coordinates the extra log cost is \(O(k^{s_{\rm sc}})=o(k)\). On the arc the independent
variables are centered at the exact graph for the flag calculation. Indeed the errors of the
centers are \(O(\exp(-Ck))\), with \(C\) chosen after the fixed orders. On a fixed smaller
polydisk the extra log cost from the graph polynomials is \(k^{o(1)}\). The bounds for the
displacements and for the digit truncation above therefore leave any required fixed exponential
accuracy.

Correct in the ambient extension in flat coordinates. For an input of scalar index \(i\) and an
output of offset \(i_0\), correct the terms of degree below \(i-i_0\). Indeed on tensoring with
a path word of Hodge index \(-\rho\), the two indices become \(i-\rho\) and \(i_0+l-\rho\) for
an output term of degree \(l\). The remaining terms already belong to the required step. In
particular the cutoff for a vector row is \(M-i_0\). For a guard, it is the sum of the errors
on the diagonal that must be corrected. Include the block of clock degree zero even if its
multiplier is zero. Its designated monomial is \(1\), so one can put the entire correction of
degrees below \(M\) on this lift, leaving its higher coefficients unchanged. On the active
factor the guard input vanishes above step \(M\). This is the construction in the
independent-input part of the proof of \cite[Proposition~12.5]{PS}.
The changes of the ambient projections lie within the tolerance
of \cite[Proposition~9.1(2)]{PS}. Apply stability at this
stage and then impose the unchanged rational wire equations,
including the diagonals.

Apply \cite[Proposition~10.4 and \S12.4]{PS} to the scalar
translations, shears and output projections. Translation of
polynomials in \(u,B_{\rm dig}\) logarithms preserves that
space upon adjoining the other variables. A guarded term of
clock degree \(j\) combines \(j\) normalized logarithms with
operation order \(D_g-j\), giving Tate exponent \(D_g\)
throughout. The fixed unit code uses just \(j=0\). For a
path row the same scalar operations act on every path coordinate,
with both endpoints held fixed at the final values. Take \(u=v\)
in the functions so obtained. An adjacent scalar lowering
has marker drop \(200\), increased by \(E_+\) across the
input--output boundary. The following estimate fixes \(E_+\)
after the polynomial bounds of the coding.
To check the total energy, take \(q\ge1\) so that the number
of punctures and the sum of absolute coefficients of the
logarithmic differentials in \cite[Lemma~9.5]{PS} are bounded
by \(k^q\). Each occurrence contributes at most its ramp
degree in roots and fixed-degree polynomials in its integral
data as coefficients. This bound is independent of the band.
Using the cutoff of that lemma with \(H=k^{q+50}\) bounds
the extra contribution in its energy-density integral by
\[
 O\big(k^{-50}+
 k^{-400-2E_++2q}(1+k^3+k^{q+50})\big).
\]
Thus we can take \(E_+\ge 2q+1\), enlarged also for the
endpoint norms. The maximum of the chordal depths in that
cutoff allows coincident or arbitrarily close punctures.
This count is made on the base of the scalar motion.
The cover degree is divided out, and tensoring with a
fixed path space adds only a bounded multiplicity.

For the tensor construction, compare \cite[\S17.2]{CMT}.
Use a direct sum of copies of the fixed path lattice, one
per scalar monomial, with Tate index \(i\) on a summand of
scalar index \(i\). The initial
arithmetic preparations are those of
Section~\ref{sec:compare} on these twists, with the prescribed
marker displacements. Apply the two endpoint motions to the
summands at each displacement, retaining their mode factors
separately. In this description a pure endpoint change is
\(1\otimes h\). Use one endpoint marking for all these
copies. Next perform the successive logarithmic transports
from the split system and the extension transport from the deep
ramp on the whole lattice, by the integral operators
\(g\otimes 1\) below. At the deep ramp the passage from the
split to the extension flag costs at most
\(k^{O(1)}\exp(-C_{\rm deep} k/2)\) on the active input,
by \cite[proof of Proposition~10.4]{PS} in the bounded moving
path frame. The two less sensitive flags admit the same
replacement. These are successive end gates, with identities
on earlier modes. There are no interpolations between motions.

For changes of coordinates, the cyclotomic part acts on the
summand of scalar index \(i\) by \(\chi^{-i}\). This is the
scalar marking in \cite[Lemma~10.1]{PS}, already present on
the twisted path copies. It conjugates the scalar translations
and shears as in that lemma. The separate path change commutes
with them. At each intermediate endpoint the changes act
on the full lattice. At the split end the registers are
products for direct sums of lattices.

During the scalar transport keep the endpoint frame \(B\) of the path factor fixed and
write \(A\) for the moving scalar frame. Additive rounding gives the moving dilation
\(D_{\rm sc}\otimes D_E\). Thus
\[
  (A\otimes B)^{-1}d(A\otimes B)=(A^{-1}dA)\otimes\id_E .
\]
The same identity holds after simultaneous conjugation by the dilations. Each adjacent
scalar lowering therefore connects adjacent indices with the same marker difference, once
for each path basis vector. The endpoint bounds for \(D_E^{-1}BD_E\) and its inverse are
uniform by the separate endpoint estimate. This use of a complex frame estimates energy
only. The finite gate uses the actual permutation for \(g\otimes\id_E\) in the integral
path lattice and does not split that lattice into Hodge summands. Hence \cite[Lemma~9.5 and
Proposition~9.6]{PS} give the energy and Taylor
estimates for this motion. For calibration take each integral translation
and shear \(g\) of the scalar system to
\(g\otimes\id_E\) on the lattice with path factor \(E\), and use its actual contragredient
permutation on the enlarged label register in \cite[Lemmas~10.1--10.3]{PS}. These operators
still have orders dividing the same level, satisfy the same conjugation identities and commute
with simultaneous changes of the path basis. The shear matrices have the same polynomial degree
in the sheet index, entry by entry. Thus the cyclic-difference estimate on every shear
character and the bounds for the Fourier projectors are unchanged. This constructs the frame
directly in the enlarged permutation representation. Explicitly, if \(T\) is one such lattice
operator and \(\Pi\) the permutation on the dual labels for \(T\otimes\id_E\) at level \(N\),
the projector for character \(j\) is
\[
              \frac{1}{N}\sum_{h=0}^{N-1}\zeta_N^{-jh}\Pi^h .
\]
It has the same denominator bound regardless of the orbit sizes. In the commuting shear group
the entries add under composition. Thus taking the \((d+1)\)-st difference of a shear of degree
at most \(d\) gives the identity at this level. On each character the corresponding difference
of the exponents is integral, exactly the hypothesis of \cite[Lemma~10.2]{PS}. This argument
also covers characters of order strictly smaller than \(N\).

\smallskip\noindent\emph{Output kernels.}
For ordinary and guarded scalar columns we use the output
reading of \cite[Proposition~10.4]{PS} and
\cite[Proposition~19.1 and Lemma~19.2]{Dav}.
Let \(S\) be the split preparation at the deep
starting ramp, \(T\) the last scalar gate and \(R'\) the reading of the output subgroup at
a fixed positive integer time. Include the comparisons of \((S,R'),(TS,R'),(TR',R')\) with
matching registers and origins on all auxiliary slots of
\(R'\). Translations and shears preserve the output subgroup.
The displacement of the reading tends to zero at infinity by
the preserved-partition argument, and hence also at the receiver.
Locally centering \(T\) after evaluation changes the operands
by \(o(1)\), by \cite[(8.5) and proof of Proposition~10.4]{PS}.
For the centered gate \(\widehat T\) we use
\[
 \big|d(\widehat T S,R')-d(S,R')\big|
               \le d(\widehat T R',R').
\]
The right side tends to zero. This argument takes place before
removing the auxiliary slots. Thus even on the arc the restriction
of the extension to zero input has the split output size. It
contains the output by the specialized inclusion, so equals it.
Conservation of the full size and the input projection arrow now
give the entire input as image.

More explicitly, use \cite[Corollary~7.9]{PS} after
the support step in Section~\ref{sec:markings}. In the
three pairs just tested use the same formula for \(S\),
with the log transports of the split factors on disjoint
modes. Only the unused mode for \(T\) is added at its origin.
After the distance comparison remove the auxiliary factors.
The product of the split factors has the output size at
input zero. The centered monomial bases exhibit the same
indices and markers for the initial and final outputs, so
their sizes agree.

For several scalar outputs on one input the maps
forgetting all but one output preserve the lift flags.
They thus give an inclusion in the fiber product of the
individual extensions. Both sides have the size of the
input plus the sum of the output sizes. For several inputs
on one output, insertion of an individual extension with
the other inputs zero and addition give an image in the
joint extension. Its projection fills the input product
and it contains the whole vertical output. Equality again
follows by size. The diagonal and signed restrictions used
in Section~\ref{sec:guarded} are taken after these operations.

For a path-valued row take the restriction of the entire
prepared extension to literal zero output and measure it
as a subgroup of the full product. Its scalar permutations
come from \(g\otimes\id_E\) and commute with the simultaneous
endpoint changes \(\id\otimes h\). These changes preserve
the zero-output condition, all repeated input copies and
their augmentations.

For common unit and monomial tests the jet multiplier \(v\)
is invertible. The change to centered logarithms and its
inverse cost bounded powers of \(v,v^{-1}\) and translations
at fixed order, hence have norms \(\exp(O(k^{s_{\rm sc}}))\)
in the active frame. Monomials of degree below \(M\) give the
translated Taylor basis. Their \(G^M\)-multiples vanish in
every tested common jet.

The guard unit uses two common comparisons, as in
\cite[proof of Proposition~12.5]{PS}. Let
\(\Gamma'\subset\Gamma\) be the output wires for \(u,B_{\rm dig}\)
alone and for the full set of variables, respectively. In
Common~2 use the \(\nu=0\) block of offset \(D_g\) and the
candidate-independent unit code on \(\Gamma'\). On the
zero-output line the constant effect
\(\varpi^{-D_g}\mathfrak m_k v\) has inverse of size
\(\exp(O(k^{s_{\rm sc}}))\). Replacing the degree-zero
output vector by the line generator thus gives a simultaneous
frame. The active index drops from \(M\) to zero and the
other two indices are unchanged, giving kernel size
\(|U_g|-2\eta M\).

In Common~1, use the full scalar input before restriction to
the guard. The code on \(\Gamma'\) is unchanged on inclusion
in \(\Gamma\). Extra translations fix the smaller polynomials,
and the common centered monomials give the exact restriction
\(O|_{\Gamma'}=O'\) by size. At the receiver pull the two
extensions back to \(U_g\) on its wire \(\Lambda_g\). If
\(C'\) and \(C\) denote the resulting columns, then
\(C'\le C|_{\Lambda_g\oplus\Gamma'}\). The latter has vertical
kernel \(O'\) and projects into \(U_g\), so its size is at most
\(|U_g|+|O'|=|C'|\). Equality gives the same zero-output kernel
for both columns, proving the asserted rank of the guarded
unit on the full output.

\subsection{Transport at one endpoint and simultaneous frames}\label{sec:gate}

\smallskip\noindent\emph{The frame at a puncture.}
Fix one reference \(o_i\) on each curve. For the terminal motion
choose a smooth section \(t_z\in F^0\) of augmentation one in
the canonical extension, holomorphic near each puncture.
Indeed augmentation is a surjection of admissible variations.
In the limit it is still onto on underlying fibers since
the monodromy exponential acts trivially on augmentation.
Strictness of the limiting Hodge filtration gives a lift at
the puncture. Extend it locally in the Hodge subbundle and
divide by its nonvanishing augmentation. Patch the local lifts
by a smooth partition of unity, retaining just the holomorphic
lift on a smaller disk about each puncture.

Composition extends to the canonical extensions by functoriality
for unipotent monodromy. With a reverse \(F^0\) lift \(r_z\)
of augmentation one the inverse is
\[
              t_z^{-1}=(r_z t_z)^{-1} r_z .
\]
Here \((r_z t_z)^{-1}\) is a finite geometric series in
\(1-r_z t_z\) in the constant based algebra. Both inverse
identities extend across the puncture.

For the two ends the frame is \(x\mapsto t_b x t_z^{-1}\).
In its flat matrix \(g\) the logarithmic derivative acts by
\[
 (g^{-1}\df g)(x)=(t_b^{-1}\nabla t_b)x
                           -x(t_z^{-1}\nabla t_z).
\]
Each multiplier has augmentation zero and strictly lowers
weight. By transversality its \((1,0)\) part belongs to
\(F^{-1}\) and its \((0,1)\) part to \(F^0\).
In the multiplicative basis of Section~\ref{sec:twomoves}
this permits at most one visible letter in the first case
and none in the second. Since concatenation adds the visible
counts on surviving words, the only Hodge changes are a
same-index term and a drop by one of type \((1,0)\).
The smooth section and the regular section used in the
equations give the same filtered subspaces.

For a puncture loop \(\gamma\), the class of \(\gamma-1\)
in \(I/I^2\) lies in \(W_{-2}\), and \(I^2\subset W_{-2}\).
Thus \(\log\gamma\in W_{-2}\) in the truncated algebra.
The local monodromy logarithm \(N\) acts on one side by
this multiplier up to sign, so \(N^hW_m\subset W_{m-2h}\).
In particular \(W\) satisfies the conditions for the relative
monodromy filtration, since the induced operator on each
weight grade is zero \cite[\S10.7]{Hai}. The regular part of
the connection in the holomorphic frame is bounded and the
logarithmic residue lowers weight by at least two.

In moving coordinates with dilation \(D_{\rm sc}\) for the
markers, the smooth coefficients have size \(O(k^{-1/2})\)
and the logarithmic pole coefficients size \(O(k^{-1})\).
Near a puncture write \(d_z=-\log|z|\) and multiply a column
of weight \(w\) by \(f^w\), where
\[
                 f=(1+(d_z-c k)_+/k)^{-1}.
\]
A drop in weight acquires a positive power of \(f\).
We may smooth the corner with the same estimates. We have
\[
     \int |d\log f|^2=O(k^{-1}),\qquad
     \int f^2|dz/z|^2=O(k).
\]
Indeed, in the cylindrical coordinate \(d_z\) the integrands,
after angular integration and up to constants, are respectively
\(k^{-2}f^2\one_{d_z>ck}\) and \(f^2\).
The corresponding energy from the smooth terms is \(O(k^{-1})\)
as well. The same-index terms use the dilation and self-shear
estimate of \cite[\S G2]{AC}. For the adjacent downward term
use the \(X\)-density estimate of \cite[Lemma~9.5]{PS},
which is pointwise in the coefficient of a \((1,0)\) form.
The higher comparator combines the conjugate orientations
with energy at most their sum.

There is a choice of representatives in this estimate. Take
the grid range \([-N_0,N_0]\) strictly larger than the index
range of the entries used. In the first orientation use the
row of second index \(-N_0\) and the normalized lower recursion
of \cite[proof of Lemma~9.5]{PS}. In that proof the adjacent
target \(W_{j-1,-N_0}\) is the lower output for
\(W_{j-1,-N_0+1},W_{j,-N_0}\). The orientation of their
antidiagonal is that of \cite[Theorem~G.9]{AC}.
Normalization uses fixed dilations. As in the cited proof, it
represents the same limiting objects; we use the density
estimate on the indicated representatives themselves.
The conjugate field has the same energy by real linear invariance
of the primitive in \cite[Theorem~E.15]{AC}.

For an entry of weight drop \(d\) the scale ratio is
\(O_R(k^{-d/2})f^d\). In particular in a puncture chart the
density is bounded by a fixed multiple of
\[
  k^{-1}|dz|^2+k^{-2}f^4|dz/z|^2+|d\log f|^2 .
\]
Here we use the positive semidefinite form of
\cite[Proposition~C.27]{AC} on the two first derivatives.
The adjacent entry at a point has the form \(a\,dz\), with
\(a\) an arbitrary complex number at that point. The estimate
for \(X\) in \cite[proof of Lemma~9.5]{PS} applies after a phase
change and multiplication by \(|a|^2\).
The same-index entries use \cite[Lemma~E.12]{AC} on two copies of
one node. These estimates apply in a product by the argument with
the constant columns in the same proof of \cite[Lemma~9.5]{PS}.
For example the same-index coefficient can contain both
\(dz\) and \(d\bar z\). For unit coefficients the two shears
\(z\) and \(\bar z\) separately have integral monodromy
on \(\C/\Z[\mathrm i]\) and constant density. Adjoin the
constant columns and use product additivity on that torus.
The self-shear bound controls both densities, since the
transport density is bounded by twice the Dirichlet density.
For general coefficients take the triangle inequality for the
square root of the positive semidefinite form above. No
antiholomorphic same-index term is put into the adjacent-index
estimate.

The formula for \(g^{-1}\df g\) makes the estimates uniform
when the fixed endpoint is a varying candidate. It also applies
to the tensor product with the other factors held fixed.
For the full direct image first work on the fixed cover ordering
the inverse branches. Choose the section and the cutoffs on the
original curve and pull them back to each branch. A change of
ordering permutes the blocks and changes their flat bases by
integral unimodular matrices. It carries the section and the cutoff
of each block to those of the corresponding block. The reference
node lists are the same on the permuted blocks. Thus the field
descends with the integral direct-image monodromy.
On the ordering cover the block product rule of
\cite[Theorem~E.15]{AC} applies. Conformal invariance gives the
energy downstairs by division by the degree of this fixed cover.
A finite branch value introduces no
additional pole. Use the parameter \(u\) over
\(u^e\), conformal invariance of
two-dimensional Dirichlet energy, and the sheet permutation.
At a deleted branch value the direct-image field has bounded
local hyperbolic speed for each fixed \(k\). For a puncture
this uses the decay of \(f\) against the log pole. For an
unpunctured ramification point it follows from differentiation
in \(u\). One may therefore truncate the cusps on the
finite-monodromy cover by \cite[Theorem~E.15]{AC}.

Outside sets of archimedean probability tending to zero, the
absolute logarithms of the distances of the candidate endpoints
to a fixed finite exceptional set, and their positive log
moduli, are \(O(k^{\alpha+10a_++o(1)})=o(k^{s_{\rm sc}})\).
Choose the fixed starting parameters of the gates different
from all numerical endpoints, which is possible already by
avoiding the \(p\)-adic disks. Include them in that finite
set. Use paths of bounded angular winding near each singularity.
Write the local flat frame on a sector as the monodromy
exponential times a regular weight-preserving matrix with bounded
inverse. The term of degree \(h\) in the exponential lowers weight
by at least \(2h\). Its norm in moving coordinates is bounded by
\(C_R((1+|\log|z||)/k)^h\), with \(z\) a parameter at the
puncture. The same estimate holds for the inverse exponential.
Thus the scaled adapted frames and their inverses are uniformly
bounded at the gate endpoints.
On the arc the limiting terminal and initial origins are ordinary. In particular
\(f=1\) near all gate endpoints for large \(k\).

\smallskip\noindent\emph{Modification on the holes.}
The modification may change the type of the adjacent Hodge term. In the doubled disks of radius \(2\exp(-C_3 k)\) the ordinary coefficient bounds for
the connection in the local frames cost at most \(\exp(o(k^{s_{\rm sc}}))\), by the same
distance estimates. The orbit bound of \cite[Theorem~G.9]{AC} then gives an ordinary Lipschitz
bound \(\exp(C_2 k+o(k))\) for the field, for some fixed \(C_2\) independent of \(C_3\). Choose
\(C_3>C_2+1\). In each doubled disk precompose with the radial map which collapses the inner
disk to the center and interpolates linearly in radius to the identity on the outer circle. Its
Lipschitz constant is at most two. Bounding the full Dirichlet integral on these disks gives an
energy cost
\[
                    O\big(\exp(-2(C_3-C_2)k+o(k))\big).
\]
Thus the type estimate is used only off the modified disks. Restriction to the band and passage
to a trivializing cover preserve the bound with the degree normalization of \cite[proof of
Proposition~9.6]{PS}.

The energy is \(O(k^{-1})\) in the \(D^2\) units of
\cite[\S D2]{AC}, hence \(O(1/(k\log k))\) in squared
signal units and \(J_{\rm raw}=O(k)\) in raw units. In these
endpoint gates choose the number of Taylor modes \(D_*\),
a \(2\)-power, with \(\lambda D_*\asymp1\).
For a finite-cover frame \(F\) as below, match the Taylor
jets \(U_x P\) and \(U_y P\) of \(FP\) of order \(<D_*\)
at the two gate endpoints, for vector polynomials \(P\) of
degree \(<D_*\). Use the absolute Taylor coordinates
\(z-x,z-y\), so that zero is an allowed endpoint. The translation
coefficients are \(\binom ji(y-x)^{j-i}\). In the proof of
\cite[Proposition~9.6]{PS} use the principal part of
\((z-x)^{-D_*}F(z)P(z)\) at \(x\).
Put \(\varrho=\exp(-C_3 k)\) and let \(V=U_x P\).
In the unit coordinate \((z-x)/\varrho\) the coefficient of
degree \(j-D_*\) of the divided section is
\(\varrho^{j-D_*}V_j\) for \(0\le j<D_*\). These entries
parametrize all principal parts in the indicated mode range.
In the coordinate \(w=(z-y)/\varrho\) its output is
\[
 \left[(y-x+\varrho w)^{-D_*}
     \sum_{j<D_*}(U_yP)_j \varrho^j w^j\right]_{<D_*}.
\]
The section is equivariant on all lifts. Since
\(P/(z-x)^{D_*}\) vanishes at infinity, the other poles are
bounded by the fixed pole divisor of the group-algebra frame.
On the doubled disks \(F\) and \(F^{-1}\) have a common
norm bound \(C_k\) independent of representation multiplicities.
Cauchy's estimate bounds their order-\(j\) coefficients in the
unit coordinates by \(2^{-j}C_k\), and hence the truncated
multiplication operators by \(2C_k\), independently of the
mode count. Use \cite[Lemma~C.28 and \S C12]{AC} for the
scalar mode changes on either side of this map.
The mode changes on the
holes, polynomial translation, and division or multiplication
by \((z-x)^{D_*}\) at \(y\) cost
\(O(kD_*)+O_k(1)+O(\log(2D_*))\) in log norm. This follows
from the distance bounds and ordinary or negative binomial
coefficients. At fixed \(k,n_*\) the mode lengths for
\cite[Theorem~C.29]{AC} are bounded above and away from zero
through the inner limit, since
\(B_{\rm cl}^{-1/2}D_*=\sqrt{n_*}\lambda D_*\).
The normalized two leak contributions of
\cite[(9.16)]{PS} therefore satisfy
\[
        \frac{J_{\rm raw}}{\lambda D_* R_*}
           +\frac{\lambda kD_*}{R_*}
               =O((\log k)^{-1/2}).
\]
Choose the finite realization error in squared signal units at most \(1/(k\log k)\). Write
\(\lambda_0=B_{\rm cl}^{-1/2}\) and \(f\) for the register dimension excluding the modes.
The register includes all labels of the original direct image and
any common passive amplification. Copies indexed by lifts of a
hole on the trivializing cover are excluded from \(f\), since
the energy in \cite[Theorem~C.29]{AC} is already divided by that
covering degree.
At fixed \(k,n_*\), \(\lambda_0\log^+\|T\|=O(\sqrt{n_*}k)+o_{B_{\rm cl}}(1)\), as required
in \cite[Theorem~C.29]{AC}. For the leak \(\mathcal L\) of the divided section this theorem
gives \(2\pi\lambda_0\mathcal L/f\le n_* J_{\rm raw}\) in the cloud limit. Hence
\[
\frac{\mathcal L}{fD_*\sqrt{n_*}R_*}
  =\frac{\lambda_0\mathcal L/f}{n_*\lambda D_*R_*}
  \le \frac{J_{\rm raw}}{2\pi\lambda D_*R_*}.
\]
Undoing the scalar changes contributes \(O(\lambda kD_*/R_*)\). The same calculation applies in the opposite direction.
The constants after normalization are independent of the
replica number, by the per-sheet estimate and the division
by the number of copies on passing back to the normalized log volume. More explicitly, energies
on a trivializing cover are divided by its degree. Repeating an orthogonal block multiplies the
total energy and the number of summands by the same factor. The estimates for coefficient norms
below are operator estimates, independent of that repetition.

\smallskip\noindent\emph{From the two gaps to signal distance.}
Fix the ranks and the recentering interval.
For states \(X,Y\) use the symmetric tail integral \(I_h(X,Y)\)
of \cite[proof of Proposition~9.6]{PS} in signal units, so
\(4I_0=d^2\). We use convexity in each state and the chain bound
\(I_h(X_0,X_s)\le s\sum_{i=1}^s I_{h/s}(X_{i-1},X_i)\) there.

Here the cap tests are made on the geometric representatives.
Use the signal units of \cite[\S8.1]{PS} before any division by a
cap width, so \(d=\sqrt2\,d_{\rm raw}/R_*\), with both thresholds
and increments divided by \(R_*\).

At fixed \(k\), place the nodes of \cite[Proposition~9.1]{PS}
on the adapted columns, using the conjugate assignment in the other
orientation as in the proof of \cite[Lemma~9.5]{PS}. In detail,
let \(g\) be the frame in flat lattice coordinates and write
\(D=D_{\rm sc}\) at the endpoints. In moving coordinates the
adapted columns form \(D^{-1}gD\). Apply \(D\) on the left
\emph{before} restricting to the band. Thus the field in flat
coordinates uses \(gD\), with the modified diagonal near the
punctures as above. A change of branch acts by the original
integral monodromy \(M\). No integrality of \(D^{-1}MD\)
is required. By \cite[Theorem~E.6]{AC} the real frame changes
act on the pad, and the higher comparison stays in the same
cap interval.

At each endpoint of this motion the three slots carry the same
Hodge flag. The bounded adapted frame and bounded inverse in
moving coordinates identify the two orientations with the unsplit
assignment in the limiting order, since the projections to the
three factors join back by \cite[proof of Proposition~9.1]{PS}.
Use the field values themselves for calibration. A change of
representative at vanishing signal distance is made afterwards by
the triangle inequality. Separate substitutions in the three slots
are also made only afterwards.

By \cite[\S\S D6, E1]{AC} the canonical restriction of a pad point
to the common band has both caps. By \cite[\S D4]{AC} the translated
grid caps \([0,1/2]\) extend to a fixed interval
\([-M_{\rm rec},U_{\rm rec}-M_{\rm rec}]\) containing them and the
required temperatures. Its lower anchor becomes the origin on
recentering. On the band, integral monodromy acts by the actual
group automorphisms by \cite[Theorem~E.6]{AC}. The contraction and
energy conclusions in \cite[Theorem~E.15 and Lemma~H.2]{AC}
thus apply. At fixed \(k\) include the finite tests below and the
transport energies of all lifted holes in the diagram of
\cite[\S H4c]{AC}. Only then choose a successful replica level as
in Section~\ref{sec:markings}. In particular we make no deduction
of a cap at the receiver from a small volume discrepancy.

Let \(c_-,c_+\) be the two cap anchors and center the Taylor
operator \(T\) by removing the determinant mean. The estimates on
\(T^{\pm1}\) above give a centering error \(O((\log k)^{-1/2})\)
in signal distance and
\[
             \frac{\lambda}{R_*}\log^+\|T^{\pm1}\|
                        =O((\log k)^{-1/2})
\]
in the cloud limit. Each label has \(O_R(\log k)\) bits and the
fresh mode register, at the origin, has dimension polynomial in
\(B_{\rm cl}\) at fixed \(k,n_*\). Thus \cite[Lemma~H.3]{AC}
applies to changes of anchor and to \((Tc_-,c_-)\). Write
\(\theta_k(h)\) for a common decreasing upper bound on these
template tails in the inner limits. Then
\(\lim_{h\to\infty}\limsup_{k\to\infty}\theta_k(h)=0\).
Unchanged spectator factors cancel. No such bound on the full
prepared state is being assumed.

Prescribe the signed exchanges of
\cite[proof of Proposition~9.6]{PS} with \(m'\) extra copies of
\(c_-\) and disjoint spectators, before the finite realization.
In the original capped system the displacement from the exchange
of \(X\) and an anchor is \(\sqrt2\,d(X,c_-)\). Among the
three shears, one is tested at \(c_-\) and the
other two at \(c_+\), at the cost of four changes of anchor.
This also gives \(d(X,c_-),d(Y,c_-)\le C\) for our endpoints.
After recentering prescribe these same tests in the realization
of \cite[Lemma~H.2 and \S H4c]{AC}. The chain for an exchange has at
most seven links. By isometry, each shear comparison can be made
on the original pair, so four links have tails bounded by the
template bound and three have arbitrarily small squared distance.

In the centered geometric product before finite realization,
start from \(V=X\otimes c_-^{\otimes m'}\) and take the successive
geodesic mean of its \(m'\) exchanged states with fractions \(1/i\).
Its squared distance to \(c_-^{\otimes(m'+1)}\) is at most
\(C^2/m'\) since each of the last \(m'\) factors travels a fraction
\(1/m'\) of the same segment, and the first is \(c_-\).
Include this distance and the mean operations in the same finite
list. Convexity gives at most \(28\theta_k(h/7)\) for the tail
between \(V\) and this mean, up to realization errors. The two-link
chain via the mean, followed by cancellation of common factors, gives
\[
        I_h(X,c_-)\le 56\theta_k(h/14)+C^2/(2m')
\]
up to those errors. The same holds for \(Y\).
Using the three links from \(TX\) through \(Tc_-,c_-\) to \(Y\)
and integrating the two zero-threshold gap bounds on \([0,h]\)
therefore gives
\[
   \tfrac14 d(TX,Y)^2
    \ \le\ 339\theta_k(h/42)+3C^2/m'
              +O_R\big(h/\sqrt{\log k}\big)
\]
in the inner limits, with arbitrarily small realization errors.
Take \(m'\) large, then \(h\) large, then \(k\) large. All the
additional tests are finite at fixed accuracy and involve no
additional arithmetic markings. This proves the claimed vanishing
for the full state with these finite tests.
Partition preservation is used separately for scalar exactness.

\subsubsection{Finite frames and their radii}

For one motion let \(\Gamma_\nu\) be the geometric frame group
at level \(2^\nu\). There is a quotient of bounded order from
the permutation of the sheets, with kernel a \(2\)-group
of order \(2^{O(\nu)}\). Indeed on the kernel the action
on each length grade is the identity. Take a connected component
of the frame torsor. The group-algebra construction of
\cite[\S H4a]{AC} applies on the parameter line with the finite exceptional set removed. After
extending the coefficient field each simple
block is a vector bundle over the localization of a polynomial
ring in one variable, hence free. This gives an invertible
regular matrix and inverse with
\[
                    F(jg)=\Pi_g^{-1}F(j),
\]
where \(\Pi\) acts on labels by the contragredient permutation.
Indeed the comparison on vectors is right-multiplied by \(g\)
under \(j\mapsto jg\), so the adapted frame is left-multiplied
by its inverse. The group-algebra norm bound is the sum of
absolute coefficients at infinity and the maximum at finite
places, independent of the representation multiplicity.

For arithmetic estimates first split the fixed permutation
cover. On the \(p\)-adic disk this was already done for all
sheets. Elsewhere its ordinary Taylor radii at a center \(x\)
cost \(O(1+\mathrm{ht}(x))\) in the weighted sum of log slopes.
For example take a finite affine \'etale presentation, clear
a fixed discriminant on the base, and apply the simple-root
Taylor expansion on disks with radii bounded below by fixed
powers of the inverse local denominators, the discriminant
modulus truncated at one and \(\max(1,|x|)^{-1}\). At almost
all places these powers have no constant loss. The sum of
their log losses is bounded by the elementary height formula.
A primitive presentation may require removing a few extraneous
values. Use finitely many presentations covering the original
base and one valid at the numerical center. Equivalently split
on the fixed Galois closure of the original finite cover.
At a finite place apply the central \(2\)-group steps of
\cite[Lemma~H.13]{AC} with trivial inertia, losing a factor
\(|4|_v\) of radius at each step. At a complex place every
remaining cover splits on a simply connected disk avoiding the
exceptional set.
There are \(O(1+\log k)\) central steps. Their summed extra log
radius losses are \(O(1+\log k)\), and are zero at \(p\).
After splitting these covers the regular frames and inverses
are analytic on the resulting disks. More precisely, the entries
are integral over the coordinate ring of the base open, by finiteness
of the cover and regularity upstairs. At the receiving prime the
denominators of this ring have no zero on the parameter disk.
The coefficients of the monic equations are therefore bounded there.
The nonarchimedean root bound, followed by the Gauss estimate on
closed subdisks with radii increasing to one, gives a bounded offset
and zero slope. At almost every finite place we have integral
equations and unit denominators at the centers. This gives summable
offsets for each fixed \(k\), independent of the multiplicity and
mode count. In particular at \(p\)
one can use the entire open arc disk and the open error disks,
as all terminal preimages split and the remaining covering
group is a \(2\)-group with \(2\ne p\).

The fixed source of a gate may be outside this disk. There
one may take a smaller positive radius, independent of the
digit level at \(p\), by the same argument starting with a
fixed local splitting. The cost of taking all its Taylor
coefficients of order below \(D_*\) is then included in the
offset as \(O(D_*)\), in addition to the fixed-level frame bound.

For a term of degree \(j+i\) the coefficient contributing
to degree \(j\) in the \(i\)-th divided derivative is
multiplied by \(\binom{j+i}{i}\). At finite places this factor
has norm at most one. At complex places use half the radius,
since \(\binom{j+i}{i}\le 2^{j+i}\). Thus on these radii
a divided derivative costs at most \(i\) additional powers
of the inverse radius.
Apply this estimate before forming the truncated multiplication
matrix. Its inverse is obtained from the inverse frame. Absolute-coordinate
translation only uses nonnegative powers of \(y-x\).
Its two directions have the same bound. Thus there are no
Laurent poles in the endpoint or error variables. For common
centers the summed slopes are \(O(1+\mathrm{ht}(b')+\log k)\),
and the sum of offsets for a bounded product of these matrices
is
\[
       C_k+O(D_*(1+\mathrm{ht}(b')+\log k))+O(\log(2D_*)).
\]
The coefficient bound for the frame occurs only once per
factor, never once per mode. On the arc the endpoint inputs
are the integral series \(e'_i(t)\) truncated at \(k^2\), plus
the independent errors. Substitution into the common expansion
at zero uses the usual coefficient slopes of the series, with
a fixed archimedean increase by Cauchy's estimate. Here and in
the estimate of offsets one can replace \(\mathrm{ht}(b')\)
by zero. The actual error at \(p\) makes each endpoint exactly
that of the candidate, by the height and proximity bounds above and the
\(k^2\)-order truncation. Its depth exceeds every required
fixed multiple of \(k^{1-a_{\rm sc}}\). The \(t\)-slope
at \(p\) is zero.

With \(\lambda D_*\asymp1\) the common normalized error in
\cite[(8.3)]{PS} after the inner limit is bounded by
\[
    O\!\left((1+\mathrm{ht}(b')+\log k)
                    (R_*^{-1}+k^{-s_{\rm sc}})\right).
\]
Multiplying by \(\mathcal D_1 k^{a_{\rm sc}}\) still gives \(o(1)\)
by the height and proximity bounds above. The arc terms are
\(O((1+\log k)(R_*^{-1}+k^{-s_{\rm sc}}+k^{-a_{\rm sc}}))\),
with the required separate \(p\)-adic bounds by the radius
calculation. At good places sum each series and its inverse
on the matched radii, using the maximum at finite places and
the geometric series on fixed meshes at infinity. The
probability that a common local slope exceeds half the
matched depth tends to zero by the same weighted estimates
and the conditioning bound. The resulting two operator-norm
bounds give the normalized log determinant bound
\cite[(8.5)]{PS}.

\subsubsection{Simultaneous frames for the exact sizes}
We finish the verification of \cite[Proposition~9.1(4)]{PS} by specifying the subspaces for
which both inequalities are needed. They are the whole unguarded solution at the common point
before any further restriction on \(c_0\), the system \(Z^{\rm base}\), the two scalar moment
systems \(A_{\rm jet},A_{\rm jet}^0\) and the common ordinary monomial tests. We only need a
lower estimate for the enlarged solution on the arc and for the common solution with a final
projected coordinate set equal to zero. Thus the final choice of a projected minor requires no
bound on its inverse.

\smallskip\noindent\emph{Heights in the lattice.} At infinity choose a finite collection of simply connected charts on the compact
part of each curve, and sectors of bounded angle at the punctures. Mark by a fixed path to each
chart followed by continuation inside it. Use the induced markings on the quotients, taking the
initial segments in the same charts. In these markings a based projection is fixed, up to the
changes from the finitely many reference paths. Thus the length conditions, repeated copies,
augmentations, selected sheets, retained map and zero outputs use bounded rational matrices,
after the fixed choices of lattices. The empty line on the arc uses its marking at the origin.
The final projection in Section~\ref{sec:costs} will also have bounded entries. Solving these
rational equations in fixed dimension gives bases with bounded numerators and denominators. The
large coefficients of \(F_{j,k}\) occur in scalar operations inside the ambient systems, not in
these rational restrictions. Section~\ref{sec:markings} treats the arithmetic change of markings.

For reduction of the integral kernel, compare
\cite[\S11, simultaneous frames]{ChA}. For one real copy
use the common band of width \(L\), translating its lower
endpoint to zero. Write \(D\) for the matrix of the
literal rational equations just listed after clearing
denominators in the geometric lattices. With nonzero
Smith factors \(d_i\), we have
\[
 \log_2 [\ker(D\bmod 2^L):\operatorname{red}_{2^L}
                       (\ker_{\Z}D)]
        =\sum_i\min(L,\ord_2 d_i).
\]
Indeed each nonzero diagonal coefficient contributes its
own annihilator, and the free coordinates occur in both
subgroups. The product of these Smith factors divides
any nonzero minor of size \(\rk D\), hence the sum is
bounded for the fixed orders. The same conclusion holds
for the empty list of nonzero factors. On both copies
the total is \(o(\log k)\), so the quotient has zero
normalized length by grading and the full upper bound
of \cite[Proposition~7.5 and Lemma~7.6]{PS}. This also
accounts for the bounded denominators. For the short intervals
we use the actual finite subgroups, whose equations can vary
with the digits.

\smallskip\noindent\emph{Frames and their inverses.}
For the exact measurements we also bound the angles between
the flag steps and the subspaces in complex coordinates.
Use the word comparison on the raw systems and the induced one on \(V(j)\). Pass to the exact
Taylor lifts in the ambient flags before imposing restrictions. For the active calculation
remove common row units while retaining their effect on the norm bounds. At order zero in \(v\) all the path maps used in these operations are
algebraic in de Rham coordinates. At higher orders the displacement and initial transports have
coefficients in the same fixed localization, by the rational connection calculation. Use
algebraic frames for the Hodge filtration and write the linear conditions defining each step as
a matrix on the input variables in these coordinates.
For the additional varying equations use as parameters the
finitely many partial derivatives of the equations evaluated at the candidate through the
maximum tested order. This number is bounded independently of their degrees. After undoing the
logarithmic changes, the matrix entries and the coefficients of each displacement minor belong
to one fixed finitely generated localization of a polynomial algebra in the centers and these
parameters. A bounded power of \(v\) clears negative powers from the jet changes.

Remove the entire unit from each zero-output row before
forming the matrices, so the localization only involves
the underlying denominators. If \(A_k=P(e')^{n_k}\), \(n_k=O(K_0)\),
then the entries of multiplication by \(A_k\) and its inverse
on jets of fixed order have log positive norms bounded by
\[
       O_R\big((1+n_k)k^{\alpha+10a_++o(1)}
                   +\log(2+n_k)\big)=o(k^{s_{\rm sc}})
\]
on the retained common charts below. Indeed a derivative of
fixed order adds boundedly many inverse powers of \(P\) and
polynomial factors in \(n_k\). Since \(K_0=\lceil k^{4a_+}\rceil\),
the exponent is at most \(\alpha+14a_++o(1)<1-3a_+\le s_{\rm sc}\). The bound on the arc follows at
an ordinary origin. The separate scalar factor \(v^{\pm1}\)
costs \(O_R(k^{s_{\rm sc}})\) on jets. These changes preserve
the tests at each step, since derivatives of smaller order
already have to lie in a deeper step. Centered logarithmic
coordinates are removed on the output, which is fixed at zero.
In particular logarithms of algebraic numbers do not enter the
algebraic estimate on minors.

For a single restriction see the frame criterion in
\cite[\S12.2, before Lemma~12.2]{PS} and its application in
\cite[\S10, after (10.1)]{Dav}.
Only minors on the input coordinates are needed. Let \(H\)
be the ambient space in moving coordinates, and let
\(0=S_0\subset\cdots\subset S_u=H\) be the chain for one exact
measurement. In a solution restriction impose all zero outputs
and literal equations together. For the rank of a projection
of a scalar column use the kernel of that component column
itself, by \cite[Lemma~7.7]{PS} and the scalar exactness of
Section~\ref{sec:scalarcode}. Thus every proper solution
subspace considered here has all its tested outputs zero.
The unrestricted polynomial outputs, the smaller output and
the guarded unit have their separate frames in that section.

Put \(E_k=\exp(k^{s_{\rm sc}})\). In the adapted frames take
the input coordinates of index below \(a\), together with
the below-step output coordinates after subtraction of the
Taylor lifts. This defines a map
\[
     T_a:H\longrightarrow H_a,\qquad
     \ker T_a=F^a,\qquad \|T_a\|\le E_k^{O_R(1)},
\]
where \(H_a\) is the coordinate space of these equations.
The norm bound follows from the endpoint estimates, the
Taylor changes and the polynomial cost of the dilations.

For \(i<u\) let \(X_i\) be the zero-output space with the
specified sheet selections, before imposing the remaining
literal equations. Parametrize \(X_i\) by an isomorphism
\(J_i:W_i\to X_i\) from independent inputs, one per copy.
Use ordinary de Rham coordinates at the undisplaced fiber
on the path inputs and the original scalar coordinates on
the others. Pass to the flat markings and then apply
\(D_{\rm sc}^{-1}\) to obtain moving coordinates. Thus
\(\|J_i\|\le E_k^{O_R(1)}\). Write the remaining equations
on \(W_i\) as \(L_i y=0\), so that \(S_i=J_i(\ker L_i)\).
Repeated copies, length and augmentation use the same word
comparison on the identified factors. For example, in the
intersection defining \(Z^{\rm base}\), write
\(y_{\lambda,e_\lambda}=\Phi_E z_{\lambda,e_\lambda}\)
before the dilation. Applying the target comparison to the
equation \(c_0=0\) gives
\[
  0=\Phi_V c_0
    =\sum_\lambda \pi_{\dR}y_{\lambda,e_\lambda}.
\]
Here \(\pi_{\dR}\) includes the short initial segments.
Thus this row of \(L_i\) uses the based de Rham map and
the displacement series. In the unrestricted solution
\(c_0\) is a map on the inputs, so this row is omitted.

On \(X_i\), reduce the rows of \(T_a J_i\) as follows. Let
\(\rho\) be the visible count of a path component and take
\(\rho=0\) for scalar rows. If \(a>M-\rho\), the input conditions
already set the corresponding input components to zero.
Subtract their lifts using these equations. Otherwise the
required Taylor order is
\[
                    \max(0,a-i_0+\rho)\le M-i_0 .
\]
Thus even for an ordinary scalar row sharing an output of
degree \(D_g-1\) with a guard, only the corrected jets enter.
Undo the centered logarithmic coordinate changes and
remove the common units, including the powers of \(\varpi\),
on these jets. Clear bounded powers of \(v\). These row
operations \(R_{i,a}\) preserve the kernel and have norm
at most \(E_k^{O_R(1)}\). The entries of
\[
       A_{i,a}=\begin{pmatrix}R_{i,a}T_aJ_i\\ L_i\end{pmatrix}
\]
are power series in \(v\) with coefficients in the stated
localization. In particular no determinant involving
unrestricted output columns is needed.

For \(x=J_i y\in S_i\) the appended rows vanish, giving
\[
  \|A_{i,a}y\|\le E_k^{O_R(1)}\operatorname{dist}(x,F^a),
          \qquad J_i(\ker A_{i,a})=S_i\cap F^a .
\]
At fixed \(R\) the matrix dimensions are bounded independently
of \(k\). The varying list has one equation per dependent
coordinate, while the auxiliary case uses a fixed list.
Only derivatives through the fixed jet order enter. All
monomials of each scalar entry act on the same input and
output wires.

For \(A=A_{i,a}\) of rank \(q>0\) and any nonzero
\(q\times q\) minor \(\Delta\), the singular values satisfy
\[
  |\Delta|\le\|\mathop{\bigwedge}\nolimits^q A\|
     =\sigma_1(A)\cdots\sigma_q(A)
     \le \|A\|^{q-1}\sigma_q(A).
\]
Thus an upper bound \(E_k^{O_R(1)}\) on the entries and a
lower bound \(E_k^{-O_R(1)}\) on one such minor in modulus
give \(\sigma_q(A)\ge E_k^{-O_R(1)}\). Bounding the distance
of \(y\) from the kernel and applying \(J_i\) gives
\begin{equation}\label{eq:active-angle}
  \operatorname{dist}(x,S_i\cap F^a)
          \le E_k^{O_R(1)}\operatorname{dist}(x,F^a)
                     \qquad(x\in S_i).
\end{equation}
For a zero matrix the left side vanishes. For \(S_i=H\)
the distances agree.

Put \(V_{i,a}=S_i\cap F^a\). In each \(V_{i,a}\) choose an
orthonormal basis of the orthogonal complement of
\(V_{i-1,a}+V_{i,a+1}\). Their union exhibits both filtrations
by induction on \(i\) and descending induction on \(a\),
since the intersection of the summands is \(V_{i-1,a+1}\).
To bound the inverse, write a vector of the sum as \(x+y\),
where \(x\in V_{i-1,a}\) is orthogonal to \(V_{i-1,a+1}\)
and \(y\in V_{i,a+1}\). By \eqref{eq:active-angle} for
\(S_{i-1},F^{a+1}\),
\[
   \|x\|\le E_k^{O_R(1)}\operatorname{dist}(x,F^{a+1})
                         \le E_k^{O_R(1)}\|x+y\| .
\]
The triangle inequality controls \(\|y\|\) as well. Recursion
has fixed depth, so both the basis and its inverse have the
required bound. It remains to estimate the entries and minors
of the input matrices \(A_{i,a}\).

For each resulting power series in \(v\), its coefficients
generate an ideal of the fixed Noetherian localization.
A finite initial segment generates the same ideal. If that
segment specializes to zero, then so do all the coefficients.
There are only finitely many minor expressions at fixed orders,
so one bound on the first nonzero index works for every nonzero
specialization. Each coefficient in these finite segments is a
fixed rational expression in the centers and the derivatives
above. A derivative of fixed order of a graph equation has
subpower degree and logarithmic coefficient height. Evaluation
at the candidate therefore gives height at most
\(k^{o(1)}(1+\mathrm{ht}(b'))\le k^{\alpha+o(1)}\),
and the same bound holds for the coefficients. Test all
the nonzero coefficients, chart denominators and distances to the fixed exceptional values
before sampling. The expected absolute logarithm of a nonzero algebraic value over complex
embeddings is bounded by twice its height, up to the fixed cost of prescribing the ground-field
embedding. Outside events of vanishing probability the absolute log moduli are at most
\(k^{\alpha+10a_++o(1)}\). At order \(l\) the analytic displacement coefficients cost at most
\(\exp(O((l+1)k^{\alpha+10a_++o(1)}))\), by the fixed rational systems and the distance bounds.
Put \(H'=k^{\alpha+10a_++o(1)}\). If \(l_0\) is the
first nonzero index, its coefficient has modulus at least
\(\exp(-O(H'))\). At \(|v|=\exp(-k^{s_{\rm sc}})\), the
ratio of the absolute tail to the leading term is therefore
\[
 \ll_R e^{O_R(H')}\sum_{h\ge1}
         e^{-h(k^{s_{\rm sc}}-O_R(H'))}=o(1).
\]
This uses the uniform bound on \(l_0\). The displacement minors chosen
for the two finite tests remain nonzero as well. At the arc
origins their chosen coefficients are nonzero. In the systems
requiring an exact frame on the arc, after undoing common units
and the Taylor changes above, the remaining minors come from
fixed germs. For such a minor take the first nonzero coefficient
in \(v\) after arc substitution and its finite order in \(t\).
These orders are fixed and \(s_{\rm sc}>a_{\rm sc}\).
For the enlarged system involving the varying \(F_{j,k}\)
on the arc we need only the one-sided estimate of
\cite[Proposition~9.1(4)]{PS}. Small endpoint errors are removed
in the ambient flag at the allowed deep tolerance. The input minors thus satisfy the bounds used in
\eqref{eq:active-angle}, which bounds the adapted frame and its inverse by
\(\exp(O_R(k^{s_{\rm sc}}))\). Changes to the smooth canonical frames satisfy this bound by
regular singularity and the distance estimates.

For the two remaining flags discard the scalar extension entries and the displacements in the
ambient systems. Their effect on the projections to steps is \(\exp(-k^{s_{\rm sc}}+o(k^{s_{\rm
sc}}))\) up to fixed subpower changes of the exponent. The inverse distances cost only
\(\exp(o(k^{s_{\rm sc}}))\), and the initial origins are ordinary. The tolerance in
\cite[Proposition~9.1(2)]{PS} permits both omissions. Return the initial ends to their starts
in the flat markings before splitting. This changes the ambient flags within the preceding
tolerance, leaving the flat projection and the rational restrictions fixed. We use strictness of the mixed Hodge
epimorphism only at the returned starts.

In the smooth augmentation-one frames the diagram for a based epimorphism is obtained from its
fixed bifiltered splitting at the origin by multiplying by the endpoint sections and their
projected images. These multiplications and inverses are bounded in moving coordinates by the
two-endpoint estimates. They preserve the length bounds. First use the unrestricted empty
variable of the empty family to split the coordinate map, subtract the other images through
this splitting and then impose the zero target in the base system. The remaining length
conditions, augmentations and diagonals of repeated copies use the same bases, since they are
bifiltered at the starts. This gives tempered frames on both remaining factors, in particular
the required \(k^{o(1)}\) bound on the last one. The auxiliary scalar moment systems require
only the Taylor monomial changes on the active part and split flags on the others. This
verifies the simultaneous frame requirements without choosing a Hodge splitting of the
numerical coordinates.

\subsection{Compatible markings and specialization}\label{sec:markings}
Work throughout at finite level, taking enough digits for the chosen band and a bounded
allowance for the lattices. We distinguish this level from the \(b_k+O_j(1)\) digits used in
sampling. At the latter precision the total degree of the marking component, including the
relative constant field, is at most \(k^{C\epsilon+o(1)}\).
Indeed at fixed ranks one needs only a
bounded number of matrices and path coordinates over \(\Z/2^{b_k+O_j(1)}\). We take compatible
markings of the raw systems and their quotients, on the component through actual based paths.

Work first on the disk in a single endpoint coordinate.
After splitting the fixed permutation cover, the residual geometric
group is a finite \(2\)-group, since it acts trivially on each length
grade. The center is ordinary, so its inertia is trivial.
Lemma~H.13 of \cite{AC} extends the marking over the open disk over
\(\C_p\). The radius factor is one since \(p\ne 2\).
For the two endpoints choose reference fibers and transport to and
from them separately. Composition identifies the two-variable
transport with the two commuting actions on the reference path
module. Pulling the one-variable splittings back along the two
projections therefore splits the raw systems on the product.
Passing to the indicated quotients and taking the component through
the chosen marking gives the required simultaneous splitting.

\smallskip\noindent\emph{The two sampling bounds.}
Let \(F\) be the relative constant field of the marking component
over \(E_0\), and \(d'\) the degree of one geometric component over
the independent coordinates. The conjugate components have equal
degree. Above the distinguished sheet of \(\cS\) there are equally
many sheets for each embedding of \(F\) over the given embedding of
\(E_0\). Indeed each conjugate component is a cover of \(\cS\) of
the same degree and the fiber splits. The horizontal degree of
\(\cS\) enters \(d'\), although only its distinguished sheet is used
in this count. Each prescribed right change stabilizes the marking
component over the approximation. It permutes this finite set of
sheets, including the constant embeddings. Thus starting with one
uniform sheet gives a uniform marginal for each prescribed request.

We apply the successive conditioning of \cite[Proposition~6.5]{PS}.
Fix a copy of \(F\). Construct the candidates over successive fields,
each containing the earlier candidates and their extra finite markings.
For a specified requested sheet, let \(\iota\) be its embedding of
\(F\) and \(\mu_\iota\) Haar probability on the extensions of \(\iota\).
Let \(\mathcal F_l\) record the restriction through candidate \(l\),
and \(A_l\in\mathcal F_l\) its incidence with the specified sheet.
By \cite[Proposition~6.1(iii)]{PS}, on every earlier atom,
\[
   q_l=\Pr_{\mu_\iota}(A_l\mid\mathcal F_{l-1})\ge
          p_0=c'\rho/d'.
\]
Preserve the law on \(\mathcal F_{l-1}\) and condition within each
atom on \(A_l\). The resulting density \(D_l=\one_{A_l}/q_l\)
has conditional mean one and conditional second moment \(1/q_l\).
For \(i<l\), \(D_i-1\) is measurable on \(\mathcal F_{l-1}\),
so it is orthogonal to \(D_l-1\). In particular
\[
 \left\|n^{-1}\sum_{l=1}^n D_l-1\right\|_{L^2(\mu_\iota)}
                      \le (np_0)^{-1/2}.
\]
For a single candidate and a specified sheet the density relative
to unconditioned Haar probability is at most
\([F:\Q]/p_0\le k^{C\epsilon+o(1)}/\rho\). For a test in \([0,1]\)
independent of candidate and sheet, average first over the \(n\)
candidates with \(np_0\ge\delta_k^{-2}\). Cauchy--Schwarz bounds
the additive error by \(\delta_k\). Averaging the starting sheet now
replaces \(\mu_\iota\) by
\([F:E_0]^{-1}\sum_{\iota\mid E_0}\mu_\iota=\mu_{E_0}\),
so the second density loss is only \([E_0:\Q]=k^{o(1)}\).
In both estimates the candidate and the embedding at infinity are
shared across the bounded list of requests. Only the marginal law
of each receiving embedding enters the union bound.

Adjoin the fixed constants, including \(t_*\), before the choice of embeddings. At a candidate
\(b\), write \(a_b\) for the raw marking transported from the initial arithmetic system,
\(j_b\) for a quotient marking extending the prescribed low digits, and
\[
                            L_b=j_b^{-1}\pi_b a_b .
\]
More explicitly, choose the marked algebraic candidate on the component
at sampling precision before selecting the starting sheet. Extend this
marking to the full band by transporting a compatible reference marking
along an \'etale path in the component at sampling precision. Such a path
exists by connectedness. This gives \(j_b\), together with a compatible
raw marking which need not be the one used in the endpoint gates.
For the latter choose \(a_b\) by endpoint transport from the fixed
sources, sending the designated summands to the ones specified by the
candidate. Each single covering curve with finitely many fibers removed
is connected, and the two endpoint paths can be chosen independently.
Do this once at each candidate, and make the analogous fixed choice at
coincidence. We use the quotient image lattices, so that the change from
one raw marking to the other preserves the relevant length bounds and
is included in \(L_b\). All these choices can enter the coefficient
field at this scale. No condition on the images of the extra digits is
imposed on a receiving embedding.
Here \(a_b,a_0\) use geometric transports from the same
fixed source in each factor. The compatible \(j_b\) can
instead involve arithmetic transport. In \(L_b\) and in
the change-of-embedding identity the initial ends are at
\(v=0\). The designated start is then rational and all
maps on the selected paths are algebraic maps of the based
systems. The projection is zero on the other summands, which
are carried to the other summands at the conjugate point.
At displaced ends the comparisons are made by continuation
after applying the embedding.

At infinity take geometric markings from paths of bounded winding. For the chosen embedding \(\sigma\) put
\[
 S_E=(a_{\sigma b}^{\rm geom})^{-1}\sigma a_b,\qquad
 S_V=(j_{\sigma b}^{\rm geom})^{-1}\sigma j_b .
\]
Equivariance of the based quotient, with its initial segments, gives
\[
                      S_V L_b=L_{\sigma b}^{\rm geom} S_E .
\]
Take the geometric paths as in Section~\ref{sec:gate}, with the quotient marking induced from
the same paths. A finite list of preliminary loops suffices to reach each sheet, by
transitivity on the finite fiber. The matrix \(L_{\sigma b}^{\rm geom}\) is then the fixed
Betti quotient after the initial ends are returned to their starts. At coincidence the identity
path is fixed by conjugation, so the geometric image of \(j_0^{-1}\one\) is the Betti empty
path. Thus the flag estimates use bounded geometric data. The same \(S_V\) acts on all
requested columns in each orientation. It preserves the ideal of maximal minors on the lattice,
up to bounded factors for commensurable choices.

To compare the transport matrices we work in the same algebraic frame at both expansions of a
motion. We use a frame with coefficients in the group algebra, as in \cite[\S H4a]{AC}. Both
the frame and its inverse then commute with the opposite endpoint action on the entire direct
image. We expand in the absolute endpoint coordinate before substituting the displaced centers.

Here is the change in the actual transport gates. For one motion let \(S\) be the change at its
fixed source and \(S_x\) the change at its endpoint. Comparing the two frame components at the
source identifies the conjugate component with the reference component translated on the right
by \(S\). Thus \(S_xS^{-1}\) belongs to the reference geometric group. Write \(\Pi_g\) for the
permutation on dual labels. For a frame with \(F(jg)=\Pi_g^{-1}F(j)\), the conjugate frame in
reference coordinates is
\[
                     \Pi_S F^\sigma(jS)\Pi_S^{-1}.
\]
At the reference endpoint marking its value is
\(\Pi_{S_x}F^\sigma(\sigma j_x)\Pi_S^{-1}\). This formula holds on every Taylor coefficient
since the changes are constant on the ordinary charts. The common right factor cancels in the
transport between the two Taylor matrices. For the two motions the total change is
\[
             (S_{\rm term}S^{-1})(S_{\rm init}S^{-1})S .
\]
Indeed the two geometric actions commute, being the actions of the two factors of the endpoint
product, also on the sheet permutations. Changes at successive intermediate endpoints cancel.

For the operator identity, compare \cite[\S17.1]{CMT} and
\cite[\S11.10]{ChA}. Put \(d_t=S_{\rm term}S^{-1}\) and
\(d_i=S_{\rm init}S^{-1}\). The two motions use separate
Taylor modes. In the conjugated initial operator \(T_i^\sigma\)
each Taylor block is in the algebra of
\(S^{-1}\Gamma_{\rm init} S\), and so commutes with
\(\Pi_{S^{-1}d_t S}\). Writing \(T_t^\sigma\) for the
terminal operator gives
\[
  (\Pi_{S_{\rm init}}T_i^\sigma\Pi_S^{-1})
  (\Pi_{S_{\rm term}}T_t^\sigma\Pi_S^{-1})
   =\Pi_{d_t d_i S}\,T_i^\sigma T_t^\sigma\Pi_S^{-1}.
\]

At a receiver apply the embedding \(\sigma\) to the finite algebraic markings first and then
continue on the split disk. At initial displacement zero denote these continuations by
\(\tau_E,\tau_V\). For the marking \(a_0\) at coincidence put \(u_\Delta=a_0^{-1}\one\) and
\(R_E=(\sigma a_b)^{-1}\tau_E(\sigma a_0)\). The preceding change of frame on the two
expansions gives precisely \(R_E\) from arc to common raw labels on the wire side.

For a single motion with common source let \(j_c\) and
\(j_a\) be the common and continued arc markings at the same physical
endpoint of the receiver. They lie in the same geometric frame
component, so \(j_a=j_c g\). The Taylor matrix in the arc marking is
\(\Pi_g^{-1}\) times the one in the common marking. The source
matrices coincide. The permutation from arc to common labels is
therefore \(\Pi_g\), with \(g=j_c^{-1}j_a\) on wires. For the two
motions the geometric factors commute and their product is \(R_E\).

This comparison intertwines the \emph{full} quotient readings. Write \(j_0\) for the quotient
marking at coincidence and set
\[
   L_{\rm diag}=j_0^{-1}\pi_0a_0,\qquad
   R_V=(\sigma j_b)^{-1}\tau_V(\sigma j_0).
\]
Functoriality gives \(\pi_{\sigma b}\tau_E=\tau_V(\sigma\pi_0)\) on path classes, hence on
their linear span. In the finite coordinates we obtain
\[
                          L_bR_E=R_VL_{\rm diag}.
\]
This also identifies the image lattices, so that both the kernel and every inverse image of a
divisibility subgroup correspond. Continuing through a shift conjugates these identifications
by the small transports used on the two diagonals.
More explicitly, let \(D_h\) be the continuation from the common undisplaced physical point
to the shifted point in the split product of disks at the receiver. In that trivialization
the two raw markings on copy \(h\) are \(D_h(\sigma a_b)\) and \(D_h\tau_E(\sigma a_0)\).
Thus their relative matrix is
\[
 (D_h\sigma a_b)^{-1}D_h\tau_E(\sigma a_0)=R_E .
\]
This equality holds on the entire register, including the terminal sheets. In particular
the relative matrix preserves the diagonals coupling distinct shifts. The scalar input has
the same Tate index \(M\) in every row, independently of the output offset.
Applying the identity to the empty path gives
\[
                     L_b R_E u_\Delta=(\sigma j_b)^{-1}\tau_V(\one).
\]
This follows by applying \(\sigma\) to the identity defining \(L_b\) in the abstract finite
coordinates, since the empty path is fixed and the transports commute with projection. With
short initial and terminal paths \(\beta,\alpha\), respectively, the raw path is
\(\alpha\beta^{-1}\), and prepending \(\beta\) gives \(\alpha\). Thus continuing both markings
at nonzero initial displacement leaves the formula unchanged. It also applies to every shifted
branch by continuation from the identity. The common Tate factor on a scalar input and on the
augmentation of a vector input acts by the same unit.

At the scalar positions use the identification of
\cite[proof of Proposition~10.4]{PS}. To check it when the
ramp also specifies a path endpoint, the matched depth of
\(v\) at \(p\) is \(k^{s_{\rm sc}-a_{\rm sc}}\) up to rounding.
All the translated or recoded endpoint units are in the
open unit disk about one, as are the clocks at \(t_*\).
The digit value is a unit with its fixed roots. Hence the
nonconstant binomial roots on these disks use \(p\nmid 2^\nu\),
and every polylogarithm argument has norm \(<1\) by its
positive ramp power and nonnegative \(t\)-power. Choose
the arc root of \(t\) at \(t_*\) to be the embedded fixed
root. This is a permitted specialization of the open disk.
The two ramp Taylor matrices use the same nonzero ramp
value, holding the already reached path endpoints and other
torus coordinates fixed. The absolute Taylor matrices of a
path movement likewise hold the other endpoint fixed.
Thus their coefficients agree separately after the indicated
changes of marking. The derivatives defining the two sets of
modes are taken separately.
The common scalar input is a single Tate line on each ordinary
position, so that logarithmic changes of the output do not
translate this input. On a path position the residual input
change is the same Tate unit times \(R_E\). The zero output
remains zero. This gives the asserted wire identification
before the limit.

\subsubsection{Realization and the order of the tests}
The law of \cite[Theorem~1.3]{SA} has a pointwise upper
inequality simultaneous on its support for integral placed
tensors and scales. We use the joint sampling with archimedean
data of \cite[\S7.1]{PS}. The organization follows the comparison
at several receivers with one complex realization in
\cite[Proposition~18.1]{Dav} and the abelian case in
\cite[Definition~7.1 and Theorem~11.8]{ChA}. Here the lists
must include the two endpoint actions, the based quotients and
the two-step moments.

Use three lists as in \cite[Table~1]{PS}. In Common~1 include the ordinary unguarded products
with all witnesses, the base and monomial tests and the two short restrictions specified below
for every request. In Common~2 use the independent scalar calculations, including the guard
with the smaller unit output in \cite[proof of Proposition~12.5]{PS}. Enlargement of this
output uses Common~1 on the unrestricted blocks as there. On the arc include the enlarged
product, the unit, paired and auxiliary rows, and also the entire ordinary unguarded product in
the marking at the origin. Include here the original rows with their original codes, before any
correction, without simplifying them by identities special to \(t_*\). Prescribe the
approximation and its equations before sampling the candidate. Only the specializations of the
error variables in the arc expressions may depend on that choice.

In each list take the self-shears, the two full anchor rays, the subgroup readings at positive
integer times, the required arrow shears and the joint lower and upper controls of
\cite[Propositions~7.5 and~7.8]{PS}. Include the products with independent copies, the changes
of placement and the output-reading tests of \cite[Proposition~10.4]{PS} for scalar extensions.
Close the prescribed lists under the finite constructions of \cite[\S8.5]{PS} in their
respective labels. In particular the line used in the arc calculus is always the fixed empty
line. At infinity one can apply the same finite calculus in geometric labels after realization,
since the geometric caps hold for every prescribed control at fixed \(k\). No arithmetic
comparison of the final projection is needed.

More precisely we use the convention of the paragraph on a single
list of tests in \cite[\S12.5]{PS}.
Every product needed for the linear operations at one receiver
is prescribed in arc coordinates. This includes, on fresh copies
as necessary, the smaller polynomial output and its unrestricted
unit extension, the guard, and the corresponding larger objects.
In particular the product used to pull back the two extensions
has its \emph{own} joint lower tests in the arc list. Control of
its separate factors alone is not the reason those tests hold.
Here the two-variable subsystem is obtained from the arc formulas
by omitting the other logarithms. This takes no new candidate data.
Products use the union of the end gates on disjoint slots, and
the single-operand reductions below remove these gates also
for this product.

The two common lists supply distances for designated readings
and vanishing displacements for designated arrows. Relabel their
receiving operands to the arc operands as explained below, using
the same relabeling on the source and target of each shared
coordinate map. A shear for a map \(f\) is thereby carried to the
shear for \(R_2 fR_1^{-1}\), in the corresponding label changes
\(R_1,R_2\). For the smaller output inclusion this gives the original
coordinate map, since the extra translations act trivially
on the smaller polynomials. Consequently the common inclusions
and equalities used in (ii) below hold on the very factors used
in that pullback. The one-sided comparison suffices on
the mixed product.

\smallskip\noindent\emph{One field and three lists.}
Fix the orders and a band covering the finitely many marker
shifts. Fix a finite stage of the prescriptions. It includes the
two orders of each increment, finitely many rational thresholds,
the required positive reading times, all accuracies used in the
finite presentations, and a finite product of lists of exponents
and seed amplitudes. All the instructions below apply for each
combination in that product.
Include from the start the recentering depths and widths, the
finite row approximations, the numbers and positions of all
auxiliary slots and the comparison of two disjoint placements
of the entire auxiliary block, modes included. Use finite
prefixes of countable lists as in \cite[\S8.5]{PS}, with dense
rational lists of the two exponents and all retained dyadic
amplitudes tested in combination. For fixed accuracy and
recentering interval the bounds for all these rows are uniform
over those exponents and amplitudes by the chains through the
origin in \cite[\S8.4]{PS}. All choices affecting an arithmetic
row are made from the retained prescriptions.

At level \(2^\nu\) fix the two source markings for each factor
and choose the geometric frame torsors through these markings.
Choose their group algebra frames, their inverses and the
coincidence data once. In particular, the arc Taylor series
use the fibers above the fixed origins, with these same frames.
They are defined before the list of candidates is sampled.
For a candidate in the first common list use the expansion of
the same frames at its chosen lifts. At the receiver the two expansions are compared
on the split disk, with the change of trivialization calculated
above. All frame coefficients required for all orders belong to
a finite field extension once the frames and center lifts have
been chosen, by the implicit function theorem for an \'etale
presentation. Take the compositum with the finite fields for the
candidates, the scalar roots on the fixed meshes and the fixed
fiber preparations. This is a number field for each \(k\) and
finite stage, independent of \(n_*,B_{\rm cl}\). The large
degree of this compositum never occurs as a density loss.
At infinity only the embedding for the fixed preparations is
prescribed. At the receivers the extra digits of the lifts are
left free.

The three lists impose the following arithmetic tests.
\begin{enumerate}[leftmargin=*,label=(\roman*)]
\item On the first list use the same unguarded product for the
two tests of each short interval. Its equations and its markings
are fixed once the candidate and the starting sheet are specified.
Both subgroups are prescribed before the receiving embeddings
are sampled. The number of intervals is bounded for fixed
orders and \(\epsilon\). Such a test may depend on the chosen
sheet through its specified digits.
\item In Common~2 use the unit in the two logarithms of the ramp
and digit variable. Common~1 identifies \(O|_{\Gamma'}=O'\)
on the unrestricted output spaces. Pullback to \(U_g\) at the
receiver now gives equality at zero output as proved at the end of
Section~\ref{sec:scalarcode}. Thus only the second density bound
is charged for the guard depth \cite[Proposition~12.5]{PS}.
\item On the arc retain the original and corrected expressions
separately. The fixed germs, including the chosen equations at
scale \(k\), their digit codes and the prescribed witness maps,
use no sampling data. For the row formula in
\cite[\S8.2]{PS} only the mixed log volume has a positive
sign. The two subtracted log volumes are single-operand terms.
Removing the final isometry, with its determinant correction,
leaves common tests on the seeds and templates for these terms,
as in \cite[\S8.4]{PS}. Thus the pointwise upper estimate at
the arc values is used only with the positive sign. In
particular it is neither averaged against a conditioned law
nor used to subtract the length of a varying kernel.
\end{enumerate}

\smallskip\noindent\emph{Losses and simultaneous success.}
Write \(\Delta\) for the coefficient cost in \cite[(8.3)]{PS},
and let \(H=1+\operatorname{ht}(b')+\log k\). Constants in
this paragraph may depend on the fixed orders and finite
stage. Always take the cloud limit at fixed \(k,n_*\) before
taking a supremum over replica numbers. The preceding
estimates apply also to the inverse gates. In particular
\[
 \mathcal D_1 k^{a_{\rm sc}}
 \left(k^{-1}+H(R_*^{-1}+k^{-s_{\rm sc}})\right)
 \ll k^{\alpha-1+4a_++C'\epsilon+o(1)} .
\]
Here \(H\le\rho k^\alpha\) and \(H\ge1\). The scalar
expressions permit replacing \(4a_+\) by \(10a_+\), still
giving a strict saving. For the seed alone the loss is
\(O(\mathcal D_1 k^{a_{\rm sc}-1}(1+\log k))\).
In the second comparison the guard contributes at most
\(O(\mathcal D_2(1+\log k)^C/H_k)\), tending to zero by
choice of \(H_k\). These are bounds for
\(\mathcal D_i k^{a_{\rm sc}}(k^{-1}+\Delta)\).
For the arc check the exceptional \(t\)-slope at the
receivers separately. The endpoint frames have zero
\(t\)-slope and no poles. For the scalar motion use its
own mode count \(\lambda D_*\asymp R_*k^{-9}\), so the
normalized pole term is
\(k^{a_{\rm sc}}\lambda O(D_*)/R_*=O(k^{a_{\rm sc}-9})\).
The error variables have no poles. Their prescribed depths
and those of the other variables give the remaining estimates
in \cite[(8.4)]{PS}. The scaled log norms on the good events
are bounded uniformly for the retained exponent and amplitude
choices. The number of scalar operations is counted after
collecting each code into one gate. Even when the number of
its summands grows, only a bounded number of elementary wire
groups and of successive transport gates occur. The modes
have log dimension \(O_k(1+\log(n_*B_{\rm cl}))\) at fixed
orders. Thus the bounded format and normalized dimension
conditions of \cite[\S8.1]{PS} hold. The residue tests use
the whole product, before projection.

For precision, let \(\tau>0\) be fixed and let a bit at level
\(n_*=2^d\) record success of the entire finite stage, with
row errors at most \(\tau R_*\) outside a set of private
phases of measure at most \(\tau\). Use the conditional law
for each requested embedding above, the identical law of
functionals given the embedding, and one joint set of roots
and generic phases for each receiver. Draw one complex embedding
independently and uniformly in the indicated packet, testing heights
for the sampled candidate. Use a single common geometric functional.
Use the same sample across the replica levels as in
\cite[proof of Proposition~8.5]{PS}. More explicitly, at each
\(B_{\rm cl}\) sample the local functionals over the embeddings
at parameters \(A B_{\rm cl}^{-1/2}\) for \(A=1\) and each
retained \(A=k^{a_{\rm sc}}\), with one parameter at all places
in each bridge. At level \(n_*\), on a placed tensor with
positions \(\mathbf z\) use
\[
  P_{v,A,n_*}(T;\mathbf z)
   =n_*^{-1/2}P_{v,A,1}(T;\sqrt{n_*}\,\mathbf z).
\]
The parameter is now \(A\lambda\) by \cite[\S7.1]{PS}.
The temperature positions are \((0,\lambda t)\) at both places.
Use the same geometric functional by homogeneity. In particular
the archimedean thermal data defining the grid are common to
all successful levels.
Use \(A=1\) for the desired archimedean reading and
\(A=k^{a_{\rm sc}}\) for the desired reading at \(p\), retaining
the unselected places at the respective parameter for each
global estimate.

For a common row
\cite[Proposition~8.2]{PS} and Markov's inequality give failure
probability, including the random phase, at most
\[
 O\!\left(\mathcal D_i k^{a_{\rm sc}}
        (k^{-1}+\Delta)/\tau\right)+o(1).
\]
For type two, take the conditional expectation of the failure
indicator given the embedding. This is the \emph{same} function, valued in
\([0,1]\), for all candidates and requests. Apply the averaged density
estimate to it \emph{before} taking a union over requests.
For type one the uniform bound holds at each specified candidate
and sheet. In neither case is there a factor equal to the number
of candidates. At infinity use the unconditioned estimate up to
the fixed field factor, including the algebraic height tests.
Use the pointwise estimate on the arc at \(p\) as above.
These estimates bound the joint probability of failure for the
ordinary tests. We include the control tests before passing to the
exceptional set of private phases.

\smallskip\noindent\emph{Simultaneous control tests.}
The two short subgroup readings are fixed before sampling. For
controls on a fixed product an index can depend on the full
marking. We use the intersection argument of
\cite[Lemma~18.1]{CMT} and \cite[Lemmas~11.6--11.7]{ChA}.
The uniformity of its input for the present path systems is
verified next.

Fix an original product, with all its partners and an anchor,
in its arithmetic labels. At fixed \(k\) take as \(G\) the finite
group of functions from the product label to permutations of a
fresh cold label, or the group of translations of a designated
label by functions of a fresh hot label. Use the same action on each
position of the string of length \(n_* B_{\rm cl}\), and the
identity on all mode and ancillary slots. In particular the
group itself does not grow with either of these two parameters
(\cite[\S7.4]{PS}). A fresh anchor of variable order
\(2^j\), \(j\le j_*=O(\log k)\), can first be given an extra
independent factor of order \(2^{j_*-j}\) at the same temperature.
By \cite[Proposition~7.3]{PS} the product is the full anchor.
Let the control ignore the extra factor and leave it unchanged,
then cancel that factor by product isometry. We keep
the operand, its placements and the fields unchanged. For each
\(g\in G\) retain together all the rows for the displacement at the
current stage, in both orders and at all retained precisions.
Postcomposing the final gate with the corresponding permutation
reorders rows and the inverse reorders columns, preserving the
norms, coefficient bounds and absolute determinant.
For the mixed volume we must also control relative matrices.
Indeed distribute the final permutations and shifts to the
leaves of the two expressions, with shared rounding choices.
As in \cite[\S8.4, pivoting the row systems]{PS}, following
\cite[\S13.3]{MP}, removing the column gates and scores
leaves \(L\otimes1\) for a rational matrix \(L\) independent
of \(g\). Its equation rows and final output are jointly
surjective. Inductively, after solving the child equations,
a join can realize a desired output \(z\) by taking child
outputs \(z,0\). At a meet with prescribed difference \(d\)
take \(z+d,z\), using the second output as the common
value at difference zero. The same argument covers the
last join. It applies also after retaining a sublist of
these rows. Choose the pivot columns in \(L\) once.
When the gates are restored and the pivot blocks
normalized, a nonpivot block is a fixed scalar times
\[
   V_i^{-1}\Pi_i^{-1}\Pi_j V_j,\qquad
                      \Pi_i,\Pi_j\in\{1,\Pi_g\},
\]
where \(V_i,V_j\) are unpermuted gates. The two middle
permutations have norm one and contribute no pole or slope.
The same convolution bound therefore applies for every \(g\),
and the mean log determinant cost of pivot normalization
is unchanged. No pivot has been selected at an evaluated
embedding.
The chains
through the origin and hence the cutoffs, mesh and tail bounds of
\cite[\S8.4]{PS} are uniform in \(g\). In Common~2 the product and
the whole indexing group are independent of candidate and sheet.
In Common~1 we may fix both before this argument. For the arc
the same one-sided estimate applies to each permuted product.

For a fixed finite stage, let \(\omega\) denote the sample before
the private phases \(w\), with their common probability law
\(\nu\) on the root cover. For a control group \(G\) put
\[
 Z_G(\omega,w)=\frac{1}{\#G}\sum_{g\in G}
    \one_{\{\text{some required test for }g\text{ fails}\}}.
\]
The event in a summand includes both orders of every increment,
every retained precision and all required place tests for that
product. Denote failure of any ordinary test by \(E\).
For Common~1 form this average conditionally on candidate and
sheet, then integrate. For Common~2 apply the averaged density
bound to each fixed index before averaging over \(G\).
The preceding uniform estimates give
\(\mathbb E Z_G=o_k(1)\) and \(\Pr(E)=o_k(1)\) after the cloud
limit, uniformly in the replica level in the order specified above.
Define \(B_\omega\) and bound its measure as follows.
\begin{align*}
 B_\omega&=\{w:(\omega,w)\in E
               \ \text{or some } Z_G(\omega,w)\ge 1/4\},\\
 \Pr_\omega\{\nu(B_\omega)>\tau\}
 &\le \tau^{-1}\bigl(\Pr(E)+4\sum_G\mathbb E Z_G\bigr).
\end{align*}
This follows by integrating the indicators in \(w\) and applying
Markov's inequality. The sum is over the finite list of products
and control types, with no factor for the size of a group.
Use \(\nu(B_\omega)\le\tau\) for the joint success bit.
At the geometric realization step include all the displacements
at this fixed \(k\). Each vanishes on the ideal recentered product
by the finite permutation argument in the proof of
\cite[Proposition~7.8]{PS}. Finiteness here increases only the
geometric threshold.

At the chosen level, after the private phases are selected, the
successful subset of \(G\) is fixed on a member of the cloud
ultrafilter. For any \(g\), even one chosen at this point, there
is an \(h\) with \(h,hg\) both successful since more than half
the indices succeeded. For the same receiving operand \(x\),
\[
 d(x,gx)=d(hx,hgx)\le d(x,hx)+d(x,hgx).
\]
Apply the deterministic passage from rows to distances in
\cite[\S8.4]{PS} to the two successful indices. Indeed, along
any sequence of scales one can take \(g=g_k\) maximizing the
displacement and use the corresponding \(h_k,h_kg_k\).
Each fixed precision eventually holds for both sequences with
the same cutoffs and mesh. At infinity either displacement is
bounded by twice the geometric approximation error plus the
realization error. Hence the supremum tends to zero in the
stated outer limit. This uniformity concerns controls on the
prescribed product and leaves the subgroup readings fixed.

Take finite stages exhausting the prescriptions, with tolerance
\(1/m\) at stage \(m\). Choose increasing thresholds in \(k\)
so that the cloud limiting success probability is at least
\(1/2\) for every fixed \(d\) at that stage. This is possible
by the uniform bounds after the cloud limit. Increase the
thresholds also to make the normalized errors required to vanish, with
their stated density factors, at most \(1/m\) on the retained
good events. At fixed \(k\) use the largest retained stage.
Include a growing finite list of the template conditions in
the bits before conditioning on the transport angles. As in
\cite[proof of Proposition~8.5]{PS}, first take an ordinary
sequence of cloud indices realizing the cloud limits of the
countably many level probabilities and template conditions
by diagonal extraction. Apply
\cite[Lemma~8.4]{PS} to these \emph{joint} bits, on the common
torus of nonprivate transport angles. This fixes the angles
and gives one increasing sequence of cloud indices on which
each of infinitely many levels is eventually successful.
A further subsequence fixes the candidate, sheet and embeddings
on the finite data field, preserving eventual success at
every one of these levels.

\smallskip\noindent\emph{Attaching the geometric tests.}
The grids are now available. Choose the limiting generic scale
exponents and approximate them from the retained lists. Use the
same exponents on every occurrence. For each fixed accuracy and finite group of comparisons use
one of the prescribed recentering intervals and a prescribed
number of ancillary placements large enough for the bounds below.
Keep this choice fixed through the limit in \(k\). The tail
tests and the phase nets for the fixed fibers may now be added
to the geometric diagram, since they leave the arithmetic rows
unchanged.
In particular a known ancillary factor at
distance \(C\) from its origin contributes at most \(C/\sqrt q\)
after the successive geodesic means over \(q\) disjoint
placements. Make this choice before the end gates. The mode
amplitude can tend to zero sufficiently slowly along the
retained dyadic lists for all finitely many seeds at once.

More explicitly, for a fixed list let \(\epsilon_k\downarrow0\)
majorize twice the largest ratio of a seed hole energy in raw
units to \(k\log k\), with the covering degree already divided out.
This bound is uniform in the phases and can precede the choice of
amplitude by \cite[\S11.5]{MP}. Allow realization error up to
\(\epsilon_k k\log k/2\) for each such energy.
With retained amplitudes down to \(2^{-J_k}\), use the smallest
dyadic amplitude \(\theta\ge\max(2^{-J_k},\sqrt{\epsilon_k})\).
Then \(\theta\to0\) and the seed leakage bound
\(O(\epsilon_k/\theta+\theta)\) tends to zero. On the common root
cover refine the phase net until every seed expression and squared
diagonal used in its recovery vary by at most \(1/k\), uniformly
in the replica level by \cite[Lemma~11.3]{MP}. The constant disk
value has just one name in this diagram. Distinct lattices, twists
or shifts carry separate names unless identified explicitly.

For a seed occurrence let \(a\) be the length of the external
reading measured from the origin, \(d_*\) its displacement and
\(Z\) the fixed extension factor in the construction of
\cite[\S11.6]{MP}. With the nearest-net-point law, the mean square
error in that occurrence is bounded by
\[
 a^2/Z^2+\mathbb E\,|2a^2-d_*^2|+o(1)
                  =a^2/Z^2+o(1).
\]
The bound for \(a\) is fixed at the chosen accuracy and width.
Choose \(Z\) as part of the prescribed expressions to make the
sum of the bounds \(a/Z\) small over the occurrences. A common
angle is allowed, since each projection from a common root cover
has uniform marginal and the root mean squares add as upper
bounds by the triangle inequality. There is no factor equal to
the cardinality of the net.

At fixed \(k\) form the union of the seed diagrams, the lifted
hole data on the finite covers, the two cap and exchange tests
for each motion and the indicated reading and shear comparisons.
Include the passive states when a factor is stationary.
The monodromy permutations act on the finite bands. Each
repeated operand uses one representative, with fresh copies for
independent tensor factors. The diagrams use a common ray time
and disjoint extra spectators, with the old spectators padded
by their reference states. All the energy tests concern finite
tuples on fixed covers at this stage. In detail let \(x_e,y_e\)
be the two actual boundary values of the field for a motion \(e\)
on its connected trivializing cover with group \(G_e\). In the
trivializations at the lifts use
\[
   \big((\Pi_g^{-1}x_e)_{g\in G_e},(\Pi_g^{-1}y_e)_{g\in G_e}\big)
\]
and take its transport energy divided by \(\#G_e\). The two
endpoint motions give separate tuples. The scalar motion on a
path row uses the entire register, with monodromy induced by
the scalar action tensored with the identity on the path lattice.
In particular the tuples use the actual field values before
any substitution of an approximating seed. In the fixed diagram
include distances from these values to the corresponding
intermediate states. No quantitative estimate for changing a
boundary energy is deduced from vanishing signal distance.
For example, require
the excess in degree-normalized raw energy to be at most
\(k^{-12}\) for each endpoint and scalar transport. Its
contribution divided by \(\lambda D_*R_*\) then tends to
zero for both mode choices. Indeed it is
\(O(k^{-13}/\sqrt{\log k})\) for the endpoint and
\(O(k^{-5}/\log k)\) for the scalar motion, since the
denominators are respectively comparable to \(R_*\) and
\(R_*^2 k^{-9}\). The accuracy at a given \(k\)
can be reduced further for any of the finitely many comparisons.
By \cite[\S H4c]{AC} and \cite[\S11.4 and the end of \S11.7]{MP}
this union can be realized at \emph{every} sufficiently high
dyadic level. In doubling use only the completed centered
states. Choose a successful level above this threshold, then
choose one sufficiently low old bottom and fresh finite
representatives at that level. Only now form the actual Taylor
operators, with fresh modes for each motion. They need not
commute with doubling.

After padding by origins, successive errors along each path
add by isometry.
For consecutive gates with output \(Y_i\) and next input
\(X_{i+1}\), and shared state \(Z_i\), the intervening cost is
at most \(d(Y_i,Z_i)+d(Z_i,X_{i+1})\). These comparisons cost
\(o(1)\) plus realization error by the equal-flag identification.
Each hole energy is still computed on the original field values.
Errors on products add by varying one factor
at a time. The lifted hole comparisons and the calibration
above apply to full states. For the scalar output readings
include the additional preserved partitions. A quotient with
\(b\) cyclic generators incurs a carry error at most
\(2U\sqrt{b\log 2/\log k}+o(1)\) at fixed recentering width
\(U\), by the argument preceding \cite[Proposition~8.6]{PS}.
Here \(b\) is bounded even for the last short interval.

For each required geometric comparison \(i\) with tolerance
\(\eta_i>0\), let \(u_i\) be the sum of the root mean square
bounds for its successive errors, including errors on all factors.
Minkowski's inequality bounds the root mean square of the total
error by \(u_i\), even for dependent occurrences.
For all the controls of one product count a single error.
By isometry their maximum displacement is bounded by twice
the error of that product plus the maximum realization
error, prescribed at fixed \(k\) for the entire finite group. Choose the
accuracies and extension factors for the fixed finite list so that
\(\sum_i(u_i/\eta_i)^2<1/4\), allowing a strict margin for the
vanishing errors. The simultaneous geometric inequalities then
hold on a closed set of private phases of measure greater than
\(1/2\) for all sufficiently large \(k\), by the second moment
bound. At each eligible cloud index intersect this set with
the arithmetic success set of measure at least \(1-1/m\),
\(m>2\). Choose a phase in the intersection. Compactness of the
common root cover and \cite[Lemma~11.3]{MP} identify all limiting
seed expressions at a single limiting phase. The later gates
are isometries independent of this private variable.

Finally the two placements of each entire auxiliary block
approximate the same state with origins in those slots.
The comparison of their distance and the support argument of
\cite[Proposition~8.6]{PS} remove the auxiliary block in the
outer limit. This takes the \(k\) limit before increasing
the recentering width or improving the geometric accuracy.
We obtain the joint metric hypotheses of
\cite[Proposition~7.8]{PS} by \cite[Theorem~8.1]{PS}.
All references to equality of sizes below concern this same
realization at each receiver.

We explain precisely what passes between lists. At a given receiver use the same local
functionals, dilations, phases, root choices, shared seed expressions, placements and mode
registers. The chosen errors make the corresponding physical endpoints identical, also after
the prescribed shifts. Use the same algebraic frame for the two expansions of each motion. The
preceding Taylor-matrix computation leaves only the final active permutations.

In the scalar ramp keep the path endpoints fixed, making the identification \(u=v\) on the
resulting functions. At both ends of this ramp all polylogarithm arguments have norm less than
one. Use one receiving embedding per request throughout. Relative Taylor coefficients agree
in common root markings, including those for \(t_*\). By \cite[Lemma~10.1 and
Proposition~10.4]{PS} a change of roots gives \(T'_{ab}=C_b T_{ab} C_a^{-1}\). Use the same
change on every shared coordinate. Intermediate changes cancel, so no root condition on the
embedding is needed. A
simultaneous path change commutes with the scalar translations and shears tensored with the
identity on the path lattice. Hence the two actual unguarded expressions are isometric by
relabeling, with the identity on the additional registers, before taking limits. The relabeling
respects forced copies, length restrictions, augmentations, selected sheets and zero outputs.

For a full wire isomorphism \(\mathscr R\) carrying a subgroup \(D\) to
\(\mathscr R D\), the dual permutation is \(\lambda\mapsto\lambda\circ \mathscr R^{-1}\).
Restriction to \(\mathscr R D\) after this permutation is restriction to \(D\)
followed by the induced dual isomorphism. Thus the reading partitions
correspond, including their fibers. At each fixed reading time the
distances agree in the limiting metric by the last paragraph of
\cite[\S8.5]{PS}. The change of the Taylor matrices is exact before
the limits. The cyclic sections of the reading templates incur the
vanishing error estimated above. Thus the specified readings
have the same sizes in the two calculi. In particular a needed ordinary inclusion can be tested on the graph with a second
copy of the target, by the matching formula of \cite[Lemma~7.6]{PS}. Equivalently one may use
the corresponding shear with all labels changed together.

\paragraph{The simultaneous comparison.}
Fix the orders and all requests. Along the limiting sequence of
\cite[Propositions~8.5--8.6]{PS} the preceding construction gives
one conjugate of one candidate at infinity and a receiver for each
translate. Repeated operands use the same copies, including across
the displacements. On the specified products the common distances
agree and the arc distances satisfy the upper bound of
\cite[Proposition~7.8]{PS}. The two subgroup readings in each short
interval use only the sampled digits, while the change of coordinates
uses the entire band. The scalar guard comparison with the smaller
output is independent of the candidate.

The lower bound for an arc restriction counts all the
witnesses. Passing to the image requires an upper bound
for the kernel of the retained map.

\subsection{The lower and upper bounds for the column space}\label{sec:costs}
We use \cite[Propositions~7.5, 7.8 and~9.1 and Lemmas~7.6--7.7]{PS}. An object on a wire \(A\)
has size denoted by vertical bars, and \(m_U(S)\) denotes the size of its restriction to
\(S\subset A\). For a product \(U\), literal wire restrictions \(S\subset A\) and retained map
\(f:A\to C\), put \(K=(f|_S)_!(U|_S)\). The witness formula is
\[
                m_K(T)=m_U(S\cap f^{-1}T)-m_U(S\cap\ker f).
\]
In particular a restriction on retained coordinates is imposed on the full product before
forgetting any witness. In our ordinary system \(f=c_0\). Denote its unrestricted image at the
common infinite place by \(K_c\), and its image in the \emph{arc labels} of receiver \(i\) by
\(K_i^{\rm arc}\). Write \(\ell^0\) for the line on both copies generated by the empty path in
these labels.

In using the paired-image calculation above take a single joint scalar column for each list on
a shared input, with the actual outputs zero in the solution. Pullback along input arrows and
taking the row of independent inputs give the required scalar equations modulo the output
object by \cite[Lemma~7.7]{PS}. In particular there are no unconstrained intermediate output
coordinates.

Put \(N=Z^+|_{c_0=0}\), \(N_1=N|_{\mu=0}\) with all \(\mu\)-coordinates set to zero, and
\(N_2=N_1|_{z=w=0}\). Projection from \(N\) to the ordinary jet inputs lands in \(A_{\rm
jet}^0\), by \(\mu_0=\aug c_0\). On \(N_1\), each auxiliary guard lies in
\(D_0=\ker\langle1\rangle\). For one guard the joint vector of its unit and all attached
coefficients has rank at most \(2\eta M\) and its unit alone has this rank. The kernel
argument above shows that every attachment vanishes modulo its output object on \(D_0\).
The auxiliary rows therefore force \([1]w_{\lambda,\alpha}=0\), so the projection from
\(N_1\) to \((z,w)\) lands in \(Z^{\rm base}\). On \(N_2\) the remaining guards also belong
to \(D_0\) by their unit matches. Projection to all guard inputs is injective there, since
all other entries are forced copies or actual zero outputs. Taking image sizes gives
\[
 |N|-|N_1|\le |A_{\rm jet}^0|,\qquad
 |N_1|-|N_2|\le |Z^{\rm base}|,\qquad
 |N_2|\le N_g(|U_g|-2\eta M).
\]
In particular the second projection retains the actual \(w\)-coordinates, including their freedom in \(\ker[1]\).
This proves \eqref{eq:kernelbound}. The two ordinary subtracted sizes are common by
their zero and unit readings, and the guard size and unit rank are common by \cite[Lemma~12.4
and Proposition~12.5]{PS}. This proof uses exactness for scalar columns alone.

In particular, writing \(c:Z^+\to\ell^0\) for the retained
coordinate on the arc at this receiver, we have
\[
  m_{K_i^{\rm arc}}(\ell^0)\ \ge\ |c_!Z^+|
  =|Z^+|-|N|\ \ge\
  |Z^+|-|A_{\rm jet}^0|-|Z^{\rm base}|
                   -N_g(|U_g|-2\eta M).
\]
The first arrow into the ordinary line restriction comes from
forgetting the new witnesses only after the unit matches have
implied the ordinary equations. None of the three subtracted
terms uses a lower estimate for a varying arc kernel.

For the flag calculation recall the input marker \(I=200M+E_+\) and let \(J\) be the right
endpoint of a sufficiently large band. For a descending flag \(F\) on \(H\) we use
\[
             h(F)=\sum_{a>0}\dim F^a-\sum_{a\le0}\codim_H F^a .
\]

\smallskip\noindent\emph{Cancellation of the witness sizes.}
Take the lower estimate for the entire arc restriction and subtract the preceding upper bound
on its kernel, using the size formula of \cite[Proposition~9.1]{PS}.
In the underlying subspaces forced copies are counted once. Relative to
the zero-coordinate raw subspace, \(A_{\rm jet}^0\) and the separate guards, there is one more
direction. Indeed the line parameter is identified with \(\mu_0\) by augmentation, and it lifts
in the empty variable of the empty family, with its forced augmentation coordinates. This
direction has marker \(I\), since augmentation is one and all other path weights are
nonpositive. Thus the additional marker contribution in the two orientations is \(2(J-I)\).

At nonpositive active steps the reverse rows of offset \(D_{\rm tot}\) impose no conditions and
the ordinary first family has only its length requirements. The remaining centered rows concern
separate extra variables. At a given displacement and basis element, translation of monomials
to the center is triangular invertible. Each centered variable is then subject only to its
indicated Hodge step, since derivatives of a centered monomial give lower centered monomials
and the offsets increase by the same amount. These dimensions are independent of the center.
Scalar zero-output rows of offset zero are free at these steps. Hence the codimensions in the
preceding difference cancel. For \(1\le a\le R\) each distribution \(\mu\) of order at most
\(R-a\) lifts as above, with the base witnesses added independently. The guard matches
determine the guard inputs by the common nonzero rescaling of \cite[(12.7)]{PS}. The extra
freedom over \(A_{\rm jet}^0\) is \(\mu(1)\), giving at least one step in each orientation.
Above \(R\) retain the base witnesses alone. Their dimensions agree at the two centers by the
raw calculation. The unit matches remove exactly the active contributions through \(M\)
assigned to each guard, and we retain its original dormant contributions. Thus each guard
contributes \(|U_g|-2\eta M\), exactly the amount subtracted for it.

On both dormant factors discard the scalar extensions and small displacements in the ambient
flags. Return the initial points to their starts and keep the actual terminal points. The
zero-coordinate raw steps then have the same dimensions at the two centers. Indeed the length
subspaces are strict, and the empty variable in the empty family maps onto the corresponding
target Hodge step by strictness of the based quotient. The other terms of \(c_0\) map into that
step. Through \(M-d_0\) this step is the full target, so one can vary the line parameter and
take its augmentation for \(\mu_0\). At the remaining positive steps use just the two
zero-coordinate subspaces. At nonpositive steps the codimension difference is again zero. 
Write \(h_s,h_m,h_d\) for the three index sums,
and take differences from the sum of the corresponding quantities
for \(Z^{\rm base}\), \(A_{\rm jet}^0\), and \(N_g\) independent
copies of \(U_g\), using the common measurements for the first two.
The preceding step counts give
\[
   \Delta h_s\ge R-N_gM,\qquad
   \Delta h_m\ge M-d_0,\qquad
   \Delta h_d\ge M-d_0 .
\]
In the kernel estimate the subtracted guard term is smaller than
\(N_g|U_g|\) by \(2\eta N_gM\). This cancels precisely the negative
guard term in \(2\eta\Delta h_s\). The remaining marker difference
is \(2(J-I)\). Since the two dormant coefficients sum to
\(1-\eta\), the guarded image gives
\begin{equation}\label{eq:one-line}
          m_{K_i^{\rm arc}}(\ell^0)
                  \ \ge\ 2(J-I)+2\eta R+2(1-\eta)(M-d_0).
\end{equation}

\subsubsection{Short readings, addition and projection}
The use of short intervals and of projections in this argument
follows \cite[Lemma~12.1 and \S\S17--19]{Dav}.
There the primitive kernel lines give a determinant of bounded
valuation. Here we allow a loss of \(o(\log k)\) in the valuation
and use one integral projection for both orientations even
if their saturated images modulo two differ.
Write \(C\) for the direct sum of the two copies of the target lattice modulo \(2^L\), where
\(L=O(\log k)\) is the band length. Take \(C_q=2^q C\). Divide \(0\le q<L\) into a bounded
number of intervals \([q,q')\) of width at most \(b_k-O_j(1)\). Put
\[
 A_q(\ell)=((\ell\cap C_q)+C_{q'})/C_{q'},\qquad
 \gr_q K=(\operatorname{pr}_{q,q'})_!(K|_{C_q}).
\]
The map \(\operatorname{pr}_{q,q'}:C_q\to C_q/C_{q'}\) is the quotient.
The signs in \(\ell^0=\ell^0_+\oplus\ell^0_-\) label the two
real lattice copies of a complex wire. We double the same arithmetic
instructions on these copies, with an independent coefficient on
each line. The two conjugate directions of the Hodge grid are used to
compute sizes at infinity. No splitting into Hodge summands is made
on the finite wires. We may choose the lifts of the two column lists
separately, as their prescribed reductions determine the lines.
For the line restriction use the induced flag \(\ell\cap C_q\). Grading its inclusion gives an
arrow
\[
       \gr_q(K|_\ell)\longrightarrow(\gr_q K)|_{A_q(\ell)} .
\]
On wires the kernel before passing to the quotient is
\(\ell\cap C_{q'}\), so the arrow is injective. Its source has
size at most that of its target. The inequality can be strict
since a lift in \(C_q\) need only lie in \(\ell\) modulo \(C_{q'}\).
For example on \(C=(\Z/2^{2d})^2\) the subgroups
\(\langle(1,2^d)\rangle\) and \(\langle(1,0)\rangle\) have
equal images modulo \(2^d\), whereas their intersection maps to
zero there. By transitivity of grading and the witness formula the target size is
\[
 m_U\big(S\cap f^{-1}((\ell\cap C_q)+C_{q'})\big)
              -m_U\big(S\cap f^{-1} C_{q'}\big).
\]
First apply this argument at receiver \(i\) in \emph{arc} coordinates to \(K_i^{\rm arc}\) and
\(\ell^0\). The two displayed readings concern only the ordinary unguarded system, including
all its witnesses. Use the image lattice of the based quotient and its transports, allowing the
fixed precision loss for changes of lattice. Each column is primitive by augmentation, so its
line meets \(2^q C\) in the \(2^q\)-multiple of that line.

To make the dependence of the two tests explicit, let \(S_i\) be the
requested sheet and write \(v_i=v(S_i)\). For
\(q'-q\le b_k-O_j(1)\), put
\[
    T_{i,q}=C_{q'}+2^q\langle\widetilde v_i\rangle,
\]
with a separate span in each copy and any lift of the prescribed
digits. The subgroup is independent of that lift.
Suppress the common input Tate unit, which preserves all
the subgroups in the following identities.
If \(f_0,f_b\)
are the retained maps in the two sets of coordinates and \(\mathscr R\)
is the entire wire change at the receiver, then on the literal
restriction
\[
       f_b \mathscr R=R_V f_0,\qquad
       R_V\big((\ell^0\cap C_q)+C_{q'}\big)=T_{i,q},
       \qquad R_V C_{q'}=C_{q'}.
\]
The first identity is the sum of the full identities
\(L_bR_E=R_VL_{\rm diag}\), and the second uses only the reduction
of \((\sigma j_b)^{-1}\tau_V(\one)\) furnished by the sheet.
Thus both common tests use the single fixed \(L_b\) and the requested
digits, independently of the extension of the receiving embedding.
At infinity the same matrix \(S_V\) carries every \(T_{i,q}\) to
geometric coordinates. In particular the columns in different
intervals are reductions of one list of lifts, up to independent
changes by units, which preserve their spans. The two distances agree at the receiver by the
preceding relabeling. Common~1 transfers both sizes to the same infinite product.

To check this use of the controls, the only effect of the unknown part of the change of labels
on a reading, after identifying the quotient sets, is a permutation of each fiber depending on
its quotient label. A quotient reading at time \(t\ge0\) is an anchor at \(t\) on the quotient
times one at zero on the fiber. These permutations fix the reading by
\cite[Proposition~7.3(3)]{PS}, also after a common shift of the two temperatures. This is the
control of one template by another, valid for every permutation by compensation at the taps. At
fixed \(k\) and replica level the possible changes on the original
finite labels form a finite list. All their replicated template
identities may be imposed in the cloud limit at this fixed level.
These are local template identities, so no enumeration of high digits
is introduced into the arithmetic distance comparisons. There is no control of a prepared
product by an unknown permutation here. All grades and restrictions at the receiver have
already been taken in the fixed arc coordinates with the prescribed controls of Proposition~7.5
there.

In geometric coordinates at infinity set
\[
       A_{i,q}=S_V(T_{i,q})/C_{q'}\ \subset\ C_q/C_{q'},
       \qquad Y_{i,q}=(\gr_q K_c)|_{A_{i,q}} .
\]
The quotient is defined since \(S_V\) preserves the power filtration. Summing the grade sizes in the arc calculation gives
\[
                   m_{K_i^{\rm arc}}(\ell^0)
                               \le\sum_q |Y_{i,q}| .
\]
Use any lifts of the specified digits of the columns at infinity. A minor of valuation \(o(\log
k)\) retains that valuation under such lifts. Take the \(B\) selected columns in both
orientations and denote their matrices by \(D_+,D_-\). There is one integral map
\(P_*:V(j)\to\Q^B\) with entries bounded independently of \(k\) and both \(\det(P_*D_\pm)\) of
valuation \(o(\log k)\). In fact we can preserve the least valuation
of a maximal minor separately for each sign. In the chosen lattice
of rank \(n_V=\dim V(j)\), let \(L_\pm\) be the saturations of the
two column lattices over \(\Z_2\). They are direct summands of rank
\(B\), with reductions \(U_\pm\subset\F_2^{n_V}\). These two
subspaces have a common complement. To see this, extend a basis of
\(U_+\cap U_-\) to bases of \(U_+\) and \(U_-\) by \(x_1,\ldots,x_t\)
and \(y_1,\ldots,y_t\), respectively. Take the span of the
\(x_i+y_i\) together with any complement of \(U_++U_-\).
Choose a surjection onto \(\F_2^B\) with this kernel and lift its
matrix entrywise to \(0,1\) to obtain \(P_*\).

Indeed, writing \(D_\pm=A_\pm C_\pm\) with \(A_\pm\) a basis matrix
of \(L_\pm\), we have \(P_*A_\pm\in\mathrm{GL}_B(\Z_2)\). Thus
\(\ord_2\det(P_*D_\pm)=\ord_2\det C_\pm\), the least minor
valuation since some maximal minor of \(A_\pm\) is a unit.
This simultaneous projection uses just two orientations.
For fixed \(j\) there are finitely many subsets of the requested
list and finitely many binary matrices of the indicated shape.
All of them can be included in the collection of maps of
\cite[\S7.4]{PS} before taking limits. Equivalently, pass to
a member of the outer ultrafilter on which the chosen subset and
matrix are constant. The choice enters only the calculation at
infinity, after the prescribed short readings have been compared.

Let \(P_q\) be the reduction of \(P_*\) on the interval. The inclusions into \(\gr_q K_c\)
followed by the arrow to its direct image, and the row rule, give an arrow
\[
 \bigoplus_{i=1}^B Y_{i,q}\longrightarrow (P_q)_!(\gr_q K_c),
           \qquad (x_i)_i\longmapsto \sum_i P_q x_i .
\]
Here the domain still consists of the original line subgroups. Thus the elementary divisors
\(2^{v_{\pm,l}}\) of \(P_*D_\pm\) bound the order of the kernel of the \emph{composite} by
\[
                    2^{\sum_{\pm,l}\min(q'-q,v_{\pm,l})}
                                =2^{o(\log k)} .
\]
This includes the last, possibly shorter, interval. Indeed write
\(L\le L_R\log_2 k\) and use full widths
\(\lfloor\epsilon\log_2 k\rfloor-c_R\) except at the end, allowing
\(c_R\) fixed digits for the lattice changes. Eventually there are at
most \(1+2L_R/\epsilon\) intervals. Each uses the same marking and
does not increase the degree of the finite marking cover. The sum of
the kernel logarithms is at most this number of intervals times
\(\sum_{\pm,l}v_{\pm,l}=o_R(\log k)\).
In particular the normalized logarithmic order of the kernel is
zero. By \cite[Lemma~7.6]{PS} the loss of size under this arrow
is at most that order. For the last comparison, filter the
source and target of \(P_*\) by the corresponding \(2^q\)-multiples.
Each \((P_q)_!(\gr_q K_c)\) maps into the \(q\)-th grade of
\((P_*)_!K_c\) by functoriality. Adding the inequalities on
the grades gives the second inequality of \cite[(7.14)]{PS}.
Thus
\begin{equation}\label{eq:line-sum}
 \sum_{i=1}^B m_{K_i^{\rm arc}}(\ell^0)
    \le \sum_q\sum_i |Y_{i,q}|
    \le \sum_q |(P_q)_!(\gr_q K_c)|
    \le |(P_*)_!K_c| .
\end{equation}
\subsubsection{The upper estimate}
In the full common product subtract \(m_U(S\cap\ker(P_*f))\) from \(m_U(S)\). The full size is
exact by the simultaneous frames above. For the subtracted size take only the lower bound of
\cite[Proposition~9.1(4)]{PS}. Indeed in geometric coordinates the extra subspace is given by a
bounded integral matrix on the fixed Betti quotient, so has subpower height. We use its induced
flags, with no inverse estimate for the new intersection. Reductions of the saturated
intersection lattice lie in the actual finite kernel, which is the direction needed for this
lower bound. Fixed changes of lattice have zero normalized loss by \cite[Lemma~7.6]{PS}.

The empty variable maps strictly onto the full target for
the weight filtration. Since \(P_*\) has rank \(B\), its image
with the induced quotient filtration has dimension \(B\) and
markers in \([I-d_0,I]\). Hence the difference in marker terms
is at most \(2B(J-I+d_0)\). On any of the three flags, write
\(H\) for the full rational solution space and
\(H'=\ker(P_*f|_H)\). For each step,
\[
 0\longrightarrow F^aH'\longrightarrow F^aH
   \xrightarrow{\,P_* f\,} P_* f(F^aH)\longrightarrow 0 .
\]
Writing \(r_a=\dim P_* f(F^aH)\), the difference of index sums is
\[
            \sum_{a>0}r_a-\sum_{a\le0}(B-r_a),
\]
where the second sum can only reduce the upper bound.
At positive active steps use \(B\) through \(d_0\),
then \eqref{eq:jet}, and zero above \(R\). The contribution
after \(d_0\) is bounded by
\[
 \sum_{a=1}^{R}\binom{R-a+r_{\rm use}}{r_{\rm use}}
                   =\binom{R+r_{\rm use}}{r_{\rm use}+1}.
\]
Dormant steps cost at most \(B\) through \(M\) and zero thereafter.
Combining the two orientations gives
\begin{equation}\label{eq:projection-cost}
\begin{split}
 |(P_*)_!K_c|
   \le {}&2B(J-I+d_0)+2(1-\eta)MB\\
        &+2\eta\left(d_0 B+\binom{R+r_{\rm use}}{r_{\rm use}+1}\right).
\end{split}
\end{equation}
By \eqref{eq:one-line} and \eqref{eq:line-sum} the left side
is at least \(B\{2(J-I)+2\eta R+2(1-\eta)(M-d_0)\}\).
Subtracting the common marker and dormant terms and dividing
by \(2B\) gives \(\eta R\le 2d_0+\eta\binom{R+r_{\rm use}}{r_{\rm use}+1}/B\).
To specify the uniformity, take \(s_+=1-a_+\) and
\(\eta_0=\eta_*(s_+)>0\) before choosing \(R\). The lower bound in
\cite[Proposition~9.1]{PS} comes from the single square of
\cite[Lemma~9.2]{MP} and the one-coordinate estimate of
\cite[Proposition~F.15]{AC}. It does not deteriorate with the rank.
Use one grid for all tests at this \(R\). After the limits for this
fixed \(R\), the coefficient \(\eta=\eta_R\) can depend on the grid
but lies in \([\eta_0,1]\). If \(r_{\rm use}<e\), take
\(j=\lfloor R^{1-1/(2e)}\rfloor\). Dividing by \(R\) gives
\[
 0<\eta_0\le\eta_R\le
 \frac{2d_0}{R}+
 \frac{1}{cRj^e}\binom{R+r_{\rm use}}{r_{\rm use}+1}
 =O(R^{-1/(2e)}+R^{-1/2}).
\]
The constants on the right are independent of \(R\). This is
impossible for large \(R\), proving Lemma~\ref{le:transfer}.
\hfill\qedsymbol\par

\section{Restricted symmetric forms and graph torsors}\label{sec:mixed}

Let \(B\) be an abelian variety over \(\qb\), and let \(M_1,\ldots,M_t\) be rationally
independent integral symmetric homomorphisms to its dual. Append \(u\) zero homomorphisms. Put
\(q=t+u\) and
\[
              \cT_B=\prod_{B,\nu=1}^{q}
                              (\id,M_\nu)^*\cP_B^\times .
\]
An empty product is \(B\). For \(B=0\) all rows are zero and
the product is a split torus.
In general rigidification trivializes the last \(u\) factors. We keep
the same notation for a list whose first \(t\) maps become dependent
upon restriction. Let \(i:H\hookrightarrow B\) be an abelian subvariety.
A row \(r\in\Z^q\) with \(\sum_\nu r_\nu\wh i M_\nu i=0\) gives
a regular function on the restricted torsor,
\[
          \chi_r(x,Q)=\prod_\nu Q_\nu^{\,r_\nu}\in\Gm,\qquad x\in H .
\]
Indeed the product lies in the fiber of the Poincar\'e bundle of \(H\)
over \((x,0)\), with its canonical rigidification. If \([n]x\in H\),
evaluate at \(([n]x,Q^{n^2})\), where the power uses both biextension
laws. Replacing \(n\) by \(mn\) raises the value to the \(m^2\)-th
power, so the torsion test is unchanged.

Write \(\Lambda=H_1(B(\C),\Z)\) for the period lattice of \(B\).
The exponential sequence
identifies \(H_1(\wh B(\C),\Z)\) with
\(\Hom(\Lambda,\Z(1))\). We compute the sign under
transposition and the factor of two for an arbitrary \(B\). Compare the explicit
description for the principally polarized universal family
in \cite[\S4.5 and Propositions~4.6, 4.8]{BE}.
For the central extension, the Appell--Humbert calculation
of the commutator and the effect of path order, see also
\cite[Lemma~2.11, proof of Lemma~2.12 and Remark~2.13]{BetSt}.

For \(\lambda:\Lambda\to 2\pi\sqrt{-1}\,\Z\) the loop
\(t\lambda\), \(0\le t\le1\), in
\(H^1(B,\cO_B)/H^1(B,\Z(1))\) is represented by the
rigidified line bundles with multipliers
\(\exp(t\lambda(v))\), \(v\in\Lambda\), on the universal
cover of \(B\). On the square of the two loops \(v,\lambda\)
this multiplier has winding \(\lambda(v)/(2\pi\sqrt{-1})\).
Hence the mixed Chern form of the Poincar\'e bundle is
evaluation, up to the common orientation sign. Its two pure
components vanish by rigidification. Interchanging the factors
interchanges the two sides of the square and reverses orientation.
Functoriality under \(M:B\to\wh B\) therefore gives
\((Mv)(w)=-(\wh M w)(v)\), using biduality.

Thus \(E_\nu(v,w)=(M_\nu v)(w)\) is alternating, and the
graph Chern form is \(2E_\nu\) up to sign. This is also the
commutator of lifts of \(v,w\), by lifting the boundary of
the square. In lattice coordinates the group law can use
the bilinear correction \(E_\nu(v,w)\) with the same sign.
Indeed this law has the prescribed commutators, and lifts of
an ordered basis of the free base lattice together with the
central fiber lattice present the extension. By faithfulness
of rational homology a rational combination of the forms
vanishes on \(H_1(H,\Q)\) precisely when the corresponding
symmetric homomorphism restricts to zero.

\section{Arithmetic translations on a graph torsor}\label{sec:kummer}

Fix an abelian variety \(B'\) over a number field and a product
\(\cT_{B'}\) of \(q\) graph torsors as in Section~\ref{sec:mixed},
allowing dependent and zero maps. Write \(F=E_0(\cS)\) with
\(E_0,\cS,k\) as in Section~\ref{sec:transfer}. Enlarge \(E_0\)
by a fixed number field defining the data and all geometric
endomorphisms of \(B'\). Every abelian subvariety of \(B'\) is
then defined over this field of definition. Indeed it is the image of
an integral multiple of an isogeny projector by Poincar\'e reducibility
\cite[Chapter~I, proof of Proposition~10.1]{MilAV}. No new endomorphisms
appear over an algebraically closed extension. To see this, spread an
endomorphism over an integral variety over \(\qb\) and subtract its
specialization at one closed point. The difference vanishes on that
fiber and on the zero section, so rigidity
\cite[Chapter~I, Theorem~1.1]{MilAV} makes it zero.

\paragraph{Precedents.}
For a \(1\)-motive the abelian part of the unipotent radical, its
commutator torus and the residual point in the quotient torus
occur in Bertolin \cite[Theorem~0.1 and Corollary~3.10]{BerU}.
See also Bertolin, Philippon, Saha and Saha
\cite[Construction~3.4 and Lemma~3.5]{BPSS} for the resulting
dimension formula. In the graph calculation below the rows
trivial on commutators are exactly those with zero restricted
form, and their values are given by the \(\chi_r\).

For a fixed nondegenerate abelian point over a number field, see
\cite[Theorem~6.9 and Remark~6.10]{CDJLZ} for the bounded index
theorem and its attribution to Ribet, Hindry and Bertrand.
Jossen \cite[Theorem~6.2]{Jos} proves openness on the unipotent
side for a fixed \(1\)-motive over a finitely generated field of
characteristic zero. For saturation, annihilation of cohomology
and the ring spanned by the linear image, compare
\cite[Theorem~5.4 and Remark~5.12]{Tro}.
The use of the commutant and a central scalar to deduce divisibility
from a proper translation image occurs in
\cite[proof of Proposition~5.2]{HJ} and
\cite[proof of Lemma~16.1]{FW}. The latter obtains central directions
from commutators of symmetric rows, including the factor of two.
For split scalar entries alongside abelian ones see \cite[\S11.4]{FW}.

For the uniform abelian projection we use the saturation
estimate with two heights and the separability tensor as in
\cite[Lemma~4.1 and Proposition~4.2]{ChA}. We compute the
geometric height on a generic line. For a dense point in a semi-abelian extension,
\cite[Theorem~15.1 and Lemma~15.3]{ChA} gives the fixed-data
division exponent \(2g+t-e\) and a varying-field estimate.
There \(g\) is the abelian dimension, \(t\) the torus dimension
and \(e\) counts torsion relations among the residual rows.
Over the torsion field of the graded pieces the linear action
can still have a shear from the extension parameters. On the
homogeneous graph used here the involution on both arguments
eliminates this shear. The two counts in the symmetric case
are compared in Section~\ref{sec:const}.

Here both the field and the point vary with \(k\). We need a bound at
the single prime \(2\), uniform even when the connected cyclic
closure shrinks and the restricted forms acquire relations.

Suppose \((x,Q)\in\cT_{B'}(F)\) is obtained at the generic point
of the approximation by a fixed morphism from a proper variety
over the fixed number field. Assume the source point in fixed charts
is given on a dense open by fixed rational expressions in the
affine approximation coordinates, with denominators nonzero
at the numerical point. Section~\ref{sec:transfer}
provides subpower bounds on the degrees and logarithmic heights
of their coordinate equations.

Let \(H=\overline{\Z x}^{\,\circ}\) be the identity component of
the Zariski closure of the cyclic subgroup, and put \(h'=\dim H\).
One fixed dilation of the base, with its square on the vectors,
ensures \(x\in H\) for all large \(k\). Indeed, at the numerical
point take a multiple into an exponential ball at zero over a
finite extension of \(\Q_p\), using compactness of the abelian
variety over that field. Take the ball inside an affine chart.
The same multiple works on every sufficiently close distinguished
sheet by \cite[Proposition~6.1(i)]{PS}. Dilation preserves the
connected cyclic closure.

To check uniformity in \(H\), write \(x\) for the dilated point
and take \(n>0\) with \([n]x\in H\), allowing \(n\) to vary.
The same inclusion holds on the sheet by closedness. For a
value \(x_s\) there the map
\[
             t\longmapsto \exp(t\log x_s),\qquad |t|_p\le1,
\]
is analytic in the fixed chart. Each defining equation of \(H\)
vanishes on this map at the sequence \(t=np^j\) tending to zero.
The identity theorem gives vanishing also at \(t=1\). Thus the
entire sheet maps into \(H\). It is Zariski dense in \(\cS\),
since it projects onto an open disk in the independent coordinates
and \(\cS\) is integral and finite over that base open. This proves
the inclusion at the generic point.

Let
\[
 \begin{split}
 \cR_H&=\{r\in\Z^q:\textstyle\sum_\nu r_\nu\wh i M_\nu i=0\},
                              \qquad i:H\hookrightarrow B',\\
 \cR_H^{\rm tor}&=\{r\in\cR_H:\chi_r(x,Q)\text{ is a root of unity}\},
                   \qquad e_H=\rk \cR_H^{\rm tor}.
 \end{split}
\]
The second lattice includes relations involving the appended trivial factors. We use the prime
\(2\) in this section.

\begin{proposition}[Uniform translations on the homogeneous graph]\label{pr:translations}
Consider the pro-\(2\) path torsor of \(\cT_{B'}\) from the rigidified origin to \((x,Q)\).
Over \(F(B'[2^\infty],\mu_{2^\infty})\) the Galois image, acting by translations in class-two
coordinates, has the following properties for some \(s_k=o(\log k)\).
\begin{enumerate}[leftmargin=*]
\item Its projection contains \(2^{s_k}T_2 H\).
\item Its translations with zero abelian projection contain
\[
                   2^{s_k}\Ann(\cR_H^{\rm tor})
                           \subset \Z_2(1)^q .
\]
\end{enumerate}
These assertions can be read in the ambient path torsor using any initial geometric path. They
are uniform for the varying \(H\).
\end{proposition}

\begin{proof}
By the ordered-lift argument of Section~\ref{sec:height}, the
geometric group is a central extension of \(T_2 B'\) by
\(\Z_2(1)^q\). Its commutator is the tuple \(2E_\nu\) on Tate
modules, up to the common sign of Section~\ref{sec:mixed}.
The simultaneous inversion of the two
arguments of the rigidified bundle induces an automorphism based at the origin, acting by
\(-1\) on the base lattice and \(+1\) on the fiber lattice
\(L_2=\Z_2(1)^q\). It is defined over our ground field.
An automorphism \(a\) fixing the fiber and inducing the
identity on the base has
\(c(\bar g)=a(g)g^{-1}\in L_2\) independent of the lift \(g\).
Since \(L_2\) is central, this defines an additive homomorphism
from the base. Commuting with the involution gives
\(c(-v)=c(v)\), whence \(2c=0\) and \(c=0\) by torsion-freeness.
This applies even for dependent rows and nonzero common radical.
It identifies the action over the stated field with pure
translations of a path torsor.
Equivalently split the Lie algebra by the involution over \(\Q_2\). The use of a logarithm in
these fixed nilpotent groups costs at most fixed denominators, as is also clear from the
ordered coordinates with bilinear group law.

\smallskip\noindent\emph{Saturation of the abelian points.}
Choose a reference path in the restriction to \(H\), which is
geometrically connected. A reference change conjugates the
translation image, preserving its projection and its intersection
with the fiber lattice. The projection is the Kummer action on
compatible divisions of \(x\). We bound its index uniformly in \(H\).
Write
\[
  T'=T_2B',\quad T_H=T_2H,\quad V'=T'\otimes\Q_2,\quad R'=\End B',
  \qquad \Gamma=R'x\pmod{\text{torsion}} .
\]
All endomorphisms here are geometric.
Let \(F_0\) be generated over \(E_0\) by the approximation
coordinates, including the independent tuple. This subfield of
\(F\) is regular over \(E_0\), and \([F:F_0]\) is at most
the subpower degree of \(\cS\) over the independent coordinates.
The point \((x,Q)\) is defined over \(F_0\). It suffices to bound
the saturation over \(F_0\), since restriction to \(F\) loses
at most this degree in the Kummer image, also after adjoining
the same torsion fields.

Fix a symmetric very ample bundle \(\mathcal L\) on \(B'\).
To bound the saturation of \(\Gamma\) modulo torsion
and the sizes of generators of its relations, use the sum
of two nonnegative quadratic forms on \(B'(F_0)\).
\begin{enumerate}[leftmargin=*]
\item For the first form take the degree of \(\mathcal L\) along
a generic line in the independent coordinates. More precisely,
write \(A=(A_1,\ldots,A_{r_0})\) for those coordinates. If
\(r_0=0\) put this form equal to zero. Otherwise take indeterminates
\(v_1,\ldots,v_{r_0},T\) over \(F_0\) and put
\[
   u_i=A_i-v_iT,\qquad L=E_0(u,v),\qquad L'=F_0(v,T).
\]
Then \(T\) is transcendental over \(L\) and
\([L':L(T)]=[F_0:E_0(A)]\), by the invertible change of
variables \(A=u+vT\). Normalize \(\PP^1_L\) in \(L'\).
On this regular projective curve each point \(P\in B'(F_0)\)
gives a morphism by properness. Put \(Q_{\rm geom}(P)=\deg P^*\mathcal L\).
Pulling the cube identity \cite[Tags 0BF4 and 0BFE]{StacksC},
\cite[Chapter~I, Corollary~5.3]{MilAV} back along \((P,R,-R)\)
and using symmetry of \(\mathcal L\) gives
\[
             Q_{\rm geom}(P+R)+Q_{\rm geom}(P-R)=2Q_{\rm geom}(P)+2Q_{\rm geom}(R).
\]
Since \(Q_{\rm geom}(0)=0\), this gives a quadratic form.

This degree is positive for any nonconstant \(P\).
Indeed the derivative at fixed \(u,v\) restricts on \(F_0\) to
\(\sum_i v_i\partial_{A_i}\), the derivations extending uniquely
by separability. For a nonconstant coordinate at least one
partial derivative is nonzero by regularity in characteristic
zero, so this sum cannot vanish. A nonconstant map has positive
integral degree for the chosen bundle.

To bound the degree, each \(A_i\) has pole divisor of degree
\([L':L(T)]\). For a further nonconstant coordinate \(b_j\)
the equation \(P_j(u+vT,b_j)=0\) gives
\[
         [L':L(b_j)]\le [L':L(T)]\,\deg P_j .
\]
Indeed \(b_j\) is transcendental over \(L\) by the derivative
argument, so this is a nonzero polynomial equation for \(T\)
over \(L(b_j)\). This bounds the degree of the pole divisor of
\(b_j\). In the projective embedding given by \(\mathcal L\),
the coordinates of \(dx\) for a fixed generator \(d\) of \(R'\)
are fixed rational functions of this list. Clearing a common
denominator expresses them by polynomials of bounded degree.
Their poles are bounded by a fixed multiple of the sum of the
coordinate pole divisors, and removing common zeros can only
decrease the degree. Thus the first form on \(dx\) is at most \(k^{o(1)}\).
\item For the second form evaluate at a smooth specialization of
the coordinate graph and use canonical height. Evaluation is
defined on all of \(B'(F_0)\) by Weil's extension theorem on
the smooth locus \cite[Chapter~I, Theorem~3.2]{MilAV}.
On the independent-coordinate base invert the leading coefficients
and discriminants of the irreducible coordinate equations. Their
product has subpower degree. Over that open the coordinate image
is a component of the resulting finite
\'etale scheme, hence smooth and surjective over the base. Any remaining
proper divisor that must be avoided and has subpower degree has projected
closure of subpower degree, by linear projection on the affine graph and
B\'ezout. For the graph of the fixed rational maps this applies in
particular to all their chart denominators, using a chart at the generic
point. The original complement in the independent coordinates
also has subpower degree by \cite[Proposition~6.1(i)]{PS}.
A nonzero polynomial of subpower degree cuts out a hypersurface
containing all these excluded loci. Interpolation on an integral grid
of side one greater than that degree gives a base point outside them.
Each point of the chosen graph component over it has subpower degree
and logarithmic height by the fixed number of coordinate equations and
the polynomial root height inequality. The images of \(x\) under a fixed basis of \(R'\) therefore have
canonical heights at most \(k^{o(1)}\). A nontorsion constant has height at least \(k^{-o(1)}\)
by \cite[Theorem, p.~154]{Ma}, since it is defined over the relative constant field.
\end{enumerate}
Consequently the square root of the sum separates distinct points of the saturation by
\(k^{-o(1)}\). Its real quadratic form on their span has no null direction. Otherwise a maximal
independent sublist would generate a subgroup with positive separation in Euclidean dimension
strictly smaller than its rank, contradicting the packing bound for integer boxes. The rank is
at most \(\rk_\Z R'\). Thus the saturation has covolume at least \(k^{-o(1)}\), by packing
balls of half the minimum length. The covolume of a maximal independent sublist is at most
\(k^{o(1)}\), by the height upper bound. This proves the index bound. Replacing one column at a
time in this comparison bounds the numerators and common denominator of the coordinates of
every other generator by \(k^{o(1)}\). Integer elimination in fixed rank gives a basis of
subpower size of the relations
\[
                 \mathcal J=\{d\in R': dx\text{ is torsion}\}.
\]
One can take the integer kernel of the cleared matrix using minors and Hermite reduction. Apply
this again to the simultaneous kernel of \(\mathcal J\) on integral first homology to obtain a
basis of subpower size for \(H_1(H,\Z)\). On rational homology that kernel is exactly the
homology of \(H\) by complete reducibility, and the integral lattice is primitive.

\smallskip\noindent\emph{An integral bound for the linear action.}
Assume \(B'\ne0\) for the linear and abelian calculations.
If \(B'=0\), take \(\cR_H=\Z^q\) with its standard basis and
proceed to the character calculation.
For each field \(L=F_0,F\) let \(U'_L\) be the image
on divisions of \(x\) over \(L(B'[2^\infty])\). Compute
first with \(U'=U'_{F_0}\subset T_H\), using \(x\in H(F_0)\)
and a system of divisions inside \(H\). Changing the system
does not affect its translations over this torsion field.
Let \(G\) be the linear image on \(T'\) over the fixed
ground field of definition of all endomorphisms, and
\(G'\) the image over \(F_0\). Then \([G:G']\le [E_0:\Q]\)
by regularity. Set \(t'=\lceil\log_2
[E_0:\Q]\rceil\). For \(D'=\End_{R'\otimes\Q_2}(V')\), one has
\[
             2^a(D'\cap\End_{\Z_2} T')\subset\Z_2[G'],
                  \qquad a=O(1+t').
\]
By regularity \(G'\) is the image over \(E_0\), and the
integral centralizer in the display is \(\End_{R'}(T')\).
For a quantitative bound compare Gaudron and R\'emond
\cite[Th\'eor\`eme~1.9(5) and Corollaire~13.8]{GaR}
and Perissinotto \cite[Remark~4.4 and Lemma~6.2]{PeK}.
The square of the index at two divides the discriminant
of the smaller order. With dimension and stable Faltings height
fixed these estimates give a bound polynomial in \([E_0:\Q]\).
Here is a direct proof using the fixed linear image.

Choose finitely many \(g_i\in G\) congruent to the identity modulo four which span
\(D'\) over \(\Q_2\). This is possible by semisimplicity, the homomorphism theorem of \cite[S\"atze~3--4 and the ensuing Korollar~1]{Fa}
over the fixed field of four-torsion and the double centralizer theorem. Intersecting a
procyclic pro-\(2\) subgroup with \(G'\) shows \(g_i^{2^{t'}}\in G'\). Write
\(Y_i'=(g_i^{2^{t'}}-1)/2^{t'+2}\). This is integral, and the binomial expansion of
\(
 (1+2^{t'+2}Y_i')^{2^{-t'}}
\)
equals \(g_i\) by the logarithm on \(1+4\End T'\). The coefficient of \((Y_i')^j\) has
valuation at least \(2j-v_2(j!)\). By Cayley--Hamilton the closed integral span of the powers
through \(\dim V'-1\) therefore contains \(g_i\). Clearing \(2^{(t'+2)(\dim V'-1)}\) and a
fixed lattice index proves the assertion.

\smallskip\noindent\emph{Divisibility of the abelian Kummer image.}
For a primitive functional on \(T_H\) extend it to \(\varphi\in (T')^*\), and choose \(v\in
T_H\) with \(\varphi(v)=1\). If \(\varphi(U')\subset 2^m\Z_2\) we claim \(m=o(\log k)\),
uniformly in this functional. The semisimple algebra \(D'\) has a separability tensor \(\sum_i
a_i\otimes b_i\) satisfying
\[
 \sum_i a_i b_i=\sum_i b_i a_i=1,\qquad
 \sum_i d a_i\otimes b_i=\sum_i a_i\otimes b_i d\quad(d\in D').
\]
Use normalized matrix units over a splitting field and descent of the linear equations. Hence
\(f=\sum_i a_i(v\otimes\varphi)b_i\) belongs to \(R'\otimes\Q_2\). The subspace
\(T_H\otimes\Q_2\) is a \(D'\)-submodule by an isogeny projector. On it \(f\) has trace one by
cyclicity. Since \(U'\) is \(G'\)-stable, the ring bound and clearing fixed denominators give,
for a fixed \(c\),
\[
          f'=2^c f\in R'\otimes\Z_2,\qquad f'(U')\subset 2^{m-a}T'.
\]
Indeed first clear the denominators of all \(b_i\) in the integral lattice of \(D'\), then
apply the ring bound before evaluating \(\varphi\), and finally clear the denominators of the
\(a_i\) and of the endomorphism lattice. In \(\Gamma\otimes\Z_2\) the element \(f'x\) has
divisibility at most \(c\). Otherwise
\(f'-2^{c+1}d\in\mathcal J\otimes\Z_2\) for some \(d\in R'\otimes\Z_2\).
Every element of \(\mathcal J\) kills \(H\), since its image
on the cyclic subgroup is finite.
The difference vanishes on \(V_H=T_H\otimes\Q_2\). As \(f'\)
preserves \(V_H\), so does \(d\). Hence \(d\) preserves
\(T_H=T'\cap V_H\) by primitivity. Taking traces there gives
\(2^c=2^{c+1}\Tr(d|_{T_H})\), impossible in \(\Z_2\).
In the saturation its divisibility is thus at most \(c+o(\log k)\).

If \(m>a\), the Kummer class of \(f'x\) modulo \(2^{m-a}\), defined using any integral
representative of \(f'\) at that level, is inflated from \(G'\). Indeed it vanishes over the
torsion field by the displayed inclusion. A polarization puts
the cyclotomic tower in the torsion field, since the pairing
on Tate modules has open image in \(\Z_2(1)\). By
\cite[Theorem~3]{Bo} the Lie algebra of \(G\) contains the
scalars. Exponentiating a sufficiently small nonzero scalar
gives a fixed infinite-order homothety \(\lambda\equiv1\bmod4\)
in \(G\). Its \(2^{t'}\)-th power lies in \(G'\). The cocycle
identity in both orders at this central element
\cite[Lemma~A.2]{BakR} shows that \(\lambda^{2^{t'}}-1\) kills
the class. Put \(e_0=v_2(\lambda-1)\), so the annihilator has
valuation \(e_0+t'\). Write \(\Lambda_0\) for the saturation
of \(\Gamma\) modulo torsion over the graph field \(F_0\).
Choose \(u\in R'\) congruent to \(f'\) modulo \(2^{m-a}\).
The Kummer injection gives
\[
       2^{e_0+t'}u x=2^{m-a}y,\qquad y\in B'(F_0).
\]
Thus the class of \(y\) lies in \(\Lambda_0\). Evaluation of
\(u-f'\) in \(\Gamma\otimes\Z_2\) preserves the congruence.
The divisibility bound already proved therefore gives
\[
       m\le a+c+e_0+t'+v_2([\Lambda_0:\Gamma]).
\]
Indeed, if \(m-a>e_0+t'\), then \(f'x\) belongs to
\(2^{m-a-e_0-t'}(\Lambda_0\otimes\Z_2)\). For smaller \(m\)
the inequality is automatic. The bound is uniform over primitive
functionals. Thus by elementary divisors \(U'_{F_0}\)
contains the full lattice multiplied by two to the power
on the right of the last inequality. In particular it
has full rank, since otherwise a primitive functional
would vanish on it. Restriction gives
\[
       U'_F\subset U'_{F_0},\qquad
       [U'_{F_0}:U'_F]\le
       [F(B'[2^\infty]):F_0(B'[2^\infty])]\le [F:F_0].
\]
This does not require a normal extension. The quotient
of translation images is a finite \(2\)-group, so its
exponent divides \(2^{\lceil\log_2 [F:F_0]\rceil}\).
Thus \(U'_F\) contains \(2^{o(\log k)}T_H\), with
a common nonnegative integral exponent. If \(H=0\) the projection
assertion is vacuous, as it is
when \(B'=0\).

\smallskip\noindent\emph{Central directions from commutators.}
The translation subgroup is compact, so its intersection with
the fiber lattice is a closed \(\Z_2\)-submodule. Commutators
of lifts of \(2^{s_A}T_H\) supply \(2^{2s_A}\) times the
columns of \(2E_\nu\) on a basis of \(H_1(H,\Z)\) of subpower
size, using Betti--Tate comparison. Here \(s_A\) is the abelian
loss above. The rational annihilator of the matrix of columns
is \(\cR_H\otimes\Q\). A nonzero maximal minor bounds the
index in the saturated span at \(2\), and integer elimination
gives a basis \(r_1,\ldots,r_f\) of \(\cR_H\) of subpower size.

\smallskip\noindent\emph{Characters on the restricted graph.}
We give the scalar calculation for the remaining directions. Let \(d_H=N_H\epsilon_H\in\End
B'\), where \(\epsilon_H\) is an isogeny projector with image \(H\) acting identically there.
Both \(N_H>0\) and the coordinates of \(d_H\) may be taken of subpower size. In a fixed
endomorphism basis the two conditions are linear on rational homology in the entries of the
projector, with subpower coefficients. Use a rational solution by minors. For a row \(r_i\) put
\[
                    Y_i=\chi_{r_i}(x,Q)^{N_H^2}.
\]
These values belong to \(E_0^\times\). To see constancy, close the image of the approximation
in the fixed proper source. Its projection to \(B'\) lies in \(H\), so a zero restricted form
gives a global invertible function on this proper image by rigidification. It is constant, and
the generic value is in the relative constant field. If the initial multiplication above was
used, take the image with that fixed dilation throughout.

We next bound the heights of these constants uniformly in the subgroup. For the row \(r_i\) let
\(M=\sum_\nu (r_i)_\nu M_\nu\). We have \(\wh d_H M d_H=0\) on the fixed ambient variety. The
\(N_H^2\)-power of the product vector can be viewed over \((d_H x,M d_H x)\). Pull it back by
\(d_H\) in the first entry to the fiber over \((x,0)\) and use rigidification there. The scalar
obtained is exactly \(Y_i\), by restriction to \(H\) and \(d_H|_H=[N_H]\). This computes the
value without choosing any equations for a varying trivialization on \(H\). In fixed affine
charts use the two additions, the pullbacks for a fixed homomorphism basis, and the inverse and
rigidification maps. Pullbacks for sums of maps are obtained by the biextension laws and
uniqueness of the rigidified isomorphisms. For instance, in computing the canonical
identification
\(\cP_{B'}((f+g)x,y)\simeq\cP_{B'}(x,(\wh f+\wh g)y)\),
split the given vector using the first addition law, apply the two
identifications for \(f,g\) and combine by the second addition law.
One factor in the split can be any nonzero frame vector in a chart
valid at the generic point. The other is determined algebraically by
the given vector. The result is independent of this choice, as
reciprocal scalars cancel. This also computes a doubling without a
square-root extraction. The binary recursion has logarithmic depth
and at most polynomially many nodes in the largest coefficient, so
all intermediate denominators can be avoided by the same subpower
degree argument.

Binary addition and doubling of the integers of size at most \(M_0=k^{o(1)}\) takes \(O(1+\log
M_0)\) stages of fixed rational operations, keeping each vector by a scalar in one of the fixed
charts. Degrees and logarithmic heights grow at most by a fixed factor plus a fixed constant
per stage. For example, for a rational map of bounded degree, substitution with common
denominators changes degree by a bounded factor. The logarithmic height of the resulting
coefficient vector is bounded by the sum of the input log heights with bounded multiplicities,
plus a constant and \(O(\log(2+\deg))\) for convolution in a fixed number of variables. Thus
the graph has subpower complexity. A specialization of subpower degree and logarithmic height
off the denominators exists by the specialization argument above, taking a small grid on the
independent-coordinate base after excluding the norms of these denominators. This proves the
required height bound for the \(Y_i\).

\smallskip\noindent\emph{Simultaneous scalar divisions.}
The following estimate is the constant part of OpenAI's argument
\cite[proof of Lemma~3.1]{MP}, applied also in
\cite[Lemma~6.3]{PS}. Let \(L\subset\Z^f\) consist of rows giving
torsion products of the \(Y_i\), and write \(\Gamma_{\rm sat}\)
for the saturation of the group they generate in \(E_0^\times\)
modulo roots of unity. In the space of weighted logarithms of
absolute values the logarithmic height is half the \(\ell^1\)-norm.
Distinct classes have distance at least \(k^{-o(1)}\), by the
bound \(h(\xi)\gg[\Q(\xi):\Q]^{-3}\) in \cite[Lemma~3.2]{MP}
for nontorsion \(\xi\ne0\). Compare \cite{BM} for algebraic
integers. Since all classes are units outside finitely many
places, the unit theorem embeds \(\Gamma_{\rm sat}\) as a lattice
of rank at most \(f\). Packing as in the abelian calculation gives
an index \(k^{o(1)}\) for the generated subgroup in that lattice.
For cyclotomic descent, the Galois group of \(E_0(\mu_{2^\infty})/E_0\)
is abelian. Its image has index at most \([E_0:\Q]\)
in \(\Z_2^\times\), so it contains a scalar \(\lambda_c\) with
\(e=v_2(\lambda_c-1)=O(1+\log[E_0:\Q])\).
By Sah's lemma the kernel of restriction on Kummer classes
at every level \(2^l\) is killed by \(2^e\), since its classes
are inflated from this group.
Let \(2^d\) kill the \(2\)-primary part of the saturation
quotient. A row \(a\) annihilating the simultaneous Kummer
image over \(E_0(\mu_{2^\infty})\) at level \(l\) gives a product
with a \(2^l\)-th root there. Thus
\(2^e[a]\in 2^l(\Gamma_{\rm sat}\otimes\Z_2)\)
in additive notation. It follows that
\[
 [a]\in 2^{\max(0,l-d-e)}
                     \big((\Z^f/L)\otimes\Z_2\big).
\]
The lattice \(L\) is saturated and its products admit all
\(2\)-power divisions in the cyclotomic tower, since powering
by two is invertible on roots of unity of odd order.
By finite duality and closedness the simultaneous Kummer
image contains \(2^{d+e}\Ann(L)\), where \(d\) can be chosen
with \(d+e=o(\log k)\). Regular base change to \(F\)
preserves the calculation.

\smallskip\noindent\emph{Separating scalar and abelian translations.}
If \(B'=0\), the preceding multiplicative calculation already proves the assertion, with the
cyclotomic field as the specified torsion field. Otherwise, to retain these multiplicative
directions over the full abelian torsion field and with zero abelian translation, use the
following commutator calculation. Choose \(\sigma\) over \(F\) acting by a homothety
\(\lambda_0\) on \(T_2B'\), with \(0<v_2(\lambda_0-1)=o(\log k)\) and
\(\lambda_0\equiv1\bmod4\). Such a scalar is obtained by a suitable power of a fixed scalar in
the original image. The cyclotomic action is \(\lambda_0^2\). For \(\tau\) fixing
\(\mu_{2^\infty}\), the commutator \(\sigma\tau\sigma^{-1}\tau^{-1}\) fixes \(B'[2^\infty]\)
and acts on the scalar divisions with translation multiplied by \(\lambda_0^2-1\). On the joint
additive image of abelian and scalar translations over the torsion field, conjugation by
\(\sigma\) minus multiplication by \(\lambda_0\) kills the abelian part and multiplies the
scalar part by \(\lambda_0^2-\lambda_0\). This closed additive image is a \(\Z_2\)-module. The
two valuation losses are \(o(\log k)\).

For such a Galois element with zero abelian translation denote its central vector by \(z\). On
the restricted graph over \(H\), the trivialized character of row \(r_i\) is a morphism to
\(\Gm\) preserving the origin and acting on the central lattice by that row. Applying the path
functor gives
\[
                         N_H^2\, r_i z=\kappa_{Y_i},
\]
where the right side is the ordinary multiplicative Kummer translation. This identity on pure
translations is independent of any choice of base path. The map with rows \(N_H^2 r_i\) has
kernel \(\Ann(\cR_H)\). Write \(D\) for this map and \(U_Z\)
for the subgroup of pure central translations. If
\(v\in\Ann(\cR_H^{\rm tor})\), then \(Dv\in\Ann(L)\).
Thus the two estimates just proved have the form
\[
          2^{s_B}\ker D\subset U_Z,\qquad
          2^{s_Y}Dv\in D U_Z .
\]
Choose \(z\in U_Z\) with \(Dz=2^{s_Y}Dv\). Since
\(2^{s_Y}v-z\in\ker D\), this gives
\(2^{s_B+s_Y}v\in U_Z\) without dividing in the fiber lattice.

\smallskip\noindent\emph{Choice of precision.}
Let \(M_*\) be the maximum
of \(2,[E_0:\Q]\), the degree of the approximation over its independent coordinates, the degree of the complement
of the base open and the degrees and logarithmic heights of the
individual coordinate equations. Constants below may depend on the
fixed ambient variety, morphisms and coordinate data. Use the small
bases and the integral multiple of the projector constructed above.
The geometric degree and specialization bounds are polynomial in
\(M_*\), and the norm separations are bounded below by inverse powers
of \(M_*\). Packing and elimination in bounded rank therefore give
polynomial bounds on the indices and on the entries of these bases
and the projector. In the binary pullback formulas first compute
all intermediate base and dual arguments in parallel, then split
the vectors down the addition trees and combine them back up.
Each of these three stages has depth \(O(1+\log M_*)\) with bounded
arity. This gives polynomial bounds on the logarithmic heights of
the \(Y_i\), so the scalar saturation index is again polynomial.

Put \(t'=\lceil\log_2[E_0:\Q]\rceil\) also in the purely toric case.
For a nonzero abelian projection take
\[
 s_A=a+c+e_0+t'+\ord_2[\Lambda_0:\Gamma]
           +\lceil\log_2[F:F_0]\rceil
\]
with \(a\) as in the linear action calculation. Let \(\delta_*\)
be the least valuation of a nonzero minor of order equal to the rank
of the commutator matrix on \(H\), including the factor of two. This is independent of
integral basis changes. It is \(O(1+\log M_*)\) by the small Betti
basis. Applying the adjugate to the corresponding rows on the
saturated column span shows that
\(s_B=2s_A+\delta_*\) suffices for the commutator directions.
For the scalar directions take \(d_{\rm sat}\) minimal among the
allowed exponents \(d\) in the scalar calculation. Use
\(5^{2^{t'}}\) on the cyclotomic tower, which belongs to the
image by its index bound, and use \(\lambda_0=\lambda^{2^{t'}}\)
for the homothety if \(B'\ne0\).
Indeed the intersection of each indicated procyclic pro-\(2\)
subgroup with the subgroup over the new field has index a
power of two at most \([E_0:\Q]\). The scalar loss is bounded by
\[
 s_Y=d_{\rm sat}+(2+t')+2(e_0+t')+1 .
\]
Here the last two terms together are
\(\ord_2(\lambda_0^2-1)+\ord_2(\lambda_0^2-\lambda_0)\).
Set the loss of each absent direction space to zero, and omit
these homothety terms if \(B'=0\). We can take
\[
          s_k=\max\{s_A,s_B+s_Y\}\ll 1+\log M_* .
\]
The estimate is uniform in \(H\). The same exponent works for
any integral reference path, since conjugation preserves the
abelian projection and fixes the fiber lattice pointwise.

\end{proof}

\begin{lemma}\label{le:smallrows}
There are \(e_H\) independent rows spanning \(\cR_H^{\rm tor}\otimes\Q\) with entries of subpower size.
\end{lemma}
\begin{proof}
Use the basis \(r_i\) of \(\cR_H\) and the constants \(Y_i\) in the last proof. In the
torsion-free multiplicative group they generate, take a maximal independent sublist. Its span
over \(\Z\) has subpower index by the same norm packing argument. More explicitly, in the
fixed-dimensional real span with the height norm take volume normalized by the unit ball. The
covolume of the saturation is at least \(k^{-o(1)}\) by disjointness of translates of a ball of
half the minimum length. Every parallelepiped of a full rank sublist has volume at most
\(k^{o(1)}\) since its edges have subpower norm. Cramer's rule, dividing volumes by the lattice
covolume, expresses each remaining generator in the sublist with common denominator and
numerators of subpower size. These relations give a basis over \(\Q\) of the space of torsion
products. Their integral combinations of the \(r_i\) have the required bounds. Passing to the
common \(N_H^2\)-th power does not change the torsion test.
\end{proof}

\subsection{From translations to moments}\label{sec:mom}
Work at a geometric generic point \(\bar\eta\) of the approximation, with field \(F=E_0(\cS)\).
Denote by \(\mathscr P\) the product of the retained pro-\(2\) path torsors there, including
the path in the semi-abelian sum when present. Let \(\mathscr Q\) be the ambient graph path
torsor with its specified endpoint. Suppose we have a \(G_F\)-equivariant map of sets
\[
                          \Psi:\mathscr P\longrightarrow\mathscr Q
\]
whose base coordinates are affine linear in the weight-one input variables and whose central
coordinates have weighted degree at most two. Here the degrees of the input variables are those
for the moment spaces of Section~\ref{sec:transfer}, so every variable in the commutative sum
has degree one. Require bounded \(2\)-adic denominators in coordinates given by integral
reference paths. We will use \(\Psi\) only at \(\bar\eta\).

\smallskip\noindent\emph{Finite markings.}
Use the marking component of Section~\ref{sec:markings}.
Transport at both ends preserves the based actions, the
quotient maps and the classes of actual paths in the
truncated modules. At fixed order \(j\ge2\), recording the
matrices of the raw and retained markings at precision \(n\)
therefore records this subset of actual classes as well.
The degree is \(2^{O_j(n)}\) by the fixed matrix ranks.

Let \(J\) be the reference marking over \(\bar\eta\) and
\(\rho\) the joint action. The absolute Galois group of
\(F\) maps onto the fundamental group of the normal base
open, so the connected marking component has generic fiber
\(\rho(G_F)J\). Consequently \(h_\sigma=J^{-1}\rho(\sigma)J\)
acts on the right preserving this component. The finite
small paths in transported frames are constant on each
split sheet. Indeed after splitting the branch labels the
remaining geometric transports have finite \(2\)-group
image, and \cite[Lemma~H.13]{AC} applies to each endpoint
disk as in Section~\ref{sec:markings}.

\smallskip\noindent\emph{Reading a translated sheet.}
To check the reading, fix a geometric point \(s\) of a starting sheet \(S\) and an \'etale path
from the marked generic point to the chosen marking over \(s\) in that component. Transport the
small path at \(s\) back along the projected path. Its retained image is an actual
\(x_S\in\mathscr P\), with the prescribed finite classes. The same path preceded by the loop of
\(\sigma\) gives the marking of \(S h_\sigma\) over the \emph{same} underlying point. Hence the
inverse reading for the latter sheet is the class of \(\sigma^{-1}x_S\) in the reference
coordinates. It follows that its assembled value is the class of
\[
                \Psi(\sigma^{-1}x_S)=\sigma^{-1}\Psi(x_S).
\]
Thus the Galois action is on the generic fiber. Constancy of the
finite readings on each split sheet permits subsequent sampling
at different points of the two sheets.

For precision, in a two-step group the logarithmic coordinates of an actual path relative to an
integral path are read by linear forms on the moments through degree two. This follows from the
symmetrized basis of Section~\ref{sec:transfer}. In the commutative factor degree one suffices.
Consequently any two lifts of the same finite moment column give the same input coordinates
modulo \(2^{n-O_j(1)}\). The polynomial assumption on \(\Psi\) gives the same conclusion for
each of the output moments through the fixed orders used below. Changes of integral reference
paths have bounded denominators by the two-step law. Thus the argument works at
\(n=b_k+O_j(1)\), irrespective of the path used to transport back or of the unused higher
digits. A uniform Tate unit on a column can be removed by normalizing its augmentation. We may
now choose the \(\sigma^{-1}\) in the subgroup of \(G_F\) in Proposition~\ref{pr:translations}.
These elements act by translations on the assembled path torsor. They give right permutations
of the original component without making the torsion field a base field of the approximation.

Right translation may permute the geometric components.
Let \(E_1\) be the relative constant field of the connected
marking component over \(E_0\). For each embedding of \(E_1\)
above the fixed embedding of \(E_0\), take the sheets above the
distinguished sheet of \(\cS\). The counts are equal by conjugacy
and splitting. Right translation fixes the point of \(\cS\) and
permutes this entire list, preserving the uniform distribution.
The simultaneous condition in \cite[Proposition~6.1(iii)]{PS}
therefore applies with the degree of one geometric component
over the independent coordinates, including the degree of
\(\cS\). Section~\ref{sec:markings} carries out the conditioning
on previous candidates and their higher digits.

\smallskip\noindent\emph{The interpolation grid.}
Choose primitive bases extending bases of \(T_2 H\) and of \(\Ann(\cR_H^{\rm tor})\) in the
ambient lattices. The former is primitive by the Tate module exact sequence for an abelian
subvariety, and the latter is the kernel of integral rows. Let \(j'=\lfloor j/2\rfloor\). Take
inverse actions giving first the prescribed abelian translation \(2^{s_k}\alpha\) and then a
pure central translation \(2^{s_k}\beta\), with nonnegative multi-indices satisfying
\(|\alpha|+|\beta|\le j'\). Project the coordinates to the chosen directions. The assembled
columns have coordinates
\[
         (v_0+2^{s_k}\alpha,\quad z_\alpha+2^{s_k}\beta).
\]
The starting values and \(z_\alpha\) are arbitrary. The central terms from the class-two law
and the starting path have been included in \(z_\alpha\). The actions are fixed prior to
choosing \(S\). All error terms in reading the coordinates have precision at least
\(b_k-O_j(1)\), including fixed Lie-coordinate denominators. The fixed-complexity statements
here concern \(2\)-adic integrality. There is no height bound required for these auxiliary
projections at the infinite place.

Use all ordinary monomials of total degree at most \(j'\) in these projected coordinates. As
functions of the original paths they are rows on \(V(j)\) with bounded denominators for fixed
\(j\), by the weighted degree assumption. Write \(\mathcal I\) for the displayed grid of pairs
\((\alpha,\beta)\). Use points as rows in the evaluation matrix. At row \((\alpha,\beta)\) take
the forward difference of multi-order \(\beta\) from zero in the central index, holding
\(\alpha\) fixed. The required rows \((\alpha,\beta')\), \(\beta'\le\beta\), all lie in
\(\mathcal I\). On the column \(v^\gamma z^\delta\) with \(|\delta|\le|\beta|\), the result
vanishes unless \(\delta=\beta\), in which case it is
\[
             2^{s_k|\beta|}\beta!(v_0+2^{s_k}\alpha)^\gamma.
\]
Thus ordering by central degree gives a block triangular matrix. For each \(\beta\) its
diagonal block is a scalar times the abelian grid of order \(j'-|\beta|\). The same differences
in the abelian indices give the full determinant up to sign as
\[
                 \prod_{(\alpha,\beta)\in\mathcal I}
                   2^{s_k(|\alpha|+|\beta|)}\alpha!\,\beta!.
\]
In particular the determinant is independent of the unknown
\(z_\alpha\). Take just \(e\) of the available \(2h'+q-e_H\)
directions, where \(1\le e\le 2h'+q-e_H\), and use the
corresponding smaller grid. Its size and total degree are
\[
          B_{\rm col}=\binom{j'+e}{e}\gg j^e,\qquad
          \sum_{\mathcal I}(|\alpha|+|\beta|)
                =e\binom{j'+e}{e+1}.
\]
By \(\ord_2(n!)\le n\), the determinant valuation is at most
\(e\binom{j'+e}{e+1}(s_k+1)\). Clearing the denominators of
the reading forms costs \(O_j(1)\) more. For fixed \(j\) this
total is \(o(\log k)\), less than \(b_k-O_j(1)\) for every
fixed \(\epsilon>0\) and large \(k\). Hence every lift of the
prescribed digits gives the same bound. Cauchy--Binet applied
to the reading forms gives a minor of the original moment
matrix with valuation \(o(\log k)\). The entire selected list
works in both orientations, since each uses a common integral
basis change on all the columns up to bounded lattice indices.

The field defining the translations includes \(K_R\) as specified
before Lemma~\ref{le:transfer}. Equivalently, for translations
obtained before this enlargement, take the \(m_R\)-th powers
of the separate abelian and pure central lifts before composing
them, with \(m_R=[K_R:\Q]!\). These powers fix \(K_R\) by their
permutation action on its embeddings. They replace the grid step
by \(m_R2^{s_k}\), with the unspecified central coordinate of
each abelian lift still arbitrary. This costs \(O_R(1)\) in the
valuation for fixed \(R\), preserving the cardinality bound
uniformly in \(R\).

\section{Two-step ordinary coordinates and algebraic constants}\label{sec:analytic}

Fix an odd prime \(p\) and an embedding \(\qb\hookrightarrow\C_p\).
Put \(k_p=\qb\cap\Q_p\). In the application to the covering
curve \(p\) splits completely in \(E\).

\subsection{Local coordinates}
Write \(B^\natural\) for the universal vector extension of an
abelian variety \(B\), and \(L_B=\Lie B^\natural\).
By \cite[I, \S2.6 and Proposition~2.6.7]{MM}
and \cite[Lemma~2.1 and Proposition~2.2]{Cais}, a point of
\(\wh B^\natural\) above \(y\in\wh B\) specifies the extension
\(\cP_B(-,y)^\times\) with an invariant differential restricting
to \(d\log\) on the fiber group. Indeed, its horizontal tangent
space gives the corresponding rigidification on the first
infinitesimal neighborhood of the identity. We identify the
vector kernel with \((\Lie B)^\vee\) by requiring that addition
of \(\eta\) add the pullback of \(\eta\) to the differential.
The differentials add under tensor product.
For a homomorphism \(f\) we use \(f^\natural\) for its lift to
the vector extensions and also for the induced map on Lie
algebras when acting on logarithms.

The invariant forms on \(B^\natural\) give all of \(H^1_{\dR}(B)\). The vector torsor induces
an isomorphism on de Rham cohomology, and a closed global one-form representing zero in degree
one is the differential of a global regular function, by the degree-one total complex on an
affine cover. For an invariant form that function, normalized at the origin, is additive by the
addition law and connectedness. There is no nonzero additive character of \(B^\natural\). Its
restriction to the vector kernel would split the pushout by that functional, forcing the
functional to be zero by universality. The character would then factor through a proper
variety. Dimension now gives the claim. For a semi-abelian extension \(G\) of \(B\) by a torus
of dimension \(s\) use \(G^\natural=G\times_B B^\natural\). The same argument works, since
additive characters vanish on the torus and hence descend to
\(B^\natural\). The first Betti number is \(2\dim B+s\) by the
homotopy sequence and commutativity. Thus by de Rham comparison
\cite[II, Theorem~6.2]{DelRS} the period matrix of a basis of
these forms is invertible.

The following exponential description of the pairing agrees
with \cite[\S15.1]{ChA}. For the signs compare Rivera Arredondo
\cite[Lemma~4.1]{RA} and Deligne \cite[formula~(10.2.7.3) and
the definition following Proposition~(10.2.7.4)]{DelIII}.
Deligne takes the negative of the curvature pairing \(\Phi\).
See also \cite[Theorem~4.3]{Bert} for perfectness and
\cite{Col} for the connection and heights.

For small \(u\in L_B,\ w\in L_{\wh B}\), define \(h_1(u,w)\) by exponentiating the tangent
vector with base \(d\pi_B u\) and differential value zero in the extension specified by
\(\exp_{\wh B^\natural}(w)\). Define \(h_2(u,w)\) by transposition in the other direction. In
the exponential direction the group law proves additivity. In the parameter direction the two
differentials add on the tensor product, so the product of the horizontal lifts is the lift for
the sum, by the exponential law. Therefore
\[
                   B_B(u,w)=\log_p\frac{h_2(u,w)}{h_1(u,w)}
\]
is analytic and additive in each argument on small balls. It is bilinear, with algebraic
coefficients given by the mixed second derivative at the origin. Indeed all formal exponentials
and the horizontal tangent splittings in these charts are defined over the algebraic field of
definition. Over the vertical parameter \(\eta\) the first horizontal vector is
\(\exp(-\eta(d\pi_Bu))\) in the rigidification and the second is one. Thus
\[
\begin{gathered}
 B_B(u,\eta)=\eta(d\pi_Bu),\qquad
 B_{\wh B}(w,u)=-B_B(u,w),\\
 B_D(f^\natural u,w')=B_B(u,\wh f^\natural w')\quad(f:B\to D).
\end{gathered}
\]
The last equality is functoriality of pullback of the invariant differential and the horizontal
exponential. These identities give perfectness and show that \(B_B(u,M^\natural v)\) is
alternating for symmetric \(M\).

This construction of a splitting of the Poincar\'e
biextension from a linear splitting goes back to
Zarhin \cite{Zar}. See \cite[\S2 and Theorem~4.4]{RA}
for an account and an extension to \(1\)-motives.
For the splitting used in Section~\ref{sec:height}, take a linear section \(s:\Lie\wh B\to
L_{\wh B}\) over the ground field. On a sufficiently small open subgroup of the two local bases
set
\[
   H_p(Q)=\log_p\bigl(Q/h_1(U,s\log y)\bigr),
           \qquad Q\in\cP_B(x,y)^\times,\quad d\pi_B U=\log x.
\]
This is independent of the first vertical coordinate. Take the subgroup small enough for the
formula, using continuous linear lifts of the first base coordinate. It is continuous, extends
\(\log_p\) on scalars and is additive in both variables by the two horizontal laws. To extend
to all local pairs choose a common positive integer \(m\) carrying both compact base groups
into the chosen open subgroups. Apply the formula to the vector obtained by multiplication by
\(m\) in both variables, and divide by \(m^2\). Functoriality of the two laws and comparison at
a common multiple give independence of \(m\), both addition laws and continuity. This is the
only ramified splitting needed.

On a graph \(y\mapsto(y,My+\beta)\) fix an algebraic lift
\(\beta^\natural\) of the parameter. Use a lift \(S\) of \(y\),
chosen by an algebraic section on the source when \(y\) varies.
For a vector \(Q\) put
\begin{equation}\label{eq:UandF}
 U=\log S,\qquad w=M^\natural U+\log\beta^\natural,\qquad
                    F_M=\log_p(Q/h_1(U,w)).
\end{equation}
All formulas are understood after a fixed multiplication of the two arguments and lifts into
small charts with the square power on vectors, and division by the corresponding factors. In
particular the expression for the local splitting is
\begin{equation}\label{eq:split}
       H_p(Q)= F_M+B_B(U,s\log(My+\beta)-w),
\end{equation}
where \(\eta=s\log(My+\beta)-w\) is vertical. Indeed the change
of second lift multiplies \(h_1\) by \(\exp(-B_B(U,\eta))\).
Transposition, on the other hand, subtracts \(B_B(U,w)\)
from the first horizontal logarithm, since
\[
          \log_p(Q/h_1)-\log_p(Q/h_2)=B_B(U,w).
\]
The following consequences also apply to products.
\begin{enumerate}[leftmargin=*]
\item Pulling a vector back by a homomorphism in the first variable preserves the first
horizontal formula with compatible lifts. Replacing a lift by a different algebraic lift of the
same base point changes its logarithm by the vertical difference, which is algebraic at an
algebraic point and a rational function for algebraic sections.
Thus performing tensor operations, pullback and transposition
introduces only polynomials in the lifted abelian logarithms,
algebraic functions of the endpoints and scalar logarithms
from changes of vectors.
\item Normalize \(F_M\) at an origin \(y=0,Q=1\), using \(S=0\) there. On an affine curve
mapping to this graph with the indicated vector there is an algebraic differential \(\Omega_M\)
such that
\begin{equation}\label{eq:dF}
                   dF_M=\Omega_M+B_B(U,M^\natural dU).
\end{equation}
Indeed pull the torsor back to the product of the two universal vector extensions. In each
partial direction take the invariant differential for the connection given by the opposite
lift, using transposition in the second direction. These relative differentials are algebraic
by the description of the universal extensions above. A tangent vector on the full torsor can
be decomposed into the two partial directions. Two decompositions differ by opposite vertical
tangent vectors, and each relative form reads \(d\log\) on the vertical line. Their sum
therefore defines a single algebraic form \(\Omega\). In the first direction the derivative of
\(\log_p(Q/h_1)\) is the first relative form. In the second direction use
\(\log_p(Q/h_1)=\log_p(Q/h_2)+B_B(U,w)\).
Its derivative there is the second relative form plus \(B_B(U,dw)\).
Pullback to the graph gives \eqref{eq:dF}.
\end{enumerate}

\subsection{The two-step quotient in the ordinary word frame}
Let \(C_i/\Q\) be a smooth proper geometrically connected curve
with rational point \(o_i\) and a based map \(j_i:C_i\to B_i\)
over \(\Q\) whose differences generate \(B_i\). Suppose a finite
free character lattice carries Galois-equivariant additive data
\((M_\nu,\beta_\nu,Q_\nu)\). In a splitting basis the \(M_\nu\)
are independent symmetric maps and the \(Q_\nu\) are nowhere
vanishing sections of
\(\cP_{B_i}(j_i,M_\nu j_i+\beta_\nu)^\times\)
on \(C_i\), normalized at \(o_i\) by the rigidification. Assume
that the data in this basis are defined over \(k_p\). Together
they give a based map over \(\Q\) to the torus torsor
\(\mathscr T_i\) over \(B_i\) constructed from the graphs
\(y\mapsto(y,M_\nu y+\beta_\nu)\). Section~\ref{sec:charts}
constructs systems of this kind.

On a suitable affine open use an algebraic lift \(S_i\) of \(j_i\) into \(B_i^\natural\),
normalized at \(o_i\). The lift exists by affineness of the source and the vector kernel.
The map to \(\mathscr T_i\) gives a quotient of the kind used in
Section~\ref{sec:transfer}. Indeed \(\beta_\nu\) contributes a
bundle in \(\Pic^0\) and leaves the Chern form unchanged. The
commutator has rows \(2E_\nu\), up to sign, and spans the
fiber lattice rationally by Section~\ref{sec:mixed}.
The map on rational first homology to the base is onto because
the induced homomorphism \(\Jac C_i\to B_i\) is onto.
Brackets of lifts supply the entire fiber, proving surjectivity
on rational Malcev groups, also after puncturing the curve.
For the quadratic Albanese map, Betts
\cite[Propositions~2.14--2.15]{BetSt} proves integral
topological surjectivity over \(\C\) and, over a number field,
identifies the maximal unipotent \'etale quotient with pure
weight \(-1\) base and Artin--Tate kernel of weight \(-2\).
Here we retain the specified symmetric rows, whose commutators
need only span over \(\Q\).

Let \(\xi_i\) be the retained coordinates in the rational
word frame of Section~\ref{sec:transfer}. At the endpoint \(z_i\)
we have
\begin{equation}\label{eq:field}
       \qb(z_i,\xi_i)=
           \qb\big(z_i,U_i,(F_\nu(z_i))_\nu\big),
\end{equation}
where the normalized integrals of \eqref{eq:UandF} are taken on the common disk from \(o_i\).
Agreement with the actual logarithms on this whole disk is
verified at the end of Section~\ref{sec:charts}.
To prove the equality, pull the graph back to \(B_i^\natural\).
Write \(du\) for the invariant vector of differentials on that
group and put \(B_\nu(u,v)=B_{B_i}(u,M_\nu^\natural v)\).
The two partial connections give the forms \(\Omega_\nu\) above.
Computing as in \eqref{eq:dF} on an exponential chart on the
total space and differentiating gives algebraically
\[
                   d\Omega_\nu=-B_\nu(du,du)
\]
with exterior product on the right. Thus \(dU=du\) and
\(dF_\nu=\Omega_\nu+B_\nu(U,du)\) define a flat two-step
system. For successive segments with normalized values
\((u_1,z_1),(u_2,z_2)\), integration gives the product
\[
       (u_2,z_2)(u_1,z_1)
         =\big(u_1+u_2,\ z_1+z_2+(B_\nu(u_1,u_2))_\nu\big).
\]
The terminal segment acts on the left.

The pullback by the vector torsor is a homotopy equivalence
over \(\C\). The induced map on the complex Malcev group is
an isomorphism. On the base its differential is the invertible
period matrix of \(du\), and on a positive loop in a torus
coordinate the integral of the corresponding \(\Omega_\nu\)
is \(2\pi\sqrt{-1}\), with all other coordinates zero. These
diagonal blocks are invertible in the two central extensions.

Choose rational representatives \(\omega\) on the affine curve, write \(I=\int\omega\), and
decompose \(dU=A\omega+da\) with \(a(o_i)=0\). In this paragraph \(A\) is the matrix of the
linear map on first integrals. On the curve the regular one-form
\[
  \Omega_\nu+B_{B_i}(a,M_\nu^\natural A\omega)
   +B_{B_i}(a,M_\nu^\natural da)-B_{B_i}(A\omega,M_\nu^\natural a)
\]
can be written \(c_\nu\omega+df_\nu\), with \(f_\nu(o_i)=0\). These decompositions follow from
the algebraic de Rham complex on an affine curve. Integration by parts gives
\[
\begin{split}
 U&=AI+a,\\
 F_\nu&=Z_\nu+f_\nu+B_{B_i}(AI,M_\nu^\natural a),\\
 Z_\nu&=c_\nu I+\int B_{B_i}(AI,M_\nu^\natural A\omega).
\end{split}
\]
By concatenation of words the pair \(W=(AI,Z)\) satisfies
the same group law. The numerical pair is \(\Delta(z_i)W\),
where \(\Delta(x)=(a(x),f(x))\). On a segment \(x\to z\)
the corresponding value is
\(\Delta(z)W_{x,z}\Delta(x)^{-1}\), as follows by taking
the quotient of two based transports. In particular, let \(x,z'\)
be the displaced initial and terminal points, let \(z\)
be the undisplaced terminal point, and write \(H_{z,z'}\)
for the projected terminal short transport in the word frame.
For the path obtained by continuing \(o_i\to z\) at both ends,
\(W_{x,z'}=H_{z,z'}W_{o_i,z}W_{o_i,x}^{-1}\), so
\[
 \big(\Delta(z')W_{x,z'}\Delta(x)^{-1}\big)
        \big(\Delta(x)W_{o_i,x}\big)
       =\Delta(z')H_{z,z'}W_{o_i,z}.
\]
After undoing the terminal correction, the initial segment
therefore acts on the right as in \(B_v\) and the terminal
transport on the left as in \eqref{eq:cancel}. The identity
holds on each displaced branch by concatenation, hence also
on its Taylor jets.

On based loops both corrections are the identity. Hence under
complex comparison the kernel of the word homomorphism \(W\)
is the complexification of the Betti kernel of the based map
to \(\mathscr T_i\). This uses the isomorphism on the graph
just proved. The de Rham kernel is defined over \(\Q\), as can
also be seen directly. Choose \(S_i\) over \(\Q\) and choose
lifts of the parameters additively and equivariantly in the
character lattice. For the latter, average a choice of additive
lifts over a finite Galois splitting field containing the choices,
taking the affine average in each vector fiber. Conjugation then
acts on the equations by the descent matrices. The decompositions
in the chosen rational basis with normalized exact terms are
unique. This descends the word kernel, and the comparison on
loops identifies its quotient with the one defining \(\xi_i\).
Changing a parameter lift adds a linear form in the base
coordinate, preserving the kernel. In a rational de Rham basis
the quotient coordinates and \((AI,Z)\) are thus related by an
invertible algebraic polynomial change. Applying or undoing
\(\Delta(z_i)\) proves \eqref{eq:field}.

For the comparison use a rational basis of the descended Lie
quotient and affine endpoint coordinates over \(\Q\).
Differentiation along the \'etale coordinate \(T_i\) is defined
over \(\Q\) on the unramified open. The finitely many Taylor
coefficients at the variable terminal point can therefore be
represented by quotients of rational polynomials. For each
coefficient the ideal of admissible denominators lies in neither
the origin prime nor the prime of the numerical point. Prime
avoidance gives a denominator nonvanishing at both, and taking
the product gives a common denominator. At the initial end the
branch is based at a rational ordinary point, so its Taylor
series is rational coefficient by coefficient. Thus the split
coordinates of the graph, and the later changes of parameter
lifts, are needed only for reading the field. They introduce no
nonrational scalars into the digit construction.

\subsection{Packaging a finite set of constants}\label{sec:const}
We use the finite-list construction of
\cite[proof of Lemma~16.1]{ChA}, with symmetric maps and
a specified embedding into \(\Q_p\). Take a finite tuple \(\mathbf p\) of abelian points with algebraic
lifts, a finite list of nonzero scalars and finitely many
Poincar\'e vectors whose arguments are images of \(\mathbf p\)
by homomorphisms. Include all abelian parameters in the tuple.
Take these data over \(k_p\), before applying logarithms.
Let \(H_0\) denote the identity component of the cyclic closure of
\(\mathbf p\), and \(h_0=\dim H_0\). Choose \(c>0\) integral
so that \(P=c\mathbf p\in H_0\). The cyclic subgroup generated
by \(P\) is dense in \(H_0\), since multiplication by \(c\)
is surjective on \(H_0\). Both descend to \(k_p\).
The logarithm of any algebraic lift of \(P\) recovers all the
lifted abelian logarithms by projection, division by \(c\) and
addition of algebraic vertical vectors.

For each vector write the scaled arguments as \(aP,bP\),
where \(a:H_0\to B\) and \(b:H_0\to\wh B\). Form the
symmetric homomorphism from \(H_0\) to \(\wh H_0\)
\[
                         \wh a b+\wh b a .
\]
Pull the scaled vector and its transpose back along \(a,b\)
and tensor them. For compatible lifted logarithms \(U_a,U_b\),
the resulting logarithm equals twice the scaled first horizontal
logarithm minus \(B_B(U_a,U_b)\), by transposition and pullback.
Use \eqref{eq:split} to pass to the chosen height splitting.
Choose a basis \(N_1,\ldots,N_{t_0}\) of the rational span
from this list of integral symmetric homomorphisms and take the
corresponding vectors \(R_\nu\) over \((P,N_\nu P)\). Any remaining map is a rational
combination of these. Clearing its denominators, the ratio of the corresponding product vectors
is an algebraic scalar by rigidification. Include those scalars in the list. All the operations
take place over \(k_p\), using the split character bases.

Include in \(c\) a further fixed multiplication making the
lifted points and parameters small, with the corresponding
square power on vectors. Multiply each \(R_\nu\) by a power
of \(p\) to make its ratio to the horizontal exponential a
unit. This is possible over \(\Q_p\), leaves the first horizontal
logarithm unchanged and gives relative compactness in the extension
of \(H_0\) with parameter \(N_\nu P\). Indeed the horizontal section
on a small compact base subgroup is a homomorphism. Normalize
the scalars in the same way and select units
\(\eta_1,\ldots,\eta_u\) forming a basis of their rational
multiplicative span modulo torsion.

Let \(G\) be the semi-abelian extension over \(H_0\) with fixed parameters \((N_\nu P)_\nu\)
and \(u\) additional split multiplicative factors. Its point \(R\) over \(P\) has coordinates
\(R_\nu,\eta_j\). We have
\begin{equation}\label{eq:u0}
                      u_0=\dim\Lie G^\natural=2h_0+t_0+u .
\end{equation}
The original constants after logarithms and heights are contained in the field over \(\qb\)
generated by the \(u_0\) coordinates of the logarithm of an algebraic lift of \(R\). Indeed the
nontrivial toric coordinates in the invariant integral frame are the first horizontal
logarithms for the fixed lifted parameters, and changing that frame contributes algebraic
linear forms in the base logarithms. Powers of \(p\) contribute
zero. If \(H_0=0\) this construction uses only split scalars.
If also \(u=0\), then \(u_0=0\) and all original logarithms
and heights are algebraic. In this case omit the auxiliary
curves and put \(b=1\) in the joint construction.

For the auxiliary curves we follow
\cite[\S\S3.1--3.2 and \S15.4]{ChA}.
Take a number field \(L\subset k_p\) defining
all these data, with split torus, and put \(G_*=\Res_{L/\Q}G\).
The multiplication map \(L\otimes_\Q L\to L\) singles out
a direct factor of this finite \'etale \(L\)-algebra. Place \(R\)
in that factor and the identity on its complement to obtain
\(R_*\in G_*(L)\). Under the chosen embedding this is a point
of \(G_*(\Q_p)\), even if the remaining local factors are
nonsplit. The vector extensions and invariant forms have the
same product decomposition after base change.
Compactify \(G\) by the fiber product over its abelian base of the projective line
bundles of the extension parameters, using the zero and infinity sections as boundary. Restrict
scalars to obtain a smooth projective compactification of \(G_*\) with normal-crossing
geometric boundary. For positive dimension \(b_*=\dim G_*\) take \(b_*\) sufficiently ample
smooth complete-intersection curves over \(\Q\) through zero with independent tangent
directions there, meeting each geometric boundary component transversely and avoiding all
deeper strata. In dimension one take the compactified group
as the projective curve. Otherwise take successive sections
of high powers of a very
ample line bundle, vanishing at zero. Off zero these linear
systems give immersions. The same holds on every smooth
stratum of the boundary. Thus the successive sections are
smooth off zero and transverse to the strata for general
choices \cite[Lemmas~33.47.1, 33.47.3]{StacksB}. Empty
intersections are allowed at this stage. At zero, the first
derivatives of sections vanishing there fill the cotangent
space by very ampleness. Smoothness there and independence of
the final tangent lines are simultaneous nonempty open
conditions on these derivatives. We may therefore make all
these choices over \(\Q\). The higher codimension strata
are missed by dimension, and the intersection with each
boundary divisor is nonempty by ampleness.

By weak Lefschetz, in the homological form recalled in
\cite[Chapter~2, Theorem~1.2]{Dug}, the successive sections are
connected and the map on rational \(H_1\) from \emph{each}
projective curve to the compactification is onto. The
projective bundle fibers contribute no \(H_1\). On removing
the boundary, the new loops at transverse intersections
map to primitive torus loops up to sign, one direction for
each geometric torus coordinate. In the homotopy sequence
of the semi-abelian group the torus maps injectively on
\(\pi_1\) since \(\pi_2\) of the abelian base vanishes.
This gives the required surjection for each open curve.

On each compactified curve choose a rational pencil of sufficiently
high degree with a simple zero at the origin. For a general
choice the zero fiber is reduced and avoids the finite boundary,
by separation of first jets and Bertini. On an affine open
containing this fiber choose a lift over \(\Q\) to \(G_*^\natural\)
normalized at zero. After a finite local extension all inverse
branches at zero split. Shrink and rescale the parameter disks as
in Section~\ref{sec:charts}, with the prescribed margin, extra
punctures and integral expansions. On the branch through the
rational origin the lift can be kept inside a small logarithm
chart. These choices precede the choice of \(b\) below.

The addition map from the product of the open curves to \(G_*\)
is \'etale at zero by the tangent condition. Thus the distinguished
branches with parameters in \(p\Z_p\) map onto a neighborhood of
zero in \(G_*(\Q_p)\). Since \(R_*\) generates a relatively compact
subgroup, some \([b]R_*\), with \(b>0\), has a preimage there
in the \'etale locus. The preimage is algebraic, since this locus
has zero-dimensional fibers over algebraic points.
For a lift of a relatively compact point the invariant logarithm
can be computed after multiplication into a small subgroup. Indeed
some multiple of the projection lies in the image of a small
exponential chart upstairs, by openness and relative compactness.
Subtract a lift in that chart. The difference is vertical, so its
\(p\)-power multiples tend to zero. A sufficiently large
such multiple of the whole lift therefore lies in the chart.
This also applies after passage to any finite local splitting field.

Write \(L^*\) for the logarithm of the sum of the chosen lifts,
and \(\widetilde R\) for the original lift of \(R\) to \(G^\natural\).
Its selected projection and the complementary projection satisfy
\[
 L^*_{\rm sel}=b\log\widetilde R+\delta,\qquad
 L^*_{\rm comp}=\delta'
\]
for algebraic vertical vectors \(\delta,\delta'\). Indeed the
differences of the algebraic lifts belong to the vector kernels,
where logarithm is the identity. Consequently
\(\qb(L^*)=\qb(\log\widetilde R)\).

To see the ordinary projection explicitly, pull back the invariant vector of forms on
\(G_*^\natural\) by each algebraic lift on an auxiliary affine curve. Their classes are
independent by the first homology surjection for that curve and the period calculation above.
Choose the rational representatives \(\omega_i\) of a de Rham basis to include these very
pullbacks, allowing fixed rational scalings for integrality. Thus the pullback is
\(A_i\omega_i\) as a column of forms, with \(A_i\) rational, with no exact correction. On the
product the invariant logarithm from zero is
\[
              L^*=\sum_i A_i I_i,\qquad
                       I_i=\int_{o_i}^{z_i}\omega_i .
\]
This follows by addition of the invariant forms and ordinary normalized integration on disks
small enough for the chosen lifts. The period calculation identifies this with the full
commutative quotient in degree one. Taking the truncated symmetric exponential gives the
required quotient in the ordinary word frame at every fixed order, by the shuffle identity. The
choice of representatives makes this formula valid for the variable
terminal chart coordinate and its Taylor transports.

\paragraph{Relation to earlier results.}
For pure cases see Section~\ref{sec:inputs}. Fan and Wan
\cite[Corollary~10.2]{FW} treat mixed elliptic logarithms.
In \cite[Proposition~18.1]{FW} their marked logarithms are
jointly algebraically independent over the field of the
projection onto the Hodge filtration along the unit-root
subspace. This assertion assumes good ordinary reduction at
every place above \(p\) and the connected Mumford--Tate
conjecture as in their Theorem~B.
He and Jian \cite[\S1]{HJ} explain the role of these division
grids in their work. The proposed elliptic Bernardi-height result
\cite[Proposed Theorem~1]{Ste} concerns independent rational
points modulo torsion on an elliptic curve over \(\Q\), at good
primes \(p\ge5\) and at good \(p=3\) with \(3\mid a_3(E)\).
Its variables include the upper triangle of a polarized height
matrix after a triangular change of variables.

The algebraic-point assertion of \cite[Theorem~15.2, Corollary~15.4 and \S16]{ChA}
assumes the approximation and comparison inputs of
\cite[Theorem~1.1]{ChA} for the fixed data, including the
connected quotients and isogenous models in that reduction.
Under those hypotheses Proposition~\ref{pr:constant} below
is its full-rank case for the selected projection \(G\). We
verify both density and the rank, since the other projections
of \(R_*\) are identities.

Write \(T\) for the torus of \(G\) and \(D\) for the connected
cyclic closure of \(R\). Then \(D\to H_0\) is onto by density
of \(P\). If \(D\ne G\), a nonzero character \((r,s)\) of \(T\)
kills \(D\cap T\), after taking a multiple to kill its component
group. Thus the pushout extension splits, since the map from \(D\)
to the pushout factors through \(D/(D\cap T)=H_0\) as a section.
It follows that \((\sum_\mu r_\mu N_\mu)P=0\). Density of \(P\)
and independence of the \(N_\mu\) force \(r=0\). Now the character
of the split factors given by \(s\) kills \(D\), so
\(\prod_j\eta_j^{s_j}\) is torsion, a contradiction.

In the notation of \cite[\S15.2]{ChA} the joint abelian subgroup
\(J\) is the graph of \(x\mapsto((N_\mu x)_\mu,0)\) over \(H_0\).
On this graph the bracket of a row \((r,s)\) is, up to sign,
\(2\sum_\mu r_\mu E_\mu\), so its kernel consists exactly of
the \(u\) split rows. For these rows take the identity projector
and zero skew map in the doubled section there. The corresponding
\(Y_j\) are \(\eta_j^2\), with no nonzero torsion relation.
Thus \(e=0\) in \cite[eq.~(24)]{ChA}, even if \(H_0\) admits
nonzero skew maps. The division exponent of
\cite[Theorem~15.1]{ChA} is \(2h_0+t_0+u\), the same count
as on the associated homogeneous graph in
Proposition~\ref{pr:translations}. Relative compactness was
arranged above. This gives precisely the instance of
\(\mathsf T\) at the start of \cite[\S16]{ChA} for \(G,R\).
The following proof uses the graph translations and
Lemma~\ref{le:transfer} independently of that assertion.
\begin{proposition}[A fixed list of algebraic arguments]\label{pr:constant}
For every odd prime \(p\) in the preceding construction, the \(u_0\) logarithm coordinates of
the lift of \(R\) are algebraically independent over \(\qb\). In particular the \(t_0\)
horizontal logarithms of the independent symmetric vectors are algebraically independent over
the field of the \(2h_0\) lifted abelian coordinates and the \(u\) scalar logarithms. The same
holds upon adjoining the algebraic closure of that field.
\end{proposition}
\begin{proof}
Suppose \(u_0>0\). Apply Lemma~\ref{le:transfer} to the
auxiliary curves alone, with the extra transcendental coordinate
excluded from \(r_*\). All curve endpoints are algebraic,
so \(r_*=\trd_{\qb}\qb(\log\widetilde R)\) by the projection
formula for \(L^*\). In Proposition~\ref{pr:translations}
take \(B'=H_0\) with maps \(N_\mu\) and \(u\) zero maps.
Use the constant morphism from a point with base \(bP\), vectors
\(R_\mu^{b^2}\) and scalars \(\eta_j^b\). Its connected base
closure is \(H_0\) on every approximation. Only the split
rows lie in the restricted kernel, and \(e_H=0\).
The required path map first projects a sum path to the
selected extension with fixed parameters \(N_\mu P\), ending
at \([b]R\). Its base path \(\gamma_0\) ends at \(bP\).
In the full Poincar\'e torsor follow the rigidified path
\((0,N_\mu\gamma_0,1)\) and then the projected extension path
with second argument multiplied by \(b\) and vector raised to
\(b\). The base pair is \((\gamma_0,N_\mu\gamma_0)\) and the
endpoint vector is \(R_\mu^{b^2}\). The scalar paths pass
unchanged. These operations give an equivariant map to paths
in the homogeneous graph, with output coordinates of degree
at most two, by the path-set calculation in
Section~\ref{sec:joint} below with the moving list empty.
That calculation uses only the group laws.

Proposition~\ref{pr:translations} now supplies \(2h_0\) abelian and \(t_0+u\) pure central
directions. The grid calculation of Section~\ref{sec:mom} and Lemma~\ref{le:transfer} give
\(r_*\ge u_0\). The frame consisting of the lifted abelian
coordinates, the invariant toric differentials for the chosen
parameter lifts and the split scalar differentials differs from
any algebraic invariant basis by an invertible algebraic linear
change. This gives both assertions.
\end{proof}

\subsection{Assembling the constant and moving paths}\label{sec:joint}
For the moving curves \(C_i\) put \(B_{\rm m}=\prod_i B_i\), take \(z=(z_i)_i\) and write
\(y=(j_i(z_i))_i\). Extend each of their rows to \(B_{\rm m}\) by pullback and denote the
resulting \(t\) maps and parameters by \(M_\nu,\beta_\nu\). These forms are independent on
\(B_{\rm m}\) since they are independent on each factor and supported on separate factors. The
endpoints in this subsection may have arbitrary algebraic relations with one another. Suppose
that some parameter \(T_{i_0}(z_{i_0})\) is transcendental and designate this coordinate in the
approximation.

Include the \(\beta_\nu\) and their lifts in the list of
Section~\ref{sec:const}. Let \(g_1=c\) include all simultaneous
multiplications in that section. The projections of the constant
tuple restrict to maps \(A_\nu:H_0\to\wh B_{\rm m}\).
Write the moving data after the choice of the row lattice with
superscript \({\rm old}\). Use
\[
 j_i=[g_1]j_i^{\rm old},\qquad
 \beta_\nu=[g_1]\beta_\nu^{\rm old}=A_\nu P,\qquad
 Q_\nu=(Q_\nu^{\rm old})^{g_1^2}.
\]
The \(M_\nu\) are unchanged. From now on \(y=(j_i(z_i))_i\)
uses these scaled maps. Take \([g_1]S_i^{\rm old}\)
as lift, and for the parameters take the images of the lift
of \(P\) by \(A_\nu^\natural,N_\mu^\natural\). Changes of
parameter lifts contribute only algebraic vertical differences.
The dilation scales \(U_i,F_\nu\) by \(g_1,g_1^2\) for compatible
lifts. It is an isomorphism on rational Malcev groups preserving
word degrees. We read the comparison columns in the original
word systems and then push the paths forward by this dilation.
The temporary chart multiplication of Section~\ref{sec:charts}
has already been divided out.

Consider \(B'=H_0\times B_{\rm m}\) and the following \(q=t_0+t+u\) graph homomorphisms on \(B'\),
\[
 \begin{pmatrix}N_\mu&0\\0&0\end{pmatrix},
       \qquad
 \begin{pmatrix}0&\wh A_\nu\\ A_\nu&2M_\nu\end{pmatrix},
       \qquad 0 .
\]
The last entries occur \(u\) times. Write \(\mathbb M_j\) for this joint list of symmetric
forms, including all moving rows. Let \(\cX=\prod_i C_i\), a fixed proper source.
Recall that the auxiliary sum point in the selected factor of Section~\ref{sec:const} is
\([b]R\) in the extension with \emph{fixed} parameters \(N_\mu P\). The map from \(\cX\) to the
graph torsor on \(B'\) has abelian coordinates \((bP,bj(z))\), with \(z\) now variable on
\(\cX\). For the first list use \(R_\mu^{b^2}\), for the second use \(Q_\nu(z)^{b^2}\) doubled
by transposition, and for the last use the scalar \(\eta_l^b\). The second vector gives the
asserted block matrix since a vector over
\[
                          (y,M_\nu y+A_\nu x_0)
\]
tensored with its transpose is, by the two addition laws, a vector over
\[
          \big((x_0,y),\,(\wh A_\nu y,\ A_\nu x_0+2M_\nu y)\big).
\]
All vectors are nonzero over the entire proper source. We allow a further fixed simultaneous
dilation by an integer \(l>0\) on \(B'\), acting by \(l^2\)-th powers on all vectors, as in
Section~\ref{sec:kummer}. With \(a=lb\) the final point of the base is
\[
                         x=(aP,a y).
\]

\smallskip\noindent\emph{From commutative paths to a common graph.}
We construct the equivariant map \(\Psi\) of
Section~\ref{sec:mom}. In a full Poincar\'e torsor, with two
independent base entries, the geometric pro-\(2\) group is
a central extension of the product of their Tate modules
by a Tate line. For a product of such torsors the kernels add.
When pulling this product back to a common base, keep a path
on that base together with paths in the full torsors whose
projections agree with its prescribed images. These data
specify a unique path in the pullback. Indeed every base path
admits a lift. For fixed base path the source and target are
torsors under the same sum of Tate lines, and the map is
equivariant for the identity on that kernel. This follows
for pro-\(2\) loops by the ordered lattice coordinates, and
for paths by translation. Only this map, inducing the
identity on the kernel, is inverted. Doubling and power
maps on the fibers are used in the forward direction.

Let \(\gamma\) be a path in the selected constant semi-abelian factor from zero to \([b]R\) and
let \(\gamma_0\) be its projection to \(H_0\). For a constant row first follow the path
\[
                   x_0\longmapsto (0,N_\mu x_0,1)
\]
on \(\gamma_0\) in the full Poincar\'e torsor of \(H_0\). Follow this by the \(\mu\)-th
extension path of \(\gamma\), pushing its second parameter \(N_\mu P\) by \(b\) and taking the
\(b\)-th power of its vectors. The first segment ends at \((0,bN_\mu P,1)\), just the start of
the second. The resulting base paths are \((\gamma_0,N_\mu\gamma_0)\), since concatenation with
a constant base segment changes no path class. The endpoint vector is \(R_\mu^{b^2}\). The
scalar paths are read directly from the last factors.

For a moving row let \(\gamma_1\) denote the product of the abelian projections of the moving
paths, multiplied by \(b\). First use \((0,A_\nu x_0,1)\) on the same \(\gamma_0\), now in the
full torsor of \(B_{\rm m}\). Continue with the moving path in \(\mathscr T_i\) for that row,
pulled back to the product description and dilated by \(b\) in both arguments. For rows
originally supported on one factor, the other abelian components are supplied by their
simultaneous base paths. The base pair after concatenation is
\[
                 (\gamma_1,\,M_\nu\gamma_1+A_\nu\gamma_0).
\]
Indeed on the dual abelian variety addition of paths agrees with following the first and then
the translated second path. The fixed parameter at the start of the second path is
\(b\beta_\nu=A_\nu(bP)\). We may now tensor with the transpose, using the displayed block
formula. Equivalently for \(p_{\rm m}(x_0,y)=y\) and
\(t(x_0,y)=M_\nu y+A_\nu x_0\), pull back the full Poincar\'e torsor
along \((p_{\rm m},t)\) and use the rigidified doubling morphism to
the graph for \(\wh p_{\rm m}t+\wh t p_{\rm m}\). Each row has
precisely the same bottom path \((\gamma_0,\gamma_1)\). The
fiber-product description assembles them into a path on \(\cT_{B'}\). Finally compose this path
with the fixed dilation by \(l\), acting by \([l]\) on the common base and by the biextension
square power \(l^2\) on the vectors.

The arithmetic map is needed at the original rational starts
and the geometric generic endpoint of the same \(\cS\).
At finite precision the shifted paths are identified with
the original ones by continuation, as in
Section~\ref{sec:markings}. For short transports \(\beta,\alpha\)
at the initial and terminal ends this replaces a path \(\gamma\)
by \(\alpha\gamma\beta^{-1}\). Prepending \(\beta\) and undoing
\(\alpha\) recovers \(\gamma\). We apply \(\Psi\) only after
transport back to \(\bar\eta\) as in Section~\ref{sec:mom}.
At this generic point the auxiliary endpoints are their
prescribed algebraic values by \cite[Proposition~6.1(ii)]{PS}
applied to coordinate differences. Thus the selected sum path
ends at exactly \([b]R\), as required to concatenate. The
selected projection, rigidifications, power maps and tensor
operations are defined over \(E_0\) after the fixed enlargements.
Concatenation commutes with the Galois action and so does the
inverse of the pullback identification by uniqueness. This gives
equivariance for \(G_F\) with \(F=E_0(\cS)\).

To see the degree bound, fix integral reference paths.
Write \(v\) for the degree-one logarithmic inputs, including
the entire commutative input, and \(z_{\rm f}\) for the
degree-two fiber inputs. A change of paths inserts loops in
the successive segments. Move all insertions to the origin
by the reference segments, leaving them in their product order.
For example, in a concatenation
\(\sigma(\gamma)\lambda(\gamma_0)\), replacing
\(\gamma\) by \(\gamma h\) inserts
\(\lambda(\gamma_0)^{-1}\sigma(h)\lambda(\gamma_0)\)
and then \(\lambda(h_0)\) on the right, where \(h_0\) is
the image of \(h\) on the base. Compute first in the product of
the full torsors, keeping the common base path. There each
transported insertion comes from a homomorphism on based
groups and in Lie coordinates has the form
\[
       X_i=(A_i'v,\ \ell_i'v+D_i'z_{\rm f}).
\]
Indeed the degree-two input lattice spans the derived algebra
of the two-step inputs. Its image lies in the output fiber.
For the product, the class-two formula gives, relative to the
image of the reference path,
\[
 \left(\sum_i A_i'v,\quad
 \sum_i(\ell_i'v+D_i'z_{\rm f})
       +\tfrac12\sum_{i<j}[A_i'v,A_j'v]\right).
\]
Here the bracket is taken on any lifts of the base vectors.
The full product of insertions satisfies the required
projection identities. On that subgroup the inverse pullback
identification is linear in Lie coordinates, fixes the fiber
lattices and retains the prescribed base, so it preserves
the degree bounds.
A different output reference adds constants and a term linear
in the base. The maps on the lattices are integral, up to fixed
coordinate denominators. The same holds for conjugation by any
integral reference path and for the class-two formula, uniformly
in the approximation.

Proposition~\ref{pr:translations} is applied on the final
homogeneous graph. Although a reference path through the
restricted graph over \(H\) is available there, the images of
arbitrary input paths lie in the ambient system on \(B'\).
Changing the reference preserves the abelian projection and
the pure fiber translations. Hence the grid of
Section~\ref{sec:mom} applies to these images, and its monomials
through degree \(\lfloor j/2\rfloor\) have weighted degree
at most \(j\) on the retained inputs.

\begin{proposition}[A lower bound from the joint orbit]\label{th:joint}
Use the approximations of Section~\ref{sec:transfer} on the joint numerical list from these
curves and the auxiliary sum. At the generic endpoint on each approximation form \(H,h',e_H\)
of Section~\ref{sec:kummer} in the ambient \(B'\), after the fixed dilation above. Then, on any
retained subsequence of fixed dimensions and ranks,
\begin{equation}\label{eq:joint}
                    \dim\cS\ \ge\ 2h'+q-e_H .
\end{equation}
\end{proposition}
\begin{proof}
Fix the sequence of approximations before choosing \(j\).
Put \(e=2h'+q-e_H\) on the retained subsequence. For \(e>0\)
the preceding map, Proposition~\ref{pr:translations} and
Section~\ref{sec:mom} verify the column hypothesis of
Lemma~\ref{le:transfer} for every sufficiently large fixed
\(j\), uniformly in the embeddings of \(H\). The designated
coordinate is a moving parameter, so \(r_{\rm use}=\dim\cS\).
The lemma gives \eqref{eq:joint}, which is automatic if \(e=0\).
\end{proof}

\subsection{Identities on the varying approximation}\label{sec:special}

Keep the endpoint morphism of Section~\ref{sec:joint}, with
\(a=lb\). On each approximation use exactly the subgroup \(H\)
and the lattice \(\cR_H^{\rm tor}\) of \eqref{eq:joint}, both
defined at its generic point. Compare \cite[\S4.1 and \S15.3]{ChA}
for the abelian identity and the quadratic relations on sheets
of a semi-abelian variety. For the graph we prove in the
function field of the approximation
\[
 \trd_{\qb(z)}\qb(z,U)\le 2h',
 \qquad
 \trd_{\qb(z,U)}\qb(z,U,F^\circ)\le q-e_H .
\]
Together with \eqref{eq:joint}, this leaves a margin of at most
\(\trd_{\qb}\qb(z)\) in the dimension count. The height
equations in Section~\ref{sec:exclude} will exceed this margin.

\paragraph{Coordinates on the approximation.}
The following convention will distinguish numerical logarithms from algebraic coordinates on
\(\cS\). On the numerical locus use \(U_0\) for the lifted logarithm at \(P\), \(U_{\rm
m}=(U_i)_i\) for the moving lifted logarithms, \(F^0_\mu\) for the first horizontal logarithms
at the constant vectors \(R_\mu\), \(F_\nu\) for those at \(Q_\nu\), and
\(\lambda_j=\log_p\eta_j\). All are algebraic coordinate functions of the numerical list on an
open of its locus. Indeed the ordinary word calculation in \eqref{eq:field} gives both changes
of coordinates by group polynomials with algebraic endpoint functions. For the auxiliary factor
use the projected logarithm of the sum and the algebraic lift difference in
Section~\ref{sec:const}. With these lifts, define
\begin{equation}\label{eq:fullcoords}
 \begin{split}
 U&=a(U_0,U_{\rm m}),\\
 F^\circ&=\left(
       (a^2 F^0_\mu)_\mu,\quad
       \big(a^2(2F_\nu-B_{B_{\rm m}}(U_{\rm m},A_\nu^\natural U_0))\big)_\nu,
       \quad(l^2 b\lambda_j)_j
       \right).
 \end{split}
\end{equation}
At the numerical point these are the lifted logarithm and homogeneous horizontal logarithms of
the assembled endpoint. In the middle entry passage to the transpose replaces \(h_1\) by
\(h_2\). It subtracts
\[
 B_{B_{\rm m}}\big(U_{\rm m},M_\nu^\natural U_{\rm m}+A_\nu^\natural U_0\big)
\]
from the sum of the two equal logarithms. The \(M_\nu\)-term vanishes by alternation. The
scalar powers account for the initial multiplication of the auxiliary extension in its group
law.

On \(\cS\) use \(U,F^\circ\) as algebraic functions of the affine
coordinates. Both changes of coordinates are rational over
\(\qb\) on a fixed open containing the numerical point.
Indeed \(L^*_{\rm sel}\) recovers the constant coordinates
by subtracting the fixed vertical difference and dividing by
\(b\), and the complementary coordinates are algebraic. In
\eqref{eq:fullcoords} one recovers \(F_\nu\) by removing the
bilinear correction and dividing by \(2a^2\). Together with
\eqref{eq:field} these give inverse formulas on the geometric
locus of the numerical point. The fixed equations of that
locus hold on \(\cS\) by \cite[Proposition~6.1(ii)]{PS}, and
the denominators stay nonzero at the distinguished point by
part (i). Thus the field of approximation coordinates over
\(\qb\) is algebraic over \(\qb(z,U,F^\circ)\). This statement
concerns algebraic coordinates, independently of the analytic
values of the logarithms away from the original point.

\begin{lemma}[Specialization with the same subgroup]\label{le:specid}
For all sufficiently large approximations the following statements hold over the algebraic
closure of the function field of \(\cS\).
\begin{enumerate}[leftmargin=*]
\item The coordinates of \(U\) have transcendence degree at most \(2h'\) over \(\qb(z)\).
\item Let \(d_H=N_H\epsilon_H\) be the integral multiple of the projector of
Proposition~\ref{pr:translations}. For every \(r\in\cR_H^{\rm tor}\), put \(\mathbb M_r=\sum
r_j\mathbb M_j\). Then
\begin{equation}\label{eq:torsionid}
       N_H^2 r F^\circ
         = B_{B'}\left(d_H^\natural U,\,
               \mathbb M_r^\natural(N_H-d_H^\natural)U\right) .
\end{equation}
The right side involves no central coordinates.
\end{enumerate}
\end{lemma}
\begin{proof}
Let \(K_{\rm ap}\) be the scale of \cite[Proposition~6.1]{PS}
before the power rescaling of its \S6.4, and let \(b^*\) be
the image on the distinguished sheet above the independent
coordinates of the numerical point. Denote its curve tuple
by \(z'\). The actual endpoint morphism carries \(b^*\) into
the graph restricted to \(H\), by closedness and the inclusion
at the generic point. The value of every restricted character
with row in \(\cR_H^{\rm tor}\) is a root of unity there, since
a power of the regular character is identically one. These
statements use the subgroup at the generic point of \(\cS\).
No membership of the original numerical endpoint in it is
assumed.

Evaluate the analytic logarithms of the endpoint at \(z'\)
using the actual fixed constants. Denote them by
\(U^{\rm an},F^{\rm an}\). The algebraic expressions
\(U(b^*),F^\circ(b^*)\) instead use the auxiliary coordinates
of the approximation. The two prescriptions agree at the
original numerical point. All fixed rational and analytic
expressions are Lipschitz in a sufficiently small neighborhood
there, by convergence on larger disks, also over \(\C_p\).
Thus \cite[Proposition~6.1(i)]{PS} gives
\[
 \max\bigl(\|U(b^*)-U^{\rm an}\|_p,\,
            \|F^\circ(b^*)-F^{\rm an}\|_p\bigr)
             \le \exp(-K_{\rm ap}^{1-o(1)}).
\]
Here the fixed endpoint charts used to identify short paths with the local primitives are
obtained in Section~\ref{sec:charts}.

\smallskip\noindent\emph{The vector coordinates.}
Write \(S(z')\) for the value of the assembled algebraic lift
to \((B')^\natural\) over \(x\), including multiplication by
\(a\). Since \(x\in H\), \((N_H-d_H)^\natural S(z')\) lies in the vector
kernel. Thus for the actual logarithm,
\[
          (N_H-d_H^\natural)U^{\rm an}
                    =(N_H-d_H)^\natural S(z')
\]
where the right side is taken in the vector coordinates. It is an algebraic function of the
endpoint. It can be written by rational expressions of subpower degree and logarithmic height
on the approximation. In fact in a fixed endomorphism basis the coefficients of \(d_H\) and
\(N_H\) have subpower size. The lifts of the fixed endomorphisms to the universal vector
extension are algebraic group homomorphisms. Use addition and doubling on this group as in the
computation of \(Y_i\) in Proposition~\ref{pr:translations}, with one of a fixed finite list of
charts at each step containing the given value at \(b^*\). Coordinates on the vector kernel
extend as regular functions locally in such charts, or one may use a local algebraic section of
the extension at zero. There are \(O(1+\log M_0)\) stages for integer coefficients bounded by
\(M_0\), and degrees and logarithmic heights increase at most by a fixed factor plus a constant
at each stage. These expressions use only fixed fields of definition.

The small-value test below gives this identity for \(U\) on
\(\cS\) after clearing denominators. In the isogeny decomposition
defined by \(\epsilon_H\), the linear map \(N_H-d_H^\natural\)
is zero on \(L_H\) and multiplication by \(N_H\) on a complement.
This follows by functoriality of the universal vector extension,
since an isogeny induces an isomorphism on Lie algebras in
characteristic zero. Hence the equation has rank
\(2\dim B'-2h'\) over \(\qb(z)\), proving (1).

\smallskip\noindent\emph{The central coordinates.}
Apply \(N_H\) to both arguments of the row product at \(z'\).
With the multiplied original lift its horizontal logarithm is
\(N_H^2 r F^{\rm an}\). Change the first lift from
\(N_H S(z')\) to \(d_H^\natural S(z')\), and take the
corresponding second lift by \(\mathbb M_r^\natural\).
The logarithm with these lifts is zero. Indeed, writing
\(d_H=i d'\) with \(d':B'\to H\), pull back along \(i\)
in the first variable. The lifted second parameter becomes
zero by \(\wh i\mathbb M_r i=0\). The vector in the
rigidification is the \(N_H^2\)-th power of a root of unity.
This comparison is valid on small exponential charts and hence
by division at \(z'\). For each fixed set of maps one may take
a multiple already small on the source and then further powers
of \(p\), whose images tend to zero by continuity, including
under \((d')^\natural\).

The first horizontal vector sees only the base of the first
lift. Returning to the original second lift adds the pairing
with the vertical difference, namely
\[
 B_{B'}\big(d_H^\natural U^{\rm an},\,
       \mathbb M_r^\natural(N_H-d_H^\natural)U^{\rm an}\big).
\]
This proves \eqref{eq:torsionid} for the analytic values, with
the sign of \eqref{eq:split}.

\smallskip\noindent\emph{The small-value test.}
Use Lemma~\ref{le:smallrows} to choose \(e_H\) spanning rows.
In their equations and the vector equations, substitute the
algebraic coordinates and clear the denominators, all nonzero
at \(b^*\).
The preceding degree estimates and the bounds on the projector
and rows give polynomials over a fixed number field of degrees
and logarithmic heights \(K_{\rm ap}^{o(1)}\). The roots of
unity have disappeared on taking logarithms. On a bounded
coordinate ball the norms and Lipschitz constants of these
polynomials are at most \(\exp(K_{\rm ap}^{o(1)})\), by the
height bound on each coefficient. After clearing, only upper
bounds on the norms of the denominators are needed. The error
estimate at \(b^*\) thus gives values of norm at most
\(\exp(-K_{\rm ap}^{1-o(1)})\).
By \cite[Proposition~6.1(ii)]{PS} the polynomials vanish
identically on \(\cS\). Dividing in the function field proves
the vector equations and \eqref{eq:torsionid}, the latter for
every row by linearity. Its coefficient rows \(N_H^2r\)
have rank \(e_H\) and the right sides depend only on \(U\).
\end{proof}

\section{Simultaneous local charts on the covering curve}\label{sec:charts}

The construction of split divisors by varying their Picard class
and approximating sections occurs in Moret-Bailly
\cite[Lemmas~3.7.2, 3.8 and 3.9]{MB}. Here we retain one
prescribed local point while adjusting each divisor. We then
choose a pencil giving a common disk of inverse branches, so
that all conjugates of the starting data lie in \(\Q_p\).

\begin{lemma}\label{le:disc}
Let \(p\) split completely in \(E\) and let \(y_\tau\in{}^\tau Y(\Q_p)\) for all \(\tau\).
There is a finite map \(t:Y\to\PP^1\) over \(K\) and a common closed disk about zero, with a
margin, over which all its conjugate covers are completely split into branches over \(\Q_p\),
such that every \({}^\tau t(y_\tau)\) lies in a strictly smaller disk. The images of the
branches can be required to be arbitrarily small in prescribed local coordinates around their
points above zero.
\end{lemma}

\begin{proof}
Take a line bundle \(\mathcal L\) over \(K\) of degree \(l>2h+3\),
for example a high power of an ample bundle. At each place
choose \(D_\tau\) consisting of \(l\) distinct local rational
points, including \(y_\tau\). There
are infinitely many points in a smooth local disk. The differential of the sum map to the
Picard variety is surjective on the variables left after removing any three of these points.
Its dual is evaluation of holomorphic differentials, and a nonzero such differential has at
most \(2h-2\) zeros. In particular with the designated point fixed, we can vary the others to
move the line bundle in a neighborhood of the identity in the Jacobian, measured from the
initial class.

By compactness of \(\prod_\tau{}^\tau A(\Q_p)\), choose
\(l_0\ge5\) with all \(l_0({}^\tau\mathcal L-D_\tau)\)
in these neighborhoods, by taking a multiple of the exponent
modulo a sufficiently small open subgroup. In \(l_0\) copies
of \(D_\tau\), correct the class on the first copy alone, keeping
one designated occurrence of \(y_\tau\). The resulting divisor
represents \(({}^\tau\mathcal L)^{l_0}\). In its local Picard
fiber all points can be made distinct. Indeed, for any two
slots there is an untouched copy avoiding them and the designated
slot. Its differential remains surjective in a sufficiently
small neighborhood. The implicit function theorem allows one
of the two slots to move, using this copy to keep the class
fixed. Thus each coincidence has empty interior in the smooth
fiber with designated slot fixed. Avoid the finite union of
these closed loci.

At each place take a numerator section with this reduced divisor and a denominator section
nonvanishing at each of its points. Their ratio has a simple, totally split fiber at zero. The
inverse function theorem with the coefficients of the two sections as additional parameters
gives the branches on common sufficiently small disks for all nearby choices of the two
sections. Their number already equals the degree. By weak approximation in the vector spaces of
sections choose one pair over \(K\) near all the local pairs, with the images of the designated
points as close to zero as needed compared with the disk radius. Base-point freeness holds in
this neighborhood. Shrinking the initial disks and then improving the approximation gives the
last assertion.
\end{proof}

\subsection{Rational starts and their conjugates}
Index by \(I\) the embeddings \(\tau_i\) for which \(y_{\tau_i}\)
is transcendental over \(\Q\), and suppose \(I\ne\varnothing\).
Write \(\lambda_i={}^{\tau_i}t(y_{\tau_i})\), transcendental
since \(t\) is finite. Choose a common radius \(r\) as in
Lemma~\ref{le:disc}, so \(|\lambda_i|_p<r\). First take
\(c_i\in p^\Z\) with \(|c_i|_p<r\), then take \(t_{0,i}\in\Q\)
with \(|\lambda_i-t_{0,i}|_p\le|pc_i|_p\). For
\[
                     T_i=(t-t_{0,i})/c_i
\]
the disk \(|T_i|_p\le1+\varepsilon\) is in the split region
for any sufficiently small common \(\varepsilon>0\).

Let \(b_i\) be the point over \(t_{0,i}\) on the branch of
\(y_{\tau_i}\). All its conjugates are algebraic and lie in
the split fibers over this rational value, hence are defined
over \(k_p\). Take a finite Galois field \(F_i/\Q\) in \(k_p\)
containing their coordinates and \(E\). Extend the representative
of \(\tau_i\) in \(\Gal(E/\Q)\) to \(\sigma_i\in\Gal(F_i/\Q)\)
and put \(b_i^{(0)}=\sigma_i^{-1}b_i\in Y(F_i)\).

Over the common \'etale open of the parameter line, form the
fiber product of the conjugate covers indexed by
\(\sigma:F_i\hookrightarrow\qb\), with descent by permutation.
This is the restriction of scalars pulled back along the
rational diagonal of the parameter line. It has the rational
point \(({}^\sigma b_i^{(0)})_\sigma\). The unique geometric
component through it is defined over \(\Q\) by smoothness.
Normalize its projective closure to obtain \(C_i/\Q\) with
rational origin \(o_i\). The projections
\(\psi_i^\sigma:C_i\to{}^\sigma Y\) are finite and nonconstant,
since each composite with the parameter map is the common
finite map. Repeated embeddings of \(K\) retain their individual
projections.

The branches above the disk are tuples of the original branches.
The tuple through \(o_i\) stays in the selected component by
connectedness of the rigid disk. It gives \(z_i\in C_i(\Q_p)\)
over \(\lambda_i\) with \(T_i(z_i)\in p\Z_p\) and
\(\psi_i^{\sigma_i}(z_i)=y_{\tau_i}\). This uses only the
conjugates of the starts. The algebraic components of the
original tuple enter the constant list at their selected
local embeddings.

Delete the points over infinity and the branch fibers, and any
further excluded fibers off the disk. For the puncture loops of
Section~\ref{sec:transfer} we use the construction of
\cite[\S3.1]{ChA}. Take
a nonconstant primitive element of
\(\Q(C_i)/\Q(T_i)\) integral over \(\Q[T_i]\). It is bounded
above the closed disk by its monic equation. Choose a rational
value outside this range, avoiding the finitely many values
at points over branch fibers, earlier deletions and exceptional
fibers of the birational plane model. Delete its inverse image.
Over each resulting \(T_i\)-value the whole fiber is unramified
and only one point has been deleted, since the two coordinates
separate points there. Repeat with disjoint lists of fibers.
Three such values suffice for two independent puncture classes,
since the only relation among all puncture loops in first
homology is their sum. For the finite direct image remove their
images from the parameter open, retaining the other points of
these fibers on the original affine curve for the monodromy test.

The resulting affine curve admits rational regular representatives of a de Rham basis. The
coefficients on the branch through \(o_i\) are rational, algebraic as series and analytic on a
larger disk. A fixed scaling of forms makes the expansions
integral at \(p\). By Eisenstein's theorem on algebraic
series, in the form recalled in \cite[\S1]{Rond}, for a
coefficient series \(f\) there is an integer \(A>0\) with
\(A f(AT)\in\Z[[T]]\). Use a common multiple for the
finite list and remove its \(p\)-part. The divisibilities
at all other primes are unchanged. At \(p\) we already have
integrality. Replacing \(c_i\) by this prime-to-\(p\) multiple
also accounts for the change of \(dT\) and leaves the local
disks unchanged. These are precisely
the charts required in Section~\ref{sec:transfer}.

\subsection{A based quotient with all conjugates}
For each \(i\), on the complete curve \(C_i\) take all the maps
\[
                   f^\sigma\psi_i^\sigma-
                          f^\sigma\psi_i^\sigma(o_i)
\]
with the understood conjugations. Let \(B_i\) be the image of \(\Jac C_i\) in the product of
the conjugate abelian varieties under the induced homomorphisms. This image with the
permutation descent is an abelian variety over \(\Q\). Denote by \(j_i\) the induced based
curve map. It generates \(B_i\) by differences. Each projection
\(u_\sigma:B_i\to{}^\sigma A\) is surjective. Indeed
\(\psi_i^\sigma\) is onto and differences of the values of
\({}^\sigma f\) generate \({}^\sigma A\), since the map is
a translate of a nonzero multiple of the Abel--Jacobi map.

Suppress the conjugation notation for a moment, put \(y_0=f\psi(o_i)\) and \(u=u_\sigma\). For
a row \(\phi\in W\) the translated data on \(B_i\) are
\begin{equation}\label{eq:translate}
           M=\wh u\phi u,\qquad
           \beta=\wh u(a_\phi+2\phi y_0).
\end{equation}
There is a normalized nowhere zero vector \(Q\) on \(C_i\) for these data. Expand
\(q_\phi(\psi(z))\) by the two addition laws with \(f\psi(z)=y_0+u j_i(z)\), divide by
\(q_\phi(\psi(o_i))\) and transpose the cross term in \(\cP_A(y_0,\phi u j_i(z))\). Symmetry of
\(\phi\) combines the two cross terms and gives exactly \eqref{eq:translate}. This construction
is algebraic over the proper curve and is equivariant in the full collection of conjugates.

Let \(\mathcal L_i'\) be the direct sum of the conjugate
copies of the stable lattice from Section~\ref{sec:deck},
before imposing relations between rows. Its kernel
\(\mathcal K_i\) under the map to symmetric homomorphisms
\(M\) is saturated. If a row maps to zero, its combined \(\beta\)
pulls back to the trivial bundle on \(C_i\) by the combined
vector. The map \(\wh B_i\to\Pic^0 C_i\) has finite kernel,
being dual to the surjection \(\Jac C_i\to B_i\). Thus these
\(\beta\)'s are torsion. Choose a single integer \(s_1>0\)
killing them on bases of the \(\mathcal K_i\) for all factors,
and multiply the data of every row by \(s_1\), keeping the
indexing lattices unchanged. The combined vector of any kernel
row is now an invertible function on the proper curve, equal
to one by normalization. Hence the data descend to
\(\mathcal L_i'/\mathcal K_i\). In a basis of this free lattice
they give independent maps, parameters and normalized vectors
as in \eqref{eq:field}. Integer changes of character basis act
by tensor products and inversion, compatibly with Galois descent.
This gives the torus torsor \(\mathscr T_i\) and its based
morphism over \(\Q\).

\smallskip\noindent\emph{Agreement on the whole chosen disk.}
The regular based lift \(S_i\) may be chosen after the charts,
on the affine open containing all branches over the disk.
Over \(\C_p\) on the distinguished branch pull back the invariant
vector of differentials of \(B_i^\natural\) by \(S_i\) and take the
primitive \(U_{\rm disk}\) vanishing at the origin. It is analytic
on a disk of radius greater than one and bounded on the unit disk.
Indeed division of the coefficients by the positive integers in
termwise integration does not reduce the radius of convergence.

Choose a positive integer \(m\) making the fixed parameter lifts small,
then increase it by a power of \(p\) so that \(mU_{\rm disk}\) and
the corresponding second tangent vectors lie in their exponential charts
on the whole disk. Such a first multiple exists for a fixed algebraic
parameter lift over a finite local field, by compactness of the
abelian base followed by multiplication on the vector kernel.
The analytic maps \([m]S_i\) and \(\exp(mU_{\rm disk})\) agree near
zero by invariant differentiation and the common initial value.
They agree throughout the disk by the identity theorem, since the
target is separated. Thus \(U_{\rm disk}\) gives the actual lifted
logarithm, including at the terminal point.

For the homogeneous or translated graph take the scaled vector under
multiplication of both arguments by \(m\). Divide by the first
horizontal vector formed from these scaled lifts. The quotient is an
invertible analytic function \(u\) on the closed disk with \(u(0)=1\).
The unit criterion in \(\C_p\langle T\rangle\) gives
\(\|u-1\|_{\rm Gauss}<1\). Indeed the Gauss norm is multiplicative by reduction
after scaling a nonzero series to norm one. Applied to \(u\)
and \(u^{-1}\), both with constant coefficient one, this
forces both norms to be one. Their reductions are inverse
polynomials over the residue field and hence are constant.
Consequently \(m^{-2}\log_p u\) is analytic on the disk.
Its differential is \eqref{eq:dF}. Indeed simultaneous
multiplication by \(m\) pulls \(\Omega\) back to \(m^2\Omega\).
On the first partial direction multiplication in that variable
scales the invariant differential by \(m\), and multiplication
in the parameter takes \(m\) copies of the connection. The
same holds in the other partial direction by transposition.
These directions span the tangent space, and the term
\(B_B(U,dw)\) has the same scaling. Thus \(m^{-2}\log_p u\)
is the normalized primitive of \eqref{eq:field}, also after
extension of the local field. For the auxiliary commutative
lifts the invariant-differential argument suffices.

\section{Excluding transcendental components}\label{sec:exclude}

For subvarieties of products of conjugate curves in Chabauty
over number fields, see Siksek's account of Wetherell's idea
and its limitations \cite[\S\S1--2]{Sik}, and Dogra's analysis
of Albanese images \cite[\S2.2, Corollary~2.2]{Dog}. For
functional transcendence of the unipotent Albanese map compare
the conditional approach of Hast \cite{Has}.

Goel \cite[Proposition~8.1 and Lemmas~9.1, 10.1]{GoelKim}
compares dimensions on a varying locus and uses a projection
to force large codimension for related conjugate factors.
His estimates concern a horizontal germ and the image of a high
Lie grade modulo the localized global image. Here we compare
dimensions on each algebraic approximation, using the image
of the class-two translations modulo a varying unit matrix.
\begin{proposition}\label{pr:trans}
Fix a level satisfying \eqref{eq:gap}. At any sufficiently
large prime \(p\) split completely in \(E\), suppose
\(y_\tau\in{}^\tau Y(\Q_p)\) satisfy \eqref{eq:lin} and
\eqref{eq:ht} with a common \(c_p\) and one of the coefficient
lists of Proposition~\ref{pr:height}. Then every \(y_\tau\)
is algebraic over \(\Q\).
\end{proposition}

\begin{proof}
Suppose the set \(I\) of transcendental components is nonempty. Apply Section~\ref{sec:charts}
to them and keep the full set of conjugate maps in each case. Denote the resulting data by
\(C_i,B_i,j_i,z_i\). Choose one \(i_0\in I\) and designate its parameter \(T_{i_0}(z_{i_0})\)
in Section~\ref{sec:joint}. Take the constant list of Section~\ref{sec:const} including the
following data.
\begin{itemize}[leftmargin=*]
\item Take the abelian arguments and lifts for the logarithm
matrix and for the coefficients in \eqref{eq:ht}, the corresponding
Poincar\'e vectors, and the scalars for that equation and \(U_p\).
\item Add the arguments, lifts and vectors at the algebraic
components and at the starts of all conjugate maps, together
with the parameters of \eqref{eq:translate}.
\item Begin the list \((\eta_j)\) with the images of a basis
of \(\cO_E^\times\) modulo torsion and extend to a basis of the
rational multiplicative span. These images are local units and
retain multiplicative independence modulo torsion.
\end{itemize}
All these data are algebraic before applying logarithms. The points and homomorphisms in
question are defined over \(k_p\), using Lemma~\ref{le:disc} for the conjugate starts. The
construction of Sections~\ref{sec:joint} and~\ref{sec:special} now gives the homogeneous joint
system of \(q=t_0+t+u\) rows. We use its full list, including rows which may become dependent
on an approximation.

At the numerical point all first-kind logarithms in
\eqref{eq:lin} are algebraic expressions in \(z,U\), since
the lifted abelian constants occur in \(U\). The coefficients
of \(B_p\) in \eqref{eq:ht} use only the constant coordinates,
including the constant entries of \(F^\circ\). The unit
functional defining \(U_p\) is read from the last entries
of \eqref{eq:fullcoords} by dividing by \(l^2 b\). The height
vector has the form
\begin{equation}\label{eq:affineF}
              R_p(y)=R_{\rm low}+\mathcal M F^\circ_{\rm m},
                \qquad \mathcal M:\qb^t\longrightarrow V_{\qb}.
\end{equation}
Here \(F^\circ_{\rm m}\) denotes the \(t\) moving entries in \eqref{eq:fullcoords}, and
\(R_{\rm low}\) involves only \(z,U\) and the constant central coordinates. For algebraic
components set the corresponding rows of \(\mathcal M\) equal to zero.

To compute a translated row before scaling, suppress the
conjugation and write \(Y_0,A_0\) for lifted logarithms of
\(y_0,a_\phi\), respectively. Set
\[
           U_i^{\rm old}=g_1^{-1}U_i=(ag_1)^{-1}U|_{B_i}
\]
in the notation of \eqref{eq:fullcoords}. Put
\(V_1=u^\natural U_i^{\rm old}\), \(W_0=\phi^\natural Y_0+A_0\),
\(W_1=W_0+\phi^\natural V_1\), and
\(D_s(W)=s(d\pi_{\wh A}W)-W\). For this calculation take the lift
of \(\beta\) with logarithm
\(\wh u^\natural(2\phi^\natural Y_0+A_0)\).
Write \(q=q_\phi(\psi(z_i))\) and \(q_0=q_\phi(\psi(o_i))\).
Then the first horizontal logarithm \(F_M\) of the normalized
translated vector satisfies
\[
\begin{split}
 H_p(q)-H_p(q_0)={}& F_M+B_A(Y_0,\phi^\natural V_1)\\
 &+B_A(Y_0+V_1,D_s(W_1))-B_A(Y_0,D_s(W_0)).
\end{split}
\]
Indeed the cross term over \((y_0,\phi u j_i^{\rm old}(z_i))\) uses \(h_1\)
before transposition and \(h_2\) afterwards. Its transposed logarithm
is its original one minus \(B_A(Y_0,\phi^\natural V_1)\). All other
first horizontal terms add directly by the two laws, and the last
two terms come from \eqref{eq:split}. A replacement of the chosen lift
of \(\beta\) by a vertical difference \(\eta\) adds
\(B_{B_i}(U_i^{\rm old},\eta)\) to \(F_M\), which is absorbed by the lower
coordinates. The graph term therefore has coefficient one before the
listed rescalings.

For a moving place \(\tau=\tau_i\), use the selected factor
\(\sigma=\sigma_i\). Given \(w\) in the original integral
lattice of \(W\), write the class of its selected conjugate
row as \(\sum_\nu d_\nu e_\nu\) in
\(\mathcal L'_i/\mathcal K_i\). The data of \(e_\nu\)
already include \(s_1\). Extend \((d_\nu)\) by zero on the
other moving factors. For the corresponding row of \(\mathcal M\)
we have
\[
 \left.\sum_\nu d_\nu M_\nu\right|_{B_i}
             =s_1\wh u_\sigma\,{}^\sigma w\,u_\sigma,
 \qquad \mathcal M_\tau(w)=\frac{(d_\nu)_\nu}{2a^2g_1^2s_1}.
\]
Indeed multiplication of the row by \(s_1\) and simultaneous
dilation by \(g_1\) scale the first logarithm by \(s_1g_1^2\).
The middle entry in \eqref{eq:fullcoords} then gives the factor
\(2a^2\), with its bilinear correction absorbed by \(R_{\rm low}\).
This proves \eqref{eq:affineF} by linear extension. In these
lattice bases \(\mathcal M\) has rational entries.

\smallskip\noindent\emph{The height equations at the generic point.}
Take the geometric algebraic locus of the numerical list over
\(\qb\). Introduce \(r\) variables for \(c_p\) and coefficients
expressing the unit contribution in a basis of the source of
\eqref{eq:units}. With the preceding substitutions and the fixed
denominators inverted, \eqref{eq:lin}--\eqref{eq:ht} define
an algebraic incidence variety. The numerical witnesses give
a point above the generic point of the locus, since the
numerical list realizes that generic point over \(\qb\).
Thus the constructible image contains a nonempty open. Intersect
this open with the nonvanishing locus of a \(w_{n,p}\)-minor
of \(\mathcal L_p\) nonzero at the numerical point. For rank
zero use the empty minor. The generic point of every sufficiently
large \(\cS\) lies in this open, by \cite[Proposition~6.1(i)--(ii)]{PS}
applied to the fixed equations of the locus and to a principal
open through the numerical point. Hence witnesses exist over the
algebraic closure of the approximation function field. They do
not enter the approximation list.

Pass to a subsequence with the relevant dimensions fixed. Work over the algebraic closure of
the function field of \(\cS\). The variable \(z\) costs at most \(|I|\le d\) transcendence
degrees, since it lies on the product of the fixed curves. Write
\[
         H\subset H_0\times B_{\rm m},\qquad
         h'=\dim H,\qquad D=\ker(H\to H_0)^\circ,\qquad
                         J_H=2h'+q-e_H .
\]
The projection \(H\to H_0\) is onto since \(aP\) generates
\(H_0\). The designated parameter is an independent coordinate,
so the projection of \(\cS\) to \(C_{i_0}\) is dominant.
On a geometrically integral open of \(\cS\) the first coordinate
of the map into \(H\) is constant. On the square of this open
the difference of the two endpoint maps therefore takes values
in \(\ker(H\to H_0)\), hence in \(D\) by connectedness and
the diagonal. Projecting to \(B_{i_0}\) gives differences of
a dense subset of the image of \([a]j_{i_0}\). Since these
generate \(B_{i_0}\), the projection \(D\to B_{i_0}\) is onto.

By Lemma~\ref{le:specid}, \(U\) contributes at most \(2h'\)
over \(\qb(z)\). The \(e_H\) equations in \(F^\circ\) retain
rank \(e_H\) on the moving entries alone. Indeed, for a torsion
row with moving part zero, vanishing of the form on \(H\) and
surjectivity onto \(H_0\) force the coefficients of the
\(N_\mu\) to vanish by their independence. What remains is
a torsion product of the \(\eta_j^{l^2b}\), so the entire row
is zero. This argument over \(\Q\) persists after scalar
extension. Fixing \(z,U\) and the constant entries of
\(F^\circ\), the moving entries therefore lie in an affine
space with translation space
\[
      L_{H,\mathrm m}=\{v\in\qb^t:
                  r_{\rm m}v=0\ \text{for all }r\in\cR_H^{\rm tor}\},
                       \qquad\dim L_{H,\mathrm m}=t-e_H,
\]
where \(r_{\rm m}\) denotes the moving part. The subspace
\(C_H=\mathcal M L_{H,\mathrm m}\) is defined over \(\qb\) and projects
onto \(W_{\tau_{i_0}}^*\). Indeed, if \(w\) annihilates the
projected image, then \(\mathcal M_{\tau_{i_0}}(w)\) belongs
to the span of the rows \(r_{\rm m}\). Here \(w\) is expressed
in the chosen lattice basis after scalar extension, and
\({}^{\sigma_{i_0}}w\) denotes the linear extension of
conjugation on that basis. Apply to such a row
the linear map
\[
            (d_\nu)_\nu\longmapsto
              \left.\sum_\nu 2d_\nu M_\nu\right|_D ,
\]
where restriction is pullback along \(D\to B_{\rm m}\).
The map kills every \(r_{\rm m}\), since the corresponding
full form vanishes on \(H\) and the constant and cross terms
vanish on \(D\). On \(\mathcal M_{\tau_{i_0}}(w)\) it gives
the pullback of \({}^{\sigma_{i_0}}w/(a^2g_1^2)\) along
\[
             D\longrightarrow B_{i_0}
                  \longrightarrow{}^{\tau_{i_0}}A .
\]
Both maps are onto. A surjection of abelian varieties admits
a right inverse up to isogeny, so pullback is injective on
rational symmetric forms and after extension of scalars.
Consequently \(w=0\). In applying Lemma~\ref{le:perturb}
we fix this \(C_H\) for the current approximation.

\smallskip\noindent\emph{Dimension count.}
Let \(\alpha\) be the unit functional read above and put
\(c=c(\alpha)\) as in Section~\ref{sec:perturb}. Among the
\(u\) scalar entries, the first \(\dim_\Q\mathcal E\) have
transcendence degree \(\dim_\Q\mathcal E-c\) over \(\qb\).
Thus all constant central entries together contribute at most
\(t_0+u-c\) over \(\qb(z,U)\). There is no auxiliary variable
here. The independent coordinates are algebraic over
\(\qb(z,U,F^\circ)\), so
\[
      \dim\cS\le d+2h'+(t_0+u-c)+(t-e_H)=J_H+d-c .
\]
If \(c>d\) this contradicts \eqref{eq:joint}.

Suppose \(c\le d\). By Lemma~\ref{le:perturb} and \eqref{eq:gap},
\[
          \kappa=\kappa(C_H,\alpha)\ge m/5-b_n d
                                      >\delta_n+d .
\]
Let \(K_{\rm low}\) be generated over \(\qb\) by \(z,U\)
and the constant entries of \(F^\circ\). The first system
\eqref{eq:lin} has coefficients in this field and rank at
least \(w_{n,p}\). Adjoining the chosen solution therefore
costs at most \(r-w_{n,p}\le\delta_n\) transcendence degrees,
by Corollary~\ref{cor:delta}. Over the resulting field,
\(B_p(c_p)\), \(R_{\rm low}\) and the matrix for \(U(\alpha)\)
are defined. Projecting \eqref{eq:ht} modulo \(U(\alpha)\)
gives an affine equation on the translate of \(L_{H,\mathrm m}\) with
linear part
\[
            L_{H,\mathrm m}\xrightarrow{\ \mathcal M\ } V
                                \longrightarrow V/U(\alpha)
\]
after scalar extension. Its rank is \(\kappa\), so the moving
entries contribute at most \(t-e_H-\kappa\). The coefficients
witnessing membership in the unit image are eliminated by
this projection. It follows that
\[
           \dim\cS\le J_H+d-c+\delta_n-\kappa<J_H ,
\]
again contradicting \eqref{eq:joint}.
\end{proof}

\section{From the tower to the section conjecture}\label{sec:finish}

\subsection{A restricted descent test}
\smallskip\noindent
\emph{Change of field.}
The forward base-change inclusion of Stoll
\cite[Lemma~5.3(4) and Propositions~5.15--5.16]{Stoll}
applies to finite abelian descent by
\cite[\S2, items (3)--(4)]{Err}. For Galois invariance in
an abelian ambient variety, and for an Albanese embedding
with torsion-free N\'eron--Severi group, see Creutz,
Pajwani and Voloch \cite[Theorem~1.3 and Corollary~1.4]{CPV}.

The same forward inclusion holds for the tests in
\(\cF_{\ell,q}\) with \(q\) fixed. For a finite extension \(L/K\)
and a torsor on \(X_L\) under a finite \'etale \(L\)-group
whose geometric group belongs to this class, restrict scalars and pull back along \(X\to\Res_{L/K}X_L\).
Its geometric group is a product of conjugates, still in the
class. A global class matching this test over \(K\) yields
a matching class over \(L\) by base change and projection to
the identity factor, compatibly with evaluation at every place.
This gives the implication for the single test in
\eqref{eq:single} as well. It uses the whole restricted torsor,
avoiding the abelian clause of \cite[Lemma~5.7(1)]{Stoll}
withdrawn in \cite[\S2, item (1)]{Err}.

Pass to a totally imaginary finite Galois extension of degree \(b\) admitting a rational point
of \(X\), temporarily denoted again by \(K\). Fix the extension and the point independently of
the family being tested. It suffices to prove diagonality at all finite places of this field.
Indeed such a point is invariant under the Galois group of the extension, since the
base-changed family is invariant and rational points inject into points over a completion. The
descended point gives the original finite components. Every family surviving our tests survives
finite abelian descent, by decomposing the group scheme and its torsors into their primary
factors. An abelian \(q\)-group with \(q\ne\ell\) belongs to the class with that \(q\), taking
\(B=H\). An abelian \(\ell\)-group belongs to the class with \(B=1\) for any prime
\(q\equiv1\bmod \exp H\), which exists by Dirichlet's theorem.

\smallskip\noindent
\emph{Real components.}
Over the original field, here denoted by \(K\), suppose that
\(x\in X(K)\) gives the finite components. Pull back multiplication
by two on \(J=\Jac X\) along the Abel--Jacobi map based at \(x\).
The matching class in \(H^1(K,J[2])\) vanishes at every finite
place. Take a finite Galois quotient through which both the action
and a representative cocycle factor. For each real place the image
of complex conjugation occurs by Chebotarev as Frobenius at an unramified finite
place, with a suitable choice of place upstairs. On the cyclic
subgroup it generates the cocycle is a coboundary by local
vanishing there. Thus the class also vanishes at that real place.
For \(y\) in the prescribed real component this gives
\([y-x]\in2J(\R)\), so \(x\) and \(y\) lie in the same component
by Gross and Harris \cite[Lemma~4.1 and Proposition~4.2(1)]{GH}.
Indeed the half is represented by a real divisor \(D\) since \(x\)
is real. Thus \(y-x-2D\) is principal over \(\R\), and on each
real circle a rational function changes sign at an even number
of zeros and poles of odd order. For the interpretation via
abelianized point sections see Wickelgren \cite[Proposition~2.1]{Wic}.

\smallskip\noindent
\emph{Matching sections.}
Return to the totally imaginary extension denoted by \(K\).
Use its fixed point as base point, so \(\pi_1(X)=\Delta\rtimes G_K\).
Write \(x=(x_v)\) for the given family. Let \(D\) be a quotient
of \(\Delta\) by a closed normal subgroup stable under the
base-point action of \(G_K\). Suppose \(x\) survives the base-point
torsors for a cofinal nested sequence of finite Galois-stable
quotients of \(D\). Then \(D\rtimes G_K\to G_K\) admits a section
matching \(x\) at every finite place.

More precisely, for a finite quotient \(H\), the first coordinate of
\[
                      \pi_1(X)\longrightarrow H\rtimes G_K
\]
is a cocycle giving a finite group-scheme torsor. There is a continuous \(G_K\)-cocycle with
the given local classes by survival of this torsor. Even the set of cocycles whose local
classes come from \emph{some} points at all finite places, allowing the family to vary, is
finite. The group and torsor spread out as finite \'etale objects away from a finite set. At
all other primes the local classes are unramified by properness and the group is unramified, so
the cocycles themselves are trivial on inertia. Combining with the action homomorphism gives
maps to a fixed finite semidirect product, to which Hermite--Minkowski applies. For the fixed
family the nonempty finite sets of matching cocycles for the quotients of \(D\) map to one
another. Compactness gives compatible cocycles and hence a continuous section. At each finite
place a single conjugator matching the projected section of the local point at all levels
exists by compactness again.

\smallskip\noindent
\emph{A sequence detecting all fixed classes.}
Stoll's finite-support criteria \cite[Theorems~3.11 and~8.2]{Stoll}
and the theorem of the diagonal \cite[Theorem~2.9]{BKL}
use a density-one set of places. For the full Tate module,
Porowski's finite covering property
\cite[Definition~2.2 and Corollary~2.13]{Por} implies simultaneous
nonvanishing of a finite list of nonzero classes somewhere in every
density-one set. We need detection at all places above every
sufficiently late term of a single sequence chosen before the
fields, abelian varieties and classes.

For finitely many rational points of infinite order on abelian
varieties, Pink \cite[Theorem~4.4]{PinkR} gives simultaneous
nonvanishing of the \(r\)-parts of the reductions on a set of
positive Dirichlet density. Perucca \cite[Corollary~4.4]{Per}
allows any prescribed common divisor of the reduction orders.
Thus the rational-point case admits a diagonal argument.
At stage \(j\) take the first \(j\) triples of fields, varieties
and points in an enumeration, together with their conjugates
over a common finite Galois extension of \(\Q\). Apply Perucca
with divisor \(\prod_{r\le j,\ r\ \mathrm{prime}} r^j\) and
take a degree-one place of good reduction, unramified over
a prime larger than \(j\). For each such \(r\) and point \(P\),
the reduction of \(r^{j-1}P\) has nonzero \(r\)-part, so fails
to be divisible by \(r^a\) in the residue group for some large
\(a\). This is the absence of a Frobenius fixed point in a
finite \'etale division fiber. Prescribe the resulting rational
Frobenius class in a finite Galois extension splitting all these
fibers. This retains complete splitting in the common field and
the tests at all places above the prime, by inclusion of all
conjugates, and allows the new prime to lie in \(\mathcal Q\).

For Selmer classes of semiabelian varieties Porowski
\cite[Definitions~3.1--3.2 and Theorem~3.3]{PorR} allows equality
after reduction on a density-one set. For noncuspidal Selmer
sections see \cite[Theorems~1.5 and~7.1]{PorF} on strongly
positive density. In fact, for a fixed proper hyperbolic curve,
enumerate the finite places \(v_i\). The sets \(\Omega(v_i)\)
of \cite[Theorem~7.3]{PorF} pull back to density one over
suitable finite extensions. So does each finite intersection
over a common extension. Choose \(w_j\) of increasing norm
in the first \(j\) sets. Equality of stable reductions at \(w_j\)
forces equality of stable reductions at all \(v_i\), \(i\le j\).
Agreement for infinitely many \(j\) implies conjugacy by
\cite[Theorem~1.1]{PorR}. The following construction deals
with the full integral cohomology of abelian varieties,
including classes outside the Mordell--Weil completion.

\begin{proposition}[Simultaneous detection by reduction]\label{pr:detect}
Let \(\mathcal Q\) meet every Frobenius class as in
Corollary~\ref{cor:sparse}. There is an increasing sequence
\(p_j\in\mathcal Q\), exceeding any prescribed lower bounds,
eventually split completely in each fixed number field, with the
following property. For every number field \(L\), every abelian
variety \(A/L\) and every nonzero element
\[
     P\in \mathcal H(A/L):=\varprojlim_N H^1(L,A[N]),
\]
the localization of \(P\) is nonzero at \emph{every} place
\(v\mid p_j\) for all sufficiently large \(j\). More precisely,
if its \(r\)-primary component has infinite order for a fixed
prime \(r\), its localization has order at least
\(r^j\) for all sufficiently large \(j\). Whenever represented
by local points at those places, the class has eventually
nonzero reductions. The threshold may depend on the class.
\end{proposition}

\begin{proof}
Use multiplication by \(M/N\) for \(N\mid M\). Projection from
level \(N\) to the levels \(r^a\Vert N\) by multiplication by
\(N/r^a\) gives the primary decomposition, compatibly with
Kummer classes. In particular
\[
  \mathcal H(A/L)=\prod_r S_r(A/L),\qquad
  S_r(A/L)= H^1(L,T_r A)=\varprojlim_a H^1(L,A[r^a]).
\]
The inverse limit description uses finiteness of the level
invariants. The Kummer sequence embeds the quotient of \(S_r\)
by the \(r\)-adic completion of \(A(L)\) into \(T_r H^1(L,A)\),
which is torsion free. By Mordell--Weil the torsion of \(S_r\)
is exactly the Kummer image of \(A(L)[r^\infty]\), and is zero
for all but finitely many \(r\). Thus every nonzero element of
\(\mathcal H\) either has a component of infinite order or comes
from a nonzero torsion point. Such a point stays nonzero upon
reduction outside finitely many places. Its local Kummer class
there is nonzero already in a primary part of order prime to the
residue characteristic, by finiteness of the reduction group.

\smallskip\noindent
\emph{Finiteness of the spaces used in the construction.}
The module \(S_r(A/L)\) is finitely generated over \(\Z_r\).
Indeed, away from \(r\), bad reduction and infinity, every
class is unramified. The restriction to inertia is an equivariant
homomorphism to \(T_r A\), hence factors through the pro-\(r\)
tame quotient \(\Z_r(1)\). By the Weil pairing the resulting
map gives a Frobenius invariant linear functional on
\(T_r\wh A\), where \(\wh A\) is the dual variety. A nonzero
functional would force eigenvalue one on the rational Tate
module, hence a nonzero invariant integral vector. This
contradicts finiteness of the group of points of the dual
special fiber over the residue field.

Let \(U\) consist of the indicated exceptional places. For the
Galois group unramified outside \(U\), each cohomology group
in degree one with coefficients \(A[r^a]\) is finite by
Hermite--Minkowski applied to the cocycles together with the
action. Inertia acts trivially on the coefficients outside \(U\),
so a cocycle in an unramified class vanishes on each such
inertia group and factors through this Galois group.
Thus \(S_r\) is compact, and the exact sequence of multiplication
by \(r\) on \(T_r A\) injects \(S_r/rS_r\) into the corresponding
finite group at level \(r\).
Lifts of generators modulo \(r\) generate by successive
approximation, since \(r^aS_r\) vanishes at level \(r^a\).
In particular the images of \(S_r\) at all finite levels are finite.

\smallskip\noindent
\emph{Compatible spaces of evaluations.}
Inside a fixed \(\qb\) enumerate the pairs \((L_i,A_i)\)
of number fields and positive dimensional abelian varieties up
to isomorphism over each field. These data are countable.
Include a pair over each embedded field, so that every
fixed number field is eventually contained in the fields below.
Let \(K_j\) be the normal closure of the compositum of the first
\(j\) fields, \(B_j=\prod_{i\le j}(A_i)_{K_j}\) and
\[
    F_{j,r}=K_j(B_j[r^\infty]),\qquad
    F_j=\text{compositum of the } F_{j,r}\text{ for primes }r\le j .
\]
For each \(i,r\) write \(V_{i,r}=S_r(A_i/L_i)\otimes_{\Z_r}\Q_r\).
For \(r\le j\) consider the image of \(G_{F_j}\) under
simultaneous evaluation of the first \(j\) spaces, and its
\(\Q_r\)-span
\[
 D_{j,r}\ \subset\
 \bigoplus_{i\le j}\Hom_{\Q_r}(V_{i,r},T_r A_i\otimes_{\Z_r}\Q_r).
\]
The action on these Tate modules is trivial there, so evaluation
is well defined on classes and is a continuous homomorphism
in the Galois variable. The image is a compact additive group,
hence a \(\Z_r\)-lattice in its span.

For every \(i\le j\), this space detects each nonzero vector in
\(V_{i,r}\). Restriction to \(K_j\) is injective rationally by
corestriction. By Bogomolov \cite[Theorem~3]{Bo}, applied to
the product \(B_j\), the Lie algebra of the \(r\)-adic image of
\(G_{K_j}\) contains the scalars. Exponentiating on a sufficiently
small neighborhood of zero in this Lie algebra gives a central
scalar \(a\ne1\) in the image, of infinite order and as close
to one as desired. For a cocycle \(u\) on the image with
values in \(T_r A_i\otimes\Q_r\), Sah's lemma
\cite[Lemma~A.2]{BakR} gives
\[
                   (a-1)u(g)=(g-1)u(a).
\]
Hence this cohomology group vanishes. By inflation--restriction
a nonzero class restricts to a nonzero homomorphism on
\(G_{F_{j,r}}\). After multiplication by a power of \(r\)
it takes values in the Tate lattice. Such a homomorphism
cannot vanish on \(G_{F_j}\).
Otherwise it factors through \(\Gal(F_j/F_{j,r})\), a closed
subgroup of the product of the finitely many other division
groups. Intersecting with their first congruence subgroups gives
an open subgroup all of whose finite continuous quotients have
order prime to \(r\), since it lies in a finite product of
pro-\(s\) groups for \(s\ne r\). This subgroup maps trivially to a
pro-\(r\) lattice. The remaining finite image is zero by
torsion-freeness.

For fixed \(m\ge r\) the projections of \(D_{j,r}\) to the first
\(m\) coordinates, \(j\ge m\), decrease and stabilize in finite
dimension. Write \(W_{m,r}\) for the stable image. It still
detects every nonzero vector of each of the first \(m\) spaces,
since it is already a projection at some finite stage.
The maps \(W_{m+1,r}\to W_{m,r}\) are surjective, by taking a
common stage of stabilization. Choose bases \(b_{m,r,t}\)
starting at \(t=0\), lifting the preceding basis in order and
appending a basis of the kernel. Thus additional basis vectors
project to zero on all earlier coordinates.

\smallskip\noindent
\emph{One evaluation per stage.}
Choose \(p_1\in\mathcal Q\) above its bound. For \(j\ge2\)
and each prime \(r\le j\), set
\[
 u_{j,r}=\sum_{0\le t<\dim W_{j,r}} r^{jt} b_{j,r,t}.
\]
Choose \(c_{j,r}\ge0\) integral so that \(r^{c_{j,r}}u_{j,r}\)
is an actual evaluation. This is possible since
\(W_{j,r}\subset D_{j,r}\) and the actual image is a lattice.
This includes the zero space.
For a fixed \(i,r\) and a fixed \(P_r\in S_r(A_i/L_i)\) of
infinite order put \(m=\max(i,r)\). Evaluation of \(u_{j,r}\)
on \(P_r\) for \(j\ge m\) is \(f(r^j)\) for the \emph{fixed}
nonzero vector polynomial
\[
 f(T)=\sum_{0\le t<\dim W_{m,r}}
             b_{m,r,t}(P_r)\,T^t ,
\]
using the \(i\)-th coordinate. Give a vector the minimum
valuation of its coordinates in a Tate lattice basis. If the
first nonzero coefficient has index \(t_0\) and valuation \(d\),
the term of degree \(t_0\) has strictly least valuation for
large \(j\), so \(\ord_r f(r^j)=d+t_0j\) eventually. The
polynomial is obtained separately for each fixed class.
The evaluation \(u_{j,r}\) uses only the spaces and their bases.

The joint evaluation image of \(G_{F_j}\) at the primes \(r\le j\)
is the product of its projections. Indeed it is a compact additive
subgroup. By the Chinese remainder theorem a sequence of integer
multipliers can converge to one at one prime and to zero at all
the others. Thus every separate component of each image vector
belongs to the joint image. Take \(\sigma_j\in G_{F_j}\) realizing
all the \(r^{c_{j,r}}u_{j,r}\) simultaneously. Set
\[
 a_j=j^2+\max_{r\le j} c_{j,r},\qquad
 N_j=\prod_{\substack{r\le j\\r\ \mathrm{prime}}} r^{a_j}.
\]
For the fixed class above the value modulo \(r^{a_j}\) has
order at least \(r^j\) eventually, since \(j^2-d-t_0j\ge j\)
eventually.

\smallskip\noindent
\emph{Specialization.}
Put \(K'_j=K_j(B_j[N_j])\). On \(G_{K'_j}\) the restrictions
of the classes of \(S_r(A_i/L_i)\) at level \(r^{a_j}\)
are homomorphisms, since \(i\le j\) and \(r\le j\) imply
trivial action there on the finite modules. They form finite
sets by the finite-image assertion above. Intersect their
kernels for all such \(i,r\). The fixed field is finite over
\(K'_j\). Let \(L'_j\) be its normal closure over \(\Q\).

Choose \(p_j\in\mathcal Q\) unramified in \(L'_j\), increasing,
above \(j\) and its prescribed bound, of good reduction for
the first \(j\) varieties, with Frobenius conjugate to the image
of \(\sigma_j\). Choose a prime of \(\qb\) above \(p_j\) for
which Frobenius in \(\Gal(L'_j/\Q)\) equals this image.
It fixes \(K'_j\) pointwise since \(\sigma_j\in G_{F_j}\).
The prime \(p_j\) splits completely in the normal field
\(K_j\). At the chosen prime the decomposition group maps
into the cyclic group generated by the indicated Frobenius
and thus fixes \(K'_j\), even when \(K'_j/\Q\) is not normal.
At the induced place of \(L_i\) the action on \(A_i[r^{a_j}]\)
is therefore trivial, and evaluation on a Frobenius lift
agrees with evaluation on \(\sigma_j\) by construction of \(L'_j\).
The order of that value bounds the order of the local class
from below.

For each embedding of \(L_i\) into \(\qb\), apply the same
conclusion to the conjugate pair and the transported class.
All of them occur in the enumeration up to isomorphism.
The transported cohomology class is independent of the
extension of a field embedding to \(\qb\). Two such extensions
differ on the source by an element of \(G_{L_i}\), whose
simultaneous action on cocycles and coefficients changes a
cocycle by a coboundary. There are only finitely many embeddings
of \(L_i\), and the chosen prime
restricts along them to all places above \(p_j\). This proves
the assertion for every such place. Finally for \(r\ne p_j\)
the good reduction kernel is pro-\(p_j\), so a point reducing
to zero has zero class at every \(r\)-power level. This proves
the reduction assertion.
\end{proof}

The threshold must depend on the class. For the \(r\)-primary
Kummer class of an infinite-order point, any finite list of
good places of residue characteristic different from \(r\)
gives localizations of finite \(r\)-power order. A single power
of \(r\) kills all of them while preserving global nonvanishing.

\subsection{Fixing the level before the second prime}\label{sec:level}
For twists of a fixed multiplication cover compare
\cite[Conjecture~9.7 and proof of Theorem~9.8]{St8}.
For each \(j\ge1\) let \(S_j\) be the finite set of all cocycle representatives of sections
with geometric group \(T_j\) that are induced by some local point at each finite place. The
sets form a finitely branching tree by projection to preceding levels, with root the trivial
quotient. Each node gives a cover \(Y_j\) by the construction of Section~\ref{sec:coh} at that
finite level. The subgroup defining it is the inverse image of the graph of the cocycle. It has
geometric kernel \(\Delta_j=\ker(\Delta\to T_j)\), independently of the node.

An infinite branch gives a section with geometric group \(T\) that is locally induced by points
at every finite place. Indeed at each such place the sets of points inducing the successive
finite-level classes are nonempty nested closed subsets of a compact space. They are closed by
local constancy of specialization on finite torsors. A point in the intersection matches the
limit up to a single geometric conjugation by compactness. Therefore the estimates of
Sections~\ref{sec:coh} and~\ref{sec:deck} apply along every infinite branch.

At a node of level \(n\) take the numerical invariants of
its cover as in Sections~\ref{sec:coh} and~\ref{sec:deck}.
In particular \(\delta_n=r_n-w_{n,\ell}\), \(B_n\) is the
cycle count in Proposition~\ref{pr:unit}, and \(b_n\) is the
maximum multiplicity in Lemma~\ref{le:perturb}. Call the node
good if
\[
             (m-B_n)/2\ \ge\ m/5\ >\ \delta_n+d+d b_n .
\]
These are the two inequalities of \eqref{eq:gap}, unchanged by
enlarging the splitting field. The generic-rank argument of
Corollary~\ref{cor:delta} gives \(r_n-w_{n,p}\le\delta_n\)
at each individual node, whether or not it extends to a branch.
Every infinite branch eventually has only
good nodes. Thus some \(M\ge1\) has the property that every
node at depth \(M\) has a good ancestor at a level
\(1\le n\le M\), possibly itself. Otherwise the finitely branching
subtree with no good ancestor would have unbounded depth and
an infinite branch. Choose one such ancestor for each node at
depth \(M\). This gives a fixed finite list of covers.

Choose one finite Galois extension \(E/\Q\) containing \(K\),
\(\mu_{\ell^M}\) and all the splitting
fields and data needed for these finitely many covers. The enlargement is allowed by
Proposition~\ref{pr:unit} and Lemma~\ref{le:perturb}. For any sufficiently large rational prime
\(p\) splitting completely in \(E\) we have \(\ell^M\mid p-1\). For \(1\le j\le M\) write
\[
 L_j=[\Delta,[\Delta_j,\Delta_j]],\qquad
 R_{p,j}=\ker\big(\Delta_j\to(\Delta_j/L_j)^{(p)}\big).
\]
These are characteristic in \(\Delta\), and \(R_{p,M}\subset R_{p,j}\) since restricting the
map at \(j\) to \(\Delta_M\) gives a map to a pro-\(p\) group killing \(L_M\).

Consider the geometric quotients
\[
       H_a=\Delta/\big(\Delta_M^{p^a} L_M\big),\qquad a\ge1 .
\]
Let \(B_a\) be the image of \(\Delta_M\). It is topologically
generated by \(2h_M\) elements, where \(h_M=1+(g-1)N_M\),
by the surface group presentation. Its exponent divides \(p^a\),
and \([B_a,B_a]\subset Z(H_a)\) by definition of \(L_M\).
Collecting words in the generators and their pairwise central
commutators leaves only finitely many products, so \(B_a\)
is a finite \(p\)-group. Since \(H_a/B_a=T_M\) and
\(\ell^M\mid p-1\), this gives \(H_a\in\cF_{\ell,p}\).
Every finite \(p\)-quotient of \(\Delta_M/L_M\) has bounded
exponent and therefore factors through some \(B_a\).
It follows that \(\Delta/R_{p,M}=\varprojlim_a H_a\).

Use on \(X_K\) the base-point torsor of each \(H_a\), and over the original field its
restriction of scalars pulled back along the diagonal. The latter has geometric group
\(H_a^b\), exactly \eqref{eq:single}, and this group can be generated by at most \(2gb\)
elements because each factor is a quotient of \(\Delta\).
If \(S_M\) is empty then the finite abelian descent locus
is empty, by base change and matching for \(T_M\). In this
case any \(a\ge1\) suffices in \eqref{eq:single}.

Suppose a family survives these specific tests for all \(a\)
at the chosen \(p\). Compactness gives a matching section
modulo \(R_{p,M}\). Its \(T_M\)-projection is a node of \(S_M\). Take the good ancestor chosen above,
with corresponding cover \(Y_n\). The section has image in the subgroup for this cover by
construction. Projecting modulo \(R_{p,n}\) gives a section of \(\pi_1(Y_n)/R_{p,n}\to G_K\).
At every finite place it is matched by a point of \(Y_n\) above the specified point of \(X\).
Indeed fix a point section of \(x_v\) and lift a matching conjugator
from \(\Delta/R_{p,M}\) to \(d_v\in\Delta\). The conjugated point
section has the prescribed \(T_n\)-projection. Its image therefore lies
in the subgroup defining \(Y_n\). Equivalently, if this subgroup is
\(H\), the coset \(d_v^{-1}H\) is fixed by the original point section
acting on the geometric fiber \(\pi_1(X)/H\). This supplies the point
of \(Y_n(K_v)\) and a representative for its section whose reduction
modulo \(R_{p,n}\) agrees with the prescribed local section.
Write \(y^{(p)}\) for the lifted family. The choice of cover
within the finite list and the family on it may both vary with \(p\).

\begin{proof}[Proof of Theorem~\ref{th:descent}]
Apply Proposition~\ref{pr:height} to \(y^{(p)}\), using \cite[Theorem~1.1]{Sha} for \(A_n\). The algebraic
input lists for the coefficients can be fixed uniformly in \(p\) since there are only finitely
many possibilities for the bad-place values. Propositions~\ref{pr:trans} and~\ref{pr:alg} give
on each listed cover a finite closed subscheme containing every \(y^{(p)}_v\) for \(v\mid p\)
whenever that cover occurs. Project all these subschemes to \(X\) and let \(Z_X\) be the
reduced union of the images. At all the indicated places it
supports the original family \(x\), independently of the chosen lifts.

Let \(K_0\) denote the original field. Enlarge \(E\) to a finite
Galois extension \(L/\Q\) splitting \(Z_X\). Embed \(X_L\) in
\(J=\Jac X_L\) by the chosen base point, and write \(z_i\in J(L)\)
for the images of the geometric support.
The base-changed family survives finite abelian descent by
restriction of scalars. For each factorial \(N\) pull back
multiplication by \(N\) on \(J\) along this embedding. The global
classes matching the local points form a nonempty finite subset
of \(\operatorname{Sel}_N(J/L)\). The transition maps preserve
matching. The conditions on any finite chain of levels
have a solution by projection from its last level, so
compactness gives a compatible system
\(P\in\mathcal H(J/L)\). Factorials are cofinal under divisibility.

The unramified places of \(L\) of absolute degree one lie
above rational primes splitting completely in \(L\), since
\(L/\Q\) is Galois. They have density one in \(L\). Indeed the
number of places of higher degree and norm at most \(B\) is
at most \([L:\Q]\sqrt B\). Thus the family over \(L\) lies in
\(Z_X\) on a density-one set. By Stoll
\cite[Theorem~8.2]{Stoll}, \cite[\S3]{Err}, it comes from
a point \(y\in Z_X(L)\). Equivalently,
\cite[Proposition~3.6]{Stoll} applied to the compatible Selmer
classes and split support gives \(P=z_i\) for some \(i\).

The sparse version will use an alternative argument. Apply
Proposition~\ref{pr:detect} with all rational primes. If every
\(P-z_i\) were nonzero, all these differences would be detected
simultaneously above each sufficiently late term of the sequence,
contradicting the support there. Thus \(P=z_i\) for some \(i\).
Equality of the classes gives
equality of points at every finite \(w\), since
\(\bigcap_j j! J(L_w)=0\) in the profinite group \(J(L_w)\).
Indeed each finite quotient is killed by some factorial.

Descend \(y\) on \(X\) itself. For each \(\sigma\in\Gal(L/K_0)\),
transport from \(\sigma^{-1}w\) to \(w\) preserves the prescribed
value because the family came from \(K_0\). Injectivity into a
completion gives \(\sigma y=y\). We have obtained a \(K_0\)-point
with the given finite components, and the parity argument recovers
all real components. This proves equality for \(\cF_\ell\).
The other equalities follow by the inclusions of the test classes
in Section~\ref{sec:main} and survival of every rational point.
\end{proof}

\subsection{How often the nonabelian tests are needed}

\begin{proof}[Proof of Corollary~\ref{cor:sparse}]
The fixed choices \(M,E\) and the finite list of covers give
the same \(Z_X\) for every family. At each sufficiently large
\(p\) splitting completely in \(E\), survival of the tests
\eqref{eq:single} for all \(a\ge1\) at that prime puts the
components above \(p\) in \(Z_X\), by the preceding argument.
Enlarge \(E\) to a finite Galois extension \(L/\Q\)
splitting \(Z_X\). Restrict to primes split in \(L\) of good reduction and
choose the embedding \(X_L\hookrightarrow J=\Jac X_L\) from the base point. Write
\(z_1,\ldots,z_s\in J(L)\) for the images of the geometric points of \(Z_X\).

\smallskip\noindent
\emph{A single torsor for each prime.}
For each sufficiently large \(p\) splitting completely in \(L\), let \(D_{p,a}\) be the subset
of the finite abelian descent locus in the original modified adelic space surviving the
indicated torsor. These compact sets are decreasing in \(a\). Indeed the torsors map to each
other, and for each fixed test there are only finitely many possible matching cocycles as in
the compactness argument above. Each imposes closed local conditions, by local constancy, also
on connected components at infinity. This argument applies over the original field without a
rational base point, using the Galois action on the finite group of the test itself. The
abelian locus is an intersection of closed sets. The ambient space is compact by properness.
Let \(O_p\) be the condition that at every place of \(L\) over \(p\) the embedded point reduces
to the reduction of some \(z_i\), allowing different indices. This condition is open and
closed, also when \(s=0\), in which case it is empty. We have
\[
                \bigcap_{a\ge1}D_{p,a}\ \subset\ O_p .
\]
Compactness of the decreasing \(D_{p,a}\setminus O_p\)
gives \(D_{p,a(p)}\subset O_p\) at one finite level uniformly in
the family. Take arbitrary positive levels at the other primes
allowed by the congruence.

Take the sequence \(p_j\) in Proposition~\ref{pr:detect}
for the prescribed \(\mathcal Q\), with lower bounds \(2^j\).
It is chosen before \(X/K\) and \(\ell\). Its terms eventually
split completely in \(L\), so \(\ell^M\mid p_j-1\) eventually.
If \(Z_X\) is empty, the inclusion just proved excludes
any sufficiently late success.

For a family surviving finite abelian descent obtain
\(P\in\mathcal H(J/L)\) as above. If \(P\) differs from every
\(z_i\), the reductions of the local points differ from the
reductions of all the \(z_i\) for every sufficiently large
\(j\), by the proposition applied to those finitely many
differences. Hence \(O_{p_j}\) fails eventually. Survival of
the specified torsor for infinitely many \(j\) forces equality
with one \(z_i\), and the finite-place and real-place arguments
in the preceding proof give diagonality. In particular,
survival of all but finitely many prescribed tests in
\(\mathcal Q\) suffices.
Finally the pairs of finite Galois extensions and conjugacy classes form a countable list.
Repeat each infinitely often, and at step \(j\) choose an unramified prime larger than all
preceding choices and larger than \(2^j\) in the prescribed class, by Chebotarev. The resulting
set has at most \(\log_2 B\) elements up to \(B\), as required.
\end{proof}

\begin{remark}[The finiteness input]\label{rem:weaksha}
For Theorem~\ref{th:descent}, Corollary~\ref{th:sc} and the
existence of a universal sequence when no ambient thin set
is prescribed, one can weaken the use of \cite{Sha}. Suppose for
each Jacobian over a number field the exceptional rational primes
with \(T_p\shag\ne0\) have natural density zero. For the fixed
finite list of good nodes their union still has density zero.
The two density-one proofs using Stoll and Porowski still
work for ordinary descent and for the omission of finitely
many local hypotheses. Above \(o(B/\log B)\) exceptional
rational primes up to \(B\) there are only \(o(B/\log B)\)
places of any fixed \(L\) of norm at most \(B\).
No such input entered the construction of the list. Enumerate
all Jacobians over number fields. At stage \(j\) in the proof of
Proposition~\ref{pr:detect} omit the exceptional sets of the
first \(j\) Jacobians. Each prescribed Frobenius class has positive
density, so each fixed list is eventually avoided. For an arbitrary
thin set \(\mathcal Q\) the required classes would have to remain
available after deletion. The finiteness theorem
\cite[Theorem~1.1]{Sha} suffices for every such \(\mathcal Q\).
\end{remark}

\begin{remark}
Some tests at the omitted primes are necessary for an assertion about the entire adelic family.
Suppose \(X(K)\ne\varnothing\), let \(v\) be a finite place of good reduction of residue
characteristic \(r\), and omit \emph{all} groups with order divisible by \(r\). Change a
rational point at \(v\) to a different point in its residue disk, leaving all other components
fixed. These two local points have conjugate sections in the quotient with maximal
prime-to-\(r\) geometric kernel. Indeed the map to the fundamental group of the special fiber,
together with the map to \(G_{K_v}\), identifies this quotient with the pullback of the
corresponding special-fiber sequence along the residue Galois map, again taking the maximal
prime-to-\(r\) quotient only on the geometric kernel. This follows from smooth proper
specialization \cite[Exp.~X, Th\'eor\`eme~3.8 and Corollaire~3.9]{SGA1}, \cite[Tag~0C0R]{StacksF}, on these kernels. The
two reductions are equal. The cocycle of every retained torsor factors through this quotient
since its restriction to the geometric group is a homomorphism with prime-to-\(r\) image. Thus
the changed family survives every retained test and is nondiagonal.
\end{remark}

\begin{remark}[Why the geometric qualification matters]\label{rem:outer}
The statement using all geometrically supersolvable groups cannot in general be changed to a
statement using only torsors with cyclic refinements stable under the outer Galois action as in
\cite[Definition~2.6]{HW}. To see this, take Zywina's smooth plane quartic \cite[(1.1) and
Theorem~1.1]{Zyw} over \(\Q\). It has the point \([1:0:0]\) and the Galois representation on
the torsion of its Jacobian \(J\) has image \(\operatorname{GSp}_6(\wh\Z)\). In particular for
every prime \(r\), \(J[r]\) has no one-dimensional Galois quotient. Indeed the symplectic group
acts transitively on nonzero vectors, also for \(r=2\).

Use the rational point as origin for the arithmetic fundamental group. For a torsor under a
finite group scheme with geometric group \(H\) and cocycle \(c\), write \(M\subset H\) for the
image of the geometric group of the curve. Its map to \(M\) is equivariant for the Galois
action on \(H\) twisted by the restriction of \(c\) to the base-point section. If a normal
series \(H_i\) with cyclic factors is preserved by the outer action, it is also preserved under
this twist. For \(M\ne1\) take the first \(i\) with \(M\subset H_i\). Then \(M/(M\cap
H_{i-1})\) is nonzero cyclic, with an equivariant quotient of some prime order \(r\). This
gives a one-dimensional quotient of the maximal elementary abelian \(r\)-quotient of the
geometric fundamental group, which is \(J[r]\), a contradiction. Thus every such torsor comes
from the ground field and every local family survives it. There are nondiagonal families by
changing one component in a local disk.
\end{remark}

\subsection{Full sections}
For the implication from finite descent see
\cite[Theorem~8.2]{Local}. The argument below uses Tamagawa's
neighborhood criterion \cite[Proposition~2.8(iv)]{Tam},
also stated in \cite[Proposition~21]{BrBir}.
For Selmer sections see Steklov
\cite[Lemma~3.18 and Proposition~3.19]{SteSel}, following
\cite[Corollary~5]{Stix}. For abelian descent on neighborhoods
with finite support see Zhou
\cite[Lemma~2.3 and Proposition~2.4]{Zhou}. The latter proposition
assumes a Selmer section and support at all finite places.
Its proof notes that density one suffices for the support.
Section~\ref{sec:outside} also permits omission of the local
point condition at finitely many places.
\begin{proof}[Proof of Corollary~\ref{th:sc}]
For each completion choose compatible algebraic closures. The
arithmetic fundamental group of \(X_{K_v}\) is the pullback of that
of \(X\) along \(G_{K_v}\to G_K\), by invariance of the geometric
fundamental group of a proper curve under extension of algebraically closed fields \cite[Tag~0A49]{StacksF}.
Thus the section restricts to a full local section. At a finite place
apply \cite[Theorem~1.1]{Local}. At a real place use the real section
theorem in the form of \cite[Introduction, Theorem]{BV}. The same statements hold on every connected finite
\'etale neighborhood of the section. Each such curve is geometrically connected when its
subgroup contains the section image, and has genus at least two. Its induced local family
survives all finite torsors by evaluation on the full section. Theorem~\ref{th:descent} thus
gives a rational point on every neighborhood.

Choose nested open characteristic subgroups \(U\) of \(\Delta\)
with intersection one, using finite generation. The neighborhoods
\(U s(G_K)\) are cofinal, and the images of their rational points
in \(X(K)\) form nested nonempty subsets of a finite set by
Faltings \cite[Satz~7]{Fa}. For a point in the intersection
the lifting criterion gives geometric conjugacy to \(s\) in
each \(\pi_1(X)/U\). Compactness of \(\Delta\) gives a single
conjugator. For injectivity use one rational point as Abel--Jacobi
base point. A second point with the same section class differs
from it in the Jacobian by an element of
\(\bigcap_{m\ge1}m(\Jac X)(K)=0\) by Kummer theory and
Mordell--Weil.
\end{proof}

\subsection{Omitting a finite set of local hypotheses}\label{sec:outside}

The estimates through Section~\ref{sec:exclude} also give
the following conclusion directly from a partial set of
local point conditions.

\begin{proposition}\label{pr:cofinite}
Let \(s\) be a full section over the number field \(K\).
Suppose its restrictions are induced by local points at all finite
places outside a fixed finite set \(\mathcal B\) of finite places. Then \(s\) is induced by
a unique point of \(X(K)\).
\end{proposition}
\begin{proof}
Enlarge \(\mathcal B\) to include every place over each rational
prime below it, so that \(\Sigma_{\mathcal B}\) below is stable
under \(\Omega\). Choose matching points \(x_v\) for all finite
\(v\notin\mathcal B\). Take the single tower
given by the projection of \(s\) to the quotient with geometric kernel
\(T\), adjoining \(\mathcal B\) to \(S\) in Section~\ref{sec:coh}.
The local hypothesis there is used to check the inertia action outside
\(S\), so the proof of Theorem~\ref{th:loc} applies. At every level \(s\)
lifts to this neighborhood. For every finite \(v\notin\mathcal B\) a geometric
conjugator identifying the point section with \(s_v\) gives a lift of
\(x_v\) to that neighborhood with the prescribed section, by the
coset argument of Section~\ref{sec:finish}.

\smallskip\noindent\emph{Cost of the missing places.}
Use the notation of Section~\ref{sec:deck} at level \(n\).
Let \(\Sigma_{\mathcal B}\) be the places of \(E\) over \(\mathcal B\),
and let \(D_v\subset G_0\) be a decomposition group above \(v\).
Replace \(\mathcal E\) in \eqref{eq:units} by
\(\mathcal E_{\mathcal B}=\cO_{E,\Sigma_{\mathcal B}}^\times\otimes\Q\).
By the divisor sequence up to finite class group, exactness in
characteristic zero and Frobenius reciprocity, the number of additional
columns needed in the unit matrix is
\[
 b_{\mathcal B,n}
 =\dim_\Q\Hom_{G_0}(W,\Q[\Sigma_{\mathcal B}])
 =\sum_{v\in\mathcal B}\dim_\Q (W^*)^{D_v}
 \ \le\ \sum_{v\in\mathcal B}\#(G_{K_v}\backslash T_n)
 =o(N_n).
\]
The inequality uses \(W\subset\Q[T_n]\) and semisimplicity in
characteristic zero. To bound the orbit counts, for each
\(v\in\mathcal B\) take an element of \(G_{K_v}\) in the
principal congruence kernel on \(T\) (modulo four at two)
with cyclotomic multiplier different from one. This is
possible since the finite extension defining this kernel
contains only finitely many \(\ell\)-power roots of unity.
Its fixed space in \(T\otimes\Ql\) is isotropic by the
multiplier condition and has codimension at least \(g\ge2\).
The cycle calculation in Proposition~\ref{pr:unit} now
applies to this one local element. Its orbits refine those
of \(G_{K_v}\), so
\(b_{\mathcal B,n}\ll_{\mathcal B}N_n/\ell^n\), uniformly in
enlargements of \(E\), also at places above \(\ell\) or of bad reduction.

Choose a single level with
\[
               (m-B_n)/2\ge m/5>\delta_n+d+d b_n+b_{\mathcal B,n}.
\]
At a sufficiently large split \(p\) avoid the residue characteristics
of \(\mathcal B\). In the abelian projection of
Proposition~\ref{pr:height} the compatible classes in \(H^1(K,A)[p^j]\)
are locally zero also at \(v\in\mathcal B\). Indeed local Tate duality \cite[\S\S3--8]{Ta}
identifies the dual of \(H^1(K_v,A)[p^\infty]\) with the pro-\(p\)
completion of \(\wh A(K_v)\), which is finite since \(v\nmid p\).
A compatible sequence in the finite \(p\)-primary group under multiplication by
\(p\) vanishes. Thus \(T_p\shag(A/K)=0\) suffices as before. At the chosen level we use \cite[Theorem~1.1]{Sha}
for \(A/K\). At archimedean places the odd primary obstruction is
automatically zero.

Enlarge \(S_0\) by \(\Sigma_{\mathcal B}\). The compactness argument for
the two sequences of sections allows ramification there. Compute
\eqref{eq:ord} only away from \(\Sigma_{\mathcal B}\) and subtract a
\(G_0\)-equivariant rational lift of the known valuations on
\(S_0\setminus\Sigma_{\mathcal B}\), choosing the lift with zero
valuations on \(\Sigma_{\mathcal B}\). After tensoring with \(\Q_p\)
the remainder belongs to \(\mathcal E_{\mathcal B}\otimes\Q_p\).
The argument with \eqref{eq:ordp} and averaging therefore gives
\eqref{eq:ht} with the enlarged unit image. There is still a finite
list of coefficient data.

In Section~\ref{sec:alg} include the scalar logarithms of all conjugates
of the extra columns in
\(k_{\rm low}\). In Section~\ref{sec:exclude} include them in the
constant package, starting the multiplicative basis with the ordinary
units as there. Keep \(c(\alpha)\) defined on the ordinary units.
For every specialization the additional columns lower the rank
modulo the unit image by at most \(b_{\mathcal B,n}\). In the algebraic
case the available rank is at least \(m/5-b_{\mathcal B,n}\).
In the moving case \(c>d\) already gives a contradiction, and for
\(c\le d\) the available rank is at least
\(m/5-b_n d-b_{\mathcal B,n}>\delta_n+d\).
Thus the same two dimension arguments give a finite closed support
\(Z\subset X\) for the \(x_v\) above all sufficiently large rational
primes split completely in \(E\), by projection from the chosen cover.

\smallskip\noindent\emph{Descent with no conditions at the omitted places.}
Let \(Y\) be any connected finite \'etale neighborhood of \(s\).
At each finite \(v\notin\mathcal B\), choose once a matching point of
\(Y(K_v)\) over \(x_v\) and use its base changes at every place over
\(v\). These points are supported above
\(Z\) at the indicated primes. Enlarge \(E\) to a finite Galois
extension \(L/\Q\) over which the inverse image of \(Z\) on \(Y\)
splits and \(Y\) has a base point. Embed \(Y_L\) into \(J=\Jac Y_L\)
using that point. Denote the images of the support by
\(z_1,\ldots,z_h\in J(L)\). This list is nonempty by the existence
of the supported points. The abelianized section over \(L\) gives
\[
          P\in\varprojlim_{N=j!} H^1(L,J[N]).
\]
By finiteness of the level invariants the displayed group
equals \(H^1(L,TJ)\) for the full Tate module \(TJ\).
The localizations of \(P\) away from \(\mathcal B\) are the
Kummer classes of the chosen lifts. At all but finitely many
unramified places of \(L\) of absolute degree one, at least one
\(P-z_i\) therefore vanishes locally. Since these places have
density one, Porowski's finite covering property
\cite[Definition~2.2 and Corollary~2.13]{Por} gives \(P=z_i\)
for some \(i\). Equivalently, Proposition~\ref{pr:detect}
detects any finite list of nonzero differences simultaneously
above sufficiently late terms of a sequence splitting in \(L\).
Both arguments apply to full cohomology.
Injectivity of the full local Kummer map on \(J(L_w)\) gives equality
with the specified local point at every finite \(w\) away from
\(\mathcal B\). Thus the point lies on \(Y_L\), and the equality
with a base-changed family implies descent to \(Y(K)\).
Every neighborhood now has a rational point. The compactness argument with nested finite sets
in the preceding subsection identifies the
given section with a point section. Injectivity is unchanged.
\end{proof}

Thus the local assertion at odd residue characteristics alone
suffices for Corollary~\ref{th:sc}. Take
\(\mathcal B=\{v:v\mid2\}\) and apply
\cite[Theorem~1.1]{Local} at the other finite places.
See also \cite[Theorem~C]{Goel} for the odd-prime case.
\section{Consequences for other forms of the section conjecture}\label{sec:fg}

For the extension from number fields to positive transcendence
degree we use Bresciani's specialization theorem and
OpenAI's strong Bombieri--Lang theorem
\cite[Theorems~C(i) and~14.1]{Voj}.

\begin{corollary}\label{cor:fgen}
Let \(k\) be a finitely generated extension of \(\Q\).
\begin{enumerate}[leftmargin=*]
\item The proper section map of Corollary~\ref{th:sc} is bijective over \(k\).
\item On a smooth geometrically connected hyperbolic curve over \(k\), every section is
geometric or cuspidal.
\item For any smooth proper geometrically connected curve \(C/k\), in any genus, the image of
every continuous section of \(G_{k(C)}\to G_k\) is contained in a decomposition group over a
unique \(k\)-point of \(C\).
\end{enumerate}
\end{corollary}
\begin{proof}
\smallskip\noindent
\emph{Proper curves.}
For a proper curve of genus at least two, every specialization
in the sense of \cite[\S1.3]{Br} is proper of the same genus.
Indeed the genus is constant in the smooth projective family,
and its finite \'etale divisor of markings is empty on the
generic fiber, hence empty on the integral base. The number-field
specializations satisfy the conjecture by Corollary~\ref{th:sc}.

For the weak Bombieri--Lang hypothesis of
\cite[Theorem~A]{Br}, let \(V\) be a positive-dimensional
variety of general type over a finitely generated field of
characteristic zero. If \(V\) is geometrically integral, take
a smooth projective model. With empty boundary,
\cite[Theorems~C(i) and~14.1]{Voj} give finiteness of the
rational points off a proper closed subset of the model.
Restricting to a common dense open shows non-density on \(V\).
If \(V\) is integral but geometrically reducible, its geometric
components are conjugate and disjoint on the smooth locus,
so this locus has no rational points. Thus
\cite[Theorem~A and Lemma~3.5]{Br} give (1).

There are also reductions avoiding Bombieri--Lang.
Sa\"idi \cite[Theorem~C]{Sai} deduces (1) from the number-field
case when the geometric curve descends to \(\qb\).
For non-isotrivial curves (1) is the assertion of
Goel \cite[Theorem~A]{Goel}. A separate route uses
Sa\"idi \cite[Definition~0.2(iii) and Corollary~B]{Sai}.
It requires vanishing of the full Tate module of the
Tate--Shafarevich group of an abelian scheme over a
separated smooth connected curve over each finitely
generated field of characteristic zero. Goel
\cite[Theorem~1.2]{GoDS} states finiteness for the
corresponding group of the generic abelian variety.
Indeed one may pass to the relative algebraic closure of
the constants in the function field. These new constants
form a finite separable extension and are regular everywhere
by normality. The curve is now smooth and geometrically integral.
Its closed points and completed fields are unchanged, and its
prime divisors are precisely the closed points, also for an
open base.

\smallskip\noindent
\emph{Open and birational sections.}
Over \(\Q\), assertion (3) is stated by Peng
\cite[Theorem~1.1]{Peng} and Goel \cite[Theorem~1.2]{GoQ}.
Peng also gives uniqueness of the prolongation for a fixed
homomorphism. For criteria in terms of representations
from the Legendre family see Steklov
\cite[Theorems~A and~B]{SteBir}.
Goel treats (3) over totally real fields
\cite[Theorem~A]{GoelTR} and in positive transcendence degree
\cite[Theorem~B]{Goel}.

For the implication from (1) to (2) see
Bresciani \cite[Theorem~8.1]{BrImp}. For the number-field case
see Stix \cite[Proposition~103]{StBook}, and for the orbicurve
argument see Borne and Emsalem \cite[\S2.2.3]{BoEm}. The implication
to (3) by Tamagawa's limit argument
\cite[Proposition~2.8(iv)]{Tam} is recorded in
\cite[Introduction]{SaiTy}. Sa\"idi and Tyler
\cite[Theorem~C]{SaiTy} also reduce the birational assertion
over finitely generated fields to that over number fields.

For the common neighborhood argument in the open case
put \(\Pi=\pi_1(U)\), with \(U\subset C\) hyperbolic and
\(C\) its smooth projective completion. In the birational
case put \(\Pi=G_{k(C)}\). Let \(\Delta\) denote the geometric
kernel and fix a section \(s\). For open normal subgroups
\(N\subset\Pi\) use \(D=\Delta\cap N\). These \(D\) are
cofinal in the open subgroups of \(\Delta\) by the subspace
topology. Each \(D s(G_k)\) is a closed subgroup of index
\([\Delta:D]\), hence open, and projects onto \(G_k\).
Its cover is geometrically connected. Denote the corresponding
smooth projective normalization over \(C\) by \(C_D\).

It suffices to find one geometric cover whose compactification has
genus at least two. By cofinality and Riemann--Hurwitz every
finer \(D\) then has this property. If \(C\) already has genus at
least two, use the identity. In genus zero take three geometric
punctures as \(0,1,\infty\) and use \(w^5=z(z-1)\). Total
ramification at all three gives genus two. In genus one send
the two handle generators to distinct transpositions of \(S_3\)
and a puncture loop to the inverse of their commutator, with
other puncture loops trivial. Riemann existence gives a connected
geometric \(S_3\)-cover. The commutator has order three, so
ramification raises the genus above one. In the birational case
one may first delete sufficiently many geometric points.

For each such \(D\) the section induces a section on \(C_D\).
Part (1) gives a unique \(k\)-point \(x_D\) inducing its class.
Functoriality and injectivity imply compatibility, so these points
lie above one \(x\in C(k)\).

To see the stabilizer explicitly, realize
\(\Pi=\Gal(\Omega/k(C))\), where \(\Omega\) is the maximal extension
unramified over \(U\) in the open case and a separable closure in the
birational case. In both cases \(\Omega\) contains \(\bar k\). We have
\[
 k(C_D)=\Omega^{D s(G_k)},\qquad
 \bar k(C_D)=k(C_D)\bar k=\Omega^D,\qquad
 \Omega=\bigcup_D\Omega^D .
\]
The middle equality follows by intersecting \(D s(G_k)\) with
\(\Delta\). The last follows from cofinality. Each rational point
\(x_D\) gives one geometric point on \((C_D)_{\bar k}\) above it,
fixed by the descent action of \(s(G_k)\). Their compatible valuations
define a prolongation of \(x\) to \(\Omega\) fixed by \(s(G_k)\).
Its stabilizer is the decomposition group. Over an interior point of
\(U\) the inertia is trivial, so this gives the point section. Over
a puncture the containment is exactly the cuspidal condition.

Conversely, any prolongation fixed by \(s(G_k)\) gives at each such
level a geometric point invariant under descent and hence a rational
point on \(C_D\). Its decomposition group in \(D s(G_k)\) maps to
the decomposition group of this point in \(\pi_1(C_D)\), where the
inertia has been killed. The projected section therefore induces
the class of this rational point. By (1) the point is \(x_D\).
The prolongation is determined by these restrictions since
\(\Omega=\bigcup_D\Omega^D\). Thus for a fixed homomorphism
the center and the invariant valuation ring are unique.
\end{proof}

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\medskip
\noindent{\small The dates of the OpenAI editions below refer to
the repository releases. Dates printed on individual title pages
can differ. Numbering refers to the editions specified here.\par}

\end{document}